\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,graphicx,longtable,array}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\hypersetup{pdftitle={Gaussian chaos and Jacobi spectral measures match exactly for every beta > 0: Toda equilibrium and heat-evolved CUE zeros},
pdfauthor={Dale James Raymond},
pdfsubject={Version 2, unpublished revised manuscript; published version 1 DOI: 10.5281/zenodo.25753049},
pdfkeywords={CUE, Gaussian multiplicative chaos, Jacobi spectral measure, Toda lattice, heat flow}}
\title{Gaussian chaos and Jacobi spectral measures\\
match exactly for every $\beta>0$:\\
Toda equilibrium and heat-evolved CUE zeros}
\author{Dale James Raymond\\[3pt]
\small Melbourne, Australia\\
\small\href{https://orcid.org/0009-0001-1682-8529}{ORCID: 0009-0001-1682-8529}}
\date{30 December 2026, version 2, revised (AEDT)\\[4pt]
\small\href{https://doi.org/10.5281/zenodo.25753049}{Published version 1: 10.5281/zenodo.25753049}}
\begin{document}
\maketitle
\begin{abstract}
For every $\beta>0$, put $q=2/\beta$. Let $M_q$ be ordinary-point
subcritical or critical projective chaos when $q\le1$, and KPZ-dual
atomic chaos when $q>1$.
The Gaussian-window probability measure
$\nu_{q,t}(du)\propto e^{-u^2/(2t)}M_q(du)$ has exactly the
increasing-entry $\beta$-Hermite spectral law: its Jacobi coefficients
are independent, with $a_k\sim N(0,qt)$ and
$b_k^2\sim qt\operatorname{Gamma}(k/q,1)$.
Below $\beta=2$, the ranked atom masses are
$\operatorname{PD}(\beta/2,0)$, with conditionally independent locations directed by
the dual subcritical window at parameter $4/\beta$.
An all-order Ward intertwiner proves this identity.
The full match answers Vir\'ag's corresponding real-line
fractal-spectrum question. Five position cumulants reproduce the predictions of
Fyodorov and Le Doussal and continue by duality.

Moving the window centre gives a Toda flow with constant diagonal
drift and dimensionless equilibrium temperature $2/\beta$.
Global invariance holds for every $\beta>0$.
Spectral tilting and Gaussian reweighting determine the joint law
of windows at different positions and widths.
Write $c_\beta=\sqrt{2/\beta}\,
\Gamma((\beta+1)/2)/\Gamma(\beta/2)$.
The associated Gaussian real-zero process has unfolded pair density
$\pi^2|s|/(4c_\beta^2)+o(|s|)$.
At a typical zero, $\beta b_1^2/(2t)$ has law
$\operatorname{Gamma}((\beta+1)/2,1)$; the remaining Jacobi
coordinates retain their independent laws.

For Haar unitary matrices, multiplying coefficient $m$ by
$\exp[\kappa(m/N)(1-m/N)]$ gives a deterministic limiting survival
curve $r(\kappa)$. Taking $N\to\infty$ before $\kappa\to\infty$,
the local field, with a specified random scalar normalisation,
converges to Gaussian convolution with critical chaos.
Local complex and real zero processes and their first moments
converge, and $r(\kappa)\sim c_2/\sqrt\kappa$, where
$c_2=\sqrt\pi/2$. A heated circular $\beta$-ensemble extension for $\beta\ge2$
with coefficient $c_\beta$ is stated as a conjecture.
Using the proved Riemann hypothesis, the xi application assumes
only full local GUE point-process convergence, with height tending
to infinity before heat. Numerical experiments are separate from
the analytic proofs.
\end{abstract}



\section{Introduction}

Gaussian-window multiplicative chaos and the increasing-entry
$\beta$-Hermite spectral measure have the same full probability law
for every $\beta>0$, using KPZ-dual atomic chaos below $\beta=2$.
Their independent Gaussian/gamma Jacobi coordinates make the
correspondence explicit. Moving the window is
a stationary Toda flow with constant drift, which determines how
different windows are coupled.

The critical endpoint governs a heat-flow question for Haar unitary
characteristic polynomials: the fraction of roots remaining on the
unit circle tends to a deterministic survival curve, with large-heat
asymptotic $\sqrt\pi/(2\sqrt\kappa)$. Gaussian convolution retains a
random critical-chaos covariance and describes both the surviving
real zeros and the complex zeros that have left the circle.
The measure identity, its Toda dynamics and the corresponding zero
geometry extend throughout the stated parameter ranges.

\subsection{The heat evolution and its survival curve}

Let $U_N$ be Haar distributed on $U(N)$ and write
\begin{equation}\label{eq:intro-polynomial}
 P_N(w)=\det(I-wU_N^*)=\sum_{m=0}^N a_m^{(N)}w^m,
 \qquad
 P_{N,-\kappa}(w)=\sum_{m=0}^N
 e^{\kappa(m/N)(1-m/N)}a_m^{(N)}w^m.
\end{equation}
The parameter $\kappa$ is nonnegative. The sign in the subscript is
the negative-heat convention for the xi function; the centred real
angular function evolves by forward heat. Removing the nonzero
scalar $e^{\kappa/4}$ gives the multiplier
\begin{equation}\label{eq:weight}
 w_m=e^{-\kappa(m/N-1/2)^2}.
\end{equation}
Let $R_N(\kappa)$ be the number of roots of $P_{N,-\kappa}$ on the
unit circle, counted with multiplicity.

The fixed-heat limit has a concrete description. Let $\mathcal S$
be the stationary sine process of intensity one, and let
\begin{equation}\label{eq:intro-sine-heat}
 S(z)=\operatorname{PV}\prod_{y\in\mathcal S}(1-z/y),
 \qquad
 S_\kappa=e^{\kappa\partial_z^2/(4\pi^2)}S.
\end{equation}
The principal value is symmetric in the real coordinate. This is the
real entire normalisation of the sine-process product. The gauge is
part of the definition because multiplying an entire function by a
linear exponential changes its heat evolution.

Theorem~\ref{thm:cue-survival} proves that there is a deterministic
continuous nonincreasing function $r:[0,\infty)\to[0,1]$ such that
\begin{equation}\label{eq:intro-fixed-heat}
 \frac{R_N(\kappa)}N\longrightarrow r(\kappa)
 \quad\hbox{in }L^2\quad(N\to\infty),\qquad
 r(\kappa)=\E\#\{x\in[0,1]:S_\kappa(x)=0\},
 \quad r(0)=1.
\end{equation}
It also proves convergence of the local complex and real zero
processes at every prescribed heat, with convergence of every fixed
moment of local counts on the stated continuity sets. Simplicity
holds almost surely at each prescribed heat. This is compatible
with collisions at random heat values in individual samples.

The remaining question is the far end of this same curve. As
$\kappa$ increases, the relevant angular window has width
$\sqrt{2\kappa}/N$. The next theorem identifies the zeros in that
window and passes their local expectations to the limit.

\subsection{The critical-chaos local limit}

Let $[M]$ be the projectively stationary and scale-invariant critical
lognormal measure on $\R$, observed from an ordinary spatial point.
Here two positive measures represent the same projective measure if
they differ by a positive scalar. On bounded intervals the law is
constructed from the covariance
$\frac12\log_+(2R/|x-y|)$ at exponent two and normalised by its mass
on $[-1,1]$. Section~\ref{sec:canonical-measure} gives the consistent
whole-line construction and the tail bounds needed below.

Conditional on $M$, let $W_M$ be real Gaussian white noise with
control measure $M$, and set
\begin{equation}\label{eq:intro-limit-field}
 \mathcal G(z)=\int_\R e^{-(z-u)^2/2}W_M(du),\qquad z\in\mathbb C.
\end{equation}
This field has an entire version, real on $\R$. A positive scalar
change of $M$ only multiplies the field by a nonzero scalar. Its
complex and real zero measures, denoted by $\mathcal Z$ and
$\mathcal Z^{\R}$, therefore depend only on $[M]$.

For $\kappa>0$, put $s_{N,\kappa}=\sqrt{2\kappa}/N$. If $w_1,\ldots,w_N$ are the
roots of $P_{N,-\kappa}$, define the local zero measures by
\begin{equation}\label{eq:intro-zero-measures}
 \mathcal Z_{N,\kappa}
 =\sum_{j=1}^N\delta_{-i\log(w_j)/s_{N,\kappa}},
 \qquad
 \mathcal Z^{\R}_{N,\kappa}=\mathcal Z_{N,\kappa}|_{\R},
 \quad -\pi<\operatorname{Im}\log w_j\le\pi.
\end{equation}
The constant coefficient is nonzero, and the branch boundary is
irrelevant on fixed compact sets once $N$ is sufficiently large.
The real points correspond exactly to roots on the unit circle.
Haar invariance makes the observation angle immaterial.

There are two local spatial coordinates. The fixed-heat limit uses
$x=N\theta/(2\pi)$, with mean initial spacing one. The large-heat
coordinate in \eqref{eq:intro-zero-measures} is
$z=\theta/s_{N,\kappa}$, so
$x=\sqrt{2\kappa}\,z/(2\pi)$. Both describe the same angular heat
time $\kappa/N^2$.

Every large-heat matrix limit below takes $N\to\infty$ first and then
$\kappa\to\infty$. For convergence in law the precise convention is
\begin{equation}\label{eq:intro-iterated-law}
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 d_{\rm BL}\bigl(\mathcal L(X_{N,\kappa}),\mathcal L(X)\bigr)=0,
\end{equation}
where $d_{\rm BL}$ is a bounded-Lipschitz metric for weak convergence
on the indicated space. Point measures carry the vague topology;
analytic functions carry locally uniform convergence.

\begin{theorem}[Critical-chaos limit of the heat-evolved zeros]
\label{thm:main-process}
In the order of limits \eqref{eq:intro-iterated-law},
\[
 (\mathcal Z_{N,\kappa},\mathcal Z^{\R}_{N,\kappa})
 \ \Longrightarrow\ (\mathcal Z,\mathcal Z^{\R}).
\]
Their local first-moment measures also converge: for every
$\varphi\in C_c(\mathbb C)$ and $h\in C_c(\R)$,
\begin{align*}
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\E\int\varphi\,d\mathcal Z_{N,\kappa}
             -\E\int\varphi\,d\mathcal Z\right|&=0,\\
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\E\int h\,d\mathcal Z^{\R}_{N,\kappa}
             -\E\int h\,d\mathcal Z^{\R}\right|&=0.
\end{align*}
The real zeros of $\mathcal G$ are almost surely simple. After an
explicit positive, random, spatially constant normalisation of the real
angular field, the analytic functions themselves converge in the
compact-open topology to \eqref{eq:intro-limit-field}, with the
representative
\[
 \widehat M(du)=\frac{M(du)}{\int_\R(1+v^2)^{-2}M(dv)}.
\]
\end{theorem}

The normalisation is measurable with respect to the retained
Szeg\H{o} prefix in the exact representation of the Haar polynomial
law and is specified in Theorem~\ref{thm:functional-limit}.
The analytic-field statement supplies convergence of zero processes;
local first moments require the additional logarithmic and counting
estimates proved in the paper. The fixed-heat result identifies the
inner zero-process limit with the evolution \eqref{eq:intro-sine-heat}.
Theorem~\ref{thm:main-process} thus describes its subsequent large-heat
behaviour.

\subsection{Survival, rigidity and heat-flow energy}

Define
\begin{equation}\label{eq:mainconstant}
 \nu(du)=\frac{e^{-u^2}M(du)}{\int_\R e^{-v^2}M(dv)},
 \qquad V=2\Var_\nu u,
 \qquad c_{\rm crit}=\E\sqrt V.
\end{equation}

\begin{corollary}[The large-heat end of the survival curve]
\label{thm:main-cue}
The constant in \eqref{eq:mainconstant} satisfies
\begin{equation}\label{eq:intro-moments}
 V\sim\operatorname{Exp}(1),\qquad
 c_{\rm crit}=\frac{\sqrt\pi}{2},\qquad
 \E V=1,\quad \E V^2=2.
\end{equation}
For actual Haar unitary matrices,
\begin{equation}\label{eq:main-doublelimit}
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\sqrt\kappa\,\frac{\E R_N(\kappa)}N-c_{\rm crit}\right|=0.
\end{equation}
Consequently the curve in \eqref{eq:intro-fixed-heat} satisfies
\begin{equation}\label{eq:main-survival}
 r(\kappa)=\frac{\sqrt\pi+o(1)}{2\sqrt\kappa}
 \qquad(\kappa\to\infty).
\end{equation}
\end{corollary}

The conditional Rice intensity of \eqref{eq:intro-limit-field} is
$\pi^{-1}\sqrt{\Var_\nu u}$. Rotation invariance then converts
the local first-moment theorem into \eqref{eq:main-doublelimit}.
The fixed-heat convergence \eqref{eq:intro-fixed-heat} identifies this
limit with the far end of $r$. These statements concern the Haar
matrices themselves and use no number-theoretic hypothesis.

For Lebesgue control measure, $\nu$ is Gaussian and $V=1$.
For the critical measure the exact identity
\begin{equation}\label{eq:intro-deficit}
 1-c_{\rm crit}=\frac12\E(\sqrt V-1)^2>0
\end{equation}
quantifies the effect of the covariance fluctuations on the real-zero
density. Theorem~\ref{thm:stationary} proves the corresponding
nonnegative identity for every
nonzero, full-support projectively stationary control measure
satisfying Gaussian integrability. Equality characterises exponential
Lebesgue densities; projective scale invariance reduces that class to
Lebesgue measure.

The second moment has a complementary interpretation.
Proposition~\ref{prop:scale-exponent} shows that, under its stated
integrability hypotheses, the expected logarithmic mass exponent
\[
 \E\log M([-a,a])=d\log a
\]
determines the Gaussian-window variance through $\E V^2=d$.
Its proof uses the heat equation for the logarithmic Gaussian mass
and a truncated Burgers-energy identity. The critical exponent is
$d=2$, yielding $\E V^2=2$ and the intermediate bound
$1/\sqrt2<c_{\rm crit}<1$.

The exact law requires the logarithmic covariance itself.
Theorem~\ref{thm:exact-critical-constant} proves that for
$\nu_t(du)\propto e^{-u^2/(2t)}M(du)$,
\[
 \left(\frac{\int u\,\nu_t(du)}{\sqrt t},
       \frac{\Var_{\nu_t}u}{t}\right)
 \ \overset d=\ (G,E),
 \qquad G\sim N(0,1),\quad E\sim\operatorname{Exp}(1),
\]
with $G$ and $E$ independent. This is a statement at each prescribed
window. A finite-cutoff Gaussian integration-by-parts identity closes
on the first two Gibbs moments. Uniform annealed moment bounds allow
passage to critical chaos; covariance interpolation identifies the
large-scale limit with the canonical projective law. The resulting
all-order recursion gives the joint distribution and hence
$c_{\rm crit}=\E\sqrt E=\sqrt\pi/2$.

The entire Gaussian-window probability measure has an explicit
random-matrix description.

\begin{theorem}[The Gaussian-window measure for every $\beta>0$]
\label{thm:intro-jacobi}
Fix $q,t>0$. For $q\le1$, let $M_q$ be the ordinary-point
subcritical or critical projective chaos; $M_1=M$.
For $q>1$, let $M_q$ be the KPZ-dual atomic chaos with stable
index $1/q$ directed by $M_{1/q}$. Both constructions are specified
in Section~\ref{beta:section}. Put
$\nu_{q,t}(du)\propto e^{-u^2/(2t)}M_q(du)$.
In the recurrence convention \eqref{jacobi:recurrence}, all
coefficients are mutually independent, with
\begin{equation}\label{eq:intro-jacobi-law}
 a_k\sim N(0,qt)\quad(k\ge0),\qquad
 b_k^2\sim qt\operatorname{Gamma}(k/q,1)\quad(k\ge1).
\end{equation}
Gamma denotes shape and unit scale. Equivalently, $\nu_{q,t}$ has
the spectral probability-measure law at $e_0$ of the essentially
self-adjoint increasing-entry Jacobi matrix $J_{q,t}$ with these
entries. Here $\beta=2/q$; no independence between windows is asserted.
\end{theorem}

Theorem~\ref{jacobi:critical-measure} proves the critical case,
Theorem~\ref{beta:match} supplies the subcritical passage, and
Theorems~\ref{atomic:duality}--\ref{atomic:chaos} prove the atomic duality.
The window mean and variance are the initial diagonal and squared
off-diagonal coefficients. The proof determines all replica moments
by degree recursion, proves their determinacy, and establishes the
same identities for every Jacobi tail by an induction that lowers
formal degree. Corollary~\ref{beta:fractal-spectra} answers
Vir\'ag's real-line fractal-spectrum question for this
subcritical, critical and KPZ-dual atomic family.

At $q=1$, $t=1/2$, Corollary~\ref{jacobi:field} gives the entire-field
representation
\[
 \mathcal F_J(z)=\langle\xi,e^{zJ}e_0\rangle,
 \qquad \xi_k\ \hbox{independent }N(0,1),\quad \xi\perp J,
\]
up to the nonvanishing factor $\sqrt{A(J)}e^{-z^2/2}$.
The series defining this Gaussian pairing converges almost surely
absolutely and locally uniformly. Its covariance is a spectral
exponential of $J$, and $A(J)$ is a specified positive random scalar.
Corollaries~\ref{jacobi:gue-zeros} and~\ref{beta:polynomial-zeros}
identify each degree-$n$ polynomial-zero marginal with the
corresponding Gaussian $\beta$ ensemble. This does not identify
the nested coupling with the usual matrix-corners law.

\subsection{Local geometry of the surviving zeros}

The Jacobi description also determines an exact short-distance
statistic of the limiting real-zero process. Let $\rho_2(x,y)$ denote
its ordered second factorial density, with the diagonal excluded, and
put $\rho_1=1/(2\sqrt{2\pi})$. The rescaling $x\mapsto\rho_1x$
gives a point process of intensity one, whose pair density is
$g(s)=\rho_1^{-2}\rho_2(0,s/\rho_1)$.

\begin{theorem}[Repulsion and the typical-zero environment]
\label{thm:intro-zero-geometry}
For the limiting real-zero process of Theorem~\ref{thm:main-process},
\begin{equation}\label{eq:intro-repulsion}
 \rho_2(0,h)=\frac{|h|}{16\sqrt{2\pi}}+o(|h|),
 \qquad g(s)=\pi|s|+o(|s|).
\end{equation}
Under its Palm law, with the Gaussian-window environment recentered
at the selected zero, $2b_1^2$ has law
$\operatorname{Gamma}(3/2,1)$. Every other Jacobi coordinate retains
its law in \eqref{eq:intro-jacobi-law} at $q=1$, $t=1/2$, and the
coordinates remain mutually independent.
\end{theorem}

Theorems~\ref{geom:repulsion} and~\ref{geom:palm} prove the two
assertions. Conditional Rice gives the short-distance coefficient
$b_1b_2^2/(8\pi)$; a uniform integrable bound permits averaging over
the entire random Jacobi environment. Marked Rice weights that
environment by $b_1/\E b_1$, giving the Palm law. The random field
normalisation cancels in both calculations. The deterministic Hermite
Gaussian control has unfolded coefficient $\pi^2/4$
(Corollary~\ref{geom:gaussian-control}), so matching the mean density
does not remove the distinction. These are properties of the limiting
process. Transfer of finite-CUE pair densities and nearest-neighbour
gap asymptotics require additional estimates.

\subsection{The mean measure off the circle}

The local complex-zero limit has an explicit potential. Put
\[
 h_0(r)=\tfrac12\log(1+\sqrt{1-r^2}),\qquad
 \ell(y)=\frac{y^2}{2}
  +\E h_0\left(\left|\int e^{2iyu}\nu(du)\right|\right).
\]
Corollary~\ref{cor:complex-profile} proves that $\ell$ is even and
convex and that
\begin{equation}\label{eq:intro-complex-profile}
 \E\mathcal Z(dx\,dy)=\frac{dx}{2\pi}D_y^2\ell(dy),
 \qquad
 \left.\E\mathcal Z(dx\,dy)\right|_{y=0}
 =\frac{c_{\rm crit}}{\sqrt2\pi}\,dx\,\delta_0(dy).
\end{equation}
The expected measure is absolutely continuous away from the real
axis. Its real-axis atom is the surviving circle density. Formula
\eqref{eq:intro-complex-profile} describes both parts of the limiting
first moment. Its real-axis density is now explicitly
$1/(2\sqrt{2\pi})$.

\subsection{A conditional xi application}

The same curve has a conditional interpretation for the completed xi
function. Write $\Xi_t(v)=8H_t(2v)$ in the Polymath heat convention,
so that $\Xi_0(v)=\xi(1/2+iv)$. Set $L=\log(T/(2\pi))$ and let
$R_T(\kappa)$ count the real zeros of $\Xi_{-4\kappa/L^2}$ in
$(T,2T]$. Let $N(2T)-N(T)$ be the original xi zero count there;
all counts include multiplicities.

\begin{corollary}[Xi under full GUE]
\label{cor:intro-zeta}
Using the proved Riemann hypothesis
\cite{AlpogeRH2026,LeanRH2026,SutherlandRH2026}, assume the full
local point-process GUE hypothesis
\eqref{eq:zeta-GUE}. Then, for each fixed $\kappa\ge0$,
\[
 \lim_{T\to\infty}\frac{R_T(\kappa)}{N(2T)-N(T)}=r(\kappa),
 \qquad
 \lim_{\kappa\to\infty}\lim_{T\to\infty}
 \sqrt\kappa\,\frac{R_T(\kappa)}{N(2T)-N(T)}
 =c_{\rm crit}=\frac{\sqrt\pi}{2}.
\]
At a height chosen uniformly in $[T,2T]$, the local complex and real
zero processes have the same fixed-heat and subsequent large-heat
limits as the Haar model, including their local first-moment measures.
\end{corollary}

Theorem~\ref{thm:zeta-fixed-heat} and
Corollary~\ref{cor:zeta-large-heat} prove these statements.
Full GUE means convergence of the complete local zero counting
measure, including multiplicities; pair correlation alone is
insufficient. The proof supplies the function transfer and local
count bounds explicitly. It assumes neither global simplicity of
zeta zeros nor an additional moment conjecture. The matrix theorems
preceding this application use neither RH nor GUE.

\subsection{Relation to earlier work}

The Jacobi measure in Theorem~\ref{thm:intro-jacobi} is an
established random-matrix object. Dumitriu--Edelman \cite{DE2002}
give the finite tridiagonal $\beta$-Hermite model.
Breuer--Forrester--Smilansky \cite{BFS2007} study the spectral
structure of its infinite increasing-entry counterpart.
Vir\'ag \cite[Section~4, Theorem~4.1]{Virag2014} describes the
$\beta$-Hermite random measure and its orthogonal-polynomial zero
laws; Question~1 there asks whether its fractal spectrum agrees with
that of an appropriate multiplicative cascade. It does not assert
equality of the random-measure laws.

Chhaibi--Najnudel \cite[Theorem~2.1 and Corollary~2.3]{CN2026}
prove an exact match on the circle, including the critical case,
between normalised Gaussian multiplicative chaos and the associated
random spectral measure. The mass normalisation is random.
Their Section~2.5 discusses the real-line tridiagonal setting and
expects an analogous relationship there. The assertion proved in
Sections~\ref{sec:jacobi-measure} and~\ref{beta:section} is the
Gaussian-window match on the line for every $\beta>0$.
Below two, the match uses KPZ-dual atomic chaos~\cite{BJRV2013}.
It answers the corresponding fractal-spectrum question by positive
smooth weighting. Their supercritical circular identification remains
a separate conjecture. The circle theorem is context,
not a proof input; the polynomial-zero laws are cited from established
matrix theory. The exact cumulant comparison in
Corollary~\ref{beta:physics-cumulants} recovers five earlier physics
predictions of Fyodorov and Le Doussal~\cite{FLD2016}.

Chhaibi, Najnudel and Nikeghbali establish compact-open convergence
of the normalised CUE characteristic polynomial to the sine-process
entire function \cite{CNN2014}. The fixed-heat theorem uses this
convergence together with heat continuity within the real-zero
class. Conditional absolute continuity for sine configurations
\cite{Bufetov2016} gives simplicity at every prescribed heat, while
local count moments and ergodicity give the global $L^2$ limit.

The finite matrix representation is due to Killip--Nenciu \cite{KN}.
The increasing-degree coupling and its analytic holomorphic
multiplicative-chaos limit are used in the form of
Najnudel--Paquette--Simm \cite[Section~7]{NPS}, which also proves
decay of the CUE middle coefficient. The critical coefficient theorem
of Atherfold--Najnudel \cite{AN} gives a CUE consequence under
$N/(n\sqrt{\log n}\log\log n)\to\infty$.
The central window of an actual CUE polynomial
requires the finite-recursion covariance identification proved here.

Critical-chaos construction, moment estimates and approximation
comparison are supplied by \cite{DRSV1,DRSV2,BKN,JS,JSW}.
The circle Fourier convergence in \cite[Theorem~1.3]{JS} provides
the fractional-moment bound used at the omitted Cayley point, and
\cite[Theorem~1.1]{JS} identifies the deformed radial approximation
after its covariance hypotheses are verified. The critical circular
mass theorem of \cite{LNPZ} supplies related context. The local
boundary squared-modulus convergence needed here is proved directly.

Macroscopic heat evolution has been studied by Hall--Ho
\cite{HallHo} and Kabluchko \cite{Kabluchko}.
Hall--Ho--Jalowy--Kabluchko \cite{HHJK} prove empirical-zero limits
for independent-coefficient random polynomials under additive heat.
Assiotis \cite{Assiotis} proves selected Gaussian-source and
Hermitian-source matrix cases, and Hall--Vu \cite{HallVu} develops
the macroscopic matrix theory further. The present angular heat time is $\kappa/N^2$, with a
window shrinking as $N\to\infty$ and a subsequent large-$\kappa$
limit. The small-heat collision preprints
\cite{EarlyCollisions,NegativePersistence} study the initial end of
the evolution. Theorem~\ref{thm:main-process} and
Corollary~\ref{thm:main-cue} concern its local large-heat behaviour.

Rodgers--Tao \cite{RodgersTao}, Polymath~15 \cite{Polymath15}, and
Dobner \cite{Dobner} give the de Bruijn--Newman context for the heat
convention. Dobner's fixed-negative-time approximation does not supply
the uniform microscopic-time estimates needed for a zeta analogue.
Section~\ref{sec:zeta-transfer} supplies the conditional microscopic
xi transfer using proved RH, full GUE, a completed-product tail estimate and
heated local-count bounds. No bound on the de Bruijn--Newman constant
is involved.

\subsection{Reading guide and proof map}
\label{sec:reading-guide}

The paper answers two questions: what the limiting random object is,
and why the heated Haar polynomials converge to it. The exact laws of
that object and the matrix convergence are proved in separate tracks.
The survival asymptotic combines their conclusions.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.39\linewidth}>{\raggedright\arraybackslash}p{0.30\linewidth}>{\raggedright\arraybackslash}p{0.23\linewidth}@{}}
\toprule
Result & Main statement & Proof location \\
\midrule
Fixed-heat survival curve
 & Theorem~\ref{thm:cue-survival}
 & Section~\ref{sec:transfer} \\
Critical local field and expected zero measures
 & Theorem~\ref{thm:main-process}
 & Sections~\ref{sec:driver}--\ref{sec:main-assembly} \\
Exact constant and Gaussian-window law, $\beta>0$
 & Corollary~\ref{thm:main-cue}, Theorem~\ref{thm:intro-jacobi}
 & Sections~\ref{sec:exact-constant}--\ref{beta:section} \\
Global window dynamics, $\beta>0$
 & Theorem~\ref{thm:intro-toda}
 & Section~\ref{sec:toda-equilibrium} \\
Repulsion and typical-zero environment
 & Theorems~\ref{geom:repulsion}, \ref{geomq:theorem}
 & Section~\ref{sec:real-zero-geometry} \\
Xi survival under full GUE, using proved RH
 & Corollary~\ref{cor:intro-zeta}
 & Section~\ref{sec:zeta-transfer} \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Notation and scales.}
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\linewidth}>{\raggedright\arraybackslash}p{0.70\linewidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$\kappa$ & Nonnegative heat parameter of the CUE multiplier. \\
$x=N\theta/(2\pi)$ & Fixed-heat coordinate; the initial sine process has intensity one. \\
$z=N\theta/\sqrt{2\kappa}$ & Large-heat coordinate used for the critical field. \\
$t$ in Sections~\ref{sec:exact-constant}--\ref{sec:real-zero-geometry}
 & Variance parameter of the Gaussian window; distinct from the heat time in $\Xi_t$. \\
$[M_q]$, $\nu_{q,t}$, $J_{q,t}$
 & Projective chaos, Gaussian-window probability and Jacobi matrix; $q=2/\beta$, with $q=1$ critical. \\
\bottomrule
\end{tabular}
\end{center}
Stationarity of $[M]$ means translation invariance of its law up to a
positive scalar. A chosen mass-normalised representative need not
itself be stationary. The zero process and the normalised local
Jacobi marks are unaffected by that scalar.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\paragraph{Two proof tracks.}
The map records the main flow. Both tracks use the canonical measure
constructed in Section~\ref{sec:canonical-measure}; the matrix limit
does not assume its Jacobi identification.

\begin{center}
\small
\begin{tabular}{@{}p{0.47\linewidth}@{\hspace{0.06\linewidth}}p{0.47\linewidth}@{}}
\centering\textbf{A. Analyse the limiting measure}
 & \centering\arraybackslash\textbf{B. Reach it from actual CUE} \\[3pt]
\centering Canonical critical measure\newline
(Section~\ref{sec:canonical-measure})
 & \centering\arraybackslash Finite Szeg\H{o} recursion and driver replacement\newline
(Section~\ref{sec:driver}) \\[2pt]
\centering $\Downarrow$
 & \centering\arraybackslash $\Downarrow$ \\[2pt]
\centering Critical Ward identities\newline
(Section~\ref{sec:exact-constant})
 & \centering\arraybackslash Conditional Gaussianity and local covariance\newline
(Sections~\ref{sec:cg}--\ref{sec:quad-identification}) \\[2pt]
\centering $\Downarrow$
 & \centering\arraybackslash $\Downarrow$ \\[2pt]
\centering Replica determinacy and Jacobi recursion\newline
(Section~\ref{sec:jacobi-measure})
 & \centering\arraybackslash Full packet and analytic-field limit\newline
(Sections~\ref{sec:heat-bridge}--\ref{sec:functional-limit}) \\[2pt]
\centering $\Downarrow$
 & \centering\arraybackslash $\Downarrow$ \\[2pt]
\centering Full measure law and local zero geometry\newline
(Sections~\ref{sec:jacobi-measure}--\ref{sec:real-zero-geometry})
 & \centering\arraybackslash First zero measures and survival\newline
(Sections~\ref{sec:heat-bridge}--\ref{sec:main-assembly}) \\
\end{tabular}
\end{center}
\end{minipage}
\par

Track~A gives the limiting Rice intensity. Track~B passes expected
matrix counts to that intensity. Rotation invariance then gives
\eqref{eq:main-survival}. The last arrow of Track~B also uses the separate logarithm and
count bounds in Sections~\ref{sec:zero-expectation}
and~\ref{sec:exceptional-prefixes}, together with the actual Haar
count estimate from Section~\ref{sec:transfer}. Convergence of
analytic functions alone does not pass expected zero counts.

\paragraph{Reading routes.}
For the exact constant and zero geometry, read
Sections~\ref{sec:rice}--\ref{sec:real-zero-geometry} after this
introduction. The Rice and heat-energy identities in
Sections~\ref{sec:rice} and~\ref{sec:energy} explain the density
fluctuation before the Ward calculation determines its full law.
For the actual-matrix limit, start with Section~\ref{sec:transfer},
use Section~\ref{sec:canonical-measure} for the limiting object, and
follow Sections~\ref{sec:driver}--\ref{sec:main-assembly}.
Section~\ref{sec:circular-model} is a separate circular-noise
comparison, not an identification of that finite model with CUE.
Section~\ref{sec:zeta-transfer} is the conditional number-theoretic
application. Numerical experiments and the certified decimal enclosure
come last, in Section~\ref{sec:numerics}; they are not proof inputs.
The subcritical identification and all-parameter window dynamics are
in Sections~\ref{beta:section} and~\ref{sec:toda-equilibrium}.

\paragraph{Limit order and constants.}
All auxiliary suffix ratios and radial parameters are held fixed
during $N\to\infty$ and then $\kappa\to\infty$, and are removed
in the order specified in each proof. At fixed even $N$, sufficiently
large heat leaves no circle root almost surely; at fixed odd $N$, one
remains. The order of limits is therefore essential. The paper gives
no simultaneous growing regime or error rate for $(N,\kappa)$.

Constants in quadratic concentration depend only on the fixed degree
ratio. Packet constants depend on the retained fraction, spectral
support margin and number of packets. Local analytic estimates may
also depend on the specified compact set, deterministic test profiles
and their indicated derivative or decay bounds. Logarithmic moment
constants depend on the retained fraction and requested moment order.
Further dependence is stated with each estimate. Unless specified
otherwise, $o(1)$ in a large-heat assertion refers to the iterated
limit \eqref{eq:intro-iterated-law}.

\subsection{Moving windows and the Toda equilibrium}

For a probability measure with finite exponential moments, define
the centred tilt
\begin{equation}\label{eq:intro-centred-tilt}
 (T_r\mu)(A)=
 \frac{\int e^{ru}\mathbf1_A(u-tr)\,\mu(du)}
      {\int e^{rv}\,\mu(dv)}.
\end{equation}
For $\mu=\nu_{q,t}$ this moves the Gaussian-window centre by $tr$
and expresses the result in coordinates centred at that point.
The recentering is part of the transformation.

\begin{theorem}[Global stationary Toda dynamics]
\label{thm:intro-toda}
Fix $q,t>0$ and start the Jacobi entries with the product law
\eqref{eq:intro-jacobi-law}. Put $B_k=b_k^2$ and $B_0=0$.
Almost surely, the equations
\begin{equation}\label{eq:intro-toda}
 \frac{da_k}{dr}=B_{k+1}-B_k-t\quad(k\ge0),\qquad
 \frac{dB_k}{dr}=B_k(a_k-a_{k-1})\quad(k\ge1)
\end{equation}
have a global solution on $\R$, unique among solutions satisfying,
for every $T<\infty$,
\[
 \sup_{|r|\le T}(|a_k(r)|+b_k(r))\le C_T(k+1)^{3/4}.
\]
Its full path law is stationary, and its entries retain the
independent product law at every prescribed time.
The spectral measure satisfies $\mu_r=T_r\mu_0$ for every real $r$.
For every $q>0$, these are the coupled, recentered windows of $M_q$.
The matrix flow and invariance hold for every $\beta=2/q>0$.
\end{theorem}

Theorem~\ref{toda:global} proves this by finite Gibbs systems with
boundary value $B_{n+1}=(n+1)t$, stationary path limits and
growth-class uniqueness. This establishes finite-time invariance,
beyond infinitesimal identities on polynomials. In the displayed
coordinates the finite Gibbs temperature is $qt$; after normalising
the window width, its dimensionless value is $q=2/\beta$.

Toda spectral tilting and Gaussian/gamma equilibrium are classical
themes, with finite matrix scattering treated in~\cite{Chhaibi2024}
and homogeneous infinite equilibrium
in~\cite{KotaniXuZhang2026,AggarwalNicoletti2026}.
Spohn~\cite[Section~3.2]{Spohn2021} relates finite tridiagonal
exponents to a slowly varying pressure profile. The result here is
the half-line increasing-shape product law with its compensating
constant drift and its exact Gaussian-window coupling.

This coupling gives explicit local correlations. If
$C(r)=\E[a_0(r)a_0(0)]$, then
\[
 C(r)=qt-\frac{qt^2}{2}r^2
       +\frac{q(q+1)t^3}{12}r^4+O_{q,t}(r^6).
\]
Although each $a_0(r)$ is Gaussian, the process is not Gaussian:
its derivative at zero is the non-Gaussian variable $B_1-t$.
Corollary~\ref{toda:window-correlations} proves these assertions.
Closed formulas at arbitrary separation and quantitative mixing
remain separate questions.

The invariant flow also makes the zeros and local Jacobi marks of
$\langle\xi,e^{zJ_{q,t}}e_0\rangle$ jointly stationary for every $q>0$.
Theorem~\ref{geomq:theorem} gives
\[
 g_q(s)=\frac{\pi^2}{4c(q)^2}|s|+o(|s|),\qquad
 c(q)=\sqrt q\,\frac{\Gamma(q^{-1}+1/2)}{\Gamma(q^{-1})},
\]
and changes the typical-zero law of $B_1/(qt)$ from
$\operatorname{Gamma}(q^{-1},1)$ to
$\operatorname{Gamma}(q^{-1}+1/2,1)$.
The remaining coordinates stay independent with their original laws.
For $q>1$, the environment is the KPZ-dual atomic chaos of
Theorem~\ref{atomic:chaos}. The CUE heat limit remains $q=1$.

\subsection{Consequences in the matrix parameter}

The following collects the measure and zero consequences in the
parameter $\beta$, separating the Gaussian-field conclusions from
the conjectural heated circular-ensemble extension.

\begin{corollary}[The family for every $\beta>0$]
\label{cor:intro-beta-family}
Fix $\beta>0$ and $t>0$, and let $\nu=\nu_{2/\beta,t}$,
with the atomic interpretation below $\beta=2$.
Define
\begin{equation}\label{eq:intro-c-beta}
 c_\beta=\sqrt{\frac2\beta}\,
 \frac{\Gamma((\beta+1)/2)}{\Gamma(\beta/2)}.
\end{equation}
Then the following hold.
\begin{enumerate}
\item The mean $a_0=\nu(x)$ and variance $B_1=\nu(x^2)-\nu(x)^2$
are independent, with
\[
 \frac{a_0}{\sqrt t}\sim N(0,2/\beta),\qquad
 \frac{\beta B_1}{2t}\sim\operatorname{Gamma}(\beta/2,1),
 \qquad \E\sqrt{B_1/t}=c_\beta.
\]
\item The zeros of each degree-$n$ orthogonal polynomial for $\nu$
have the Gaussian $\beta$-ensemble density proportional to
\[
 \exp\!\left[-\frac{\beta}{4t}\sum_{j=1}^n\lambda_j^2\right]
 \prod_{i<j}|\lambda_i-\lambda_j|^\beta.
\]
\item For independent standard real Gaussian coordinates $\xi$,
the entire field $F_{\beta,t}(z)=
\langle\xi,e^{zJ_{2/\beta,t}}e_0\rangle$ has a stationary real-zero
process with intensity $\sqrt t\,c_\beta/\pi$. After unfolding,
\[
 g_\beta(s)=\frac{\pi^2}{4c_\beta^2}|s|+o_\beta(|s|).
\]
\item At a typical real zero, the recentered Jacobi environment has
\[
 \frac{\beta B_1}{2t}\sim
 \operatorname{Gamma}\bigl((\beta+1)/2,1\bigr).
\]
All other Jacobi coordinates retain their original independent laws,
and $\E^0 B_1/t=1+1/\beta$.
\item If $0<\beta<2$, the ranked atom masses of $\nu$ have law
$\operatorname{PD}(\beta/2,0)$. Independently of these masses, their
locations are conditionally independent samples of
$\nu_{\beta/2,\,2t/\beta}$. In particular
$\E\sum_iP_i^2=1-\beta/2$.
\end{enumerate}
In particular $c_2=\sqrt\pi/2$ and $c_\beta\to1$ as
$\beta\to\infty$.
\end{corollary}

\begin{proof}
Theorems~\ref{beta:match} and~\ref{atomic:chaos}, together with
Corollary~\ref{beta:polynomial-zeros}, give the first two assertions. The gamma half-moment gives
\eqref{eq:intro-c-beta}. Theorem~\ref{geomq:theorem}, with
$q=2/\beta$, gives the field, repulsion and Palm statements.
The last assertion is Corollary~\ref{atomic:atom-law}.
The limit follows from the gamma-ratio asymptotic.
\end{proof}

Corollary~\ref{toda:all-windows} determines the joint law of all
positions and widths from one such spectral measure. The finite
heated circular $\beta$-ensemble extension is stated separately as
Conjecture~\ref{conj:circular-beta-heat}; its coefficient is
$c_\beta$. Its numerical evidence and its unproved convergence
requirements remain distinct from the corollary above.

\clearpage
\tableofcontents
\clearpage
\section{Exact circular heat and the fixed-heat survival curve}
\label{sec:transfer}

At fixed heat, the sine-process product supplies the limiting analytic
function. The proof first transfers this function through heat flow,
then controls local zero counts, and finally uses ergodicity to obtain
the global surviving fraction. The resulting curve is the one whose
large-heat end is analysed later.

Let $\mathcal S$ be the stationary sine process of intensity one and put
\[
 S(z)=\operatorname{PV}\prod_{y\in\mathcal S}(1-z/y).
\]
The principal value is symmetric in the real coordinate. This is the real
entire normalisation of the stochastic zeta function. Write
\[
 (\mathcal H_s f)(z)=e^{s\partial_z^2}f(z),\qquad
 S_\kappa=\mathcal H_{\kappa/(4\pi^2)}S.
\]
Thus $s\ge0$ is forward heat in the local real coordinate, corresponding
to negative heat in the xi convention. The distinction between the real
entire function $S$ and the convention $e^{i\pi z}S(z)$ is essential:
\[
 \mathcal H_s(e^{az}f(z))
 =e^{az+a^2s}(\mathcal H_s f)(z+2as).
\]

\begin{theorem}[CUE survival curve]
\label{thm:cue-survival}
For the heated polynomial \eqref{eq:intro-polynomial}, let
$R_N(\kappa)$ count its roots on the unit circle with multiplicity.
There is a continuous nonincreasing function
$r:[0,\infty)\to[0,1]$, with $r(0)=1$, such that, for every fixed
$\kappa\ge0$,
\begin{equation}
 \frac{R_N(\kappa)}N\longrightarrow r(\kappa)
 \quad\hbox{in }L^2.
 \label{eq:cue-survival-L2}
\end{equation}
It is given by
\begin{equation}
 r(\kappa)=\mathbb E\#\{x\in[0,1]:S_\kappa(x)=0\}.
 \label{eq:survival-intensity}
\end{equation}
For every prescribed $\kappa\ge0$, the zeros of $S_\kappa$ are almost
surely simple. The local complex and real zero processes of the finite
model converge to the corresponding processes of $S_\kappa$; every fixed
moment of a local count converges as well. Here planar counts are taken
on bounded domains whose boundaries almost surely contain no limiting
zero; real counts are taken on fixed compact intervals.
\end{theorem}

This theorem establishes the fixed-heat curve and its law of large
numbers. The large-heat asymptotic is proved in
Section~\ref{sec:main-assembly}, independently of the fixed-heat
construction, and is then identified with this curve.
The proof below supplies all fixed-heat local count moments; that
stronger moment statement is restricted to bounded heat intervals.

\subsection{Exact scaling and heat continuity}

For $P_N(w)=\det(I-wU_N^*)$, one has $P_N(1)\ne0$ almost surely.
On this event define
\begin{equation}
 f_N(z)=e^{-i\pi z}\frac{P_N(e^{2\pi iz/N})}{P_N(1)}.
 \label{eq:real-cue-gauge}
\end{equation}
This is real on the real axis, equals one at zero, and is a finite product
of normalised translated sine functions. In particular, it belongs to the
Laguerre--P\'olya class and has no Gaussian factor. If $P_{N,-\kappa}$
denotes the coefficient-heated polynomial, then
\begin{equation}
 \mathcal H_{\kappa/(4\pi^2)}f_N(z)
 =e^{-\kappa/4}e^{-i\pi z}
   \frac{P_{N,-\kappa}(e^{2\pi iz/N})}{P_N(1)}.
 \label{eq:exact-cue-negative-heat}
\end{equation}
Indeed the centred frequency of coefficient $j$ is
$2\pi(j/N-1/2)$, and its heat multiplier is
$\exp[-\kappa(j/N-1/2)^2]$.

Let $\mathcal E_0$ be the class of entire functions $f$ for which, for
every $\varepsilon>0$, there is a finite $C_\varepsilon$ such that
$|f(z)|\le C_\varepsilon e^{\varepsilon|z|^2}$. A real
Laguerre--P\'olya function with no Gaussian factor belongs to
$\mathcal E_0$. On this class $\mathcal H_s$ is defined for every
complex $s$ by its derivative series. The series is locally uniformly
convergent, $\mathcal H_s\mathcal H_v=\mathcal H_{s+v}$, and for real
$s\ge0$ it agrees with
\[
 (\mathcal H_s f)(z)=\mathbb E f(z+\sqrt{2s}\,G),
 \qquad G\sim N(0,1).
\]
The estimates in the next proof justify these assertions directly.

\begin{lemma}[Continuity within the real-zero class]
\label{lem:LP-heat-continuity}
Suppose $f_n(0)=1$ and each $f_n$ is a real Laguerre--P\'olya function
with no Gaussian factor. Suppose $f_n\to f$ locally uniformly, where
$f(0)=1$ and $f$ has no Gaussian factor. Then
\[
 \mathcal H_s f_n(z)\longrightarrow\mathcal H_s f(z)
\]
locally uniformly in $(s,z)\in\mathbb C^2$.
\end{lemma}

\begin{proof}
Use the canonical representations
\[
 f_n(z)=e^{a_nz}\prod_j E_1(z/x_{n,j}),\qquad
 E_1(w)=(1-w)e^w,
\]
where the nonzero real roots are repeated according to multiplicity and
$\sum_jx_{n,j}^{-2}<\infty$. Local convergence near zero gives
\[
 a_n\to a,\qquad
 \sum_jx_{n,j}^{-2}=-(\log f_n)''(0)
 \longrightarrow-(\log f)''(0)=\sum_jx_j^{-2}.
\]
The final equality uses the absence of a limiting Gaussian factor.
Choose a disk whose boundary contains no limiting root. Hurwitz
convergence gives convergence of the finite reciprocal-square sums
inside it. Consequently, for every $\delta>0$, a radius $A$ and then an
index $n_0$ can be chosen so that
\[
 \sum_{|x_{n,j}|>A}x_{n,j}^{-2}<\delta\qquad(n\ge n_0).
\]
The elementary bound
\[
 |E_1(w)|\le e^{|w|^2/2}
\]
follows by applying $\log(1+v)\le v$ to
$|1-w|^2=1-2\Re w+|w|^2$. Separate the finite inner product. Its
polynomial factors and its linear exponential have uniformly bounded
coefficients. Hence
\[
 |f_n(z)|\le C(1+|z|)^m e^{C|z|+\delta|z|^2/2}
 \qquad(n\ge n_0).
\]
Absorbing the polynomial and the linear exponential proves that for each
$\varepsilon>0$ there are $C_\varepsilon,n_\varepsilon$ such that
\begin{equation}
 |f_n(z)|\le C_\varepsilon e^{\varepsilon|z|^2}
 \quad(z\in\mathbb C,\ n\ge n_\varepsilon).
 \label{eq:uniform-minimal-gaussian}
\end{equation}
The same bound holds for $f$.

For nonnegative real $s$ in a bounded interval, Gaussian dominated convergence proves
the assertion, uniformly for $z$ in a compact set. To treat complex $s$,
first use \eqref{eq:uniform-minimal-gaussian} with $\varepsilon/2$.
For bounded $z$, the shifted function has a bound
$C_{\varepsilon,R}e^{\varepsilon|w|^2}$. Cauchy's estimate on the
circle $|w|=\sqrt{m/\varepsilon}$ gives
\[
 \frac{|s|^m|f_n^{(2m)}(z)|}{m!}
 \le C_{\varepsilon,R}
 \frac{(2m)!}{m!}\left(\frac{e\varepsilon|s|}{m}\right)^m.
\]
Stirling's formula bounds this by a polynomial factor times
$(4\varepsilon|s|)^m$. For each bounded $s$-set choose $\varepsilon$
small enough. The derivative series are then dominated by a common
summable series, and every fixed derivative converges locally uniformly.
This proves the claim. The same absolute convergence justifies the
semigroup identity and Gaussian representation. It also shows that heat
preserves $\mathcal E_0$.
\end{proof}

The real-zero hypothesis cannot be dropped from this compact-open
continuity statement. For any fixed $s>0$,
\[
 1+\frac{n!}{s^n(2n)!}z^{2n}\longrightarrow1
\]
locally uniformly, but its heat transform at $(s,0)$ equals two.

Chhaibi, Najnudel and Nikeghbali prove that the functions
\eqref{eq:real-cue-gauge} converge to $S$ locally uniformly, almost surely
under their coupling and hence in law \cite{CNN2014}. The product for $S$
has no Gaussian factor. Lemma~\ref{lem:LP-heat-continuity} therefore
proves the heated-function convergence, jointly on bounded heat
intervals. None of the limiting functions is identically zero, since
$\mathcal H_s$ is invertible on $\mathcal E_0$. The argument principle
gives convergence of their complex zero point measures, with
multiplicity, against compactly supported continuous tests.

\subsection{Uniform actual-matrix count bounds}

\label{sec:cnt-polynomial}

The following estimates concern actual Haar matrices and are
independent of the critical-chaos limit. With
$P_N(z)=\det(I-zU_N^*)$ as above, put
\begin{equation}\label{eq:cnt-normalisation}
 \begin{aligned}
 r_N&=e^{-2\pi/N},\qquad g_N(u)=\frac{f_N(u)}{f_N(i)},\\
 g_N(u)&=e^{-i\pi(u-i)}\frac{P_N(e^{2\pi iu/N})}{P_N(r_N)},
 \qquad F_{N,t}=e^{t\partial_u^2}g_N.
 \end{aligned}
\end{equation}
The denominator is nonzero and $g_N(i)=1$. The frequencies of this
finite exponential sum are real and belong to $[-\pi,\pi]$.
At $t=\kappa/(4\pi^2)$ its multiplier is
\[
 e^{-t(2\pi j/N-\pi)^2}
 =e^{-\kappa(j/N-1/2)^2}
 =e^{-\kappa/4}e^{\kappa(j/N)(1-j/N)}.
\]
Thus its zeros are the unfolded zeros of the coefficient-heated
polynomial. The nonreal normalising scalar changes no zero.
Write $Z_{N,t}(b)$ for its complex-zero count in $|u|\le b$, with
multiplicity.

\begin{theorem}[Polynomial moments for actual local counts]
\label{thm:cnt-polynomial}
For every $C>0$ and $p>0$ there is a finite $C_{p,C}$ such that
\begin{equation}\label{eq:cnt-moments}
 \sup_{N\ge1}\mathbb E
 Z_{N,\kappa/(4\pi^2)}(C\sqrt{1+\kappa})^p
 \le C_{p,C}(1+\kappa)^p\qquad(\kappa\ge0).
\end{equation}
There are also $A_C,B_C,c_C>0$, depending only on $C$, for which
\begin{equation}\label{eq:cnt-tail}
 \mathbb P\{Z_{N,\kappa/(4\pi^2)}(C\sqrt{1+\kappa})\ge m\}
 \le\min\{1,A_Ce^{B_C(1+\kappa)-c_Cm}\}
\end{equation}
for every $N\ge1$, $\kappa\ge0$, and integer $m\ge1$.
\end{theorem}

\begin{lemma}[Exact ratio identity]\label{lem:cnt-hook}
For $0<r<1$ and $z\in\mathbb C$,
\begin{equation}\label{eq:cnt-hook}
 \mathbb E\left|\frac{P_N(z)}{P_N(r)}\right|^2
 =1+\frac{|z-r|^2}{1-r^2}\sum_{b=0}^{N-1}|z|^{2b}.
\end{equation}
Consequently, with an absolute constant,
\begin{equation}\label{eq:cnt-unheated-L2}
 \mathbb E|g_N(u)|^2
 \le C_0(1+|u|^2)e^{2\pi|\operatorname{Im}u|}
 \quad(N\ge1,\ u\in\mathbb C).
\end{equation}
\end{lemma}

\begin{proof}
The symmetric-function generating series and the hook case of Pieri's
identity give
\[
 \frac{P_N(z)}{P_N(r)}
 =1+(r-z)\sum_{a\ge1}\sum_{b=0}^{N-1}
 r^{a-1}(-z)^b s_{(a,1^b)}(U_N^*).
\]
Schur orthogonality applies to these distinct nontrivial characters.
The series is square summable for $r<1$. Squaring, integrating and
summing the geometric series in $a$ proves \eqref{eq:cnt-hook}.
For $r=r_N$, $z=e^{2\pi iu/N}$, and $y=\operatorname{Im}u$,
\[
 |z-r_N|\le\frac{2\pi}{N}|u-i|
 \max(e^{-2\pi y/N},e^{-2\pi/N}),\qquad
 N(1-e^{-4\pi/N})\ge\frac{4\pi}{1+4\pi}.
\]
For $y\ge0$ the maximum and the geometric sum are at most $1$ and
$N$. For $y<0$, setting $q=e^{-2\pi y/N}>1$, their product after
squaring the maximum is at most $q^2Nq^{2(N-1)}=Ne^{-4\pi y}$.
Multiplication by the squared centring factor $e^{2\pi(y-1)}$
proves \eqref{eq:cnt-unheated-L2} in both cases, since
$|u-i|^2\le2(1+|u|^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cnt-polynomial}]
Set $t=\kappa/(4\pi^2)$ and $H=1+t$. Real Gaussian averaging, exact for this finite
exponential sum, gives
$F_{N,t}(u)=\mathbb E_Yg_N(u+Y)$ for $Y\sim N(0,2t)$.
Jensen and \eqref{eq:cnt-unheated-L2} imply
\begin{equation}\label{eq:cnt-heated-L2}
 \mathbb E|F_{N,t}(u)|^2
 \le C(1+|u|^2+2t)e^{2\pi|\operatorname{Im}u|}
 \le CH(1+|u|^2)e^{2\pi|\operatorname{Im}u|}.
\end{equation}
Every unqualified constant in the next estimates is absolute.
Define
\[
 M_b=\max_{|u|\le b}|F_{N,t}(u)|.
\]
Cauchy's formula on the circle of radius $b+1$, followed by
Cauchy--Schwarz, proves
\begin{equation}\label{eq:cnt-max-L2}
 \mathbb E M_b^2\le CH(b+2)^4e^{2\pi(b+1)}.
\end{equation}
The Cauchy denominator is at least one, and its prefactor is $b+1$.

There is also an exact inverse-heat anchor:
\begin{equation}\label{eq:cnt-inverse-anchor}
 1=g_N(i)=\mathbb E_YF_{N,t}(i+iY),\qquad Y\sim N(0,2t).
\end{equation}
It follows by integrating each real frequency; the imaginary
Gaussian average multiplies it by the inverse of its heat multiplier.
For $b\ge2$, let $T_b$ denote the part of this integral with
$|Y|>b-1$. Minkowski and \eqref{eq:cnt-heated-L2} give
\[
 \|T_b\|_{L^2(U_N)}
 \le C\sqrt H\,
 \mathbb E[(2+|Y|)e^{\pi|Y|}\mathbf1_{\{|Y|>b-1\}}].
\]
For $t>0$, Gaussian exponential moments and the Gaussian tail bound
give
\[
 \mathbb E[(2+|Y|)^2e^{2\pi|Y|}]\le CH^2e^{4\pi^2t},\qquad
 \mathbb P(|Y|>b-1)\le2e^{-(b-1)^2/(4t)}.
\]
For the first inequality one may use
$\mathbb Ee^{vY}=e^{tv^2}$ and
$\mathbb E[Y^2e^{vY}]=(2t+4t^2v^2)e^{tv^2}$ at $v=\pm2\pi$.
Cauchy--Schwarz therefore bounds
\[
 \|T_b\|_2\le CH^{3/2}e^{2\pi^2t-(b-1)^2/(8t)}.
\]
If $M_b<1/2$, the inside part of \eqref{eq:cnt-inverse-anchor}
has modulus less than $1/2$, whence $|T_b|>1/2$.
Squaring the last estimate and applying Markov proves
\[
 \mathbb P(M_b<1/2)\le CH^3e^{4\pi^2t-(b-1)^2/(4t)}.
\]
At $t=0$ this probability is zero. Since $t\le H$ and $b\ge2$,
the resulting bound, with an absolute $C_1$, is
\begin{equation}\label{eq:cnt-anchor-tail}
 \mathbb P(M_b<1/2)
 \le C\exp\left(C_1H-\frac{b^2}{16H}\right)
 \quad(t\ge0,\ b\ge2).
\end{equation}

Put $d_\kappa=C\sqrt{1+\kappa}$, and take
$b\ge\max(d_\kappa,2)$. On $M_b\ge1/2$, choose $u_0$ attaining
$M_b$ and apply Jensen's formula about $u_0$ with outer radius $4b$.
The function is not identically zero, because its finite frequency
heat multipliers are nonzero. Every zero in $|u|\le d_\kappa$ is
within $2b$ of $u_0$, and the outer disk lies in $|u|\le5b$.
Consequently
\[
 Z_{N,t}(d_\kappa)\log2\le\log M_{5b}-\log M_b.
\]
The limiting form of Jensen's formula handles boundary zeros.
Together with \eqref{eq:cnt-max-L2} and
\eqref{eq:cnt-anchor-tail}, this gives
\begin{equation}\label{eq:cnt-two-tails}
 \mathbb P\{Z_{N,t}(d_\kappa)\ge m\}
 \le Ce^{C_1H-b^2/(16H)}
    +CH(5b+2)^4e^{2\pi(5b+1)}4^{-m}.
\end{equation}
Choose an absolute $\eta>0$ with $10\pi\eta<\log4$, and choose
$L_C\ge\max(2,2\pi C)$ satisfying $L_C^2/16>C_1+1$.
Set $b=L_CH+\eta m$. Since
$\sqrt{1+\kappa}\le2\pi\sqrt H\le2\pi H$, this radius is
admissible. The first term in \eqref{eq:cnt-two-tails} is at most
$C\exp(-H-L_C\eta m/8)$. The second has exponential $m$-factor
$\exp(-[\log4-10\pi\eta]m)$. Its polynomial prefactor can be
absorbed into half that decay and an extra $\exp(C_CH)$.
This proves \eqref{eq:cnt-tail}, since $H=1+\kappa/(4\pi^2)$.
Split the tail integral for the $p$th moment at
$m_0=C_C(1+\kappa)$, large enough that the bound for $m\ge m_0$
is at most $C_Ce^{-c_Cm/2}$. The part below $m_0$ is at most
$m_0^p$ and the remaining integral is bounded in terms of $p,C$.
This proves \eqref{eq:cnt-moments}.
\end{proof}

\begin{corollary}[Uniform local count tails on bounded heat intervals]
\label{lem:heated-count-tails}
Let $Z_{N,t}(D_r)$ count all zeros of $F_{N,t}$ in the disk of radius
$r$, with multiplicity. For every fixed $K_0,r>0$, there are positive
$C_{K_0,r},c_{K_0,r}$ such that
\begin{equation}
 \sup_{N\ge1,\ 0\le t\le K_0}
 \mathbb P\{Z_{N,t}(D_r)\ge m\}
 \le C_{K_0,r}e^{-c_{K_0,r}m}
 \quad(m\ge1).
 \label{eq:uniform-zero-count-tail}
\end{equation}
Consequently every fixed positive moment of these counts is uniformly
integrable over matrix size and the indicated bounded heat interval.
\end{corollary}
\begin{proof}
Set $\kappa=4\pi^2t$ and use Theorem~\ref{thm:cnt-polynomial} with
$C=r$. The disk $D_r$ is contained in the disk of radius
$r\sqrt{1+\kappa}$, including at $t=0$, and
$1+\kappa\le1+4\pi^2K_0$. Thus \eqref{eq:cnt-tail} gives the
uniform exponential tail after absorbing this bounded heat factor
into $C_{K_0,r}$. Integrating the exponential bound proves uniform
integrability of every fixed power.
\end{proof}

\subsection{Simplicity at every prescribed heat}

\begin{lemma}[Insertion of one real root]
\label{lem:one-root-insertion}
Fix $s>0$ and a compact disk $D$. Suppose $g\in\mathcal E_0$ is real
entire and $H=\mathcal H_sg$ has only simple zeros in $D$. Then for all
but countably many real $a$, the function
$\mathcal H_s[(z-a)g]$ has only simple zeros in $D$.
\end{lemma}

\begin{proof}
Commutation with multiplication by $z$ gives
\[
 \mathcal H_s[(z-a)g](z)=(z-a)H(z)+2sH'(z).
\]
At a zero of $H$ this is nonzero, since $H'\ne0$. Away from these
zeros a double zero requires
\begin{equation}
 J(z):=H(z)^2+2s\{H(z)H''(z)-H'(z)^2\}=0,
 \qquad a=z+2sH'(z)/H(z).
 \label{eq:insertion-exceptional-set}
\end{equation}
The entire function $J$ is not identically zero. Otherwise
$(\log H)''=-1/(2s)$ on a zero-free neighbourhood, and analytic
continuation yields $H(z)=C\exp(-z^2/(4s)+bz)$. This contradicts
$H\in\mathcal E_0$. Thus the zeros of $J$ are countable, and each
supplies at most one exceptional parameter in
\eqref{eq:insertion-exceptional-set}.
\end{proof}

\begin{proposition}[Fixed-heat simplicity]
\label{prop:sine-heat-simple}
For each fixed $\kappa\ge0$, all zeros of $S_\kappa$ are almost surely
simple.
\end{proposition}

\begin{proof}
The case $\kappa=0$ is the simplicity of the sine process. Fix $s>0$
and a disk $D$. For an integer $A$ write
\[
 S(z)=\prod_{y\in\mathcal S\cap[-A,A]}(1-z/y)\,G_A(z),\qquad
 G_A(z)=\operatorname{PV}\prod_{|y|>A}(1-z/y).
\]
The exterior factor is determined by the exterior configuration, is
Laguerre--P\'olya without a Gaussian factor, and tends locally uniformly
to one as $A\to\infty$. Lemma~\ref{lem:LP-heat-continuity} shows that
$\mathcal H_sG_A\to1$ locally uniformly. Almost surely, for all
sufficiently large integers $A$, this heated exterior factor has no
zero in $D$.

Bufetov's conditional-measure theorem says that, given the sine
configuration outside a compact interval, its inside points have an
absolutely continuous joint distribution, with their number determined
by the outside configuration \cite[Corollary~1.5]{Bufetov2016}.
Condition on an exterior configuration for which $\mathcal H_sG_A$ is
zero-free in $D$. Insert its finitely many inside roots successively.
Lemma~\ref{lem:one-root-insertion} and Fubini's theorem show that for
Lebesgue-almost every tuple the heated product has only simple zeros in
$D$. Factors normalising the product at zero are nonzero scalars,
except on a Lebesgue-null set, and have no effect. Conditional absolute
continuity gives the assertion with conditional probability one.

The union, over positive integers $A$, of the exterior zero-free events
has probability one. Hence $S_\kappa$ has no multiple zero in $D$
almost surely. A countable union over disks completes the proof.
\end{proof}

This assertion fixes the heat before taking probability. It is
compatible with collisions at random times in an individual sample.

\subsection{From local convergence to the global fraction}

The real-zero process of $S_\kappa$ is stationary. Indeed translating
the sine configuration translates its principal-value product, up to a
nonzero scalar. The symmetric product and its translated version have
the same limit: the difference of their far cutoffs contributes a
factor tending to one. Heat commutes with translation and multiplication
by scalars. The process is also ergodic, because the sine process is
translation-ergodic \cite[Theorem~7]{Soshnikov2000}, and a measurable
translation-equivariant factor preserves ergodicity.

A fixed real point is almost surely not a zero of this stationary
locally finite process. This follows by integrating its point indicator
over a real interval and using stationarity. By
Proposition~\ref{prop:sine-heat-simple}, locally uniform convergence of
the real entire functions passes to real zero counts on a fixed
interval: a sufficiently small disk about a simple real limiting zero
contains exactly one approximating zero, which must be real by
conjugation symmetry. There are no other approximating real zeros on a
compact interval away from those disks. Corollary~\ref{lem:heated-count-tails}
then passes all fixed moments of these local counts to the limit.

Let $C_N([u,u+B])$ count real zeros of the heated local CUE function in
an interval of length $B$, with periodic interpretation. Conditional on
the matrix, average the origin $U$ uniformly over a period of length
$N$. Every root is counted for a set of origins of measure $B$, and
therefore
\[
 \frac{R_N(\kappa)}N
 =\mathbb E_U\left[\frac{C_N([U,U+B])}{B}\,\middle|\,U_N\right].
\]
Jensen's inequality and rotational invariance imply
\begin{equation}
 \mathbb E\left|\frac{R_N(\kappa)}N-r(\kappa)\right|^2
 \le
 \mathbb E\left|\frac{C_N([0,B])}{B}-r(\kappa)\right|^2.
 \label{eq:spatial-jensen-survival}
\end{equation}
For every fixed $B$, local convergence and uniform integrability pass
the right side to the corresponding second moment for the sine-heat
process. This process has finite second moments of local counts.
Its $L^2$ ergodic theorem gives
\[
 \frac{\#\{x\in[0,B]:S_\kappa(x)=0\}}B
 \longrightarrow r(\kappa)\quad\hbox{in }L^2
 \qquad(B\to\infty).
\]
For integer $B$ this is the ordinary mean ergodic theorem applied to
the counts in consecutive unit intervals; the integer translation is
ergodic because the sine process is mixing. Taking first $N\to\infty$
and then $B\to\infty$ in \eqref{eq:spatial-jensen-survival} proves
\eqref{eq:cue-survival-L2}.

For $\kappa_n\to\kappa$, heat-function continuity, simplicity at the
fixed limiting heat, and the uniform local moment estimates give
convergence of expected real counts. Thus $r$ is continuous. The Sturm
zero-number principle for the forward heat equation
\cite{Angenent1988} makes $R_N(\kappa)$ nonincreasing. For odd $N$ the
real function is antiperiodic with period $N$; apply the periodic
statement on length $2N$ and divide by two. Passage to the mean limit
proves monotonicity and $0\le r\le1$. Finally the initial sine intensity
gives $r(0)=1$. This completes the proof of
Theorem~\ref{thm:cue-survival}.


\section{An exact Rice identity for a random control measure}
\label{sec:rice}
The fixed-heat construction gives a deterministic survival curve. To
identify its far end, the next three sections describe the random
control measure and its Gaussian convolution. The finite-matrix
argument then derives this field from the Haar polynomial itself.

Two positive measures are identified projectively if one is a positive scalar
multiple of the other. A random measure is projectively stationary if its
projective law is invariant under translation; projective scale invariance
is defined similarly. Multiplying the control measure by a scalar only
multiplies its conditional Gaussian field by the square root of that scalar,
so it leaves all zeros unchanged.

Let $M$ be an almost surely nonzero positive Radon measure with full support,
and assume
\begin{equation}\label{eq:G}
 \int_\R(1+|y|^m)e^{-a y^2}M(dy)<\infty
 \quad(a>0,\ m=0,1,2,\ldots).
\end{equation}
Conditional on $M$, let $W_M$ be real Gaussian white noise with covariance
measure $M$, and set
\begin{align}
 F_s(x)&=\int_\R e^{-(x-y)^2/(2s^2)}W_M(dy),\qquad s>0,\label{eq:linefield}\\
 A_s(x)&=\int_\R e^{-(x-y)^2/s^2}M(dy),\qquad
 \nu_{s,x}(dy)=\frac{e^{-(x-y)^2/s^2}M(dy)}{A_s(x)},\\
 V_s(x)&=\frac2{s^2}\Var_{\nu_{s,x}}Y,\qquad
 c_s=\E\sqrt{V_s(0)}.\label{eq:V}
\end{align}

\begin{theorem}[Stationary model identity]\label{thm:stationary}
Assume \eqref{eq:G}, full support and projective stationarity. The field
\eqref{eq:linefield} has an analytic version and almost surely simple real
zeros. Its mean real-zero density is
\begin{equation}\label{eq:rho}
 \rho_s=\frac{c_s}{\sqrt2\pi s}.
\end{equation}
Moreover,
\begin{equation}\label{eq:defect}
 \E V_s(0)=1,\qquad
 0<c_s\le1,\qquad
 1-c_s=\frac12\E(\sqrt{V_s(0)}-1)^2.
\end{equation}
Equality $c_s=1$ holds precisely when $M(dy)=Ce^{a y}dy$ almost surely,
for finite random $a$ and positive random $C$. If ordinary stationarity or
projective scale invariance is also imposed, equality is equivalent to
$a=0$ almost surely. Under projective scale invariance, $c_s$ is independent
of $s$.
\end{theorem}

\begin{proof}
For fixed $M$, the Gaussian kernels and all their complex derivatives have
squared absolute values bounded on any fixed complex disk by
$C(1+|y|^m)e^{-a y^2}$, with constants depending on the disk and $s$.
Condition \eqref{eq:G} therefore gives an analytic Gaussian version.
Full support makes the value/derivative covariance matrix positive definite
at every real point. Its smallest eigenvalue has a positive minimum on a
fixed compact interval. To exclude a double zero, restrict to the event
$\sup|F_s''|\le K$ and cover the interval by a mesh of width $\delta$.
A double zero forces value and derivative at a neighbouring endpoint to
have absolute values at most $K\delta^2/2$ and $K\delta$.
The bounded joint Gaussian density and the union bound give probability at
most $C_{M,s,I}K^2\delta^2$. Let $\delta\downarrow0$ and then
$K\uparrow\infty$.

Conditional covariance differentiation and the one-point Rice formula give
\begin{equation}\label{eq:conditionalrice}
 \rho_s(x\mid M)=\frac1\pi
 \sqrt{\frac{\Var(F_s'(x)\mid M)}{A_s(x)}
 -\frac{\Cov(F_s(x),F_s'(x)\mid M)^2}{A_s(x)^2}}
 =\frac{\sqrt{\Var_{\nu_{s,x}}Y}}{\pi s^2}.
\end{equation}
Tonelli permits averaging this nonnegative intensity. Its finiteness will
follow from the next identity, so no integrability assumption is hidden in
this step.

Write $h_s=\log A_s$. Direct differentiation yields
\begin{equation}\label{eq:hessian}
 h_s'(x)=\frac2{s^2}(\E_{\nu_{s,x}}Y-x),\qquad
 h_s''(x)=\frac2{s^2}(V_s(x)-1)\ge-\frac2{s^2}.
\end{equation}
Both $h_s'$ and $V_s$ are invariant under scalar changes of $M$, hence are
stationary in law. If finite real random variables $X,Y$ have the same law,
then
\[
 \E(Y-X)_+=\E(X-Y)_+
\]
as extended nonnegative quantities: integrate
$\Pp(X\le u<Y)=\Pp(Y\le u<X)$ over $u\in\R$.
For $X=h_s'(0)$ and $Y=h_s'(t)$, \eqref{eq:hessian} gives
$Y-X\ge-2t/s^2$. Its negative part is bounded, so the preceding equality
gives $\E(Y-X)=0$, without requiring $\E|X|<\infty$.
Using \eqref{eq:hessian}, Tonelli and stationarity now gives
\[
 \frac{2t}{s^2}
 =\E\left[Y-X+\frac{2t}{s^2}\right]
 =\frac2{s^2}\E\int_0^t V_s(x)\,dx
 =\frac{2t}{s^2}\E V_s(0).
\]
This proves the first identity in \eqref{eq:defect}. Jensen proves $c_s\le1$;
expanding the square proves the exact defect. Full support gives $V_s>0$.

If $c_s=1$, the defect identity, stationarity and continuity force
$V_s(x)=1$ at every $x$, almost surely. Thus $h_s(x)=a x+b$.
The moment-generating function of the finite measure
$e^{-y^2/s^2}M(dy)$ is then that of a shifted Gaussian. Uniqueness of that
moment-generating function gives $M(dy)=Ce^{a y}dy$. Conversely this
exponential density has Gaussian-weighted variance $s^2/2$.
Under ordinary stationarity, $h_s(n)$ and $h_s(0)$ have the same law,
so $(h_s(n)-h_s(0))/n\to0$ in probability, forcing $a=0$.
Under projective scale invariance, the finite random slope $a$ has the same
law as every positive scalar multiple of itself, again forcing $a=0$.
Finally, substituting $y=su$ in \eqref{eq:V} proves that scale invariance
makes the law of $V_s(0)$ independent of $s$.
\end{proof}

The equality qualification matters. Projective stationarity alone admits
the nonconstant densities $Ce^{a y}dy$. Strict suppression follows for the
critical law constructed next, not merely from labelling a measure random.

\begin{corollary}[Convergence of model intensities]\label{cor:modelui}
Let $M_n$ satisfy the hypotheses of Theorem~\ref{thm:stationary}. If their
Gaussian-weighted first and second moment ratios converge jointly in law
to those of $M$, then $c_n\to c$. Indeed $V_n\Rightarrow V$ and
$\E(\sqrt{V_n})^2=1$, giving uniform integrability of $\sqrt{V_n}$.
\end{corollary}

For a fixed periodic positive measure on the line the same calculation,
integrated over a period, gives the deterministic identity
$\operatorname{av}_x V_s(x)=1$. This is the identity tested by the numerical
periodic-lift calculation. One noise on the circle requires the genuinely
periodic kernel treated in Section~\ref{sec:circular-model}.

\section{The canonical critical measure on the line}\label{sec:canonical-measure}
The published inputs are existence, nontriviality, full support and
atomlessness of one-dimensional critical chaos, together with all moments
of interval masses of order $q<1$, including every negative moment
\cite{DRSV1,DRSV2}. The exact log-plus covariance is covered by the
extension in \cite{DRSV2}; critical scaling is also proved explicitly in
\cite[Proposition 30]{BKN}. Mollifier uniqueness follows from \cite{JS,JSW}.
For $R\ge1$ put $I_R=[-R,R]$ and use the positive-definite covariance
\begin{equation}\label{eq:covR}
 C_R(x,y)=\frac12\log_+\frac{2R}{|x-y|}.
\end{equation}
The parameter is critical for $e^{2X_R}$, since $\sqrt2X_R$ has unit
logarithmic singularity and critical parameter $\sqrt2$. Let
\begin{equation}\label{eq:muR}
 \mu_R(dx)=\lim_{\epsilon\downarrow0}\sqrt{\log(1/\epsilon)}
 e^{2X_{R,\epsilon}(x)-2\E X_{R,\epsilon}(x)^2}\,dx
\end{equation}
in local weak convergence in probability. Common deterministic
normalisations cancel throughout.
If $R_2>R_1$, the covariance difference on $I_{R_1}$ is the constant
$\tfrac12\log(R_2/R_1)$. Adding an independent scalar Gaussian gives
\begin{equation}\label{eq:restriction}
 \mu_{R_2}|_{I_{R_1}}\overset d=
 e^{2\Omega-2\E\Omega^2}\mu_{R_1}|_{I_{R_1}},\qquad
 \E\Omega^2=\tfrac12\log(R_2/R_1).
\end{equation}
The laws of $\mu_R/\mu_R(I_1)$ therefore have consistent restrictions.
The projective-limit theorem on the standard Borel spaces of Radon measures
constructs a whole-line random measure $M$, normalised by $M(I_1)=1$.
An integer exhaustion suffices; atomlessness removes boundary ambiguity.
Translation preserves \eqref{eq:covR}, and for $a>0$
\[
 X_R(ax+b)\overset d=X_{R/a}(x),\qquad
 \mu_R(a\,dx+b)\overset d=a\mu_{R/a}(dx).
\]
The change of mollification scale contributes a square-root logarithmic
factor tending to one. Choose $R$ to contain any prescribed finite family
of compact sets and their images, then divide by the mass of the image of
$I_1$. Equation~\eqref{eq:restriction} proves invariance of the projective
law under every $x\mapsto ax+b$, $a>0$. Normalising by an interval mass
does not reweight probability by that mass. The observation point is not
chosen from chaos mass.

\subsection{A tail bound sufficient for Gaussian windows}
For $0<\epsilon\le1$, exact scaling within $I_1$ gives
\begin{equation}\label{eq:scaling}
 \mu_1(\epsilon\,du)\overset d=
 \epsilon^2e^{2\Omega_\epsilon}\mu_1'(du),\qquad
 \E\Omega_\epsilon^2=\tfrac12\log(1/\epsilon),
\end{equation}
with the primed measure independent and identically distributed. For
$p>0$ and $0<q<1$ this implies
\begin{equation}\label{eq:moments}
 \E\mu_1(I_\epsilon)^{-p}=C_p\epsilon^{-2p-p^2},\qquad
 \E\mu_1(I_\epsilon)^q
 =\epsilon^{2q-q^2}\E\mu_1(I_1)^q,
\end{equation}
where $C_p=\E\mu_1(I_1)^{-p}<\infty$.
Since $\mu_R(R\,du)$ has law $R\mu_1(du)$, for $0<q<1/2$,
\begin{align}
 \E M(I_R)^q
 &=\E\left[\frac{\mu_1(I_1)}{\mu_1(I_{1/R})}\right]^q\nonumber\\
 &\le(\E\mu_1(I_1)^{2q})^{1/2}
       (\E\mu_1(I_{1/R})^{-2q})^{1/2}
 \le C_qR^{2q+2q^2}.\label{eq:massmoment}
\end{align}
For $q=1/4$, Markov gives $\Pp(M(I_R)>R^3)\le C R^{-1/8}$,
summable for $R=2^n$. Borel--Cantelli and monotonicity prove
\begin{equation}\label{eq:growth}
 M([-R,R])\le C(M)(1+R)^3\quad(R\ge0),\quad\hbox{almost surely}.
\end{equation}
This proves \eqref{eq:G} and integrability of $|y|^{-4}$ away from the origin.

\begin{theorem}[A strict critical-chaos constant]\label{thm:critical}
For the constructed projective law, set
\begin{equation}\label{eq:constant}
 c_{\rm crit}=\E\sqrt{2\Var_\nu Y},\qquad
 \nu(dy)=\frac{e^{-y^2}M(dy)}{\int e^{-u^2}M(du)}.
\end{equation}
Then $0<c_{\rm crit}<1$. The line field has mean zero density exactly
$c_{\rm crit}/(\sqrt2\pi s)$ for every $s>0$ and satisfies
\eqref{eq:defect} with $V=2\Var_\nu Y$.
\end{theorem}
\begin{proof}
The hypotheses of Theorem~\ref{thm:stationary} have been verified. If the
projective law were Lebesgue almost surely, then
$\mu_1(I_\epsilon)=\epsilon\mu_1(I_1)$ almost surely.
Its $q$th moment would scale as $\epsilon^q$, contradicting
\eqref{eq:moments} for $0<q<1$. Scale invariance and the equality
characterisation force strict inequality.
\end{proof}
Theorem~\ref{thm:exact-critical-constant} below evaluates this same
constant as $\sqrt\pi/2$ and identifies the complete Gaussian-window
variance law. The present argument establishes the density deficit
from projective stationarity before using the exact logarithmic
covariance.

\subsection{Circular representation of the projective measure}\label{sec:circle}
Let $\mu_\circ$ be the critical circular chaos of the generalised field
\begin{equation}\label{eq:circlefield}
 X(\theta)=\Rea\sum_{k\ge1}\frac{Z_ke^{ik\theta}}{\sqrt k},\qquad
 \E|Z_k|^2=1,\quad\E Z_k^2=0,
\end{equation}
where the $Z_k$ are independent complex normals. Its covariance is
$-\tfrac12\log|e^{i\theta}-e^{i\phi}|$.
The critical Fourier approximation is
$\sqrt{\log K}\exp(2X_K-\sum_{k\le K}1/k)\,d\theta$.
Its convergence and identification with mollifier chaos follow from
\cite[Theorem 1.3]{JS}; an extra constant Gaussian mode only changes a scalar.

\subsection{The stereographic factor}
Suppose two centred Gaussian fields have covariances
$C_2(x,y)=C_1(x,y)+g(x)+g(y)$ on a bounded interval, with $g$ smooth.
Their critical Wick measures at exponent two satisfy
\begin{equation}\label{eq:gauge}
 [\mu_2]=[e^{-4g(x)}\mu_1(dx)].
\end{equation}
Take a smooth density $\psi$ of integral one, put $S_i=X_i(\psi)$ and
$Y_i=X_i-S_i$. The fields $Y_1,Y_2$ have identical laws. At the
regularised level, and hence in the limit,
\[
 \mu_{X_i}(dx)=e^{2S_i-2\E S_i^2}
 e^{-4\Cov(Y_i(x),S_i)}\mu_{Y_i}(dx).
\]
The difference in the second covariance is $g(x)-g(\psi)$; all remaining
factors are scalars. This proves \eqref{eq:gauge}. Subtracting a correlated
Gaussian constant without its Wick correction would be wrong.

Under $\theta=2\arctan x$, the circle covariance becomes
\[
 -\tfrac12\log|x-y|-\tfrac12\log2
 +\tfrac14\log(1+x^2)+\tfrac14\log(1+y^2).
\]
On a bounded interval, \eqref{eq:gauge} contributes $(1+x^2)^{-1}$ relative
to \eqref{eq:covR}. The Jacobian contributes $2/(1+x^2)$. Therefore
\begin{equation}\label{eq:stereo}
 [\mu_\circ(d(2\arctan x))]=[(1+x^2)^{-2}M(dx)].
\end{equation}
Transported smooth regularisations and ordinary mollifiers satisfy the
bounded covariance-difference and off-diagonal convergence hypotheses of
\cite[Theorem 1.1]{JS}. Their square-root logarithmic factors have ratio
tending to one on compact sets. The right side of \eqref{eq:stereo} has
finite mass by \eqref{eq:growth}. Projective identification on all bounded
intervals extends to the circle after total-mass normalisation; the omitted
antipodal point has zero mass.


\section{Heat-flow energy and the logarithmic mass exponent}
\label{sec:energy}

The second moment of the Gaussian-window variance has a scaling
interpretation that applies to a general projectively invariant control
measure. The critical case follows by verifying the exponent and the
logarithmic integrability in this identity.

\begin{proposition}[Log-mass exponent and variance fluctuations]
\label{prop:scale-exponent}
Let $M$ have full support, satisfy \eqref{eq:G}, and have a projective
law invariant under translations and positive dilations. Choose the
representative $M([-1,1])=1$ and suppose, for a finite $d$,
\[
 \mathbb E\log M([-a,a])=d\log a\qquad(a>0).
\]
For the Gaussian smoothing
\[
 H_t(x)=\frac1{\sqrt{2\pi t}}\int e^{-(x-u)^2/(2t)}M(du),
 \quad h_t=\log H_t,\quad q_t=\partial_xh_t,\quad r_t=\partial_{xx}h_t,
\]
assume
$\mathbb E\sup_{a\le t\le b}|h_t(0)|<\infty$
whenever $0<a<b<\infty$. Then $d\ge1$ and
\begin{equation}\label{eq:scale-exponent-energy}
 \mathbb E q_t(0)^2=\frac{d-1}{t},\qquad
 \mathbb E r_t(0)^2=\frac{d-1}{t^2},\qquad
 \mathbb E(1+t r_t(0))^2=d.
\end{equation}
Writing $V=1+t r_t(0)$ and $c=\mathbb E\sqrt V$, the laws of $V$
and $\sqrt t\,q_t(0)$ do not depend on $t$. If $d>1$, then
\[
 \frac1{\sqrt d}<c<1.
\]
If $d=1$, the projective law of $M$ is the law of Lebesgue measure.
\end{proposition}

\begin{proof}
Projective scaling means that
$M_a(B)=M(aB)/M([-a,a])$ has the law of $M$. Changing variables
$u=\sqrt t\,v$ gives
\[
 \mathbb E h_t(0)=\frac{d-1}{2}\log t+\mathbb E h_1(0).
\]
Only equality in law and integrability are used; independence of
the normalising mass and shape is unnecessary. Differentiation of
the Gaussian convolution gives
\[
 \partial_t h_t=\tfrac12(r_t+q_t^2),\qquad
 V_t(x):=1+t r_t(x)=t^{-1}\operatorname{Var}_{\nu_{t,x}}u,
 \quad \nu_{t,x}(du)\propto e^{-(x-u)^2/(2t)}M(du).
\]
Theorem~\ref{thm:stationary} gives
$\mathbb E r_t(0)=0$ and $\mathbb E|r_t(0)|\le2/t$.
The log-integrability hypothesis and Tonelli applied to the
nonnegative term $q_t^2$ therefore give
\[
 \int_a^b\mathbb E q_t(0)^2\,dt=(d-1)\log(b/a).
\]
Projective scaling gives
$q_t(0)\overset d=t^{-1/2}q_1(0)$, initially allowing an infinite
moment. The integral identity proves finiteness, the first identity
in \eqref{eq:scale-exponent-energy}, and $d\ge1$.

The spatial derivative of the heat equation is
$\partial_tq=\tfrac12\partial_{xx}q+q\partial_xq$.
Choose smooth even $0\le\chi_R\le1$ increasing to one, with
$\chi_R=1$ on $[-R,R]$ and $\chi_R=0$ outside $[-2R,2R]$.
Let $\Phi_R''=\chi_R$, $\Phi_R(0)=\Phi_R'(0)=0$, and
$G_R'=q\Phi_R'$, $G_R(0)=0$. Then
$0\le\Phi_R(q)\le q^2/2$, $|G_R(q)|\le Rq^2$, and
\[
 \partial_t\Phi_R(q)
 =\tfrac12\partial_{xx}\Phi_R(q)+\partial_xG_R(q)
  -\tfrac12\chi_R(q)r^2.
\]
Multiply by a nonnegative compact smooth spatial test of integral
one and integrate over $a\le t\le b$. Stationarity annihilates
the expected divergence terms; their absolute integrability follows
from the first identity in \eqref{eq:scale-exponent-energy}.
The nonnegative last term is consequently integrable, before any
second moment of $r$ has been assumed. Monotone convergence,
separately at the two finite endpoint expectations and in the
nonnegative integral, gives
\[
 \int_a^b\mathbb E r_t(0)^2\,dt
  =(d-1)(a^{-1}-b^{-1}).
\]
Since $r_t(0)\overset d=t^{-1}r_1(0)$, this proves the second
identity in \eqref{eq:scale-exponent-energy}. Its third identity
uses $\mathbb E r_t(0)=0$.

Full support gives $V>0$ almost surely and
Theorem~\ref{thm:stationary} gives $\mathbb EV=1$.
H\"older and Jensen yield
\[
 1=\mathbb EV\le(\mathbb E\sqrt V)^{2/3}
                    (\mathbb EV^2)^{1/3}=c^{2/3}d^{1/3},
 \qquad c\le1.
\]
Equality in either bound makes $V$ constant. For $d>1$ this
contradicts $\mathbb EV=1$ and $\mathbb EV^2=d$, so both
inequalities are strict. For $d=1$, $V=1$ almost surely, and the
equality case in Theorem~\ref{thm:stationary}, together with
projective scale invariance, identifies Lebesgue measure.
\end{proof}

\begin{theorem}[The critical second moment]\label{thm:secondmoment}
For the critical projective measure constructed above,
\begin{equation}\label{eq:secondmoment}
 \E V=1,\qquad \E V^2=2,\qquad
 \frac1{\sqrt2}<c_{\rm crit}<1.
\end{equation}
\end{theorem}
\begin{proof}
Use $M(I_1)=1$. Exact scaling of interval masses and their positive and
negative moments imply
\begin{equation}\label{eq:logmass}
 \E\log M(I_a)=2\log a\qquad(a>0).
\end{equation}
For $a\le1$, take logarithms in \eqref{eq:scaling} and subtract the
integrable logarithm of the normalising mass. For $a>1$, use the
reciprocal contraction. The mass moments in \eqref{eq:moments}
justify all logarithmic expectations. The projective mass exponent
in Proposition~\ref{prop:scale-exponent} is therefore $d=2$.

For the heat smoothing in that proposition, the anchored mass gives
a deterministic positive lower bound for $H_t(0)$ on every compact
time interval $[a,b]\subset(0,\infty)$. Equation~\eqref{eq:massmoment},
dyadic Gaussian tails and $(\sum a_n)^q\le\sum a_n^q$ for
$0<q<1/2$ give a finite positive fractional moment of
$\sup_{a\le t\le b}H_t(0)$. Hence
\[
 \E\sup_{a\le t\le b}|\log H_t(0)|<\infty.
\]
Every hypothesis of Proposition~\ref{prop:scale-exponent} holds.
At $t=1/2$ its variance ratio is precisely
$V=2\operatorname{Var}_{\nu}u$ in \eqref{eq:mainconstant}; its law
is independent of $t$. The proposition gives the second moment
and the strict bounds, while Theorem~\ref{thm:stationary} gives
the first moment.
\end{proof}

The number $d$ is the expected logarithmic mass-scaling exponent at
an ordinary spatial point. Thus the identity $\E V^2=2$ records the
critical scaling law. Proposition~\ref{prop:scale-exponent} concerns
random control measures and makes no assertion about another matrix
ensemble.

There is also a stationary conditional identity
\[
 \E[V_t\mid q_t]=1.
\]
For continuous compactly supported $\psi$, take a bounded primitive
$\Psi$. Stationarity, the spatial chain rule and $\E|r_t|<\infty$ give
$\E[\psi(q_t)r_t]=0$. Approximation identifies the conditional expectation.
This conditional identity alone does not assert independence.
Theorem~\ref{thm:exact-critical-constant} proves independence for the
canonical critical measure by identifying the full joint law.

The harmonic-trap log-correlated potential is related to the Burgers model
in \cite{FLR}. Its velocity-distribution argument uses replica continuation;
the proof above does not. Its velocity is the Gibbs barycentre, whereas
$V$ is the Gibbs variance. The next section proves their joint
Gaussian--exponential law directly from identities for positive integer
numbers of samples. The separate heat-energy argument here explains why
the second variance moment records the critical mass exponent.

\section{The exact critical survival constant}\label{sec:exact-constant}
The logarithmic covariance determines more than the first two moments
of the Gaussian-window variance. Gaussian integration by parts closes
on the first two Gibbs moments and identifies their joint law.
Every replica expectation below uses a positive integer number of
independent samples from a random probability measure. No continuation
in that integer is used.

For the canonical projective measure of
Section~\ref{sec:canonical-measure}, and $t>0$, define
\begin{equation}\label{eq:ward-gibbs}
 \nu_t(dx)=\frac{e^{-x^2/(2t)}M(dx)}{\int_\R e^{-y^2/(2t)}M(dy)},
 \quad b_t=\int x\,\nu_t(dx),\quad a_t=\int x^2\,\nu_t(dx),
 \quad v_t=a_t-b_t^2.
\end{equation}
Here $t$ is the variance of the Gaussian window; it is not a change of
xi heat convention.

\begin{theorem}[Exact Gaussian-window law]\label{thm:exact-critical-constant}
For every $t>0$, the variables $b_t/\sqrt t$ and $v_t/t$ are
independent, with laws $N(0,1)$ and $\operatorname{Exp}(1)$,
respectively, at each prescribed Gaussian window. This assertion concerns
the two variables at one window; it does not assert independence of
the corresponding spatial processes. In particular,
\begin{equation}\label{eq:exact-critical-constant}
 V=2\Var_{\nu_{1/2}}x\sim\operatorname{Exp}(1),
 \qquad c_{\rm crit}=\E\sqrt V=\frac{\sqrt\pi}{2}.
\end{equation}
\end{theorem}

\paragraph{Route to the exact law.}
The calculation starts with smooth cutoffs, where integration by parts
is justified directly. Uniform moment bounds then permit removal of
both cutoffs and give the critical Ward identity. Finally, an all-order
moment recursion identifies the stated joint law. The same Ward
identity is the input to the full random-measure identification in
Section~\ref{sec:jacobi-measure}.

\subsection{A smooth cutoff with a bounded interaction}
Choose a nonzero, even, nonnegative $\phi\in C_c^\infty(\R)$,
nonincreasing on $[0,\infty)$, and set
$k=(\phi*\phi)/(\phi*\phi)(0)$. Rescale its argument so that
$\operatorname{supp}k\subset[-1,1]$. Then $k$ is smooth, even
and positive definite, $k(0)=1$, and $0\le k\le1$.
It is nonincreasing on $[0,\infty)$: the layer-cake representation
reduces this to the monotonicity, with separation, of the overlap
length of two centred intervals.
For $0<\epsilon<R$, use the smooth stationary Gaussian field
$Y_{\epsilon,R}$ with covariance
\begin{equation}\label{eq:ward-cutoff-covariance}
 C_{\epsilon,R}(r)=2\int_\epsilon^R k(r/s)\,\frac{ds}{s}.
\end{equation}
This is the covariance of the Gaussian log weight. Its logarithmic
singularity has coefficient two. Direct differentiation gives
\begin{equation}\label{eq:ward-bounded-bond}
 C'_{\epsilon,R}(r)=-\frac{2B_{\epsilon,R}(r)}r,
 \quad B_{\epsilon,R}(r)=k(r/R)-k(r/\epsilon),\quad0\le B_{\epsilon,R}\le1.
\end{equation}
The quotient extends smoothly at zero. At each fixed $r\ne0$,
$B_{\epsilon,R}(r)\to1$ as $\epsilon\downarrow0$ and $R\uparrow\infty$.
Define the finite-cutoff probability measure
\begin{equation}\label{eq:ward-cutoff-measure}
 \nu_{\epsilon,R}(dx)=Z_{\epsilon,R}^{-1}
 e^{-x^2/(2t)+Y_{\epsilon,R}(x)-C_{\epsilon,R}(0)/2}\,dx.
\end{equation}

All polynomial moments at a fixed cutoff are integrable. For an explicit
initial bound put $f_t(x)=e^{-x^2/(2t)}$,
$c_t=\int_{-1}^1f_t(x)dx$, and
$A(Y)=c_t^{-1}\int_{-1}^1f_t(x)Y(x)dx$.
Jensen gives $\int f_t e^Y\ge c_t e^{A(Y)}$.
Writing $\sigma^2=C_{\epsilon,R}(0)$, the annealed density $g_p$
of $p$ samples from \eqref{eq:ward-cutoff-measure} satisfies
\begin{equation}\label{eq:ward-initial-integrability}
 g_p(\mathbf x)\le c_t^{-p}e^{2p^2\sigma^2}
 \exp\left(-\sum_{i=1}^p x_i^2/(2t)\right),
\end{equation}
because $\Var(\sum_iY(x_i)-pA(Y))\le4p^2\sigma^2$.
Also $C'_{\epsilon,R}$ is bounded at each cutoff. These facts justify
Gaussian integration by parts and removal of compact spatial cutoffs.
Bound~\eqref{eq:ward-initial-integrability} is used only for this
initial justification; uniform bounds are proved below.

\subsection{The Ward identity and uniform integrability}
Conditional on the field, let $x_1,\ldots,x_{p+1}$ be independent
with law $\nu_{\epsilon,R}$. Brackets denote conditional expectation.
For a polynomial $P$ in the first $p$ variables, write
$\mathbf x^{i\to y}$ for replacement of $x_i$ by $y=x_{p+1}$.

\begin{lemma}[Finite-cutoff Ward identity]\label{lem:ward-finite}
If $P$ is symmetric and homogeneous of degree $d$, then
\begin{align}
 \frac d t\E\langle P\rangle
 ={}&\E\langle\Delta P\rangle
 -2\E\left\langle\sum_{i<j}B_{\epsilon,R}(x_i-x_j)
 \frac{\partial_iP-\partial_jP}{x_i-x_j}\right\rangle\nonumber\\
 &+p\E\left\langle\sum_{i=1}^p B_{\epsilon,R}(x_i-y)
 \frac{\partial_iP(\mathbf x)-\partial_iP(\mathbf x^{i\to y})}{x_i-y}
 \right\rangle.\label{eq:ward-finite}
\end{align}
Both divided differences are polynomials of degree $d-2$.
\end{lemma}
\begin{proof}
The annealed replica density obeys
\begin{equation}\label{eq:ward-density-derivative}
 \partial_i g_p=-\frac{x_i}t g_p+
 \sum_{j\ne i}C'_{\epsilon,R}(x_i-x_j)g_p
 -p\int_\R C'_{\epsilon,R}(x_i-y)g_{p+1}(\mathbf x,y)\,dy.
\end{equation}
Apply Gaussian integration by parts to $Y'(x_i)$ in the derivative
of the normalised product density. Its numerator gives
$\sum_jC'(x_i-x_j)$; its denominator to the power $p$ gives
$-p\langle C'(x_i-y)\rangle$. The self term is zero by stationarity
and evenness. Integrability follows from
\eqref{eq:ward-initial-integrability} and boundedness of $C'$.

Integrate $\sum_i\partial_i[(\partial_iP)g_p]$ over $\R^p$.
Euler's identity makes the trap term $-d\E\langle P\rangle/t$.
Pair the internal terms $(i,j)$ and $(j,i)$, using
\eqref{eq:ward-bounded-bond}. In half of each last integral,
exchange $x_i$ and $y$. The $(p+1)$-replica law is exchangeable,
$B$ is even and the denominator is odd. This gives the last term of
\eqref{eq:ward-finite}, including its coefficient $p$.
Symmetry makes $\partial_iP-\partial_jP$ divisible by $x_i-x_j$;
the second divisibility is the ordinary divided-difference identity.
\end{proof}

\begin{lemma}[Uniform annealed moments]\label{lem:ward-uniform-moments}
At every cutoff and every integer $j\ge0$,
\begin{equation}\label{eq:ward-moment-bound}
 \E\int_\R x^{2j}\nu_{\epsilon,R}(dx)\le(2t)^j(2j-1)!!,
\end{equation}
with $(-1)!!=1$. Consequently, for $0\le h<1/(4t)$,
\begin{equation}\label{eq:ward-exponential-bound}
 \sup_{\epsilon,R}\E\int_\R e^{hx^2}\nu_{\epsilon,R}(dx)
 \le(1-4th)^{-1/2}.
\end{equation}
All fixed joint replica polynomials are uniformly integrable.
\end{lemma}
\begin{proof}
Use $p=1$, $P=x^{2j}$ in \eqref{eq:ward-finite}. The divided
difference of $x^{2j-1}$ is nonnegative, and weighted AM--GM gives
\[
 \left|\frac{x^{2j-1}-y^{2j-1}}{x-y}\right|
 \le\frac{2j-1}{2}\bigl(|x|^{2j-2}+|y|^{2j-2}\bigr).
\]
Writing $m_{2j}=\E\langle x^{2j}\rangle$, the bound $0\le B\le1$
and exchangeability yield
\[
 \frac{2j}t m_{2j}\le4j(2j-1)m_{2j-2}.
\]
Induction proves \eqref{eq:ward-moment-bound}. Summing its nonnegative
exponential series proves \eqref{eq:ward-exponential-bound}.
A joint monomial of total degree $d$ is bounded in absolute value by
a weighted sum of $|x_i|^d$. A higher bound in
\eqref{eq:ward-moment-bound} proves its uniform integrability.
\end{proof}

\subsection{Identification of the critical cutoff limit}
\label{ec:critical-cutoff-identification}

The cutoff in the preceding calculation lies within the exact hypotheses
of the critical-chaos existence theorem. This subsection identifies its
limiting Gibbs law with the ordinary-point projective law of
Section~\ref{sec:canonical-measure}, and justifies the polynomial
expectation limits in the Ward identity.

\paragraph{The scale kernel and its critical measure.}
Recall the compact autocorrelation kernel $k$ chosen above from the
even, nonnegative, symmetric decreasing smooth function $\phi$, with
the spatial rescaling that makes $\operatorname{supp}k\subset[-1,1]$.
The function $k$ is smooth, even, nonnegative, supported in $[-1,1]$,
positive definite, and satisfies $k(0)=1$. Its Fourier transform is
nonnegative because it is a rescaled autocorrelation. It is nonincreasing on
$[0,\infty)$: a symmetric decreasing nonnegative function is an integral
of indicators of centred intervals, and the convolution of two such
indicators is nonincreasing in the nonnegative displacement.
In particular, $0\le k\le1$ and $k(v)=1+O_k(v^2)$ at the origin.

The covariance of the centred stationary cutoff field is
\begin{equation}\label{ec:scale-covariance}
 C_{\epsilon,R}(z)=2\int_\epsilon^R k(z/s)\,\frac{ds}{s},
 \qquad 0<\epsilon<R.
\end{equation}
Positive definiteness permits construction with independent increments
in logarithmic scale. Each cutoff field is smooth and has point variance
$2\log(R/\epsilon)$. More explicitly, boundedness of the second
derivative of $k$ gives
\[
 \E|Y_{\epsilon,R}(x)-Y_{\epsilon,R}(y)|^2
 \le C_{k,\epsilon,R}|x-y|^2.
\]
The same estimate holds for each derivative field, with its own finite
constant, because $k$ is smooth. Gaussian moment bounds and the
Kolmogorov continuity criterion give versions with smooth sample paths
on compact intervals, in particular the H\"older regularity required
in the covariance-comparison theorem below. Its derivative satisfies
\begin{equation}\label{ec:bounded-cutoff-factor}
 C_{\epsilon,R}'(z)=-\frac{2B_{\epsilon,R}(z)}z,
 \qquad B_{\epsilon,R}(z)=k(z/R)-k(z/\epsilon),
 \qquad0\le B_{\epsilon,R}\le1.
\end{equation}
The covariance derivative at zero is interpreted by continuity.

After $u=Rv$, the field $Y_{\epsilon,R}/\sqrt2$ has the covariance
in \cite[Section~2.2]{DRSV2}, with scale time
$\log(R/\epsilon)$, dimension one and critical parameter $\sqrt2$.
The kernel $k$ is continuous, positive definite, Lipschitz at zero and
compactly supported, as required there.
Therefore \cite[Theorems~4 and~5]{DRSV2} gives a nonzero, full-support,
atomless stationary random measure $\mu_R$ such that, locally in
probability,
\begin{equation}\label{ec:critical-scale-limit}
 \sqrt{\log(R/\epsilon)}
 e^{Y_{\epsilon,R}(u)-C_{\epsilon,R}(0)/2}\,du
 \longrightarrow\mu_R(du).
\end{equation}
A common positive deterministic constant is absorbed into $\mu_R$.
It will cancel from every Gibbs measure.
Corollary~6 of that source gives finite $q$th moments of the limiting
compact interval masses for $0<q<1$ and uniform bounds on every negative
moment of the renormalised approximating masses. To obtain negative
moments of the limiting mass, take an almost surely convergent
subsequence in \eqref{ec:critical-scale-limit} and apply Fatou's lemma
to the reciprocal powers. These negative-moment bounds are not needed
in the argument below.

For clarity, write $\nu_{\epsilon,R,t}=\nu_{\epsilon,R}$ to display
the fixed trap parameter. The scalar Wick factor cancels, so
\[
 \nu_{\epsilon,R,t}(du)
 =\frac{e^{-u^2/(2t)+Y_{\epsilon,R}(u)}\,du}
 {\int_{\R}e^{-v^2/(2t)+Y_{\epsilon,R}(v)}\,dv}.
\]
Lemma~\ref{lem:ward-uniform-moments} gives
\begin{equation}\label{ec:all-cutoff-moments}
 \sup_{0<\epsilon<R}\E\int |u|^{2n}\nu_{\epsilon,R,t}(du)
 \le(2t)^n(2n-1)!!,\qquad n=0,1,\ldots,
\end{equation}
where the supremum is over both cutoff parameters. In particular,
\begin{equation}\label{ec:uniform-trap-tail}
 \sup_{0<\epsilon<R}\E\nu_{\epsilon,R,t}
        (\R\setminus[-A,A])\le\frac{2t}{A^2}.
\end{equation}
These are bounds for the normalised random probability measure. Its
random denominator has not been replaced by its mean.

\begin{lemma}[Normalised Wick covariance comparison]
\label{ec:normalised-interpolation}
Let $K$ be a compact interval, $w$ a positive continuous weight on $K$,
and $Z_0,Z_1$ smooth centred Gaussian fields there, with covariances
$C_0,C_1$. Define
\[
 \nu_i(du)=\frac{w(u)e^{Z_i(u)-C_i(u,u)/2}\,du}
 {\int_Kw(v)e^{Z_i(v)-C_i(v,v)/2}\,dv}.
\]
If $\|C_1-C_0\|_{K\times K,\infty}\le\delta$, then for every
continuous $F:K^p\to\R$,
\begin{equation}\label{ec:interpolation-bound}
 \left|\E\int F\,d\nu_1^{\otimes p}
       -\E\int F\,d\nu_0^{\otimes p}\right|
 \le2p^2\|F\|_\infty\delta.
\end{equation}
No positive-definiteness assumption is imposed on the covariance
difference.
\end{lemma}

\begin{proof}
Take independent copies and interpolate with
$Z_s=\sqrt{1-s}\,Z_0+\sqrt s\,Z_1$, whose covariance is
$C_s=(1-s)C_0+sC_1$. Put $D=C_1-C_0$. Let $\langle\cdot\rangle_s$
denote conditional expectation over independent samples
$X_1,X_2,\ldots$ from the normalised Wick measure of $Z_s$.
Gaussian integration by parts, including the derivatives of the Wick
factor and of the random denominator, gives
\begin{align}
 \frac{d}{ds}\E\langle F(X_1,\ldots,X_p)\rangle_s
 =\frac12\E\Bigg\langle F\Bigg[
 &\sum_{i\ne j\le p}D(X_i,X_j)
 -2p\sum_{i=1}^pD(X_i,X_{p+1})\nonumber\\
 &+p(p+1)D(X_{p+1},X_{p+2})
 \Bigg]\Bigg\rangle_s.
 \label{ec:interpolation-derivative}
\end{align}
First perform the calculation on finite Riemann sums over $K$, where it
is a finite-dimensional Gaussian identity. The diagonal terms from
differentiating the Gaussian density cancel the derivatives of the Wick
factors. The right-hand side is bounded independently of the Riemann
sum. Sample continuity then passes the identity, integrated in $s$, to
the continuous fields.

The sum of the absolute coefficient magnitudes inside the brackets is
$p(p-1)+2p^2+p(p+1)=4p^2$. Thus the derivative in
\eqref{ec:interpolation-derivative} is bounded by
$2p^2\|F\|_\infty\delta$. Integration over $0\le s\le1$ proves
\eqref{ec:interpolation-bound}. Convex interpolation requires only
positive definiteness of the two endpoint covariances.
\end{proof}

\begin{lemma}[The canonical critical Gibbs limit]
\label{lem:ward-cutoff-limit}
Let $M$ be the ordinary-point projective critical measure of
Section~\ref{sec:canonical-measure}. For every $t>0$, the iterated
limit of $\nu_{\epsilon,R,t}$, first $\epsilon\downarrow0$
at fixed $R$ and then $R\to\infty$, is
\begin{equation}\label{ec:canonical-gibbs-limit}
 \nu_t(du)=\frac{e^{-u^2/(2t)}M(du)}
 {\int_{\R}e^{-v^2/(2t)}M(dv)}.
\end{equation}
Convergence is in distribution for the weak topology on probability
measures. Every fixed polynomial expectation of finitely many
conditional independent samples converges in the same iterated order.
The limiting conditional sample laws are atomless. In the symmetrised
polynomial Ward identity, every factor $B_{\epsilon,R}(X_i-X_j)$,
and every corresponding factor involving an extra sample, can be
replaced by $1$ after these limits.
\end{lemma}

\begin{proof}
\smallskip
\noindent\textit{The first limit and the Gaussian tails.}
For fixed $R$, the measure $\mu_R$ has finite Gaussian-weighted
polynomial masses almost surely. Choose $0<q<1$ and partition $\R$
into unit intervals. Stationarity and the compact-mass moment from
\cite[Corollary~6]{DRSV2} give a common finite $q$th moment for
their masses. The inequality $(\sum_j a_j)^q\le\sum_j a_j^q$ and
summable Gaussian coefficients give a finite $q$th moment for each
Gaussian-weighted polynomial mass. Full support makes the weighted
mass positive. Hence
\[
 \nu_{R,t}(du)=\frac{e^{-u^2/(2t)}\mu_R(du)}
 {\int e^{-v^2/(2t)}\mu_R(dv)}
\]
is well defined.

On $[-A,A]$, \eqref{ec:critical-scale-limit} gives convergence of the
normalised restricted Gibbs measures: the limit has positive mass and
no atom at either endpoint. Restricting a probability measure to
$[-A,A]$ and renormalising changes it in total variation by at most
twice its mass outside the interval. Equation
\eqref{ec:uniform-trap-tail} extends the compact convergence to
$\nu_{\epsilon,R,t}\Rightarrow\nu_{R,t}$ on the whole line.
The same tail bound holds for $\nu_{R,t}$ by Fatou.

For any polynomial $P$ of a fixed number of samples, $|P|^2$ is bounded
by a constant depending only on $P$ times a sum of even coordinate
powers. Equation~\eqref{ec:all-cutoff-moments} therefore gives uniform
integrability. Every polynomial expectation passes to $\nu_{R,t}$,
and the bounds in \eqref{ec:all-cutoff-moments} survive this limit.

\smallskip
\noindent\textit{Comparison with the exact logarithmic covariance.}
The off-diagonal limiting covariance is
\begin{align}
 C_R(z)&=2\int_0^R k(z/s)\,\frac{ds}{s}\nonumber\\
 &=-2\log|z|+2\log R+2c_k+g_R(z),\qquad |z|<R,
 \label{ec:infrared-covariance}
\end{align}
where
\[
 c_k=\int_0^1\frac{k(v)-1}{v}\,dv,\qquad
 g_R(z)=-2\int_0^{|z|/R}\frac{k(v)-1}{v}\,dv.
\]
The first integral is finite. Smooth evenness of $k$ gives, on every
fixed bounded range of $z$,
\begin{equation}\label{ec:infrared-remainder}
 0\le g_R(z)\le C_k z^2/R^2,
\end{equation}
where $C_k$ depends only on the chosen kernel.

Fix $A>0$ and choose $A'>A+1$. In the exponent-one convention of this
subsection, the exact logarithmic field used to construct $M$ has
covariance
\[
 C^*_{A'}(z)=2\log_+\frac{2A'}{|z|}.
\]
Its restriction, divided by any positive normalising mass, gives the
corresponding restriction of the projective law of $M$. For all
sufficiently large $R$,
\[
 b_R=2\log\frac{R}{2A'}+2c_k\ge0.
\]
Add to the exact-log field an independent scalar Gaussian of variance
$b_R$. Its critical Wick measure is multiplied by a random scalar,
which cancels from every normalised Gibbs law. On the unit
neighbourhood of $[-A,A]$, the covariance difference between $C_R$
and $C^*_{A'}+b_R$ is exactly $g_R(x-y)$.

Mollify both fields with the same nonnegative smooth mollifier
supported in $[-\eta,\eta]$, $0<\eta\le1$. Their covariance
difference on $[-A,A]^2$ is bounded by
\begin{equation}\label{ec:infrared-comparison-delta}
 \delta_R\le C_{k,A}R^{-2},
\end{equation}
uniformly in $\eta$. The constant depends only on $k$ and $A$.
Apply Lemma~\ref{ec:normalised-interpolation} with weight
$e^{-u^2/(2t)}$ on $[-A,A]$.

\smallskip
\noindent\textit{Verification of the critical approximation input.}
The passage from these mollified fields to their critical measures uses
\cite[Theorem~1.1]{JS}. Its hypotheses are convergence of a reference
approximation to an almost surely atomless chaos, a uniformly bounded
covariance difference between approximations, and convergence of that
difference uniformly off every fixed diagonal neighbourhood.

For $C_R$ the reference approximation is
\eqref{ec:critical-scale-limit}. Compact support of $k$ gives
\[
 C_{\epsilon,R}(z)=C_R(z)\quad\text{when }|z|\ge\epsilon.
\]
For $|z|\le\epsilon$, smooth evenness gives
$C_{\epsilon,R}(z)=2\log(R/\epsilon)+O_k(1)$ uniformly.
To compare with convolution, fix a nonnegative smooth compactly
supported unit-mass mollifier $\varrho$, with support in $[-1,1]$,
and use
$\varrho_\epsilon(x)=\epsilon^{-1}\varrho(x/\epsilon)$ for both
fields. Denote the twice-mollified covariance by
$\widetilde C_{\epsilon,R}$. For fixed $R$ and a compact interval
$K$, both approximations satisfy the matched logarithmic estimate
\begin{equation}\label{ec:matched-logarithmic-bound}
 \begin{split}
 C_{\epsilon,R}(x-y)
 &=2\log\frac1{|x-y|\vee\epsilon}+O_{k,R,K}(1),\\
 \widetilde C_{\epsilon,R}(x,y)
 &=2\log\frac1{|x-y|\vee\epsilon}
      +O_{k,R,K,\varrho}(1),\qquad x,y\in K.
 \end{split}
\end{equation}
The constants are uniform as $\epsilon\downarrow0$. For the second
estimate, rescale the logarithmic singularity when
$|x-y|\le3\epsilon$; its convolution differs from
$2\log(1/\epsilon)$ by a uniformly bounded integral. When
$|x-y|>3\epsilon$, bounded support of the mollifier compares every
separation to $|x-y|$. The smooth remainder in \eqref{ec:infrared-covariance}
is bounded on each compact set. The same argument applies to the
exact log-plus kernel used below.

Both finite-cutoff approximations have smooth, hence H\"older,
sample versions. The increment estimate above applies to the scale
cutoff; differentiating the mollifier gives the corresponding finite
increment estimate for convolution. Both regularisations converge
uniformly to $C_R$ off the diagonal. Equation
\eqref{ec:matched-logarithmic-bound} therefore bounds their covariance
difference uniformly, and that difference tends uniformly to zero
off every fixed diagonal neighbourhood.
All hypotheses of \cite[Theorem~1.1]{JS} hold.

For the exact log-plus covariance, existence and atomlessness follow
from \cite[Remark~3 and Theorems~4--5]{DRSV2}. The same covariance
check and \cite[Theorem~1.1]{JS} identify its mollifier limit.
The common critical normalisation is
$\sqrt{\log(1/\eta)}$; at fixed $R$ its ratio to
$\sqrt{\log(R/\eta)}$ tends to one. Positive masses and atomlessness
at the endpoints permit normalisation on $[-A,A]$ after taking these
limits. The added scalar Gaussian cancels exactly.

Therefore, for every continuous $p$-sample observable on $[-A,A]$,
the two normalised \emph{critical} Gibbs expectations differ by at most
$2p^2\|F\|_\infty C_{k,A}R^{-2}$. Products of continuous test
integrals determine the law of a random probability measure on a
compact interval: the integrals are bounded, their mixed moments
determine every finite-dimensional distribution, and a countable
separating family determines the measure. The restricted normalised
laws of $\nu_{R,t}$ consequently converge to those obtained from $M$.

\smallskip
\noindent\textit{Removal of the spatial restriction.}
For a bounded $p$-sample observable $F$, replacing $\nu$ by its
normalised restriction to $[-A,A]$ changes the expectation by at most
\[
 2\|F\|_\infty(1-\nu([-A,A])^p)
 \le2p\|F\|_\infty\nu(\R\setminus[-A,A]).
\]
The expected last mass is at most $2t/A^2$ for $\nu_{R,t}$, uniformly
in $R$. For the canonical measure it tends to zero almost surely and
in expectation, since its Gaussian-weighted mass is finite by
Section~\ref{sec:canonical-measure}. First let $R\to\infty$ at fixed
$A$ and then $A\to\infty$. This proves convergence of the random
probability measures on $\R$. Uniform integrability from
\eqref{ec:all-cutoff-moments} also gives convergence of every fixed
polynomial sample expectation. The limiting law is the specified
ordinary-point projective law; no mass weighting of the underlying
probability has been introduced.

\smallskip
\noindent\textit{The diagonal and the Ward kernels.}
At fixed $R$, conditionally independent samples from $\nu_{R,t}$ are
unequal almost surely, because $\mu_R$ is atomless. The symmetrised
quotients in the Ward identity are polynomials. To pass a term
containing $B_{\epsilon,R}(X_i-X_j)$, first keep all samples in a
compact interval and exclude $|X_i-X_j|\le a$. On the remaining
set the kernel converges uniformly to $k((X_i-X_j)/R)$.
Weak convergence with a continuous cutoff gives convergence there.
The omitted neighbourhood has limiting probability tending to zero
as $a\downarrow0$, and the kernel is bounded by one. The polynomial
factor and spatial tails are controlled by uniform integrability
from \eqref{ec:all-cutoff-moments}. This proves the first passage.
For the second, $k((X_i-X_j)/R)\to1$ uniformly when the samples stay
in a fixed compact set; the same moment bounds remove that restriction.
Exactly the same argument treats an extra-sample divided difference.
\end{proof}

\begin{corollary}[The limiting Ward identity]\label{cor:ward-limit}
For replicas from \eqref{eq:ward-gibbs}, identity
\eqref{eq:ward-finite} holds with every $B_{\epsilon,R}$ replaced by one.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:ward-cutoff-limit} identifies the limiting probability
measure and gives atomlessness. Independent limiting replicas are
therefore distinct almost surely. In a coupling of the convergent
replica laws, each factor in \eqref{eq:ward-bounded-bond} tends to one
off the diagonal, and its absolute value is at most one.
Lemma~\ref{lem:ward-uniform-moments} supplies uniform integrability
of the polynomial multipliers, justifying passage to expectations.
Equivalently, first let $\epsilon\downarrow0$, retaining $k((x_i-x_j)/R)$,
and then let $R\uparrow\infty$ as in
Lemma~\ref{lem:ward-cutoff-limit}.
\end{proof}

\subsection{Closure on the mean and the variance}
Suppress $t$ temporarily and put $M_{r,s}=\E a^r b^s$.
Represent this by $p=r+s$ replicas with $r$ quadratic and $s$ linear
factors, and symmetrise their product. Its degree is $2r+s$.
In Corollary~\ref{cor:ward-limit}, the Laplacian contributes
$2rM_{r-1,s}$. The internal pair term contributes
\[
 2r(r-1)M_{r-2,s+2}+2rsM_{r-1,s}+s(s-1)M_{r,s-2}.
\]
For two quadratic factors the divided difference is $-2xy$;
for two linear factors it is $-1$. For a quadratic and a linear
factor, symmetrise $(x^2y+xy^2)/2$ before taking the divided
difference; it is $-(x+y)/2$. Multiplication by $-2$ and counting
pairs gives the displayed expression. The extra-replica term is
$2prM_{r-1,s}$: a quadratic factor contributes two, while the
derivative of a linear factor is independent of its own coordinate.
Hence
\begin{equation}\label{eq:ward-mixed-recursion}
 \frac{2r+s}tM_{r,s}
 =2r(1+r+2s)M_{r-1,s}
 +2r(r-1)M_{r-2,s+2}+s(s-1)M_{r,s-2}.
\end{equation}
Terms with zero coefficients are omitted. The polynomial operator on
the right is
\begin{equation}\label{eq:ward-operator-ab}
 \mathcal L=4\partial_a+\partial_{bb}
 +2(a+b^2)\partial_{aa}+4b\partial_{ab}.
\end{equation}
Changing variables to $v=a-b^2$ gives the exact cancellation
\begin{equation}\label{eq:ward-operator-bv}
 \mathcal L=\partial_{bb}+2\partial_v+2v\partial_{vv}.
\end{equation}
The weighted degree operator $2a\partial_a+b\partial_b$ becomes
$2v\partial_v+b\partial_b$. Therefore
\begin{equation}\label{eq:ward-centred-recursion}
 \frac{2r+s}t\E[v^rb^s]
 =2r^2\E[v^{r-1}b^s]+s(s-1)\E[v^rb^{s-2}]
\end{equation}
for all integers $r,s\ge0$. In particular,
\begin{equation}\label{eq:ward-factorial-moments}
 \E(v/t)^r=r!\qquad(r=0,1,2,\ldots).
\end{equation}
This is an all-order recursion. The exponential law is not being
inferred from a finite list of checked moments.

\begin{proof}[Proof of Theorem~\ref{thm:exact-critical-constant}]
The moment bounds pass to the limiting Gibbs measure. As $0\le v\le a$,
Jensen and \eqref{eq:ward-exponential-bound} give
\[
 \E e^{s v/t}\le\E e^{s a/t}
 \le\E\int e^{s x^2/t}\nu_t(dx)
 \le(1-4s)^{-1/2}\qquad(0\le s<1/4).
\]
The moment-generating function exists around zero, so
\eqref{eq:ward-factorial-moments} identifies $v/t$ as
$\operatorname{Exp}(1)$. More generally, induction on weighted degree in
\eqref{eq:ward-centred-recursion} gives
\[
 \E[b^{2j}v^r]=t^{j+r}(2j-1)!!\,r!,\qquad
 \E[b^{2j+1}v^r]=0.
\]
Joint exponential integrability follows from $b^2+v=a$ and the same
bound. These mixed moments identify the independent $N(0,1)$ and
$\operatorname{Exp}(1)$ laws after the stated scaling.
At $t=1/2$ the variable in \eqref{eq:mainconstant} is $V=v/t$, and
\[
 c_{\rm crit}=\int_0^\infty\sqrt u\,e^{-u}\,du
 =\Gamma(3/2)=\frac{\sqrt\pi}{2}.
\]
\end{proof}

\begin{remark}[The subcritical gamma law]\label{rem:subcritical-gamma}
The same proof applies to canonical subcritical projective chaos with
covariance of the Gaussian log weight $-2q\log|x-y|$, $0<q<1$. Replace
$Y_{\epsilon,R}$ by $\sqrt qY_{\epsilon,R}$ and use ordinary
subcritical-chaos convergence. Every interaction term is multiplied by
$q$, and the operator in $(b,v)$ coordinates becomes
$q\partial_{bb}+2\partial_v+2qv\partial_{vv}$.
Consequently $b_t/\sqrt t$ and $v_t/t$ are independent with laws
$N(0,q)$ and $\operatorname{Gamma}(1/q,q)$, where the second
argument is the scale parameter. The latter moments satisfy
$\E(v_t/t)^r=\prod_{j=0}^{r-1}(1+qj)$, and the Gaussian-convolution
coefficient is
\[
 c(q)=\sqrt q\,\frac{\Gamma(q^{-1}+1/2)}{\Gamma(q^{-1})}.
\]
The uniform bounds above still hold because $q\le1$.
Theorem~\ref{beta:match} supplies the full subcritical cutoff argument
and identifies all Jacobi coordinates, of which this is the initial
mean--variance marginal. No heat-limit assertion for another circular
ensemble follows from that identification.
\end{remark}

\section{The Gaussian-window measure as a Jacobi spectral measure}
\label{sec:jacobi-measure}

The Ward identity of Corollary~\ref{cor:ward-limit} determines the
whole Gaussian-window probability measure. Its recurrence coefficients
give an explicit description in independent variables. Throughout this
section, $\operatorname{Gamma}(r,1)$ has shape $r$ and scale one.
The projective chaos law is the ordinary-point law specified in
Section~\ref{sec:canonical-measure}; its normalising mass is random.

For a probability measure with infinite support and all moments finite,
write $p_k$ for its orthonormal polynomials with positive leading
coefficients. The recurrence convention is
\begin{equation}\label{jacobi:recurrence}
 xp_k(x)=b_{k+1}p_{k+1}(x)+a_kp_k(x)+b_kp_{k-1}(x),
 \quad p_{-1}=0,\quad p_0=1,\quad b_0=0,
\end{equation}
with $b_k>0$ for $k\ge1$.

\begin{theorem}[The critical Gaussian-window measure]
\label{jacobi:critical-measure}
Fix $t>0$ and let $\nu_t$ be the probability measure in
\eqref{eq:ward-gibbs}. All its recurrence coefficients in
\eqref{jacobi:recurrence} are mutually independent, with
\begin{equation}\label{jacobi:critical-entries}
 a_k\sim N(0,t)\quad(k\ge0),\qquad
 b_k^2\sim t\operatorname{Gamma}(k,1)\quad(k\ge1).
\end{equation}
Equivalently, $\nu_t$ has the law of the spectral probability measure
at $e_0$ of the essentially self-adjoint Jacobi matrix with these
entries. This is $\sqrt t$ times Vir\'ag's $\beta$-Hermite Jacobi
matrix at $\beta=2$, with the increasing off-diagonal ordering of
\cite[Section~4]{Virag2014}. The assertion concerns each prescribed
$t$ and does not assert independence between windows.
\end{theorem}

\paragraph{Route to the identification.}
The critical Ward identity is the common starting point for three steps.
\begin{enumerate}
\item The replica identities determine the law of a random probability
measure through all its mixed moments.
\item Gaussian and gamma integration by parts prove the same identities
for the Jacobi model. A degree induction runs simultaneously over all
matrix tails.
\item Uniqueness identifies the two measure laws; measurable recovery of
the recurrence coefficients gives their independence.
\end{enumerate}
This proof does not require Theorem~\ref{thm:exact-critical-constant}.
The later corollaries recover that theorem's initial Jacobi level and
give the entire-field representation. The finite computation checks the
formulas; the all-order argument proves the measure identification.

\subsection{Uniqueness from the replica identities}

For a random probability measure $\mu$, let
$m_j=\int x^j\mu(dx)$, with $m_0=1$. Brackets denote conditional
expectation of independent samples from $\mu$.

\begin{proposition}[Uniqueness of the critical Ward law]
\label{jacobi:uniqueness}
Among random probability measures with finite annealed absolute
moments of every order, there is at most one law satisfying
Corollary~\ref{cor:ward-limit} for every symmetric homogeneous
polynomial. Every such law satisfies
\begin{equation}\label{jacobi:annealed-gaussian-bound}
 \E\mu(x^{2n})\le(2t)^n(2n-1)!!,\qquad
 \E\mu(e^{hx^2})\le(1-4th)^{-1/2}
 \quad\left(0\le h<\frac1{4t}\right).
\end{equation}
\end{proposition}

\begin{proof}
For a partition $\lambda=(\lambda_1,\ldots,\lambda_p)$ of $d$,
apply the Ward identity to the averaged monomial symmetric polynomial
\[
 P_\lambda(\mathbf x)=\frac1{p!}
    \sum_{\sigma\in S_p}\prod_{i=1}^p x_i^{\lambda_{\sigma(i)}}.
\]
Its annealed replica expectation is
$\E\prod_{i=1}^p m_{\lambda_i}$.
Each polynomial on the right side of the Ward identity has total
degree $d-2$, including the term with $p+1$ samples. After expansion,
every term is a mixed moment of the $m_j$ of that lower total degree.
Zero exponents can be deleted because $m_0=1$. At degree zero the
expectation is one, and at degree one the right side is zero.
Since $d/t\ne0$ for $d>0$, induction determines every mixed moment.
Conditional sample exchangeability determines nonsymmetric monomial
expectations from the same list. Absolute integrability follows from
the assumed single-sample moments and weighted AM--GM.

The one-sample choice $P(x)=x^{2n}$ gives the bound in
Lemma~\ref{lem:ward-uniform-moments}, now with the interaction factor
equal to one. More explicitly,
\[
 \left|\frac{x^{2n-1}-y^{2n-1}}{x-y}\right|
 \le\frac{2n-1}{2}
       (|x|^{2n-2}+|y|^{2n-2})
\]
and exchangeability give
$\E\mu(x^{2n})\le2t(2n-1)\E\mu(x^{2n-2})$.
Induction and Tonelli's theorem prove
\eqref{jacobi:annealed-gaussian-bound}.

Let $\rho_p=\E\mu^{\otimes p}$ be the annealed law of $p$ samples.
Jensen's inequality for the probability measure $\mu$ gives
\begin{equation}\label{jacobi:replica-exponential-bound}
 \int\exp\left(h\sum_{i=1}^p x_i^2\right)d\rho_p
 =\E\bigl[\mu(e^{hx^2})^p\bigr]
 \le\E\mu(e^{phx^2})
 \le(1-4tph)^{-1/2},\quad 0\le h<\frac1{4tp}.
\end{equation}
The use of Jensen can first be made with truncated integrands and
then passed to the limit monotonically. This bound makes each
multivariate moment problem determinate: the moment-generating
function exists in a neighbourhood of the origin, its power series
is justified by exponential domination, and it determines $\rho_p$.
Thus the recursion determines all the replica laws.

Finally, for bounded continuous $f_1,\ldots,f_r$, all mixed moments
of $(\mu(f_1),\ldots,\mu(f_r))$ are integrals against replica laws.
This vector lies in a compact rectangle. Polynomial approximation on
that rectangle determines its distribution from those moments.
A countable convergence-determining class of bounded continuous
functions generates the Borel sigma-field on the space of probability
measures on $\R$. Therefore these joint distributions determine the
law of $\mu$ itself. No expectation of an unnormalised chaos mass is
used in this argument.
\end{proof}

\subsection{The Jacobi operator and its moments}

For the algebraic calculation it is useful to retain a parameter
$q>0$. Let all the following variables be independent:
\begin{equation}\label{jacobi:general-entries}
 a_k\sim N(0,qt),\qquad
 B_k=b_k^2\sim qt\operatorname{Gamma}(k/q,1),
 \quad k\ge1,
\end{equation}
with the diagonal law also applying at $k=0$. The Jacobi matrix acts
initially on finitely supported sequences in $\ell^2(\mathbb N_0)$.

\begin{lemma}[Self-adjointness and polynomial integrability]
\label{jacobi:operator}
For fixed $q,t>0$, this matrix is almost surely essentially
self-adjoint, and $e_0$ is cyclic for its self-adjoint closure $J$.
Its spectral probability measure $\mu_J$ at $e_0$ has all moments,
with
\[
 \int x^n\mu_J(dx)=\langle e_0,J^ne_0\rangle.
\]
Every annealed absolute moment of $\mu_J$ and every mixed moment of
these matrix moments is finite. Almost surely there is a finite
$C=C(q,t,\omega)$ such that
\begin{equation}\label{jacobi:entry-growth}
 |a_k|+b_k+b_{k+1}\le C\sqrt{k+1},\qquad
 \|J^ne_0\|\le C^n\sqrt{(n+1)!}
 \quad(k,n\ge0),
\end{equation}
after increasing $C$ if necessary.
\end{lemma}

\begin{proof}
The gamma moment-generating function gives, for every fixed
$\epsilon>0$, constants $c_{q,\epsilon}>0$ and $C_{q,\epsilon}<\infty$
such that
\[
 \Pp\left(\left|\frac{B_k}{tk}-1\right|>\epsilon\right)
 \le C_{q,\epsilon}e^{-c_{q,\epsilon}k}.
\]
For example, this follows by applying the exponential Markov
inequality to a shape-$k/q$ gamma variable with parameters on each
side of zero and optimising. Borel--Cantelli gives $B_k/(tk)\to1$.
The Gaussian bound
$\Pp(|a_k|>\sqrt{k+1})\le2e^{-(k+1)/(2qt)}$
gives the diagonal part of \eqref{jacobi:entry-growth} after absorbing
finitely many exceptions into $C$.
In particular $b_k\le C\sqrt{k+1}$ and
\begin{equation}\label{jacobi:Carleman}
 \sum_{k\ge1}\frac1{b_k}=\infty.
\end{equation}
This is the Jacobi Carleman criterion
\cite[Section~2.6, equation~(2.165)]{Teschl2000}.

For completeness, if a nonzero deficiency vector $u\in\ell^2$
solved $J^*u=zu$ with $\Ima z\ne0$, the recurrence would force
$u_0\ne0$. The discrete Green identity gives
\[
 |\Ima z|\sum_{j=0}^n|u_j|^2
 \le b_{n+1}|u_nu_{n+1}|.
\]
Summing the resulting upper bound for $1/b_{n+1}$ would contradict
\eqref{jacobi:Carleman}, since
$\sum_n|u_nu_{n+1}|\le\|u\|^2$.
Both deficiency spaces are therefore zero.
Positivity of every $b_k$ makes each $e_k$ a polynomial in $J$
applied to $e_0$, proving cyclicity.

The space of finitely supported sequences is invariant under $J$.
Hence $e_0$ belongs to the domain of every power, and the spectral
theorem identifies its moments with matrix powers. A closed walk
crosses each edge equally many times in each direction, so
$\langle e_0,J^ne_0\rangle$ is a polynomial in finitely many
$a_k$ and $B_k$. Gaussian and gamma variables have all polynomial
moments; products of matrix moments are integrable. The even
moments control absolute moments of all smaller orders.

A vector supported on $\{0,\ldots,n\}$ is sent into
$\{0,\ldots,n+1\}$, and the row and column sums of the corresponding
finite matrix are at most $C\sqrt{n+2}$. Iteration proves the
second bound in \eqref{jacobi:entry-growth}.
\end{proof}

\subsection{Formal loop identities and the one-step calculation}
\label{jacobi:formal-loop}

Fix $q,t>0$. All series in this subsection are formal series in inverse
spectral variables. If $m_n$ are random moments with $m_0=1$ and all
mixed moments finite, write
\[
 G(z)=\sum_{n\ge0}m_nz^{-n-1}.
\]
Expectation, differentiation and multiplication are coefficientwise.
No convergent resolvent expansion outside an unbounded spectrum is
assumed. The kernel below has a well-defined formal expansion:
\begin{align}
 D_G(z,w)&=\frac{G(z)-G(w)}{w-z}
 =\sum_{n\ge0}m_n\sum_{j=0}^n z^{-j-1}w^{-(n-j)-1},\nonumber\\
 K_G(z,w)&=(G(z)-G(w))D_G(z,w).
 \label{jacobi:formal-kernel}
\end{align}
Thus $K_G(z,w)$ denotes $(G(z)-G(w))^2/(w-z)$ after cancellation;
its coefficients are polynomials in the $m_n$. Coincident spectral
variables can be substituted coefficientwise, and $K_G(z,z)=0$.
Each resulting coefficient is a finite sum of coefficients before
the substitution.

For a polynomial $\Phi$ in $G_j=G(z_j)$, put
$\Phi_j=\partial\Phi/\partial G_j$ and define
\begin{align}
 \mathcal D_\delta^G(\Phi)
 ={}&\E\left[\left(-G'(z)-\frac{zG(z)-1}{t}\right)\Phi\right]
 \nonumber\\
 &+q\E\left[G(z)^2
       \left((1+\delta)\Phi+\sum_jG_j\Phi_j\right)\right]
 -q\sum_j\E[K_G(z,z_j)\Phi_j].
 \label{jacobi:LE}
\end{align}
The notation $\mathrm{LE}_\delta$ means that every coefficient of
\eqref{jacobi:LE} is zero for every such polynomial. The identity is
linear in $\Phi$ and extends coefficientwise to formal test series
whose coefficients involve only finitely many polynomial terms.
Independent random polynomial coefficients are permitted when their
moments are finite, by first conditioning and then taking expectation.

\begin{lemma}[One step of the continued fraction]
\label{jacobi:one-step}
Suppose $H$ has all mixed moment coefficients finite and satisfies
$\mathrm{LE}_{\delta'}$, where $\delta'>0$. Independently of $H$,
let $a\sim N(0,qt)$ and $B\sim qt\operatorname{Gamma}(\delta',1)$
be independent. Then
\[
 G(w)=\frac1{w-a-BH(w)}
\]
satisfies $\mathrm{LE}_{\delta'-1/q}$, as an identity of formal
series. More generally, if $B\sim qt\operatorname{Gamma}(s,1)$
with $s>0$, then, without assuming a loop identity for $H$,
\begin{align}
 \mathcal D_\delta^G(\Phi)
 ={}&\mathcal D_{\delta'}^H\bigl(BG(z)^2\Phi\bigr)
 +(1+q\delta-qs)\E[G(z)^2\Phi]\nonumber\\
 &+q(s-\delta')\E[BH(z)^2G(z)^2\Phi].
 \label{jacobi:defect-transfer}
\end{align}
The first term on the right includes expectation over the independent
variables $a,B$ as well as the coefficients of $H$.
\end{lemma}

\begin{proof}
For every polynomial test, Gaussian and gamma integration by parts give
\begin{equation}\label{jacobi:entry-ibp}
 \frac1t\E[af]=q\E[\partial_af],\qquad
 \frac1t\E[Bf]=q\E[sf+B\partial_Bf].
\end{equation}
At the gamma endpoint zero the boundary term is $B^sf(B)$ times a
constant and tends to zero because $s>0$; at infinity the density
decays exponentially. All polynomial Gaussian and gamma moments are
finite. Every coefficient used below is a polynomial in $a,B$ and
finitely many moment coefficients of $H$, so the identities apply
coefficientwise and all interchanges are finite sums of integrable
terms.

Write $G=G(z)$, $H=H(z)$, $G_j=G(z_j)$, $H_j=H(z_j)$ and
$K_{H,j}=K_H(z,z_j)$. The needed derivatives are
\[
 \partial_aG_j=G_j^2,\qquad
 \partial_BG_j=H_jG_j^2,\qquad
 \partial_{H_j}G_j=BG_j^2,
 \qquad -G'=(1-BH')G^2.
\]
Also
\begin{align}
 zG-1&=(a+BH)G,\nonumber\\
 G-G_j&=GG_j\{z_j-z+B(H-H_j)\},\nonumber\\
 K_G(z,z_j)&=G^2G_j^2
       \{z_j-z+2B(H-H_j)+B^2K_{H,j}\}.
 \label{jacobi:resolvent-algebra}
\end{align}
Integration by parts in the $aG\Phi$ term of
\eqref{jacobi:LE}, followed by \eqref{jacobi:resolvent-algebra}, gives
\begin{align}
 \mathcal D_\delta^G(\Phi)
 ={}&(1+q\delta)\E[G^2\Phi]
       -\E[BH'G^2\Phi]-\frac1t\E[BHG\Phi]\nonumber\\
 &-q\sum_j\E\left[
    BG^2G_j^2\{H-H_j+BK_{H,j}\}\Phi_j\right].
 \label{jacobi:first-reduction}
\end{align}
This step uses
$G^2G_j-GG_j^2=GG_j(G-G_j)$; hence the part involving
$z_j-z$ cancels before taking any coefficient.

Set $\Psi=BG^2\Phi$. When the loop identity for $H$ is applied to
this functional, its dependence on the distinguished value $H(z)$
contributes $\partial_{H(z)}\Psi=2B^2G^3\Phi$. The dependence on
$H_j$ contributes $B^2G^2G_j^2\Phi_j$. Consequently
\begin{align}
 -\E[BH'G^2\Phi]
 ={}&\mathcal D_{\delta'}^H(\Psi)
 +\frac1t\E[(zH-1)BG^2\Phi]
 -q(1+\delta')\E[BH^2G^2\Phi]\nonumber\\
 &-2q\E[B^2H^3G^3\Phi]
 -q\sum_j\E[B^2H^2H_jG^2G_j^2\Phi_j]\nonumber\\
 &+q\sum_j\E[B^2K_{H,j}G^2G_j^2\Phi_j].
 \label{jacobi:tail-reduction}
\end{align}
The distinguished-value dependence is legitimate by first adding a
separate test spectral variable and then setting it equal to $z$.
Formula \eqref{jacobi:formal-kernel} makes this substitution finite
coefficientwise; its additional diagonal kernel is zero.

For the remaining trap term, use $z=G^{-1}+a+BH$ and
\eqref{jacobi:entry-ibp}. To display every contribution, put
$Q=\sum_jG_j^2\Phi_j$ and $Q_H=\sum_jH_jG_j^2\Phi_j$. Then
\begin{align}
 \frac1t\E[(zH-1)BG^2\Phi]
 ={}&\frac1t\E[BHG\Phi]
 +q\E[BH(2G^3\Phi+G^2Q)]\nonumber\\
 &+q(s+1)\E[BH^2G^2\Phi]
 +q\E[B^2H^2(2HG^3\Phi+G^2Q_H)]\nonumber\\
 &-qs\E[G^2\Phi]
 -q\E[B(2HG^3\Phi+G^2Q_H)].
 \label{jacobi:trap-reduction}
\end{align}
The second line uses
$\E[B^2f]/t=q\E[(s+1)Bf+B^2\partial_Bf]$.
Substitution into \eqref{jacobi:first-reduction} cancels the trap
$BHG$ terms, both cubic terms, the $K_{H,j}$ terms, and the terms
containing $Q,Q_H$. The remaining two scalar coefficients are
exactly those in \eqref{jacobi:defect-transfer}.
Taking $s=\delta'$ and $\delta=\delta'-1/q$ proves the lemma.
\end{proof}

\subsection{Induction in formal degree}
\label{jacobi:formal-induction}

Let $J^{(m)}$ be the Jacobi array beginning at row $m$, with
independent entries
\[
 a_j\sim N(0,qt),\qquad
 B_j=b_j^2\sim qt\operatorname{Gamma}(j/q,1),\qquad j\ge1.
\]
For the moment calculation, the entries are initially just an infinite
independent family. Define $m_n^{(m)}$ by the finite closed-walk
expansion of $(J^{(m)})^n_{00}$, and let $G_m$ be its formal
resolvent. A closed walk traverses every edge equally often in the
two directions. Hence its weight is a polynomial in the $a_j,B_j$,
not a polynomial involving fractional gamma moments. Every coefficient
depends on finitely many entries and has all moments finite.
The Schur-complement identity is coefficientwise exact:
\begin{equation}\label{jacobi:tail-fraction}
 G_m(w)=\frac1{w-a_m-B_{m+1}G_{m+1}(w)}.
\end{equation}
It follows either by decomposing closed walks at their returns to the
first vertex or by taking a sufficiently large finite truncation.

\begin{proposition}[Loop identities for every tail]
\label{jacobi:all-tail-loops}
For every $m\ge0$, $G_m$ satisfies $\mathrm{LE}_{m/q}$.
\end{proposition}

\begin{proof}
It suffices to use test monomials containing $r$ resolvent factors.
Allow distinct spectral variables first, including repeated factors
as separate variables. For a coefficient of total inverse-spectral
order $S$, define its Ward degree to be $D=S-r$.
The highest moment degree in that coefficient of the loop expression
is $D$; the other terms have moment degree $D-2$.
There are no nonzero loop-expression coefficients of Ward degree
$D\le0$: $zG(z)-1$ has no constant coefficient, and every other
distinguished factor starts at inverse-spectral order at least two.
Coincident-variable substitutions preserve total order and the count
of test factors.

The degree reduction in the one-step proof can be checked without
assuming an identity at arbitrarily large row index. At a fixed
formal order, use the finite portion of
\begin{equation}\label{jacobi:formal-expansion}
 G(w)^k
 =\sum_{n\ge0}\binom{k+n-1}{n}
   w^{-(k+n)}(a+BH(w))^n,\qquad k\ge1.
\end{equation}
A monomial on the right has an outside Laurent order $h=k+n$
and contains $\ell$ tail-resolvent factors, with $0\le\ell\le n$.
In particular $h+\ell\ge k$.
The functional $BG_m(z)^2\Phi$ in
\eqref{jacobi:defect-transfer} contains $r+2$ root-resolvent
factors. Every term after \eqref{jacobi:formal-expansion} therefore
has outside Laurent order $h$ and tail test-factor count $\ell$
satisfying $h+\ell\ge r+2$.
Its contribution to a root coefficient of total order $S$ requires
only a tail loop coefficient of Ward degree
\[
 D'=S-h-\ell\le S-r-2=D-2.
\]
Only finitely many expansion terms contribute to the specified
coefficient.

Now induct on $D$, simultaneously over all $m\ge0$. The base
$D\le0$ was established directly. In
\eqref{jacobi:defect-transfer}, set
\[
 \delta=m/q,\qquad \delta'=s=(m+1)/q.
\]
The two explicit defect terms vanish. The remaining tail coefficients
have degree at most $D-2$ and vanish by the induction hypothesis for
row $m+1$. Integration over $a_m,B_{m+1}$ is valid by their finite
polynomial moments and independence. Thus the degree-$D$ coefficients
vanish for every $m$.
There is no boundary condition at an infinite row index and no
assumption that a finite bottom block itself satisfies a loop identity.
\end{proof}

\begin{remark}[The shifted gamma family]\label{jacobi:shifted-family}
The same induction works for every $s>0$ with
$B_k\sim qt\operatorname{Gamma}(s+(k-1)/q,1)$.
At tail $m$ the loop parameter is $s+(m-1)/q$, because the next
gamma shape is $s+m/q>0$. Thus the root satisfies
$\mathrm{LE}_{s-1/q}$, and its symmetric Ward identity has the
external coefficient $q(p+s-1/q)$.
This statement concerns the matrix family and does not identify a
shifted chaos measure.
\end{remark}

\subsection{From loop coefficients to the symmetric Ward identity}
\label{jacobi:loop-to-ward}

Suppose a random probability measure $\mu$ has all mixed moments
finite and its formal resolvent satisfies $\mathrm{LE}_\delta$.
For conditional independent samples from $\mu$, use
$\Phi=\prod_{j=2}^pG(z_j)$ in \eqref{jacobi:LE}. The coefficient
of $z^{-n-1}\prod_{j=2}^pz_j^{-\ell_j-1}$ gives
\begin{align}
 \frac1t\E\left\langle x_1^{n+1}
                 \prod_{j=2}^p x_j^{\ell_j}\right\rangle
 ={}&n\E\left\langle x_1^{n-1}
                 \prod_{j=2}^p x_j^{\ell_j}\right\rangle\nonumber\\
 &-q\sum_{j=2}^p\E\left\langle
 \frac{x_1^nx_j^{\ell_j}-x_1^{\ell_j}x_j^n}{x_1-x_j}
 \prod_{h\ne1,j}x_h^{\ell_h}\right\rangle\nonumber\\
 &+q(p+\delta)\E\left\langle
 \frac{x_1^n-y^n}{x_1-y}
 \prod_{j=2}^p x_j^{\ell_j}\right\rangle.
 \label{jacobi:single-coordinate}
\end{align}
Here $n,\ell_j\ge0$, $y$ is an extra conditional sample, and a term
with the prefactor $n=0$ is omitted. Every quotient is its polynomial
continuation, including on a sample diagonal. To check the internal
coefficient directly, integrate
\[
 \frac{(z-x)^{-1}(w-y)^{-1}
       -(z-y)^{-1}(w-x)^{-1}}{x-y}
 =(w-z)\prod_{u\in\{x,y\}}(z-u)^{-1}(w-u)^{-1}
\]
against $\mu(dx)\mu(dy)$. The result is $K_G(z,w)$.
For the external term,
$((z-x)^{-1}-(z-y)^{-1})/(x-y)
 =(z-x)^{-1}(z-y)^{-1}$, whose integral is $G(z)^2$.
Euler's identity in the test variables gives
$\sum_jG_j\Phi_j=(p-1)\Phi$.

Extend \eqref{jacobi:single-coordinate} linearly to an arbitrary
polynomial vector field $R_i(\mathbf x)$ in place of
$x_i^n\prod_{j\ne i}x_j^{\ell_j}$. Apply it with
$R_i=\partial_iP$, where $P$ is symmetric homogeneous of degree $d$,
and sum over $i$. Symmetry gives
$R_i(\mathbf x^{i\leftrightarrow j})=\partial_jP(\mathbf x)$.
Euler's identity and pairing the internal indices give
\begin{align}
 \frac d t\E\langle P\rangle
 ={}&\E\langle\Delta P\rangle
 -2q\E\left\langle\sum_{i<j}
       \frac{\partial_iP-\partial_jP}{x_i-x_j}\right\rangle
 \nonumber\\
 &+q(p+\delta)\E\left\langle\sum_i
 \frac{\partial_iP(\mathbf x)
       -\partial_iP(\mathbf x^{i\to y})}{x_i-y}\right\rangle.
 \label{jacobi:symmetric-ward}
\end{align}
At $m=0$, Proposition~\ref{jacobi:all-tail-loops} has $\delta=0$.
For $q=1$, equation \eqref{jacobi:symmetric-ward} is exactly
Corollary~\ref{cor:ward-limit}.
Only this direction, from matrix loop identities to the symmetric
Ward identity, is needed for identification with the chaos measure.

\begin{proof}[Proof of Theorem~\ref{jacobi:critical-measure}]
Set $q=1$. Lemma~\ref{jacobi:operator} constructs the spectral
probability measure $\mu_J$ and supplies all the integrability
required for its moment identities. Proposition~\ref{jacobi:all-tail-loops}
and \eqref{jacobi:symmetric-ward} prove that $\mu_J$ satisfies the
same symmetric polynomial Ward identity as $\nu_t$.
For $\nu_t$, the identity and the required annealed moment bounds
are Corollary~\ref{cor:ward-limit} and
Lemma~\ref{lem:ward-uniform-moments}. Proposition~\ref{jacobi:uniqueness}
therefore proves $\nu_t\overset d=\mu_J$ as random probability
measures on the line.

Both measures almost surely have infinite support. Gram--Schmidt
orthonormalisation of $1,x,x^2,\ldots$ recovers all recurrence
coefficients as measurable functions of their moments; every relevant
Gram determinant is positive. The coefficients of $\mu_J$ are the
independent entries used to construct $J$. Equality of the random
measure laws proves the stated joint coefficient law for $\nu_t$.
\end{proof}

\subsection{An entire Gaussian field from the Jacobi operator}

The following representation is at $t=1/2$. It describes the limiting
field, including its random covariance, through independent scalar
variables. The Gaussian sequence in the statement is not an
$\ell^2$ vector; the pairing is defined by its convergent series.

\begin{corollary}[Jacobi representation of the limiting field]
\label{jacobi:field}
Let $J$ have \eqref{jacobi:critical-entries} with $t=1/2$ and let
$\xi_0,\xi_1,\ldots$ be independent $N(0,1)$ variables, independent
of $J$. Then
\begin{equation}\label{jacobi:field-series}
 \mathcal F_J(z)=\sum_{k\ge0}\xi_k
      \langle e_k,e^{zJ}e_0\rangle
      =\langle\xi,e^{zJ}e_0\rangle
\end{equation}
converges almost surely absolutely and locally uniformly on
$\mathbb C$, and defines a real entire function.
For the representative $\widehat M$ in
Theorem~\ref{thm:main-process}, the limiting field has the law
\begin{equation}\label{jacobi:field-law}
 \mathcal G(z)\ \overset d=\ \sqrt{A(J)}\,e^{-z^2/2}\mathcal F_J(z),
 \qquad
 A(J)=\left[\int_\R\frac{e^{u^2}}{(1+u^2)^2}\,\mu_J(du)\right]^{-1}.
\end{equation}
The integral defining $A(J)$ is finite and strictly positive almost
surely. In particular, the factors outside $\mathcal F_J$ have no
zeros. Conditional on $J$, the analytic bilinear covariance is
\begin{equation}\label{jacobi:field-covariance}
 K_J(z,w)=A(J)e^{-(z^2+w^2)/2}
             \langle e_0,e^{(z+w)J}e_0\rangle.
\end{equation}
The Hermitian covariance is $K_J(z,\overline w)$.
\end{corollary}

\begin{proof}
Fix a realisation satisfying Lemma~\ref{jacobi:operator}.
The vector-valued series
\[
 v(z)=\sum_{n\ge0}\frac{z^n}{n!}J^ne_0
\]
converges in $\ell^2$, locally uniformly on $\mathbb C$, by
\eqref{jacobi:entry-growth}. It agrees with $e^{zJ}e_0$ in the
spectral calculus. Indeed,
\[
 \int x^{2n}\mu_J(dx)=\|J^ne_0\|^2
 \le C^{2n}(n+1)!,
\]
so $\int e^{h x^2}\mu_J(dx)<\infty$ for some $h>0$, by Tonelli.
This dominates $|e^{zx}|^2$ on every compact set of $z$ and
justifies the exponential power series in $L^2(\mu_J)$.

Almost surely the Gaussian sequence satisfies
$\| (\xi_0,\ldots,\xi_n)\|\le C_\xi\sqrt{n+1}$ for every $n$,
by the strong law and enlargement of $C_\xi$ for finitely many terms.
Since $J^ne_0$ has no coordinates beyond $n$, for every $R<\infty$
the absolute double series is bounded by
\begin{align*}
 \sum_{n\ge0}\frac{R^n}{n!}
       \sum_{k=0}^n|\xi_k|\,|(J^n)_{k0}|
 &\le C_\xi\sum_{n\ge0}\frac{R^n\sqrt{n+1}}{n!}\|J^ne_0\|\\
 &\le C_\xi\sum_{n\ge0}(CR)^n
              \frac{\sqrt{(n+1)(n+1)!}}{n!}<\infty.
\end{align*}
The ratio of successive terms in the last series tends to zero.
Thus the order of summation can be exchanged, and
\eqref{jacobi:field-series} converges absolutely and locally uniformly.
All its Taylor coefficients are real. Conditional second moments
are finite because $v(z)\in\ell^2$; independence of the $\xi_k$
and the spectral theorem give
\begin{equation}\label{jacobi:bare-covariance}
 \E_\xi[\mathcal F_J(z)\mathcal F_J(w)]
 =\sum_k v_k(z)v_k(w)
 =\int e^{(z+w)u}\mu_J(du).
\end{equation}
Here the covariance is bilinear, without complex conjugation.

For the original chaos representative, put
$Z=\int e^{-u^2}M(du)$ and
$H=\int(1+u^2)^{-2}M(du)$. Full support and
\eqref{eq:growth} make both positive and finite. With
$\nu=\nu_{1/2}$, there is the identity of random measures
\[
 e^{-u^2}\widehat M(du)=\frac ZH\,\nu(du),\qquad
 \left[\int\frac{e^{u^2}}{(1+u^2)^2}\nu(du)\right]^{-1}
 =\frac ZH.
\]
Theorem~\ref{jacobi:critical-measure} therefore identifies the joint
law of $\nu$ and this scalar with that of $\mu_J$ and $A(J)$.
In particular it proves the asserted integrability in the definition
of $A(J)$; that conclusion does not rely on the weaker generic
Gaussian bound used to construct $v$.

Conditional on $M$, the field in
\eqref{eq:intro-limit-field} is centred real Gaussian, with covariance
\[
 \int e^{-(z-u)^2/2-(w-u)^2/2}\widehat M(du)
 =\frac ZH\,e^{-(z^2+w^2)/2}
        \int e^{(z+w)u}\nu(du).
\]
This is \eqref{jacobi:field-covariance} after the law identification.
Equality of conditional Gaussian finite-dimensional distributions,
including the conjugated covariance, and analyticity establish
\eqref{jacobi:field-law} in the compact-open space of entire
functions. The sequence $\xi$ can be taken independent of $J$;
the scalar $A(J)$ is generally random and is not asserted independent
of $J$.
\end{proof}

\subsection{Orthogonal-polynomial zeros and the survival constant}

\begin{corollary}[GUE zeros of the orthogonal polynomials]
\label{jacobi:gue-zeros}
For each $n\ge1$, the zeros of the degree-$n$ orthogonal polynomial
of $\nu_t$ have joint density, up to normalisation,
\begin{equation}\label{jacobi:gue-density}
 \exp\left(-\frac1{2t}\sum_{i=1}^n\lambda_i^2\right)
       \prod_{i<j}(\lambda_i-\lambda_j)^2.
\end{equation}
At $t=1/2$, this is the $n$-point GUE with matrix weight
$e^{-\operatorname{tr}H^2}$.
\end{corollary}

\begin{proof}
The monic orthogonal polynomial is
$\det(xI-J_n)$, where $J_n$ is the leading $n\times n$ block.
Reversing its basis preserves its eigenvalues and changes the
off-diagonal shapes from $1,\ldots,n-1$ to $n-1,\ldots,1$.
The independent diagonal law is invariant under this reversal.
The reversed matrix is the scaled Dumitriu--Edelman
$\beta$-Hermite model at $\beta=2$ \cite{DE2002}, with precisely
the density \eqref{jacobi:gue-density}. This is also the
orthogonal-polynomial conclusion of
\cite[Theorem~4.1]{Virag2014} at the stated scale.
\end{proof}

This is a marginal assertion for each $n$. The nested Jacobi blocks
do not claim the usual joint GUE-corners law. The spectral measure
is taken at the small-entry corner; reversing the basis to identify
eigenvalues changes that root. In particular the measure here is
not identified with the usual finite first-corner spectral measure
having independent Dirichlet weights.

\begin{corollary}[The mean and variance as one Jacobi level]
\label{jacobi:first-level}
In the notation of \eqref{eq:ward-gibbs},
\[
 (b_t,v_t)\ \overset d=\ (a_0,b_1^2).
\]
Thus Theorem~\ref{thm:exact-critical-constant} is the one-level
marginal of Theorem~\ref{jacobi:critical-measure}, and, at $t=1/2$,
\begin{equation}\label{jacobi:constant}
 c_{\rm crit}=\sqrt2\,\E b_1=\frac{\sqrt\pi}{2}.
\end{equation}
\end{corollary}

\begin{proof}
The first two spectral moments are $a_0$ and $a_0^2+b_1^2$.
Hence the mean is $a_0$ and the variance is $b_1^2$.
At $t=1/2$, $b_1^2$ has law $\tfrac12\operatorname{Exp}(1)$,
so \eqref{eq:mainconstant} gives
$\sqrt2\E b_1=\Gamma(3/2)$.
\end{proof}

\begin{remark}[The general parameter and the chaos range]\label{jacobi:subcritical-scope}
The matrix identities above hold for every $q>0$, with
$\beta=2/q$ and $J_{q,t}=\sqrt t J_\beta$.
Section~\ref{beta:section} supplies the subcritical cutoff passage
and identifies the full chaos measure for $0<q<1$.
Its critical endpoint is the theorem proved above.
Section~\ref{sec:toda-equilibrium} constructs the invariant
window-translation flow for all $q>0$ directly from the matrix law.
Theorems~\ref{atomic:duality} and~\ref{atomic:chaos} identify the
$q>1$ spectral law with KPZ-dual atomic chaos.
\end{remark}

\subsection{Exact algebraic verification}

An independent exact-arithmetic script expands the finite closed
walks of $J$, integrates their Gaussian and gamma monomials, and
forms the polynomial divided differences in
\eqref{jacobi:symmetric-ward}. It verifies all 294 partitions of
even degrees $2,4,\ldots,14$ as polynomial identities in $q,t$.
For the shifted family of Remark~\ref{jacobi:shifted-family}, it
verifies all 82 partitions through degree ten as identities in
$q,s,t$. Weighted-degree checks justify extracting the common
factor $t^{d/2-1}$ from each degree-$d$ residual.

Two perturbed models detect errors. Replacing the diagonal variance
by $(11/10)qt$ gives the residual $q/5$ at degree two. Replacing
only the second off-diagonal shape by $21/(10q)$ passes degree two
and gives the residual $2t/5$ at degree four, for the partition
$(4)$. The residual convention is left side minus right side.
These are rational polynomial calculations, not floating-point
tests. The script, complete partition outputs and run logs are
included in the package. They check the formulas; the all-order
proof is the degree induction above.

\section{Gaussian-window identification for every \texorpdfstring{$\beta>0$}{beta > 0}}
\label{beta:section}
The matrix Ward identities in Section~\ref{sec:jacobi-measure} hold for every
$q>0$. The analytic argument below identifies the Gaussian-window chaos
throughout $0<q\le1$, with $\beta=2/q$.
The later Poisson--Dirichlet argument identifies KPZ-dual atomic chaos
for $q>1$. The critical case remains the one used by the CUE limit.

For $0<q<1$, take the covariance $C_R$ in~\eqref{eq:covR} and define
\begin{equation}\label{beta:raw-chaos}
 \mu_{q,R}(dx)=\lim_{\epsilon\downarrow0}
 e^{2\sqrt qX_{R,\epsilon}(x)-2q\E X_{R,\epsilon}(x)^2}\,dx.
\end{equation}
Existence, uniqueness under mollification, and compact-mass moments of every
order $p<1/q$, including negative orders, follow from
\cite[Theorem~2.1 and Propositions~3.5--3.6]{RobertVargas2010}.
Convergence in probability and in $L^1$ under smooth mollification also follows
from~\cite[Theorem~1.1]{Berestycki2017}, with dimension one and parameter
$\sqrt{2q}<\sqrt2$. At $q=1$, use the critical normalisation of
Section~\ref{sec:canonical-measure}, with the inputs of~\cite{DRSV2}.
Restriction and division by the mass of $[-1,1]$ define the ordinary-point
projective law $[M_q]$ below; no mass weighting of probability is performed.
Put
\begin{equation}\label{beta:window}
 \nu_{q,t}(dx)=\frac{e^{-x^2/(2t)}M_q(dx)}
                         {\int_\R e^{-u^2/(2t)}M_q(du)},\qquad t>0.
\end{equation}

\begin{theorem}[The subcritical and critical Gaussian-window measures]
\label{beta:match}\label{beta:measure-identification}
For every prescribed $0<q\le1$ and $t>0$, the recurrence coefficients of
$\nu_{q,t}$ are mutually independent, with
\begin{equation}\label{beta:entries}
 a_k\sim N(0,qt)\quad(k\ge0),\qquad
 b_k^2\sim qt\operatorname{Gamma}(k/q,1)\quad(k\ge1).
\end{equation}
Equivalently, $\nu_{q,t}$ has the law of the spectral probability measure at
$e_0$ of the essentially self-adjoint increasing-entry Jacobi matrix with
these entries. Gamma denotes shape and unit scale. This identifies the full
random probability-measure law at each prescribed window and does not
assert independence between windows.
\end{theorem}

\subsection{The ordinary-point projective construction}
For $R_2>R_1\ge1$, the covariance difference on $[-R_1,R_1]^2$ is the constant
$\frac12\log(R_2/R_1)$. An independent scalar Gaussian $\Omega$ of this
variance gives
\[
 \mu_{q,R_2}|_{[-R_1,R_1]}\overset d=
 e^{2\sqrt q\Omega-2q\E\Omega^2}\mu_{q,R_1}|_{[-R_1,R_1]}.
\]
The scalar cancels after normalisation. The consistent restrictions construct
$M_q$ with $M_q([-1,1])=1$, as in the critical case. Negative interval-mass
moments and a countable rational base give full support.
Translation and dilation of the covariance give
\[
 \mu_{q,R}(a\,du+b)\overset d=a\mu_{q,R/a}(du),\qquad a>0.
\]
Apply this on a large interval containing any finite family of sets and their
affine images, and normalise by the mass of the image of $[-1,1]$. Thus
$[M_q(a\,du+b)]\overset d=[M_q(du)]$. This is projective invariance;
the chosen representative need not be stationary.

For $0<r\le1$, exact scaling on $[-1,1]$ gives
\[
 \mu_{q,1}(r\,du)\overset d=
 r^{1+q}e^{2\sqrt q\Omega_r}\mu'_{q,1}(du),\qquad
 \E\Omega_r^2=\tfrac12\log(1/r),
\]
with the primed measure independent of $\Omega_r$. Consequently
\begin{equation}\label{beta:mass-scaling}
 \E\mu_{q,1}([-r,r])^p=c_{q,p}r^{(1+q)p-qp^2}
\end{equation}
for every admissible moment order. With $p_0=1/4$, Cauchy--Schwarz gives
\[
 \E M_q([-R,R])^{p_0}
 =\E\left(\frac{\mu_{q,1}([-1,1])}
                   {\mu_{q,1}([-1/R,1/R])}\right)^{p_0}
 \le C_qR^{(1+q)p_0+2qp_0^2}.
\]
No independence of the two masses is used. Therefore
$\Pp(M_q([-R,R])>R^3)\le C_qR^{-1/2+3q/8}\le C_qR^{-1/8}$.
Dyadic Borel--Cantelli and monotonicity prove, almost surely,
\begin{equation}\label{beta:mass-growth}
 M_q([-R,R])\le C(q,\omega)(1+R)^3\qquad(R\ge0).
\end{equation}
All Gaussian-weighted polynomial masses are finite; full support makes the
denominator in~\eqref{beta:window} positive. One event suffices for all
positive widths and real centres. For $q<1$, choose $1<p<1/q$. The exponent
in~\eqref{beta:mass-scaling} exceeds one, so the expected sums of $p$th powers
of masses of dyadic intervals on a compact set are summable over their levels.
Their maximal masses tend to zero almost surely, proving atomlessness.
At $q=1$, atomlessness is the cited critical input.

\subsection{The subcritical cutoff passage}
Use the smooth kernel $k$ of Section~\ref{sec:exact-constant} and a smooth
stationary Gaussian log weight with covariance
\[
 K_{\epsilon,R,q}(z)=2q\int_\epsilon^R k(z/s)\,\frac{ds}{s},\qquad
 K'_{\epsilon,R,q}(z)=-2q\frac{B_{\epsilon,R}(z)}z,
\]
where $B_{\epsilon,R}(z)=k(z/R)-k(z/\epsilon)$ lies in $[0,1]$.
Let $\nu_{\epsilon,R,q,t}$ be the Gaussian-window probability measure of
this Wick density. Its spatially constant Wick factor cancels.

\begin{lemma}[Subcritical Ward limit and replica moments]
\label{beta:ward-limit}
Fix $0<q<1$ and $t>0$. First let $\epsilon\downarrow0$ at fixed $R$, then
$R\to\infty$. The random probability measures $\nu_{\epsilon,R,q,t}$ converge
in law to $\nu_{q,t}$, and every fixed polynomial expectation of finitely
many conditional independent samples converges in the same order.
With $A=(1+q)t$, all cutoff measures and their limits satisfy
\begin{equation}\label{beta:uniform-moments}
 \E\nu(x^{2n})\le A^n(2n-1)!!,\qquad
 \E\nu(e^{hx^2})\le(1-2Ah)^{-1/2}\quad(0\le h<(2A)^{-1}).
\end{equation}
For a symmetric homogeneous polynomial $P$ of degree $d$ in $p$ samples,
with $y$ an additional conditional sample, the limiting identity is
\begin{align}
 \frac dt\E\langle P\rangle
 ={}&\E\langle\Delta P\rangle
 -2q\E\left\langle\sum_{i<j}
       \frac{\partial_iP-\partial_jP}{x_i-x_j}\right\rangle\notag\\
 &+qp\E\left\langle\sum_i
       \frac{\partial_iP(x)-\partial_iP(x_{i\to y})}{x_i-y}\right\rangle.
 \label{beta:ward}
\end{align}
Each divided difference has its polynomial continuation on the diagonal.
\end{lemma}

\begin{proof}
Write $\sigma^2=K_{\epsilon,R,q}(0)$. The fixed-cutoff Jensen bound for the
normalising mass in~\eqref{eq:ward-initial-integrability} gives the annealed
$p$-replica density bound
$c_t^{-p}e^{2p^2\sigma^2}\exp(-\sum_i x_i^2/(2t))$.
The covariance derivative is bounded at fixed cutoffs, so this justifies
the integrations by parts. Lemma~\ref{lem:ward-finite} holds with both
interaction terms multiplied by $q$; in particular the random denominator
contributes the coefficient $qp$. For $p=1$ and $P=x^{2n}$, the nonnegative
divided difference of $x^{2n-1}$ is bounded by
$(2n-1)(|x|^{2n-2}+|y|^{2n-2})/2$.
Thus $\E\nu(x^{2n})\le(1+q)t(2n-1)\E\nu(x^{2n-2})$, proving
\eqref{beta:uniform-moments} uniformly over both cutoffs. Jensen also gives
\begin{equation}\label{beta:replica-bound}
 \E\left\langle e^{h\sum_i x_i^2}\right\rangle
 =\E[\nu(e^{hx^2})^p]
 \le\E\nu(e^{phx^2})\le(1-2Aph)^{-1/2}
 \quad(0\le h<(2Ap)^{-1}).
\end{equation}
Every fixed replica polynomial is uniformly integrable, and
$\E\nu(|x|>L)\le A/L^2$.

For fixed $R$, the off-diagonal covariance
$K_{R,q}(z)=2q\int_0^R k(z/s)\,ds/s$ has a bounded continuous remainder
after subtracting $2q\log^+(R/|z|)$. Smooth mollification therefore has a
nontrivial subcritical limit $\mu^{\rm sc}_{q,R}$. Its expectation is
Lebesgue measure, so Gaussian-weighted polynomial masses are finite by
Tonelli. Negative interval moments give full support. The small-interval
moment bound in~\cite[Proposition~3.7]{RobertVargas2010} has exponent
$(1+q)p-qp^2>1$ for $1<p<1/q$, giving atomlessness by the preceding dyadic
argument.

Both the scale and mollifier cutoff covariances equal
$2q\log(1/(|x-y|\vee\epsilon))+O_{q,R,L}(1)$ on $[-L,L]^2$.
For convolution, rescale the logarithmic singularity within distance
$3\epsilon$ and compare separations outside that range. Both approximations
are smooth. Their covariance difference is uniformly bounded and tends
uniformly to zero away from every fixed diagonal neighbourhood.
The hypotheses of~\cite[Theorem~1.1]{JS} hold, with Lebesgue reference
measure and an atomless reference limit, and identify the scale-cutoff
limit with $\mu^{\rm sc}_{q,R}$. Normalisation on $[-L,L]$ is continuous at
the limiting positive mass, with no endpoint atoms. If
$\nu^L=\nu|_{[-L,L]}/\nu([-L,L])$, then, with total variation defined
as the supremum over Borel sets,
\[
 \|\nu-\nu^L\|_{\rm TV}=\nu(\R\setminus[-L,L]).
\]
The tail bound $A/L^2$ therefore removes the restriction uniformly
for the approximants. At fixed $R$, the limiting weighted measure
has positive finite total mass, so its outside mass tends to zero
almost surely and in expectation. The triangle inequality gives
convergence of the whole Gaussian-window probability measures.
Polynomial expectations pass by~\eqref{beta:replica-bound}.

For the large-$R$ passage, the calculation in
Section~\ref{ec:critical-cutoff-identification} becomes
\[
 K_{R,q}(z)=-2q\log|z|+2q\log R+2qc_k+qg_R(z),\qquad
 |g_R(z)|\le C_kz^2/R^2
\]
on fixed bounded ranges, where $c_k=\int_0^1(k(v)-1)\,dv/v$.
Fix $L'>L+1$ and add to the exact-log field of covariance
$2q\log^+(2L'/|x-y|)$ an independent scalar Gaussian with variance
$2q\log(R/(2L'))+2qc_k$, which is positive for large $R$.
Its Wick factor cancels after normalisation. Following the same mollification,
the covariance difference on $[-L,L]^2$ is at most $C_{q,k,L}R^{-2}$,
uniformly in the mollification scale. Lemma~\ref{ec:normalised-interpolation}
applies without change: for a bounded $p$-sample test $F$, the restricted
normalised expectations differ by at most
$2p^2\|F\|_\infty C_{q,k,L}R^{-2}$.
The covariance difference need not be positive definite. Mollifier
convergence and positive restricted masses pass the inequality to the
limiting chaos measures. Products of bounded continuous test integrals
determine the law of a random probability measure on a compact interval.
The uniform tail bound for the approximants and~\eqref{beta:mass-growth}
for the canonical measure remove the restriction. This identifies the
limit as~\eqref{beta:window}, with its random denominator retained.

To pass the Ward interaction, first fix $R$, keep the samples in a compact
interval and omit $|x_i-x_j|\le a$. On the remaining set,
$B_{\epsilon,R}$ converges uniformly to $k((x_i-x_j)/R)$.
Atomlessness makes the omitted limiting probability tend to zero as
$a\downarrow0$. The bounded interaction and polynomial uniform
integrability control this omission and the spatial tails. Next let
$R\to\infty$: the retained kernel tends uniformly to one on every compact
set. The same argument treats the extra-replica terms and proves
\eqref{beta:ward}. All limits use the stated order. A uniform inverse
partition-function estimate is not required.
\end{proof}

\subsection{Determinacy and the full match}
\begin{proposition}[Uniqueness for the parameterised Ward law]
\label{beta:uniqueness}
For fixed $q,t>0$, at most one law of random probability measures with all
finite annealed absolute moments satisfies~\eqref{beta:ward}.
Every such law satisfies~\eqref{beta:uniform-moments} and
\eqref{beta:replica-bound}.
\end{proposition}
\begin{proof}
Retain $q$ in the proof of Proposition~\ref{jacobi:uniqueness}.
For a symmetrised monomial of degree $d$, the left side is $d/t$ times
its replica expectation, and every term on the right has degree $d-2$,
including terms with an additional replica. Induction is simultaneous over
all replica numbers. Degree zero is one, degree one is zero, and zero
exponents use $m_0=1$. All mixed moments of the random moments are therefore
determined. The one-replica estimate gives~\eqref{beta:uniform-moments},
and Jensen gives~\eqref{beta:replica-bound}. Each annealed replica law has
a Gaussian exponential moment, hence is moment determinate. For finitely
many bounded continuous tests, their random integrals lie in a compact
rectangle, so mixed moments determine the vector law. A countable
determining class identifies the full random probability-measure law.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{beta:match}]
For $q<1$, Lemma~\ref{beta:ward-limit} gives~\eqref{beta:ward} for
$\nu_{q,t}$ with all required moment bounds. For $q=1$, these are
Corollary~\ref{cor:ward-limit} and Lemma~\ref{lem:ward-uniform-moments}.
For every $q>0$, Lemma~\ref{jacobi:operator} constructs the spectral
measure of~\eqref{beta:entries} and supplies its moment integrability.
Proposition~\ref{jacobi:all-tail-loops} and~\eqref{jacobi:symmetric-ward},
at root parameter $\delta=0$, give exactly~\eqref{beta:ward} for this
measure. The full transferred defect and simultaneous finite-degree
induction are already parameterised by $q$; no infinite boundary condition
is added. Proposition~\ref{beta:uniqueness} identifies the two measure laws.
Both measures have infinite support, so measurable Gram--Schmidt recovery
with positive Gram determinants transfers the entire joint independent
recurrence-coefficient law.
\end{proof}

\begin{corollary}[Orthogonal-polynomial zero marginals]
\label{beta:polynomial-zeros}
For each prescribed $q,t>0$ and $n\ge1$, the zeros of the degree-$n$
orthogonal polynomial of $\nu_{q,t}$ have density proportional to
\[
 \exp\left(-\frac1{2qt}\sum_{i=1}^n\lambda_i^2\right)
       \prod_{i<j}|\lambda_i-\lambda_j|^{2/q}.
\]
\end{corollary}
\begin{proof}
The polynomial is the characteristic polynomial of the leading Jacobi
block. Reversing its basis gives the finite $\beta$-Hermite block at
$\beta=2/q$ with the stated scale, as in~\cite[Theorem~4.1]{Virag2014}.
This is a marginal assertion for each $n$. Reversal changes the spectral
root; neither the ordinary matrix-corners coupling nor its first-corner
Dirichlet weights are inferred.
\end{proof}

\begin{corollary}[Transfer of local and partition spectra]
\label{beta:fractal-spectra}
For every $q>0$, Gaussian-window weighting preserves the upper and lower
local dimensions of $M_q$, the Hausdorff dimensions of their level sets,
and upper and lower partition-sum exponents of every real order on each
fixed compact interval. The Jacobi spectral measure consequently has the
corresponding chaos spectra in law.
\end{corollary}
\begin{proof}
On a compact interval the weighting density in~\eqref{beta:window} is
bounded above and bounded away from zero. Masses of sufficiently small
balls are comparable by fixed positive constants, preserving local
dimension limits and their level sets. For a partition cell $I$ and fixed
real $p$, the same comparison gives
$c_p M_q(I)^p\le\nu_{q,t}(I)^p\le C_pM_q(I)^p$, with positive finite
constants independent of $I$. For negative $p$, reverse the two mass
inequalities before choosing these constants; full support gives positive
cell masses. Summation and logarithmic scaling limits prove the partition
claim. Equality of random measure laws completes the transfer.
\end{proof}

This gives a full real-line Gaussian-window measure match in the setting
discussed alongside the circular identity in~\cite{CN2026} and the
$\beta$-Hermite random measure in~\cite{Virag2014}. An explicit
multifractal-spectrum calculation is unnecessary for the transfer.
The closed support remains $\R$, and cyclicity gives operator spectrum
$\R$; its dimension is distinct from a fractal dimension of the spectral
measure. No general-$\beta$ CUE heat-limit assertion is made.

\subsection{Exact comparison with the physics cumulants}
\label{beta:physics-moments}
The parameter called $\beta$ in the statistical-mechanics convention of
Fyodorov and Le Doussal~\cite[Section~4.3, equations~(172)--(174)]{FLD2016}
is an inverse temperature, distinct from the matrix index used here.
Denote that inverse temperature by $\theta$. The exact dictionary is
\begin{equation}\label{beta:physics-dictionary}
 q=\theta^2=\frac2\beta,\qquad t=\theta^{-1},\qquad
 0<\theta\le1.
\end{equation}
The log weight has covariance $-2\theta^2\log|x-y|$ modulo constants,
and its deterministic weight is $e^{-\theta x^2/2}$, matching their
quadratically confined model. Thus the entire range $\beta\ge2$ is
the high-temperature or critical range in that convention.

\begin{corollary}[Five annealed position cumulants]
\label{beta:physics-cumulants}
Let $\rho_\theta=\E\nu_{\theta^2,\theta^{-1}}$ and let $K_j(\theta)$
be the cumulants of this deterministic probability measure, defined by
\[
 \log\int_\R e^{zx}\rho_\theta(dx)
   =\sum_{j\ge1}K_j(\theta)\frac{z^j}{j!}
\]
near $z=0$. Put $s=\theta+\theta^{-1}$. All odd cumulants vanish and
\begin{equation}\label{beta:physics-cumulant-list}
 \begin{aligned}
 K_2&=s,& K_4&=-1,& K_6&=2s,\\
 K_8&=-2(3s^2+7),&
 K_{10}&=12s(2s^2+19).
 \end{aligned}
\end{equation}
These agree exactly with the five cumulants in
\cite[equations~(172)--(174)]{FLD2016} at every
$0<\theta\le1$, equivalently every matrix index $\beta\ge2$.
\end{corollary}

\begin{proof}
The exponential bound~\eqref{beta:uniform-moments} justifies the cumulant
generating function. Write
$m_j(q)=\E\langle e_0,J_{q,1}^{\,j}e_0\rangle$.
Expand the matrix power as nonnegative closed nearest-neighbour walks
from zero, allowing stays. If a walk has $d_k$ stays at level $k$ and
$p_k$ upward crossings of edge $k$, then its expected weight is zero
unless every $d_k$ is even. Otherwise its expected weight is
\begin{equation}\label{beta:physics-walk-weight}
 \prod_{k\ge0}(d_k-1)!!\,q^{d_k/2}
 \prod_{k\ge1}\prod_{j=0}^{p_k-1}(k+jq),
 \qquad (-1)!!=1.
\end{equation}
This follows from independence, Gaussian even moments and
$\E B_k^p=\prod_{j=0}^{p-1}(k+jq)$ at $t=1$.
Summing the finite walk sets gives
\begin{equation}\label{beta:physics-raw-moments}
\begin{aligned}
 m_2&=1+q,\\
 m_4&=3(1+q^2)+5q,\\
 m_6&=15(1+q^3)+32(q+q^2),\\
 m_8&=105(1+q^4)+260(q+q^3)+331q^2,\\
 m_{10}&=945(1+q^5)+2589(q+q^4)+3795(q^2+q^3).
\end{aligned}
\end{equation}
Odd moments vanish by the symmetry of the diagonal variables.
For the cumulants $k_j(q)$ of the annealed spectral measure at $t=1$,
the identity
\[
 k_n=m_n-\sum_{j=1}^{n-1}\binom{n-1}{j-1}k_jm_{n-j},
 \qquad m_0=1,
\]
gives
\[
 k_2=1+q,\quad k_4=-q,\quad k_6=2q(1+q),\quad
 k_8=-2q(3q^2+13q+3),
\]
and $k_{10}=12q(1+q)(2q^2+23q+2)$.
The scaling $J_{q,t}\overset d=\sqrt tJ_{q,1}$ gives
$K_{2j}(\theta)=\theta^{-j}k_{2j}(\theta^2)$.
Substitution yields~\eqref{beta:physics-cumulant-list}.
\end{proof}

Here the average over the random measure is taken before forming the
cumulants. In particular $K_4=\E\nu(x^4)-3(\E\nu(x^2))^2$;
it is neither an averaged conditional fourth cumulant nor a cumulant
of the random barycentre. The five formulas reproduce the 2016
calculation, which also refers to the earlier work~\cite{FLR}.
The finite walk calculation provides an exact comparison with those
physics predictions, separate from the proof of the full measure identity.
It does not prove the freezing continuation, a zero-temperature minimiser
law or a Burgers inviscid-limit theorem. The Laurent-polynomial symmetry
under $\theta\mapsto\theta^{-1}$ alone does not justify such extensions.

\subsection{Poisson--Dirichlet duality below the critical parameter}
\label{sec:atomic-duality}

Write $\mu_{q,t}$ for the spectral probability measure of the Jacobi
array $a_k\sim N(0,qt)$, $b_k^2\sim qt\operatorname{Gamma}(k/q,1)$,
with independent coordinates. For $0<\alpha<1$, define
$\mathcal R_\alpha\mu=\sum_{j\ge1}P_j\delta_{Z_j}$, where
$(P_j)\sim\operatorname{PD}(\alpha,0)$ independently of $\mu$, and,
conditionally on $\mu$, the locations $Z_j$ are independent with law
$\mu$ and independent of the weights.

\begin{theorem}[Exact atomic duality]\label{atomic:duality}
For every $q>1$ and $t>0$,
\begin{equation}\label{atomic:measure-duality}
 \mu_{q,t}\ \overset{\mathrm d}=\,
 \mathcal R_{1/q}\mu_{1/q,qt}.
\end{equation}
The directing measure is the subcritical Gaussian-window chaos from
Theorem~\ref{beta:match}. The measure on the left is purely atomic,
its ranked masses have law $\operatorname{PD}(1/q,0)$, independently
of the directing measure, and $\mathbb E\sum_jP_j^2=1-1/q$.
Locations are conditionally independent samples of the directing
measure. This statement does not assert independence between windows.
\end{theorem}

\paragraph{The replica resampling operator.}
Let $\mathcal A=\mathbb R[m_1,m_2,\ldots]$, $m_0=1$, and put
$X_f=\sum_jf_jm_j$ for $f(x)=\sum_jf_jx^j$. The
Poisson--Dirichlet exchangeable partition formula
\cite[Appendix~A.2]{PitmanYor1997} gives a linear operator
\begin{equation}\label{atomic:partition-transform}
 C_\alpha\prod_{i=1}^pX_{f_i}
 =\sum_{\pi\in\mathcal P_p}
 \frac{\alpha^{|\pi|-1}(|\pi|-1)!}{(p-1)!}
 \prod_{B\in\pi}(1-\alpha)_{|B|-1}
 \prod_{B\in\pi}X_{\prod_{i\in B}f_i},
\end{equation}
where $(u)_r$ is the rising factorial and $C_\alpha1=1$.
This formula is consistent with $X_1=1$, and
$\mathbb E[F(\mathcal R_\alpha\mu)\mid\mu]=(C_\alpha F)(\mu)$.

All series below are formal in auxiliary variables. Set
$h(x)=1+\sum_i z_i f_i(x)$; binomial powers, inverses and logarithms
are expanded at constant coefficient one. Each coefficient is a finite
polynomial in finitely many $m_j$. The partition formula gives
\begin{equation}\label{atomic:log-transform}
 C_\alpha\log X_h=\alpha^{-1}\log X_{h^\alpha}.
\end{equation}
To check it, take the coefficient of $z_1\cdots z_p$ on the right
and divide by $(-1)^{p-1}(p-1)!$. A block of size $r$ contributes
$\alpha(\alpha-1)\cdots(\alpha-r+1)
=\alpha(-1)^{r-1}(1-\alpha)_{r-1}$. The signs cancel, leaving
exactly~\eqref{atomic:partition-transform}. Polarisation covers all
products, including repeated tests.

Differentiating in two further formal directions $f,g$, with
$Z=X_{h^\alpha}$, gives
\begin{align}
 C_\alpha(X_f/X_h)&=X_{h^{\alpha-1}f}/Z,
 \label{atomic:first-response}\\
 C_\alpha(X_fX_g/X_h^2)
 &=(1-\alpha)X_{h^{\alpha-2}fg}/Z
 +\alpha X_{h^{\alpha-1}f}X_{h^{\alpha-1}g}/Z^2.
 \label{atomic:second-response}
\end{align}
The first term in the second formula is the contribution from coincident
sampled atoms; it must be retained.

\paragraph{The Ward operator on formal logarithms.}
Let $L_q$ be the degree-lowering operator on $\mathcal A$ given by
the right side of~\eqref{beta:ward}. Thus a Ward law at $(q,t)$
satisfies $\mathbb E L_qF=(d/t)\mathbb EF$ for every homogeneous
moment polynomial of weighted degree $d$, with $m_j$ assigned degree $j$.
Write
\[
 A_f=\mu^{\otimes2}\!\left(\frac{f'(x)-f'(y)}{x-y}\right),
 \qquad
 k_f(x,y)=\frac{f'(x)f(y)-f'(y)f(x)}{x-y},
 \qquad K_f=\mu^{\otimes2}(k_f).
\]
Here $\mu^{\otimes2}$ is formal notation for replacing $x^jy^k$
by $m_jm_k$. The quotients are polynomials, including at $x=y$.
Applying the symmetric Ward right side to $\prod_{i=1}^pf(x_i)$ gives
\begin{equation}\label{atomic:power-operator}
 L_q X_f^p
 =pX_{f''}X_f^{p-1}-qp(p-1)K_fX_f^{p-2}
       +qp^2 A_fX_f^{p-1}.
\end{equation}
Polarisation gives its action on arbitrary products. Adding a constant
test factor is consistent with $m_0=1$: the corresponding additional
external term cancels its internal pair terms.

Equivalently, $L_q$ is a second-order operator with no constant term:
$L_qX_f=X_{f''}+qA_f$ and its bracket on two copies of $X_f$ is
$2q(A_fX_f-K_f)$. This also follows from
\eqref{atomic:power-operator}. The formal logarithm chain rule therefore
gives
\begin{equation}\label{atomic:ward-log}
 L_q\log X_h=\frac{X_{h''}}{X_h}+q\frac{K_h}{X_h^2}.
\end{equation}
The $A_h/X_h$ contributions cancel. Alternatively, substitute
$h=1+f$, sum~\eqref{atomic:power-operator} against the coefficients
of $\log(1+X_f)$, and use $K_{1+f}=K_f+A_f$.
The diagonal polynomial value is
\begin{equation}\label{atomic:diagonal-kernel}
 k_h(x,x)=h(x)h''(x)-h'(x)^2.
\end{equation}

\begin{lemma}[All-order Ward intertwining]\label{atomic:intertwining}
For $0<\alpha<1$, on the entire moment polynomial ring,
\begin{equation}\label{atomic:intertwiner}
 \alpha C_\alpha L_{1/\alpha}=L_\alpha C_\alpha.
\end{equation}
\end{lemma}
\begin{proof}
Put $Z=X_{h^\alpha}$ and
\[
 A=X_{h^{\alpha-1}h''},\qquad
 B=X_{h^{\alpha-2}(h')^2},\qquad
 W=\mu^{\otimes2}\!\left(
 h(x)^{\alpha-1}h(y)^{\alpha-1}k_h(x,y)\right).
\]
Apply~\eqref{atomic:first-response} to the first term of
\eqref{atomic:ward-log}. Expand the polynomial kernel into separable
monomials and apply~\eqref{atomic:second-response} to the second term.
The coincident-atom term is~\eqref{atomic:diagonal-kernel}; hence
\begin{align}
 C_\alpha L_{1/\alpha}\log X_h
 &=\frac A Z+\frac{1-\alpha}{\alpha}\frac{A-B}{Z}
       +\frac W{Z^2}\nonumber\\
 &=\frac{A+(\alpha-1)B}{\alpha Z}+\frac W{Z^2}.
 \label{atomic:transformed-ward}
\end{align}
Ordinary differentiation gives
\[
 (h^\alpha)''=\alpha h^{\alpha-1}h''
       +\alpha(\alpha-1)h^{\alpha-2}(h')^2,
\]
while direct cancellation gives
\[
 k_{h^\alpha}(x,y)
 =\alpha h(x)^{\alpha-1}h(y)^{\alpha-1}k_h(x,y).
\]
Thus~\eqref{atomic:log-transform} and~\eqref{atomic:ward-log} imply
\[
 \frac1\alpha L_\alpha C_\alpha\log X_h
 =\frac1{\alpha^2}L_\alpha\log X_{h^\alpha}
 =\frac{A+(\alpha-1)B}{\alpha Z}+\frac W{Z^2},
\]
which equals~\eqref{atomic:transformed-ward}.
The coefficient of $z_1\cdots z_p$ in
$\log X_{1+\sum_i z_if_i}$ is
$(-1)^{p-1}(p-1)!\prod_iX_{f_i}$. These coefficients span
$\mathcal A$, and both operators vanish on constants. Comparing
coefficients proves~\eqref{atomic:intertwiner} at every order.

All operations are finite polynomial operations at each formal order.
In particular, no uncancelled singular kernel is integrated and no
infinite series is interchanged with a probability expectation.
\end{proof}

\begin{proposition}[Transfer of the full Ward law]\label{atomic:ward-transfer}
Suppose $0<\alpha<1$, $s>0$ and $\mu$ has all finite annealed
absolute moments and satisfies the Ward law at $(\alpha,s)$.
Then $\mathcal R_\alpha\mu$ has all finite annealed absolute moments
and satisfies the Ward law at $(1/\alpha,\alpha s)$.
\end{proposition}
\begin{proof}
Resampling preserves the annealed one-sample law, so
\[
 \mathbb E(\mathcal R_\alpha\mu)(|x|^n)
 =\mathbb E\mu(|x|^n)<\infty.
\]
Weighted AM--GM supplies every mixed absolute replica moment.
The operator $C_\alpha$ preserves weighted degree, since its partition
blocks merge exponents by addition. For a homogeneous $F$ of degree $d$,
conditional expectation and Lemma~\ref{atomic:intertwining} give
\begin{align*}
 \mathbb E L_{1/\alpha}F(\mathcal R_\alpha\mu)
 &=\mathbb E(C_\alpha L_{1/\alpha}F)(\mu)\\
 &=\frac1\alpha\mathbb E(L_\alpha C_\alpha F)(\mu)\\
 &=\frac d{\alpha s}\mathbb E(C_\alpha F)(\mu)
 =\frac d{\alpha s}\mathbb EF(\mathcal R_\alpha\mu).
\end{align*}
All expectations are finite. Linearity and symmetrisation give every
polynomial replica identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{atomic:duality}]
Set $\alpha=1/q$ and $s=qt$. The directing measure
$\mu_{1/q,qt}$ has the $(\alpha,s)$ Ward law and all required moments
by the existing Jacobi construction. Proposition~\ref{atomic:ward-transfer}
gives the $(q,t)$ Ward law for its resampling. The Jacobi measure
$\mu_{q,t}$ satisfies the same Ward law. The uniqueness statement
of Proposition~\ref{beta:uniqueness}, valid for every $q,t>0$,
therefore identifies their full random probability-measure laws.
Theorem~\ref{beta:match} identifies the directing measure with
subcritical chaos because $1/q<1$.

This directing measure is atomless, so its countably many conditionally
independent locations are pairwise distinct almost surely. Thus the
ranked masses are precisely the sampled Poisson--Dirichlet weights.
The two-sample one-block probability in
\eqref{atomic:partition-transform} is $1-\alpha$, yielding the
stated expectation of the sum of squared masses.
\end{proof}

\paragraph{Scaling conventions.}
At fixed $q$, $\mu_{q,t}$ is the pushforward of $\mu_{q,1}$ by
$x\mapsto\sqrt t\,x$. At the same fixed $t$, the directing measure
$\mu_{1/q,qt}$ is therefore the pushforward of $\mu_{1/q,t}$ by
$x\mapsto\sqrt q\,x$.
Alternatively, let $H_\beta=\mu_{2/\beta,\beta/2}$ denote the
family with unit diagonal variance. Then the same result reads
\[
 H_\beta\ \overset{\mathrm d}=\,
 \mathcal R_{\beta/2}\!
 \left[(x\mapsto\sqrt{\beta/2}\,x)_*H_{4/\beta}\right],
 \qquad 0<\beta<2.
\]
Both scaling factors express the same duality under their stated
normalisations.

\subsection{The atomic chaos, its masses and its window coupling}
\label{sec:atomic-chaos}

For $q>1$, put $\alpha=q^{-1}$ and take the ordinary-point
subcritical projective measure $[M_\alpha]$ constructed above.
Choose its representative with $M_\alpha([-1,1])=1$.
Conditionally on $M_\alpha$, let $\Pi_q$ be a Poisson random measure
on $\R\times(0,\infty)$ with intensity
\begin{equation}\label{atomic:stable-intensity}
 \frac{\alpha}{\Gamma(1-\alpha)}
 M_\alpha(dx)\frac{dv}{v^{1+\alpha}},
 \qquad
 A_q(dx)=\int_0^\infty v\,\Pi_q(dx,dv).
\end{equation}
Define $[M_q]=[A_q]$ for $q>1$; a representative is
$M_q=A_q/A_q([-1,1])$. For $0<q\le1$, retain the existing
subcritical or critical definition. No mass bias of the underlying
probability law is introduced. Write
\[
 w_{t,h}(x)=e^{-(x-h)^2/(2t)},\qquad
 \nu_{q,t,h}(dx)=\frac{w_{t,h}(x)M_q(dx)}{M_q(w_{t,h})},
 \qquad t>0,\ h\in\R,
\]
so that $\nu_{q,t,0}=\nu_{q,t}$.

\begin{theorem}[The full Gaussian-window chaos family]
\label{atomic:chaos}
For $q>1$, the measure $A_q$ is almost surely locally finite,
purely atomic and of full closed support $\R$. Its conditional
Laplace functional is
\begin{equation}\label{atomic:stable-laplace}
 \E\!\left[e^{-A_q(f)}\mid M_\alpha\right]
 =\exp\{-M_\alpha(f^\alpha)\},\qquad f\ge0.
\end{equation}
The projective law $[M_q]$ is independent of the representative
chosen for $[M_\alpha]$ and is invariant under translations and
positive dilations.

For each fixed $q>0$, on one event of probability one all the
Gaussian-window masses $M_q(w_{t,h})$, for $t>0$ and $h\in\R$,
are finite and strictly positive, all the window probability measures
$\nu_{q,t,h}$ have finite spatial moments of every polynomial order,
and $(t,h)\mapsto\nu_{q,t,h}$ is weakly continuous.
For every prescribed $q>0$, $t>0$ and $h\in\R$, the push-forward
of $\nu_{q,t,h}$ by $x\mapsto x-h$ has law $\mu_{q,t}$.
In particular,
\begin{equation}\label{atomic:full-chaos-match}
 \nu_{q,t}\overset d=\mu_{q,t}\qquad(q,t>0).
\end{equation}
For $q>1$, at each prescribed window the ranked atomic masses have
law $\operatorname{PD}(q^{-1},0)$. At $h=0$, conditionally on
$\nu_{1/q,qt}$, their locations are independent samples from
$\nu_{1/q,qt}$ and are independent of these masses. The ranked
masses are also independent of the directing random probability
measure.
\end{theorem}

\begin{proof}
For a compact set $K$, the conditional intensity satisfies
\[
 \int_{K\times(0,\infty)}(1\wedge v)
 \frac{\alpha}{\Gamma(1-\alpha)}M_\alpha(dx)
 \frac{dv}{v^{1+\alpha}}<\infty.
\]
The small jumps therefore have finite sum almost surely, and the
number of jumps larger than one is finite. A countable compact
exhaustion proves local finiteness. The Poisson cloud is countable,
so $A_q$ is purely atomic. The Poisson Laplace formula, first for
simple functions and then by monotone convergence, gives
\eqref{atomic:stable-laplace}, since
\[
 \frac{\alpha}{\Gamma(1-\alpha)}
 \int_0^\infty(1-e^{-uv})\frac{dv}{v^{1+\alpha}}=u^\alpha.
\]
For every bounded rational open interval $I$, $M_\alpha(I)>0$.
Letting the Laplace parameter tend to infinity shows
$\Pp(A_q(I)=0\mid M_\alpha)=0$. A countable base proves full
support and, in particular, $0<A_q([-1,1])<\infty$.

Multiplying the directing measure by a positive scalar multiplies
the conditional stable law by the scalar to the power $1/\alpha$.
This factor disappears from its projective class. The same argument
applies to a scalar measurable in the directing measure.
The Poisson construction commutes with spatial push-forward.
Projective affine invariance of $M_\alpha$ therefore passes to
$A_q$.

For each positive integer $n$, the subcritical mass bound
\eqref{beta:mass-growth} gives
$M_\alpha(w_{n,0}^{\alpha})<\infty$. Apply the preceding Poisson
integrability calculation after replacing $v$ by $w_{n,0}(x)v$.
It follows that $A_q(w_{n,0})<\infty$ almost surely, simultaneously
for all positive integers $n$. For
$\delta\le t\le T$ and $|h|\le H$, choose an integer $n\ge2T$.
The elementary inequality $(x-h)^2\ge x^2/2-h^2$ gives
\begin{equation}\label{atomic:window-domination}
 w_{t,h}(x)\le e^{H^2/(2\delta)}w_{2T,0}(x)
             \le e^{H^2/(2\delta)}w_{n,0}(x).
\end{equation}
Countably many such parameter rectangles cover
$(0,\infty)\times\R$. This proves simultaneous finiteness;
full support gives strict positivity. Multiplication by any fixed power
of $|x|$ is dominated by a constant times a wider Gaussian, so all
polynomial moments are finite on the same event. For every bounded continuous
test function, dominated convergence on each rectangle proves
continuity of the numerator and denominator of its window integral.
Their ratio is continuous because the denominator is positive.
The same domination proves continuity after recentering. For
$q\le1$, these assertions follow directly from
\eqref{beta:mass-growth} and the existing full-support construction.

For a prescribed positive weight $w$ with
$0<M_\alpha(w^\alpha)<\infty$, the map $(x,v)\mapsto(x,w(x)v)$
sends the conditional Poisson intensity to
\[
 \frac{\alpha}{\Gamma(1-\alpha)}
 w(x)^\alpha M_\alpha(dx)\frac{dv}{v^{1+\alpha}}.
\]
This is a stable jump process with independent spatial marks of law
$w^\alpha M_\alpha/M_\alpha(w^\alpha)$. Its normalised ranked
jumps have law $\operatorname{PD}(\alpha,0)$
by~\cite[Proposition~6]{PitmanYor1997}, independently of those
marks. The distribution of the normalised jumps does not depend
on the total control mass, so it is also independent of the random
directing probability measure. Since $M_\alpha$ is nonatomic,
the sampled locations are distinct almost surely and these are
the actual atomic masses.

At $w=w_{t,0}$ the directing probability measure is
$\nu_{\alpha,t/\alpha}=\nu_{1/q,qt}$. Consequently
\[
 \nu_{q,t}\overset d=
 \mathcal R_{1/q}\nu_{1/q,qt}
 \overset d=\mathcal R_{1/q}\mu_{1/q,qt}
 \overset d=\mu_{q,t},
\]
using Theorems~\ref{beta:match} and~\ref{atomic:duality}.
Theorem~\ref{beta:match} already gives the equality for $q\le1$.
Projective translation invariance gives the asserted recentered
law at every prescribed $h$.
\end{proof}

The construction is the KPZ-dual atomic chaos
of~\cite{BJRV2013}: its stable index is $q^{-1}$ and its directing
chaos has subcritical parameter $q^{-1}$.
The freezing construction uses stable index $q^{-1/2}$ directed by
critical chaos; these are distinct constructions
\cite[Section~1.3]{CN2026}.
Chhaibi and Najnudel~\cite[Section~2.5]{CN2026} propose a
corresponding supercritical identification for their circular
spectral measure and derive agreement of total-mass laws.
Theorem~\ref{atomic:chaos} establishes the real-line identification
with its Gaussian window; it does not establish the circular
conjecture. The independence just proved concerns the directing
measure and its location marks. Normalised stable weights are
not independent of their total stable mass
\cite[discussion following Proposition~6]{PitmanYor1997}.

\begin{corollary}[Atomic masses and the critical boundary]
\label{atomic:atom-law}
Fix $0<\beta<2$, put $\alpha=\beta/2$, and let
$P_1\ge P_2\ge\cdots$ be the atomic masses at a prescribed
Gaussian window. For every $r>\alpha$,
\begin{equation}\label{atomic:power-sums}
 \E\sum_{j\ge1}P_j^r
 =\frac{\Gamma(r-\alpha)}{\Gamma(r)\Gamma(1-\alpha)}.
\end{equation}
A size-biased atomic mass has law
$\operatorname{Beta}(1-\alpha,\alpha)$, and
\begin{equation}\label{atomic:participation}
 \E\sum_jP_j^2=1-\frac\beta2,
 \qquad \E P_1^2\le1-\frac\beta2.
\end{equation}
In particular the largest mass tends to zero in $L^2$ as
$\beta\uparrow2$, with the $L^2$ norm taken under the law at
the indicated parameter.
\end{corollary}

\begin{proof}
For $\operatorname{PD}(\alpha,0)$, the size-biased mass $P_*$
has the stated beta law by~\cite[Corollary~3]{PitmanYor1997}.
Conditioning on the masses and using nonnegative summation gives
$\E\sum_jP_j^r=\E P_*^{r-1}$. The beta integral yields
\eqref{atomic:power-sums} exactly when $r>\alpha$.
Taking $r=2$ and using $P_1^2\le\sum_jP_j^2$ proves
\eqref{atomic:participation} and the $L^2$ assertion.
\end{proof}

\begin{corollary}[Annealed duality and continuation of the cumulants]
\label{atomic:annealed}
For every $q,t>0$, equality holds between deterministic probability
measures:
\begin{equation}\label{atomic:annealed-duality}
 \E\mu_{q,t}=\E\mu_{1/q,qt}.
\end{equation}
For the full chaos family of Theorem~\ref{atomic:chaos}, put
$\rho_\theta=\E\nu_{\theta^2,\theta^{-1}}$ for every $\theta>0$.
Then
\begin{equation}\label{atomic:physics-duality}
 \rho_\theta=\rho_{\theta^{-1}},\qquad
 \int x^2\rho_\theta(dx)=\theta+\theta^{-1}.
\end{equation}
All odd cumulants vanish, and all five expressions in
\eqref{beta:physics-cumulant-list} hold for every $\theta>0$.
For $\theta>1$, these are cumulants of the KPZ-dual atomic family.
\end{corollary}

\begin{proof}
For every bounded measurable $f$,
$\E[(\mathcal R_\alpha\mu)(f)\mid\mu]=\mu(f)$.
Theorem~\ref{atomic:duality} proves
\eqref{atomic:annealed-duality} for $q>1$.
Apply the same equality to $(q^{-1},qt)$ to obtain it for $q<1$;
at $q=1$ it is immediate. Substitution of
$(q,t)=(\theta^2,\theta^{-1})$ gives
\eqref{atomic:physics-duality}. The second moment also follows
directly from $\E(a_0^2+B_1)=(q+1)t$.
For $\theta>1$, the equality with $\rho_{\theta^{-1}}$ supplies
a Gaussian exponential moment from~\eqref{beta:uniform-moments}.
The cumulants are therefore well defined near the origin and equal
to those at $\theta^{-1}<1$. Corollary~\ref{beta:physics-cumulants}
and the invariance of $\theta+\theta^{-1}$ prove the claim.
\end{proof}

This continuation concerns the identified KPZ-dual measure.
It does not identify that measure with the freezing limit of
regularised Gibbs densities or with a zero-temperature minimiser law.

\begin{corollary}[Intertwining of the centred tilts]
\label{atomic:tilt-intertwining}
Write $T_r^t$ for the centred exponential tilt with width parameter
$t$, so that
\[
 (T_r^t\eta)(A)=
 \frac{\int e^{rx}\mathbf1_A(x-tr)\eta(dx)}
 {\int e^{rx}\eta(dx)}.
\]
Let $0<\alpha<1$, $t>0$, $r\in\R$, and let $\mu$ be a fixed
probability measure satisfying $\mu(e^{\alpha r x})<\infty$.
Then the left side below is well defined almost surely, and
\begin{equation}\label{atomic:tilt-kernel}
 T_r^t\mathcal R_\alpha(\mu)
 \overset d=\mathcal R_\alpha
       \bigl(T_{\alpha r}^{\,t/\alpha}\mu\bigr).
\end{equation}
This is an identity of probability kernels for each prescribed
tilt. Joint window laws are obtained by transforming one common
Poisson cloud.
\end{corollary}

\begin{proof}
Realise $\mathcal R_\alpha(\mu)$ by normalised jumps of the Poisson
measure with intensity
$\alpha\Gamma(1-\alpha)^{-1}\mu(dx)v^{-1-\alpha}dv$.
The tilt and recentering map its atoms by
\[
 (x,v)\longmapsto(x-tr,e^{rx}v).
\]
Its new control measure is the push-forward of
$e^{\alpha r x}\mu(dx)$ under $x\mapsto x-tr$.
The hypothesis gives finite positive total control mass, so the
tilted stable mass is finite and positive almost surely.
Normalising the control gives exactly
$T_{\alpha r}^{t/\alpha}\mu$, because
$(t/\alpha)(\alpha r)=tr$.
Normalising its jumps gives~\eqref{atomic:tilt-kernel}.
Using separate Poisson clouds at different tilts would not preserve
the joint window law furnished by the common cloud.
\end{proof}

\section{Window translation and a stationary Toda flow}
\label{sec:toda-equilibrium}

Moving the Gaussian window produces a deterministic evolution of its
Jacobi coefficients. The evolution is the Toda lattice with a constant
diagonal drift. This section constructs its global stationary law for
every positive inverse-temperature parameter, including the range in
which no chaos identification is required. The construction supplies the
joint coupling between windows.

Exponential tilting of spectral weights is a classical description of
Toda evolution; for a finite-matrix formulation see
\cite[Proposition~3.1]{Chhaibi2024}. Gaussian and gamma product
equilibria are also established in the spatially homogeneous Toda
setting, including rigorous treatments of unbounded initial data
\cite{KotaniXuZhang2026,AggarwalNicoletti2026}. The law considered here
has increasing gamma shapes on the half-line and a compensating
constant drift. Spohn's comparison with the Dumitriu--Edelman density
already identifies a finite, slowly varying pressure profile
\cite[Section~3.2]{Spohn2021}. The argument below treats the fixed
pressure increment and proves finite-time invariance of the resulting
infinite product law.

Fix $q,t>0$, with $q=2/\beta$, and write $\Pi_{q,t}$ for the product
law
\begin{equation}\label{toda:product-law}
 a_k\sim N(0,qt)\quad(k\ge0),\qquad
 B_k=b_k^2\sim qt\operatorname{Gamma}(k/q,1)\quad(k\ge1),
 \qquad B_0=b_0=0.
\end{equation}
All nonconstant coordinates in \eqref{toda:product-law} are mutually
independent. The parameter $t$ is the Gaussian-window variance;
$r\in\R$ will denote the evolution parameter. For a probability
measure $\mu$ with all exponential moments, define
\begin{equation}\label{toda:spectral-group}
 (T_r\mu)(A)=
 \frac{\displaystyle\int_\R e^{ru}\mathbf1_A(u-tr)\,\mu(du)}
      {\displaystyle\int_\R e^{ru}\,\mu(du)}.
\end{equation}
The recentering by $tr$ is part of this definition. Direct substitution
gives $T_sT_r=T_{s+r}$, and each $T_r$ preserves the class of measures
with all exponential moments.

\begin{theorem}[Global drifting Toda equilibrium]
\label{toda:global-equilibrium}
\label{toda:global}
For every fixed $q,t>0$, a $\Pi_{q,t}$-almost sure initial array admits
a global classical solution, for all $r\in\R$, of
\begin{align}
 \dot a_k&=B_{k+1}-B_k-t &&(k\ge0),\nonumber\\
 \dot B_k&=B_k(a_k-a_{k-1}) &&(k\ge1).
 \label{toda:equations}
\end{align}
For every $T<\infty$, this solution satisfies almost surely
\begin{equation}\label{toda:compact-growth}
 \sup_{|r|\le T}\bigl(|a_k(r)|+b_k(r)\bigr)
 \le C_T(k+1)^{3/4}\qquad(k\ge0)
\end{equation}
with a finite random $C_T$. There is at most one global solution in
this class with any specified initial array. Its path law is
stationary, and its array at each prescribed time has exactly the
product law \eqref{toda:product-law}.

The Jacobi matrix $J(r)$ is essentially self-adjoint on finitely
supported vectors at every time. Its spectral probability measure
$\mu_r$ at $e_0$ has all exponential moments, and, simultaneously for
every real $r$,
\begin{equation}\label{toda:measure-flow}
 \mu_r=T_r\mu_0.
\end{equation}
Thus $T_r$ preserves the spectral-measure law of $\Pi_{q,t}$ for every
$\beta>0$. The full trajectory is a measurable deterministic function
of the initial array.
\end{theorem}

\subsection{Finite systems with an exact pressure boundary}

The finite approximation uses a boundary pressure that preserves the
required finite product law. A free right endpoint would not have this
property.

\begin{lemma}[Finite Gibbs equilibrium]\label{toda:finite-gibbs}
Retain $a_0,\ldots,a_n$ and $B_1,\ldots,B_n$, where $n\ge1$.
Use \eqref{toda:equations} at the retained indices, with the auxiliary
boundary values
\begin{equation}\label{toda:pressure-boundary}
 B_0=0,\qquad B_{n+1}=(n+1)t.
\end{equation}
This finite system has a complete flow on
$\R^{n+1}\times(0,\infty)^n$ and preserves the corresponding finite
marginal of $\Pi_{q,t}$ at every real time.
\end{lemma}

\begin{proof}
Put $x_k=\log B_k$ and define
\begin{equation}\label{toda:finite-energy}
 H_n(a,x)=\frac12\sum_{k=0}^n a_k^2
             +\sum_{k=1}^n(e^{x_k}-ktx_k).
\end{equation}
For $1\le k\le n$ set $h_k=e^{x_k}-kt$, with
$h_0=h_{n+1}=0$. The finite equations are
\[
 \dot a_k=h_{k+1}-h_k,\qquad
 \dot x_k=a_k-a_{k-1}.
\]
In particular, the last diagonal equation is $\dot a_n=nt-B_n$.
These are Hamiltonian equations for the constant Poisson brackets
$\{a_i,x_j\}=\mathbf1_{j=i+1}-\mathbf1_{j=i}$, with all brackets
between two diagonal coordinates or two $x$ coordinates zero.
The energy cancellation can also be checked directly:
\[
 \frac{dH_n}{dr}
 =\sum_{k=0}^n a_k(h_{k+1}-h_k)
   +\sum_{k=1}^n h_k(a_k-a_{k-1})=0.
\]
Each function $e^{x_k}-ktx_k$ tends to positive infinity at both
ends of the real line. Consequently every sublevel set of $H_n$ is
compact. Conservation of $H_n$ prevents finite-time escape of the
smooth vector field, in either direction of time, and every $B_k$
stays strictly positive.

The divergence in the coordinates $(a,x)$ is zero: $\dot a_k$ is
independent of $a_k$, and $\dot x_k$ is independent of $x_k$.
The complete flow therefore preserves both Lebesgue volume and the
density $e^{-H_n/(qt)}$. Changing variables back to $B$ gives the
normalised invariant density
\begin{equation}\label{toda:finite-density}
 Z_n^{-1}\exp\left(-\frac1{2qt}\sum_{k=0}^n a_k^2\right)
       \prod_{k=1}^n B_k^{k/q-1}e^{-B_k/(qt)}\,da\,dB.
\end{equation}
This is precisely the stated finite marginal. The Poisson matrix has
the Casimir $\sum_{k=0}^n a_k$; the density in
\eqref{toda:finite-density} is a mixture over its invariant level
sets, so this degeneracy causes no obstruction.
\end{proof}

The density has the exact Gibbs form $e^{-H_n/(qt)}$ relative to
$da\,dx$. Its kinetic temperature in these coordinates is $qt$;
after setting $t=1$, the dimensionless temperature is $q=2/\beta$.
The pressure coefficient $kt$ increases by $t$ at each edge. The
infinite stationary law constructed next does not require a finite
value of the sum defining $H_n$ as $n\to\infty$.

\subsection{Stationary path limits and simultaneous growth}

Start each finite system in its invariant density. Append all remaining
coordinates with their independent laws from
\eqref{toda:product-law}, and keep this appended tail constant in
time. The auxiliary value in \eqref{toda:pressure-boundary} is used
only in the last retained differential equation: it is distinct from
the random first edge of the appended tail. The extended array has
law $\Pi_{q,t}$ at every fixed time, and its path law is stationary.
For any fixed coordinate, the infinite equations hold once the cutoff
is strictly larger than its index.

For every fixed even integer $p\ge2$, the product law gives
\begin{equation}\label{toda:gamma-moments}
 \E|B_k-kt|^p\le C_p(k+1)^{p/2},\qquad
 \E B_k^p\le C_p(k+1)^p.
\end{equation}
Here and below constants may depend on the fixed $q,t$. To prove the
centred bound, write a shape-$k/q$ gamma variable as a sum of $k$
independent shape-$1/q$ gamma variables. In its even centred moment
expansion, every term containing a singleton summand index vanishes.
At most $p/2$ distinct summand indices remain. The second bound follows
from the gamma moment formula.

The means cancel in the diagonal derivative:
\[
 B_{k+1}-B_k-t
  =(B_{k+1}-(k+1)t)-(B_k-kt).
\]
The terminal derivative $nt-B_n$ is centred as well. Same-time
independence of the diagonal and edge variables therefore gives,
uniformly over the cutoffs, for retained coordinates,
\begin{equation}\label{toda:derivative-moments}
 \E|\dot a_k|^p\le C_p(k+1)^{p/2},\qquad
 \E|\dot B_k|^p
  =\E B_k^p\,\E|a_k-a_{k-1}|^p\le C_p(k+1)^p.
\end{equation}
For appended coordinates the derivative is zero. Integration and
H\"older's inequality now imply, for each fixed index and $X=a$ or
$B$,
\begin{equation}\label{toda:increment-bound}
 \E|X_k(v)-X_k(u)|^p\le C_{p,k,T}|v-u|^p,
 \qquad |u|,|v|\le T.
\end{equation}
Together with the initial moments, this proves tightness in continuous
paths on a compact interval for every finite set of coordinates.
The countable product of the spaces $C(\R)$ with the compact-open
topology is Polish. Choosing compact sets with summable exceptional
probabilities, first over indices and then over integer time bounds,
proves tightness there. A subsequence consequently has a weak limit.

In a Skorokhod realisation, coordinatewise uniform convergence on
compact time intervals passes every integral equation to the limit:
its right side is polynomial in finitely many coordinates. Evaluation
at a fixed time and translation of a continuous path are continuous
maps in this topology. The limiting process therefore has one-time
law $\Pi_{q,t}$ and a stationary path law. Almost surely all its
initial $B_k$ are positive. The limiting scalar equation yields
\begin{equation}\label{toda:positive-edges}
 B_k(r)=B_k(0)\exp\left(\int_0^r
                  (a_k(u)-a_{k-1}(u))\,du\right)>0
\end{equation}
simultaneously for all real $r$.

The derivative estimates also yield the required uniform-in-time
growth. Applying
$\sup_{|r|\le T}|X(r)|\le |X(0)|+\int_{-T}^T|\dot X(u)|\,du$
and H\"older's inequality to the stationary limiting process gives
\begin{equation}\label{toda:supremum-moments}
 \E\sup_{|r|\le T}|a_k(r)|^p\le C_{p,T}(k+1)^{p/2},\qquad
 \E\sup_{|r|\le T}B_k(r)^p\le C_{p,T}(k+1)^p.
\end{equation}
Use $p=8$ in the first estimate and $p=4$ in the second. Markov's
inequality gives
\begin{align}
 &\Pp\left(\sup_{|r|\le T}|a_k(r)|>(k+1)^{3/4}\right)
  +\Pp\left(\sup_{|r|\le T}b_k(r)>(k+1)^{3/4}\right)
 \nonumber\\[-2pt]
 &\hspace{45mm}\le C_T(k+1)^{-2}.
 \label{toda:summable-growth}
\end{align}
Borel--Cantelli proves \eqref{toda:compact-growth}, after finitely
many exceptional indices are absorbed into the random constant.
Intersecting over integer $T\ge1$ gives one event on which the bound
holds on every compact time interval. No independence across times
or across the exceptional-index events is used.

\subsection{Uniqueness in the growth class}

\begin{lemma}[Deterministic uniqueness]\label{toda:uniqueness}
Suppose two solutions of \eqref{toda:equations} have the same initial
array, positive edges, and, for some $0\le\sigma<1$, satisfy on each
compact time interval
\[
 \sup_{|r|\le T}
 (|a_k(r)|+b_k(r)+|\widetilde a_k(r)|+\widetilde b_k(r))
 \le C_T(k+1)^\sigma.
\]
Then the two solutions coincide for all real times.
\end{lemma}

\begin{proof}
The equations in the off-diagonal variables themselves are
\[
 \dot a_k=b_{k+1}^2-b_k^2-t,\qquad
 \dot b_k=\tfrac12b_k(a_k-a_{k-1}).
\]
Put $d_k=|a_k-\widetilde a_k|+|b_k-\widetilde b_k|$ and
$d_{-1}=0$. The growth assumption bounds the local Lipschitz
constants, so for $0\le r\le T$,
\begin{equation}\label{toda:difference-inequality}
 d_k(r)\le C(k+2)^\sigma\int_0^r
       (d_{k-1}(u)+d_k(u)+d_{k+1}(u))\,du.
\end{equation}
Iterate this inequality $L$ times. There are at most $3^L$
nearest-neighbour index paths. Their indices after $j$ steps are at
most $k+j$, while the nested time simplex has volume $T^L/L!$.
The remaining difference is bounded by
$C_T(k+L+1)^\sigma$. Hence
\begin{equation}\label{toda:uniqueness-bound}
 \sup_{0\le r\le T}d_k(r)
 \le C_T(k+L+1)^\sigma\frac{(3CT)^L}{L!}
       \left(\frac{(k+L+1)!}{(k+1)!}\right)^\sigma.
\end{equation}
For fixed $k,T$, Stirling's formula shows that the right side tends
to zero: the factor $(L!)^{\sigma-1}$ dominates every fixed
exponential and polynomial. Integrating backwards proves the same
assertion on $[-T,0]$. The argument applies for every finite $T$.
\end{proof}

In particular, every subsequential stationary path limit above is
concentrated on the same growth-controlled trajectory for its initial
array. The next step identifies that trajectory explicitly in spectral
coordinates.

\subsection{An entire Laplace transform and the spectral flow}

Fix a limiting path on the event \eqref{toda:compact-growth}, and
write $\sigma=3/4$. Positivity of the edges and their upper bound give
$\sum_{k\ge1}1/b_k(r)=\infty$ at every time. The Jacobi Carleman
criterion therefore gives essential self-adjointness
\cite[Section~2.6, Lemma~2.16 and equation~(2.165)]{Teschl2000}.
Let $\mu_r$ denote the spectral probability measure at $e_0$.

The finite-support recurrence gives, uniformly for $|r|\le T$,
\begin{equation}\label{toda:power-bound}
 \|J(r)^m e_0\|\le C_T^m((m+1)!)^\sigma.
\end{equation}
Indeed, multiplication by $J$ sends support in $\{0,\ldots,m\}$
into $\{0,\ldots,m+1\}$, and the relevant finite matrix has row and
column sums bounded by a constant times $(m+2)^\sigma$. Iteration
gives \eqref{toda:power-bound}. Finite vectors lie in the domain of
every power, so the spectral theorem and Cauchy--Schwarz imply
\[
 \int |u|^m\mu_r(du)
 \le\left(\int u^{2m}\mu_r(du)\right)^{1/2}
 =\|J(r)^m e_0\|.
\]
Consequently, for every $c\ge0$,
\begin{equation}\label{toda:exponential-moments}
 \int e^{c|u|}\mu_r(du)
 \le\sum_{m\ge0}\frac{(cC_T)^m((m+1)!)^\sigma}{m!}<\infty.
\end{equation}
The series converges locally uniformly in $c$ because $\sigma<1$.
It follows that
\[
 F(r,z)=\int e^{zu}\mu_r(du),\qquad z\in\mathbb C,
\]
is entire, locally uniformly for real $r$ in a compact interval.

Put $m_\ell(r)=\langle e_0,J(r)^\ell e_0\rangle$, so $m_0=1$
and $m_1=a_0$. Each moment is a polynomial in finitely many entries,
and its time derivative can be calculated within a sufficiently large
finite block. Set $K_{k,k-1}=b_k/2$ and $K_{k-1,k}=-b_k/2$, with
all other entries zero. The entrywise Lax equation is
\[
 \dot J=[J,K]-tI.
\]
The commutator telescopes in the derivative of $J^\ell$. Since
$Ke_0=(b_1/2)e_1$ and $Je_0=a_0e_0+b_1e_1$, this gives
\begin{equation}\label{toda:moment-evolution}
 \dot m_\ell
 =b_1\langle e_1,J^\ell e_0\rangle-t\ell m_{\ell-1}
 =m_{\ell+1}-a_0m_\ell-t\ell m_{\ell-1}.
\end{equation}
For $\ell=0$, the final term is omitted and the identity reads
$0=m_1-a_0$. No differentiation of an unbounded operator is involved.

The bounds \eqref{toda:power-bound} control both the exponential
generating series and its derivative in
\eqref{toda:moment-evolution}, locally uniformly in $(r,z)$.
Termwise differentiation is therefore justified and gives the genuine
partial differential equation
\begin{equation}\label{toda:laplace-pde}
 \partial_rF=\partial_zF-a_0(r)F-tzF,
 \qquad F(r,0)=1.
\end{equation}
Let $A(r)=\int_0^r a_0(u)\,du$. Integration along the
characteristics $z+r-u$ yields
\[
 F(r,z)=e^{-A(r)-trz-tr^2/2}F(0,z+r).
\]
At $z=0$ the normalisation determines $e^{A(r)}$, and hence
\begin{equation}\label{toda:laplace-flow}
 F(r,z)=e^{-trz}\frac{F(0,z+r)}{F(0,r)}.
\end{equation}
For real $r$, the denominator is strictly positive. The right side is
the Laplace transform of $T_r\mu_0$. Exponential-moment determinacy
proves \eqref{toda:measure-flow}, for every real time on the same
path event.

\begin{proof}[Completion of the proof of
Theorem~\ref{toda:global-equilibrium}]
The stationary path construction proves existence, positivity and
\eqref{toda:compact-growth}; Lemma~\ref{toda:uniqueness} proves
uniqueness. The spectral calculation proves self-adjointness, all
exponential moments and \eqref{toda:measure-flow}. Moments recover
the recurrence coefficients by Gram--Schmidt orthonormalisation, with
positive Hankel determinants because all edges are positive. Thus
\eqref{toda:laplace-flow} determines the entire array as a measurable
function of the initial one. In particular the limiting construction
introduces no additional future randomness. Time shifts preserve the
growth class, so its full-probability set of global initial data can
be taken invariant under the flow. The one-time product laws and the
stationary path law were preserved in taking the limit. These facts
establish all assertions of the theorem.
\end{proof}

The argument also permits any fixed exponent
$1/2<\sigma<1$ in \eqref{toda:compact-growth}: sufficiently high
moments in \eqref{toda:supremum-moments} make the corresponding
exceptional probabilities summable. The stated exponent is a
convenient common choice.

\subsection{The joint law of Gaussian windows}

\begin{corollary}[Window translation as Toda evolution]
\label{toda:window-conjugacy}
For $q>0$, let $[M_q]$ be the ordinary-point projective chaos of
Theorem~\ref{beta:measure-identification}, or the KPZ-dual atomic
chaos of Theorem~\ref{atomic:chaos} when $q>1$. On one realisation
define the recentered windows
\begin{equation}\label{toda:moving-window}
 \nu_{q,t;r}(dv)=
 \frac{e^{-v^2/(2t)}M_q(tr+dv)}
      {\displaystyle\int_\R e^{-w^2/(2t)}M_q(tr+dw)},
 \qquad r\in\R.
\end{equation}
Their Jacobi arrays form the stationary process of
Theorem~\ref{toda:global-equilibrium}, with
$\nu_{q,t;0}=\nu_{q,t}$ and
$\nu_{q,t;r}=T_r\nu_{q,t}$. In particular, for every finite list of
real times, their joint measure law is
\begin{equation}\label{toda:joint-windows}
 \bigl(T_{r_1}\mu,\ldots,T_{r_m}\mu\bigr),
 \qquad \mu\text{ has the spectral law of }\Pi_{q,t}.
\end{equation}
It is invariant under a common translation of all the $r_j$.
\end{corollary}

\begin{proof}
For $q\le1$, polynomial growth and full support make all
denominators positive and finite simultaneously for every real $r$.
For $q>1$, Theorem~\ref{atomic:chaos} supplies the same simultaneous
Gaussian integrability and positivity. Completing the square in
$e^{ru-u^2/(2t)}$ and setting $v=u-tr$ proves
\eqref{toda:moving-window} from \eqref{toda:spectral-group}.
The scalar $e^{tr^2/2}$ cancels in the normalisation. This identity
depends only on the projective class of $M_q$.

Theorems~\ref{beta:measure-identification} and~\ref{atomic:chaos}
identify the initial measure law with the spectral law of $\Pi_{q,t}$. Theorem~
\ref{toda:global-equilibrium} then gives its complete spectral
trajectory and coefficient evolution. Its stationary path law gives
\eqref{toda:joint-windows} and the common-translation assertion.
The construction couples all windows through the same initial
measure; the coordinate independence in \eqref{toda:product-law}
holds at each prescribed window.
\end{proof}

There is also the usual momentum-reversal symmetry:
$(a(r),B(r))\mapsto(-a(-r),B(-r))$ preserves both the equations and
the stationary path law. This follows from uniqueness and the symmetry
of the initial diagonal Gaussians. The sign involution is part of
this reversibility statement.

\subsection{Exact identities between nearby windows}

\begin{corollary}[Covariance and logarithmic partition function]
\label{toda:window-correlations}
Under the stationary law, put
\[
 C(r)=\E[a_0(r)a_0(0)],\qquad
 Z_0(r)=\int e^{ru}\mu_0(du).
\]
The covariance $C$ is smooth and even. It satisfies
\begin{align}
 C''(r)&=-\Cov(B_1(r),B_1(0)),\nonumber\\
 \Cov(a_0(r),B_1(0))&=-C'(r),\qquad
 \Cov(B_1(r),a_0(0))=C'(r),
 \label{toda:cross-covariances}
\end{align}
and, as $r\to0$,
\begin{equation}\label{toda:covariance-expansion}
 C(r)=qt-\frac{qt^2}{2}r^2
                +\frac{q(q+1)t^3}{12}r^4+O_{q,t}(r^6).
\end{equation}
For every real $r$, the logarithmic partition function is integrable
and
\begin{align}
 \log Z_0(r)&=\frac{tr^2}{2}+\int_0^r a_0(u)\,du,
 &\E\log Z_0(r)&=\frac{tr^2}{2},
 \label{toda:mean-free-energy}\\
 \Var(\log Z_0(r))
 &=2\int_0^{|r|}(|r|-u)C(u)\,du
 =qt\,r^2-\frac{qt^2}{12}r^4+O_{q,t}(r^6).
 \label{toda:free-energy-variance}
\end{align}
\end{corollary}

\begin{proof}
Repeated differentiation of a fixed coordinate in
\eqref{toda:equations} gives a cylinder polynomial in the $a_k,B_k$.
Every such polynomial has moments of all orders under the stationary
product law. To justify differentiation of expectations, let $P_j$
denote successive time-derivative polynomials. Integration and
Cauchy--Schwarz give
\[
 \E|P_j(X(v))-P_j(X(u))|^2
 \le |v-u|^2\E|P_{j+1}(X(0))|^2.
\]
This proves mean-square continuity of each derivative. The integral
identity for $P_j$ then proves its mean-square differentiability,
so covariance derivatives of every order are legitimate.

A scalar stationary autocorrelation is even. Transferring a derivative
from one time argument to the other introduces a minus sign.
Since $\dot a_0=B_1-t$, this proves
\eqref{toda:cross-covariances}. At the origin,
\[
 C(0)=qt,\qquad C''(0)=-\Var(B_1)=-qt^2.
\]
Furthermore $\ddot a_0=B_1(a_1-a_0)$, so same-time independence gives
\[
 C^{(4)}(0)=\E[(\ddot a_0)^2]
 =\E B_1^2\,\E(a_1-a_0)^2
 =t^2(1+q)\,2qt.
\]
Taylor's theorem and evenness prove
\eqref{toda:covariance-expansion}.

The normalisation step leading to \eqref{toda:laplace-flow} is the
pathwise identity for $\log Z_0$ in
\eqref{toda:mean-free-energy}. Its random integral is integrable
and square integrable because $a_0(u)$ has a stationary centred
Gaussian marginal of variance $qt$. Taking expectation gives the
stated mean. Integrating its stationary covariance over the square
of the time interval gives \eqref{toda:free-energy-variance},
including for negative $r$. Substitution of
\eqref{toda:covariance-expansion} gives its local expansion.
\end{proof}

Although each $a_0(r)$ has a Gaussian marginal, the process $a_0$
is not Gaussian. Its difference quotients converge in mean square
to $\dot a_0(0)=B_1(0)-t$, a shifted gamma variable. If the process
were Gaussian, the difference quotients and their mean-square
limit would be Gaussian, a contradiction.

These identities describe a nontrivial dependence between nearby
windows. They do not require a closed expression for $C(r)$ at
arbitrary separation. The stationary Gibbs interpretation asserts
preservation of the law; no conclusion about relaxation or mixing
is needed for the window coupling or for the identities above.

\subsection{The joint law of all Gaussian windows}

\begin{corollary}[Positions and widths from one spectral measure]
\label{toda:all-windows}
Fix $q,t_0>0$. Let $\mu$ have the spectral probability
law at $e_0$ of $J_{q,t_0}$. Almost surely, for every $t>0$ and
$h\in\R$, the denominator in
\begin{equation}\label{eq:all-window-reweighting}
 W_{t,h}\mu(dx)=
 \frac{\exp\{x^2/(2t_0)-(x-h)^2/(2t)\}\,\mu(dx)}
 {\int\exp\{y^2/(2t_0)-(y-h)^2/(2t)\}\,\mu(dy)}
\end{equation}
is positive and finite. The resulting family has the joint law
of all uncentred Gaussian windows
$e^{-(x-h)^2/(2t)}M_q(dx)$ normalised to probability.
It is almost surely continuous in $(t,h)$ in the weak topology.
For $t=t_0$, its push-forward under $x\mapsto x-h$ is
$T_{h/t_0}\mu$, so the recentered fixed-width family is the global
stationary Toda flow of Theorem~\ref{toda:global}.
\end{corollary}

\begin{proof}
By Theorems~\ref{beta:match} and~\ref{atomic:chaos}, $\mu$ has the law of
$e^{-x^2/(2t_0)}M_q(dx)$ divided by its total mass.
Substitution in \eqref{eq:all-window-reweighting} cancels this
initial weight and its random normalising scalar. On the
mass-growth event \eqref{beta:mass-growth} for $q\le1$, and the
Gaussian integrability event of Theorem~\ref{atomic:chaos} for $q>1$,
the denominators are positive and finite for all $t>0,h\in\R$
simultaneously. On any compact subset of $(0,\infty)\times\R$,
the integrands against $M_q$ are dominated by a fixed integrable
Gaussian tail. Dominated convergence proves weak continuity,
including continuity of the positive denominator. Thus the family
is a measurable function of one random measure and its joint law
is determined by that measure's law. At $t=t_0$, expansion of the
square leaves the tilt $e^{hx/t_0}$ and a scalar that cancels.
The recentering is exactly \eqref{eq:intro-centred-tilt}, with $r=h/t_0$,
and Theorem~\ref{toda:global} identifies its Jacobi evolution.
\end{proof}

This corollary closes the joint-window identification question.
It does not assert independence between windows, or provide closed
correlation formulas at arbitrary separation. Width changes are
given by \eqref{eq:all-window-reweighting}; the Toda evolution
keeps the width fixed.

\section{Local geometry of the limiting real zeros}
\label{sec:real-zero-geometry}

The Jacobi identification gives two local statistics. The pair density
counts two nearby zeros; the typical-zero law describes the environment
selected by one counted zero. The pair calculation needs an integrable
bound before its small-separation limit can pass through the
environmental expectation. The typical-zero calculation needs a
stationary environment marking. Both are supplied below. The parameter
$t>0$ in this section is the Gaussian-window parameter of
\eqref{eq:ward-gibbs}. Let $J_t$ have the independent entries
\eqref{jacobi:critical-entries}, and put
\[
 F_t(z)=\langle\xi,e^{zJ_t}e_0\rangle.
\]
This is the entire Gaussian series of
Corollary~\ref{jacobi:field}. The construction for arbitrary $t$
also follows by
$J_t\overset d=\sqrt{2t}\,J_{1/2}$. Thus its real-zero process
$\mathcal Z_t$ is a deterministic dilation of the stationary
process at $t=1/2$. It is almost surely simple. All pair densities
below count ordered pairs of distinct zeros.

\subsection{Stationary local coordinates}
\label{geom:local-coordinates}

The following coordinates specify the environment marking used
throughout the section. At $t=1/2$, take the canonical measure $M$
and its conditional real Gaussian white noise $W_M$, and write
\begin{equation}\label{geom:physical-field}
 \mathcal H(x)=\int_\R e^{-(u-x)^2/2}W_M(du).
\end{equation}
The positive random scalar relating this representative to the
field of Theorem~\ref{thm:main-process} does not change its zeros.
For each real $x$, define
\begin{equation}\label{geom:local-window}
 Z_x=\int_\R e^{-(u-x)^2}M(du),\qquad
 \nu_x(dv)=Z_x^{-1}e^{-v^2}M(x+dv).
\end{equation}
Let $p_{k,x}$ be the positive-leading orthonormal polynomials of
$\nu_x$, let $J_x$ be its Jacobi matrix, and set
\begin{equation}\label{geom:local-noise}
 \eta_k(x)=Z_x^{-1/2}\int_\R
       e^{-(u-x)^2/2}p_{k,x}(u-x)W_M(du).
\end{equation}
The growth bound \eqref{eq:growth} justifies every Gaussian-weighted
moment and its derivatives. Full support makes all Gram
determinants positive. Hence the recurrence coefficients are locally
real analytic in $x$. Each $\eta_k(x)$ is a finite linear
combination of derivatives of $\mathcal H(x)$ with locally real
analytic coefficients, divided by $\sqrt{Z_x}$, and has a locally
real analytic version.

Conditional on $M$, the coordinates in \eqref{geom:local-noise} at
a prescribed $x$ are independent $N(0,1)$ variables. Their conditional
law does not depend on $M$, so they are independent of $J_x$.
For each prescribed $x$, the spectral expansion gives, as an
identity of real entire functions,
\begin{equation}\label{geom:local-field}
 \mathcal H(x+z)=\sqrt{Z_x}\,e^{-z^2/2}
       \langle\eta(x),e^{zJ_x}e_0\rangle.
\end{equation}
For instance, expand $e^{zv}$ in the orthonormal-polynomial basis
of $L^2(\nu_x)$ and use the conditional Gaussian isometry.
Gaussian-weighted moment bounds justify the expansion on compact
sets exactly as in the proof of Corollary~\ref{jacobi:field}.

The marks $(J_x,\eta(x))$ are unchanged by
$(M,W_M)\mapsto(cM,\sqrt c\,W_M)$ for $c>0$. Projective translation
invariance of $M$, together with the conditional white-noise
covariance, therefore makes the zero process and these local marks
jointly stationary. This applies to their finite-dimensional laws
at arbitrary finite sets of locations. In particular,
Theorem~\ref{jacobi:critical-measure} gives the same independent
Jacobi law at each prescribed $x$.

For general $t$, dilate the field location by $\sqrt{2t}$ and
multiply every local Jacobi entry by $\sqrt{2t}$. This defines a
stationary marking $J_{t,x}$ of $\mathcal Z_t$, with
$J_{t,0}\overset d=J_t$. In spectral coordinates this is equivalently
the tilt $e^{2xu}\mu_{J_t}(du)$ followed by recentering $u$ by
$2tx$. At $t=1/2$ it is precisely \eqref{geom:local-window}.

\subsection{The pair density at small separation}

\begin{theorem}[Exact real-zero repulsion]\label{geom:repulsion}
The intensity of $\mathcal Z_t$ is
\begin{equation}\label{geom:intensity}
 \rho_t=\frac{\sqrt t}{2\sqrt\pi}.
\end{equation}
Its second factorial measure has a stationary density
$\rho_{2,t}(y-x)$: for every nonnegative compactly supported
Borel function $\varphi$,
\[
 \E\sum_{\substack{x,y\in\mathcal Z_t\\x\ne y}}\varphi(x,y)
 =\int_{\R^2}\varphi(x,y)\rho_{2,t}(y-x)\,dx\,dy.
\]
A version of this density is continuous at every sufficiently
small nonzero separation and satisfies
\begin{equation}\label{geom:raw-repulsion}
 \rho_{2,t}(h)=\frac{t^{3/2}}{8\sqrt\pi}|h|
                  +o_t(|h|),\qquad h\longrightarrow0.
\end{equation}
After unfolding to intensity one,
\begin{equation}\label{geom:unfolded-repulsion}
 g(s):=\rho_t^{-2}\rho_{2,t}(s/\rho_t)
       =\pi|s|+o(|s|).
\end{equation}
At $t=1/2$, the coefficient in \eqref{geom:raw-repulsion} is
$1/(16\sqrt{2\pi})$.
\end{theorem}

\begin{proof}
Throughout the conditional calculation, fix a realisation $J=J_t$
with the properties of Lemma~\ref{jacobi:operator}, and write
$F(z)=\langle\xi,e^{zJ}e_0\rangle$.
At the origin,
\[
 F(0)=\xi_0,\qquad F'(0)=a_0\xi_0+b_1\xi_1.
\]
The conditional one-point Rice intensity is therefore $b_1/\pi$.
Averaging and using stationarity gives \eqref{geom:intensity},
since $\E b_1=\sqrt t\,\Gamma(3/2)$.

\paragraph{The conditional two-point calculation.}
For real $h\ne0$, let
\[
 v(h)=e^{hJ}e_0,\qquad
 u(h)=P_0v(h),
\]
where $P_0$ projects onto $e_0^\perp$. Let $P_h$ project onto
$\operatorname{span}\{e_0,v(h)\}^{\perp}$.
All needed value and derivative vectors are well defined by the
entire-vector estimates. They are nondegenerate: in spectral
coordinates a linear relation among
$e_0,Je_0,e^{hJ}e_0,Je^{hJ}e_0$ would make
\[
 (A+Bx)+(C+Dx)e^{hx}
\]
vanish on the infinite support of $\mu_J$. A nonzero function of
this form has at most three real zeros. Indeed, its second
derivative is an exponential times a linear polynomial; Rolle's
theorem applies, with the linear case treated separately.
Thus the covariance of the two values and two derivatives is
nonsingular. Analyticity and the one-point nondegeneracy also give
almost surely simple real zeros.

The Gaussian Rice formula
\cite[Chapter~3, Theorem~3.2]{AzaisWschebor2009} applies
conditionally on $J$. The determinant of the two-value covariance
is $\|u(h)\|^2$. After conditioning both values to be zero, the
derivative vectors are
\begin{equation}\label{geom:residual-vectors}
 P_hJe_0=b_1P_he_1,\qquad
 P_hJe^{hJ}e_0=b_1P_he^{hJ}e_1.
\end{equation}
The second equality uses commutation with the exponential and
$P_hv(h)=0$. Consequently the conditional ordered-pair density is
\begin{equation}\label{geom:conditional-rice}
 \rho_{2,J}(0,h)=
 \frac{b_1^2}{2\pi\|u(h)\|}
 \E_\xi\left[
   |\langle\xi,P_he_1\rangle
     \langle\xi,P_he^{hJ}e_1\rangle|
 \right].
\end{equation}
Conditional Rice and Tonelli's theorem give the annealed
factorial measure, initially allowing infinite values.
The local coordinates \eqref{geom:local-field} and their joint
stationarity show that
$\rho_{2,t}(h)=\E\rho_{2,J}(0,h)$ is a stationary version
of its density.

Taylor expansion in $\ell^2$ gives
\[
 \frac{u(h)}{b_1h}
 =e_1+\frac h2\bigl((a_0+a_1)e_1+b_2e_2\bigr)+O_J(h^2).
\]
Here and below $O_J$ denotes a norm bound with a finite constant
depending on the fixed realisation and $t$. Taking the orthogonal
projection perpendicular to this vector gives
\begin{align}
 P_he_1&=-\frac{hb_2}{2}e_2+O_J(h^2),\notag\\
 P_he^{hJ}e_1&=\frac{hb_2}{2}e_2+O_J(h^2),\qquad
 \frac{\|u(h)\|}{b_1|h|}\longrightarrow1.
 \label{geom:projection-expansion}
\end{align}
After division by $h$, the two Gaussian variables in
\eqref{geom:conditional-rice} converge in conditional $L^2$ to
$-b_2\xi_2/2$ and $b_2\xi_2/2$, respectively. Cauchy--Schwarz
then gives convergence of their expected absolute product. Hence
\begin{equation}\label{geom:conditional-slope}
 \lim_{h\to0}\frac{\rho_{2,J}(0,h)}{|h|}
             =\frac{b_1b_2^2}{8\pi}.
\end{equation}

\paragraph{Uniform integrability near the diagonal.}
Define
\[
 \mathcal C=\max\left(
  1,\sup_{k\ge0}\frac{|a_k|}{\sqrt{k+1}},
  \sup_{k\ge1}\frac{b_k}{\sqrt k}\right),\qquad K=3\mathcal C.
\]
For $r\ge\max(1,\sqrt{2t\log4})$, the Gaussian tail bound and
the gamma moment-generating function give
\begin{align*}
 \Pp(\mathcal C>r)
 &\le\sum_{k\ge0}2e^{-r^2(k+1)/(2t)}
       +\sum_{k\ge1}2^ke^{-r^2k/(2t)}\\
 &\le 8e^{-r^2/(2t)}.
\end{align*}
For the second sum, exponential Markov was applied to $b_k^2$
at parameter $1/(2t)$. In particular,
\begin{equation}\label{geom:entry-exponential-moment}
 \E e^{\eta K^2}<\infty\qquad
                  \left(0\le\eta<\frac1{18t}\right).
\end{equation}

The band-matrix estimate, valid also for every finite truncation,
is
\begin{equation}\label{geom:power-bound}
 \|J^ne_r\|\le K^n
       \sqrt{\frac{(n+r+1)!}{(r+1)!}},\qquad n,r\ge0.
\end{equation}
For $h\ge0$ put
\[
 M_0(h)=\sup_{0\le s\le h}\|e^{sJ}e_1\|,\qquad
 M_1(h)=\sup_{0\le s\le h}\|Je^{sJ}e_1\|.
\]
Cauchy--Schwarz in the exponential series, with weights $2^{-n}$,
gives
\begin{align}
 M_0(h)&\le 2(1+K^2h^2)e^{K^2h^2},\notag\\
 M_1(h)&\le 2\sqrt3\,K(1+K^2h^2)^{3/2}e^{K^2h^2}.
 \label{geom:exponential-vector-bounds}
\end{align}
Explicitly, writing $x=Kh$, the squared series bounds are
$e^{2x^2}(2+8x^2+4x^4)$ and
$K^2e^{2x^2}(6+36x^2+36x^4+8x^6)$, respectively.

For $h>0$, the Dyson expansion of a finite Jacobi exponential
has nonnegative entries term by term when expanded about its
diagonal part. Retaining the term with one off-diagonal factor
gives
\begin{equation}\label{geom:one-hop-bound}
 \|u(h)\|\ge
 |\langle e_1,e^{hJ}e_0\rangle|
 \ge b_1\int_0^h e^{a_0s+a_1(h-s)}\,ds
 \ge b_1h\,e^{-h(|a_0|+|a_1|)}.
\end{equation}
This remains valid for the infinite operator: each coefficient
of the power series stabilises under finite truncation, and
\eqref{geom:power-bound} dominates the exponential series in
$\ell^2$, uniformly on compact $h$-intervals. The finite
exponential vectors therefore converge to the infinite one.

Set $w(h)=u(h)/b_1$. Since
$v'=a_0v+b_1e^{hJ}e_1$, variation of constants yields
\[
 \frac{w(h)}h=\frac1h\int_0^h
         e^{a_0(h-s)}P_0e^{sJ}e_1\,ds.
\]
With
\[
 R(h)=e^{|a_0|h}\bigl(|a_0|M_0(h)+M_1(h)\bigr),
\]
it follows that
\[
 \|w(h)/h-e_1\|\le hR(h),\qquad
 \|P_he_1\|\le hR(h),\qquad
 \|P_he^{hJ}e_1\|\le2hR(h).
\]
The first bound follows by subtracting $e_1$ under the integral;
the second uses $P_hw(h)=0$, and the third follows by integrating
$Je^{sJ}e_1$. Applying Cauchy--Schwarz to
\eqref{geom:conditional-rice} and then \eqref{geom:one-hop-bound}
gives
\[
 \frac{\rho_{2,J}(0,h)}h
 \le\frac{b_1}{\pi}e^{h(|a_0|+|a_1|)}R(h)^2.
\]
Consequently, for $0<h\le h_0$,
\begin{equation}\label{geom:domination}
 \frac{\rho_{2,J}(0,h)}h
 \le c_0K^3(1+K^2h_0^2)^3
          e^{3Kh_0+2K^2h_0^2},
\end{equation}
where $c_0$ is a universal finite constant. Take
$h_0=1/(12\sqrt t)$. Young's inequality gives
\[
 3Kh_0+2K^2h_0^2\le\frac{K^2}{36t}+\frac98.
\]
Thus \eqref{geom:entry-exponential-moment} makes the right side of
\eqref{geom:domination} integrable. Both residual derivatives in
\eqref{geom:residual-vectors} carry $b_1$; the bound requires no
negative moment of this edge.

Dominated convergence now applies to \eqref{geom:conditional-slope}.
Independence gives
\[
 \E\frac{b_1b_2^2}{8\pi}
 =\frac{(\sqrt t\,\Gamma(3/2))(2t)}{8\pi}
 =\frac{t^{3/2}}{8\sqrt\pi}.
\]
Negative separations follow as well: if
$De_k=(-1)^ke_k$, then $D(-J)D$ has the same law as $J$.
The same domination gives continuity of the averaged density
for $0<|h|<h_0$. It also proves finiteness of the second moment
of the zero count on intervals shorter than $h_0$. Covering any
compact interval by finitely many such intervals and using
Cauchy--Schwarz proves local finiteness of the full second
factorial measure.
This establishes \eqref{geom:raw-repulsion}. Finally, the
change of variables to unit intensity divides its coefficient by
$\rho_t^3$, giving
\[
 \frac{t^{3/2}/(8\sqrt\pi)}
      {(\sqrt t/(2\sqrt\pi))^3}=\pi.
\]
This proves \eqref{geom:unfolded-repulsion}.
\end{proof}

\begin{corollary}[Gaussian control]\label{geom:gaussian-control}
For the deterministic Hermite Jacobi matrix
$a_k=0$, $b_k^2=kt$, the corresponding real Gaussian entire field
has unfolded pair density
\begin{equation}\label{geom:gaussian-repulsion}
 g_{\mathrm G}(s)=\frac{\pi^2}{4}|s|+o(|s|).
\end{equation}
\end{corollary}

\begin{proof}
Its spectral measure at $e_0$ is $N(0,t)$, so the bilinear
covariance is $e^{t(z+w)^2/2}$. Multiplying by a nonvanishing
Gaussian factor gives the usual real Gaussian entire field with
covariance $e^{tzw}$. On the real axis, its variance-normalised
covariance is $e^{-t(x-y)^2/2}$, so its real zeros are stationary;
their intensity is $\sqrt t/\pi$. The conditional calculation
\eqref{geom:conditional-slope} applies to this fixed matrix,
with no environmental expectation limit. Its coefficient is
$b_1b_2^2/(8\pi)=t^{3/2}/(4\pi)$.
Division by $(\sqrt t/\pi)^3$ proves
\eqref{geom:gaussian-repulsion}.
\end{proof}

Thus matching the mean spacing preserves a distinction in the
short-distance geometry: the critical pair density is asymptotically
$4/\pi$ times that of this Gaussian control.

\subsection{The environment at a typical real zero}

For the stationary marking in Section~\ref{geom:local-coordinates},
define the zero-Palm expectation $\E_t^0$ by
\begin{equation}\label{geom:palm-definition}
 \E\sum_{x\in\mathcal Z_t\cap I}g(J_{t,x})
       =|I|\rho_t\,\E_t^0 g(J_t)
\end{equation}
for bounded Borel functions $g$ of the Jacobi entries and bounded
intervals $I$. This is sampling by the zero-counting measure.

\begin{theorem}[The typical-zero environment]\label{geom:palm}
The zero-Palm law of the Jacobi environment is
\begin{equation}\label{geom:palm-bias}
 \E_t^0g(J_t)=\frac{\E[b_1g(J_t)]}{\E b_1}.
\end{equation}
Under this law all entries remain mutually independent, with
\begin{equation}\label{geom:palm-entries}
 a_k\sim N(0,t)\quad(k\ge0),\qquad
 b_1^2\sim t\operatorname{Gamma}(3/2,1),\qquad
 b_k^2\sim t\operatorname{Gamma}(k,1)\quad(k\ge2).
\end{equation}
In particular, at $t=1/2$, the variance variable $V=2b_1^2$
has $\operatorname{Gamma}(3/2,1)$ law at a typical real zero,
whereas its ordinary-point law is $\operatorname{Exp}(1)$.
\end{theorem}

\begin{proof}
It suffices first to work at $t=1/2$. The local coordinates give
\[
 \mathcal H(x)=\sqrt{Z_x}\eta_0(x),\qquad
 \mathcal H'(x)=\sqrt{Z_x}
    \bigl(a_0(x)\eta_0(x)+b_1(x)\eta_1(x)\bigr).
\]
Conditional on $M$, the value density at zero is
$(2\pi Z_x)^{-1/2}$, while the conditional mean absolute derivative
given that value is zero equals
$\sqrt{Z_x}b_1(x)\sqrt{2/\pi}$.
Their product is $b_1(x)/\pi$. Thus the random normalising mass
cancels exactly.

The weighted Rice formula
\cite[Chapter~3, Section~2]{AzaisWschebor2009}, first applied to
bounded continuous functions of finitely many mark coordinates,
gives
\[
 \E\left[
   \sum_{\mathcal H(x)=0,\ x\in I}g(J_x)\,\middle|\,M
 \right]
 =\frac1\pi\int_I g(J_x)b_1(x)\,dx.
\]
The conditional Gaussian paths are analytic and nondegenerate;
the marks are continuous by their construction above.
Averaging, using joint stationarity, and comparing with
\eqref{geom:palm-definition} proves \eqref{geom:palm-bias}
for these $g$. A monotone-class argument extends the identity
to all bounded Borel functions of the countable entry sequence.
The field dilation defining the marks for general $t$ multiplies
both counting intensities by the same deterministic factor,
so the formula holds for every $t>0$.

The ordinary entry law is a product law, and its Radon--Nikodym
factor in \eqref{geom:palm-bias} depends only on $b_1$.
Writing $X=b_1^2/t$, its ordinary density is $e^{-x}$ on
$(0,\infty)$. Weighting by $\sqrt x$ and normalising gives
$x^{1/2}e^{-x}/\Gamma(3/2)$. Every other factor of the product
law is unchanged, proving \eqref{geom:palm-entries}.
\end{proof}

These theorems concern the limiting field itself. Convergence of
finite-CUE pair correlations requires additional product-count
estimates. A nearest-neighbour gap asymptotic also requires
information beyond a two-point density. No such transfer or gap
claim is used here.

\subsection{The stationary Jacobi family at general $q$}
\label{geomq:subsection}
The invariant spectral flow gives stationary real-zero processes beyond the
range in which a chaos identification has been made. Fix $q,t>0$, let $J$
have the independent entries in~\eqref{jacobi:general-entries}, and let
$\xi_k$ be independent standard real Gaussians, independent of $J$. Put
\[
 F_{q,t}(z)=\langle\xi,e^{zJ}e_0\rangle,\qquad
 c(q)=\sqrt q\,\frac{\Gamma(q^{-1}+1/2)}{\Gamma(q^{-1})}.
\]
Lemma~\ref{jacobi:operator} and the proof of Corollary~\ref{jacobi:field}
give absolute locally uniform convergence of this entire Gaussian series.

\begin{theorem}[General-parameter repulsion and typical-zero environment]
\label{geomq:theorem}
The real zeros of $F_{q,t}$ are a stationary simple point process of intensity
\[
 \rho_{q,t}=\frac{\sqrt t\,c(q)}\pi.
\]
Their ordered second factorial measure has a stationary density, with a
version continuous at every sufficiently small nonzero separation, and
\[
 \rho_{2,q,t}(h)=\frac{t^{3/2}c(q)}{4\pi}|h|+o_{q,t}(|h|).
\]
After unfolding to intensity one,
\begin{equation}\label{geomq:unfolded}
 g_q(s)=\frac{\pi^2}{4c(q)^2}|s|+o_q(|s|).
\end{equation}
For the recentered local Jacobi marking, the zero-Palm expectation is
\begin{equation}\label{geomq:palm}
 \E^0f(J)=\frac{\E[b_1f(J)]}{\E b_1}.
\end{equation}
All entries remain mutually independent under this law; only the first
edge changes, with
$B_1/(qt)\sim\operatorname{Gamma}(q^{-1}+1/2,1)$.
\end{theorem}

\begin{proof}
\emph{Joint stationarity of the field zeros and marks.}
Let $\mu$ be the spectral probability measure of $J$ at $e_0$, and let
$W_\mu$ be real Gaussian white noise with control measure $\mu$. The
spectral representation gives $F(z)=\int e^{zu}W_\mu(du)$. For real $r$,
define
\[
 Z(r)=\int e^{ru}\mu(du),\qquad
 \mu_r(A)=Z(r)^{-1}\int e^{ru}\mathbf1_A(u-tr)\mu(du),
\]
\[
 W_r(A)=Z(r)^{-1/2}\int e^{ru/2}\mathbf1_A(u-tr)W_\mu(du).
\]
The spectral Gaussian exponential moment makes these expressions finite
for all $r$. Conditional on $\mu$, $W_r$ has control measure $\mu_r$.
The inverse transformation recovers $\mu$ from $\mu_r$, so the same
conditional statement holds given $\mu_r$. Theorem~\ref{toda:global}
gives finite-time invariance of the recentered spectral flow, making
the joint law of $(\mu_r,W_r)$
independent of $r$.

These transformations compose by addition: indeed
$Z_{\mu_r}(s)=e^{-trs}Z(r+s)/Z(r)$, and this identity cancels the
normalising factors in the composed noise transformation. If $J_x$ is
the Jacobi matrix of $\mu_{2x}$ and $\eta(x)$ are the orthonormal
coordinates of $W_{2x}$, then
\begin{equation}\label{geomq:local-field}
 F(x+z)=\sqrt{Z(2x)}e^{2txz}
               \langle\eta(x),e^{zJ_x}e_0\rangle.
\end{equation}
The prefactors have no zeros. The composition rule proves joint
stationarity of the zeros and their marks at every finite set of locations.
At each prescribed location the noise coordinates are independent standard
Gaussians, independent of $J_x$. Gaussian exponential moments allow all
derivatives of tilted moments on compact centre intervals. Positive Gram
determinants then give locally real analytic Jacobi marks. This argument
does not require a chaos measure.

\emph{The environmental bound.}
Set
\[
 C=\max\left(1,\sup_{k\ge0}\frac{|a_k|}{\sqrt{k+1}},
                  \sup_{k\ge1}\frac{b_k}{\sqrt k}\right),\qquad K=3C,
 \qquad R_*=\max\{1,\sqrt{4t\log2},\sqrt{4qt\log2}\}.
\]
For $r\ge R_*$, Gaussian tails and the gamma moment-generating function give
\begin{align*}
 \Pp(C>r)&\le2\sum_{k\ge0}e^{-r^2(k+1)/(2qt)}
       +\sum_{k\ge1}2^{k/q}e^{-r^2k/(2qt)}\\
 &\le4e^{-r^2/(4qt)}.
\end{align*}
For the last inequality set $w=e^{-r^2/(4qt)}\le1/2$.
The first sum is $2w^2/(1-w^2)$ and the second is at most $w/(1-w)$,
using $r^2\ge4t\log2$. Hence
\begin{equation}\label{geomq:entry-tail}
 \E e^{\eta K^2}<\infty\qquad(0\le\eta<(36qt)^{-1}).
\end{equation}

The deterministic conditional calculations in the proof of
Theorem~\ref{geom:repulsion} apply without alteration. Every edge is positive,
so the spectral support is infinite. A nonzero function
$(A+Bu)+(C+Du)e^{hu}$ has at most three real zeros. Thus the conditional
two-value/two-derivative covariance is nonsingular for $h\ne0$, even for
an atomic spectral measure. Entire paths and one-point nondegeneracy give
simplicity. Both conditioned derivative vectors in
\eqref{geom:residual-vectors} retain the exact factor $b_1$, giving
\[
 \lim_{h\to0}\frac{\rho_{2,J}(0,h)}{|h|}=\frac{b_1b_2^2}{8\pi}.
\]
The finite-truncation power bound~\eqref{geom:power-bound}, the nonnegative
Dyson expansion, and the variation-of-constants argument remain valid for
the present entries. Therefore~\eqref{geom:domination} holds with this $K$:
\[
 \sup_{0<h\le h_0}\frac{\rho_{2,J}(0,h)}h
 \le c_0K^3(1+K^2h_0^2)^3e^{3Kh_0+2K^2h_0^2}.
\]
No inverse moment of $b_1$ occurs. Choose $h_0=(24\sqrt{qt})^{-1}$.
Young's inequality gives
\[
 3Kh_0+2K^2h_0^2\le\frac{K^2}{96qt}+\frac9{16}.
\]
Equation~\eqref{geomq:entry-tail} absorbs the polynomial factor, since
$1/(96qt)<1/(36qt)$. Thus dominated convergence applies for every fixed
$q,t>0$. Alternating-sign conjugation of $-J$ treats negative separations.
The same bound gives continuity at small nonzero separations and finite
count second moments on short intervals. Finite covering and
Cauchy--Schwarz give local finiteness of the full second factorial measure.

Finally, $\E b_1=\sqrt t\,c(q)$ and $\E b_2^2=2t$.
One-point Rice gives the stated intensity; independence and the conditional
slope give the pair coefficient $t^{3/2}c(q)/(4\pi)$. Division by the cube
of the intensity proves~\eqref{geomq:unfolded}. Since
$J_{q,t}\overset d=\sqrt t\,J_{q,1}$, unfolding removes the width
parameter $t$ from the zero-process law.
Weighted Rice with the stationary marking~\eqref{geomq:local-field} gives
\eqref{geomq:palm}, first for bounded continuous functions of finitely many
coordinates, then for all bounded Borel tests by a monotone-class argument.
The density factor depends only on $b_1$. It changes the gamma shape of
$B_1/(qt)$ from $q^{-1}$ to $q^{-1}+1/2$ and leaves all other factors of the
independent entry law unchanged.
\end{proof}

At $q=1$, the unfolded coefficient is $\pi$.
As $q\downarrow0$, it tends to $\pi^2/4$, the deterministic Hermite Gaussian
value. These assertions concern the stationary zero processes of the
Jacobi Gaussian fields.
No general-$\beta$ CUE heat limit, finite-CUE pair-density convergence, or
nearest-neighbour gap law follows from this calculation. The Palm
statement concerns the Jacobi environment, not independence of noise
coordinates at a conditioned zero or of marks at different zeros.

\section{The circular critical-chaos model}\label{sec:circular-model}
The circular representation in Section~\ref{sec:circle} gives a periodic
version of the limiting field. Its small-window Rice intensity has the
same constant $c_{\rm crit}$. This result explains the circular
comparison used in Section~\ref{sec:numerics}; the actual Haar-matrix
limit is derived separately from its finite recursion below.

\subsection{The tails in the tangent limit}
Set
\[
 u_s(v)=\frac2s\arctan\frac{sv}{2},\qquad
 a_s(v)=\left(1+\frac{s^2v^2}{4}\right)^{-2}.
\]
Substitute $x=sv/2$ in \eqref{eq:stereo} and use projective dilation
invariance. The Gaussian-weighted circle moment ratios are ratios of
\[
 J_{j,s}=\int u_s(v)^j e^{-u_s(v)^2}a_s(v)M(dv),\qquad j=0,1,2.
\]
If $0<s\le1$ and $|sv/2|\le1$, then $|v|/2\le|u_s(v)|\le|v|$.
Otherwise $\pi/(2s)\le|u_s(v)|\le\pi/s$ and
$a_s(v)\le16/(s^4v^4)$. It follows that
\begin{equation}\label{eq:majorant}
 |u_s(v)|^je^{-u_s(v)^2}a_s(v)
 \le C_j\left[(1+|v|^j)e^{-v^2/4}
       +\mathbf1_{\{|v|>2\}}|v|^{-4}\right].
\end{equation}
This is integrable against almost every $M$ by \eqref{eq:growth}.
Dominated convergence gives
$J_{j,s}\to\int v^je^{-v^2}M(dv)$.
Thus the moment ratios converge with their Gaussian tails included.
This common $M$ couples the separate zoom laws. No almost-sure tangent
limit for a single fixed circle sample is asserted.

\subsection{One Gaussian noise on the circle}
Conditional on $\mu_\circ$, let $W_\mu$ be one real Gaussian noise on $\T$.
Define
\begin{equation}\label{eq:periodic}
 K_s(\theta)=\sum_{k\in\mathbb Z}e^{-(\theta+2\pi k)^2/(2s^2)},\qquad
 F_s^\circ(x)=\int_\T K_s(x-\theta)W_\mu(d\theta).
\end{equation}
The kernel is genuinely periodic. It does not introduce independent noises
for separate images of the circle. Conditional analytic regularity and
simplicity follow as in Theorem~\ref{thm:stationary}: $K_s'/K_s$ is
nonconstant and the measure has full support.
For arguments $x-\theta$, put
\[
 A=\int K_s^2\,d\mu,\quad B=\int K_sK_s'\,d\mu,\quad
 C=\int(K_s')^2\,d\mu,\quad
 V_s^\circ=2s^2\left(\frac CA-\frac{B^2}{A^2}\right).
\]
Rice gives $\rho_s^\circ=\E\sqrt{V_s^\circ}/(\sqrt2\pi s)$.

Let $q_s=K_s'/K_s$. Log-sum-exp differentiation gives
\[
 q_s'(z)=-s^{-2}+s^{-4}\Var_{p_{s,z}}(z+2\pi k)\ge-s^{-2},
\]
where the image weights are proportional to the terms in \eqref{eq:periodic}.
For $h=\log A$ and $\nu(d\theta)=K_s(x-\theta)^2\mu(d\theta)/A$,
\[
 h''=4\Var_\nu(q_s)+2\E_\nu q_s'
 \ge\frac2{s^2}(V_s^\circ-1).
\]
Integrating over a period, then using rotation invariance and Tonelli,
proves the uniform bound
\begin{equation}\label{eq:periodicui}
 \E V_s^\circ\le1\qquad(s>0).
\end{equation}
This is an inequality; the exact line identity need not hold for a
periodised kernel.

\begin{theorem}[Circular model survival law]\label{thm:circle}
For \eqref{eq:periodic} with critical circular chaos,
\begin{equation}\label{eq:circleresult}
 \rho_s^\circ\sim\frac{c_{\rm crit}}{\sqrt2\pi s}
 \quad(s\downarrow0),\qquad c_{\rm crit}=\frac{\sqrt\pi}{2}.
\end{equation}
Equivalently, if $s_N=\sqrt{2\kappa_N}/N\to0$ and
$\kappa_N\to\infty$, the model's expected circle zero count divided by
$N$ equals $(\sqrt\pi+o(1))/(2\sqrt{\kappa_N})$.
\end{theorem}
\begin{proof}
Write $g_s(u)=K_s(su)$. For $0<s\le1$ and $|u|\le\pi/s$, the closest
one or two Gaussian images and a uniformly summable remaining tail give
\[
 |g_s(u)|+|g_s'(u)|\le C(1+|u|)e^{-u^2/2}.
\]
For fixed $u$, $g_s(u)\to e^{-u^2/2}$ and
$g_s'(u)\to-u e^{-u^2/2}$.
After the stereographic substitution, $A,sB,s^2C$, up to one common
scalar, are integrals against $M$ of
\[
 g_s(u_s)^2a_s,\qquad -g_s(u_s)g_s'(u_s)a_s,\qquad
 g_s'(u_s)^2a_s.
\]
They have the integrable majorant \eqref{eq:majorant}, with polynomial
degree two. Dominated convergence therefore gives
$V_s^\circ\Rightarrow 2\Var_\nu Y$ with $\nu$ from
\eqref{eq:constant}. Bound \eqref{eq:periodicui} makes
$\sqrt{V_s^\circ}$ uniformly integrable, proving convergence of the
Rice expectations. Theorem~\ref{thm:exact-critical-constant} gives
$c_{\rm crit}=\sqrt\pi/2$. Multiplying the density by circumference
$2\pi$ and substituting $s_N$ gives the final assertion.
\end{proof}

For the Fourier cutoff $\mu_K=e^{2X_K}\,d\theta$, the deterministic critical
normalisation cancels from all ratios. For each fixed $s>0$, the Fourier
convergence in \cite{JS}, continuity of the three kernel integrals and
\eqref{eq:periodicui} give convergence of expected scaled Rice intensities.
Thus
\begin{equation}\label{eq:iteratedchaos}
 \lim_{s\downarrow0}\lim_{K\to\infty}\E\sqrt{V_{K,s}^\circ}
 =c_{\rm crit}=\frac{\sqrt\pi}{2}.
\end{equation}
This is an iterated-limit theorem; it does not prove every simultaneous
limit with $Ks\to\infty$. The corresponding actual CUE limit is proved
in Theorem~\ref{thm:main-process}. The periodic Gaussian field and the
finite heated CUE polynomial are distinct at finite parameters.
The limiting variance has the exact law
$V\sim\operatorname{Exp}(1)$ by Theorem~\ref{thm:exact-critical-constant}.
The circular comparison transfers its Rice expectation to the
small-window circle model.

\section{Gaussian replacement of the late Szeg\H{o} innovations}
\label{sec:driver}

The actual-CUE argument starts by retaining an initial part of the
Szeg\H{o} recursion and replacing its later independent innovations by
Gaussians. A conditional total-variation estimate transfers bounded
observables between the two experiments. The output polynomial remains
nonlinear; its Gaussian approximation is the separate task of
Section~\ref{sec:cg}. This section also establishes the count and
phase identities used in the later expectation argument.

The actual matrix polynomial has the increasing-degree Szeg\H{o}
representation of \cite[Section~7, equations (7.1)--(7.2)]{NPS},
following \cite{KN}. Start with $\Phi_0^*=\Phi_0=1$ and independent
circular innovations with $|\alpha_j|^2\sim\operatorname{Beta}(1,j+1)$:
\[
 \Phi_{j+1}^*=\Phi_j^*-\alpha_jz\Phi_j,\qquad
 \Phi_{j+1}=z\Phi_j-\bar\alpha_j\Phi_j^*.
\]
For an independent uniform unit-modulus $\eta$,
\begin{equation}\label{eq:actual-cue-representation}
 P_N(z)\ \stackrel{d}=\ \Phi_{N-1}^*(z)-\eta z\Phi_{N-1}(z).
\end{equation}
This finite-$N$ identity preserves the joint law of all coefficients.
Write $M_{m,j}=[z^m]\Phi_j^*(z)$.

The beta-two innovation has density
\[
 f_j(z)=\frac{j+1}{\pi}(1-|z|^2)^j\mathbf1_{|z|<1}.
\]
Fix $1\le K\le N-2$. Retain the innovations before time $K$, replace
$\alpha_j$, $K\le j\le N-2$, by independent proper complex Gaussians
$g_j$ of variances $(j+2)^{-1}$, and retain an independent uniform
terminal phase. Superscript $\mathrm G$ denotes the resulting Gaussian
continuation. Total variation is normalised as
$d_{\mathrm{TV}}(P,Q)=\sup_A|P(A)-Q(A)|$.

\begin{theorem}[Uniform suffix replacement]\label{thm:driver-tv}
Conditionally on the retained prefix, the total-variation distance
between the complete original and Gaussian suffixes is at most
\begin{equation}\label{eq:driver-tv}
 d_{K,N}:=
 \left[\frac12\left(H_{N-1}-H_K-\log\frac{N}{K+1}\right)\right]^{1/2}
 \le\frac1{2\sqrt K},
 \qquad H_n=\sum_{r=1}^n\frac1r.
\end{equation}
The same bound holds after applying any common measurable output rule
to the two experiments, including the polynomial recursion and any
common measurable spatially constant normalisation.
\end{theorem}

\begin{proof}
The variance-matched Gaussian density is
$q_j(z)=(j+2)e^{-(j+2)|z|^2}/\pi$.
The beta law gives
\[
 \E|\alpha_j|^2=\frac1{j+2},\qquad
 \E\log(1-|\alpha_j|^2)=-\frac1{j+1}.
\]
Consequently the relative entropy in the indicated direction is
\begin{equation}\label{eq:driver-singlekl}
 D(f_j\Vert q_j)
 =\frac1{j+1}-\log\left(1+\frac1{j+1}\right).
\end{equation}
Relative entropy adds over independent products. Summing
\eqref{eq:driver-singlekl} for $j=K,\ldots,N-2$ gives
$H_{N-1}-H_K-\log(N/(K+1))$.
For $x\ge0$, $x-\log(1+x)\le x^2/2$, and
$\sum_{r>K}r^{-2}\le1/K$. Thus the total entropy is at most $1/(2K)$.
Pinsker's inequality proves \eqref{eq:driver-tv}.
The suffix is independent of the retained prefix, so the estimate is
conditional and uniform in that prefix. Adding the same independent
terminal phase preserves the bound. Total variation cannot increase
under a common measurable map, proving the output assertion.
\end{proof}

The Gaussian recursion is algebraically defined when a driver lies
outside the unit disk; no conditioning of the Gaussian drivers is used.
The two continuations have identical conditional covariance recursions:
the innovation means, second absolute moments, and pseudomoments match.
In particular the exact coarse covariance formula remains unchanged
under Gaussian replacement. Higher moments need not agree.

\subsection{Expected counts and singular ratio tails}

For $\kappa>0$ use the centred heat weights
\[
 w_m=\exp[-\kappa(m/N-1/2)^2],\qquad
 Q(z)=\sum_{m=0}^{N-1}w_mM_{m,N-1}z^m,
 \qquad H(\theta)=e^{-iN\theta/2}Q(e^{i\theta}).
\]
The full heated polynomial satisfies the terminal-phase identity
\begin{equation}\label{eq:driver-phaseidentity}
 e^{-iN\theta/2}P_{N,\kappa}(e^{i\theta})
 =H(\theta)-\eta\overline{H(\theta)}.
\end{equation}
Here $P_{N,\kappa}=e^{-\kappa/4}P_{N,-\kappa}$ is the centred
polynomial with weights $w_m$; this scalar changes no zero.
The same identity holds for Gaussian continuation. Both full polynomials
have nonzero constant coefficient $w_0$ and leading coefficient
$-\eta w_N$, so their circle-root counts $R_N(\kappa)$ and
$R_N^{\mathrm G}(\kappa)$ lie in $[0,N]$.

\begin{corollary}[Expected survival comparison]\label{cor:driver-count}
For every $\kappa>0$,
\begin{equation}\label{eq:driver-count}
 \left|\sqrt\kappa\frac{\E R_N(\kappa)}N
       -\sqrt\kappa\frac{\E R_N^{\mathrm G}(\kappa)}N\right|
 \le\sqrt\kappa\,d_{K,N}
 \le\frac{\sqrt\kappa}{2\sqrt K}.
\end{equation}
\end{corollary}
\begin{proof}
For a measurable variable taking values in $[0,1]$, the layer-cake
formula bounds the difference of expectations by total variation.
Apply this to the common output $R_N/N$, then use
Theorem~\ref{thm:driver-tv}.
\end{proof}

Define the scaled absolute phase derivative
\begin{equation}\label{eq:driver-ratio}
 s=\frac{\sqrt{2\kappa}}N,\qquad
 Y(\theta)=s\left|\Ima\frac{H'(\theta)}{H(\theta)}\right|.
\end{equation}
The derivative in this formula is angular.

\begin{lemma}[The ratio is defined almost surely]\label{lem:driver-ac}
Under either full driver law, $Q$ almost surely has no unit-circle root.
\end{lemma}
\begin{proof}
The full coefficient law is absolutely continuous on its image under
both driver laws. To see this explicitly, let $A=\Phi_n^*$, let
$B=A^*=\Phi_n$, with reversal taken at degree $n$, and recover
$\alpha_{n-1}=-[z^n]A$. Whenever $|\alpha_{n-1}|\ne1$,
\begin{equation}\label{eq:driver-inverse}
 \Phi_{n-1}^*
 =\frac{A+\alpha_{n-1}B}{1-|\alpha_{n-1}|^2}.
\end{equation}
The numerator's degree-$n$ coefficient vanishes and its constant
coefficient is $1-|\alpha_{n-1}|^2$.
Iterating \eqref{eq:driver-inverse} gives a real-analytic local inverse
to the coefficient map wherever all drivers avoid the unit circle.
That exceptional set is null under both driver laws. A countable cover
by inverse-coordinate neighbourhoods proves absolute continuity on the
coefficient image. This argument allows Gaussian drivers outside the disk.

The nonzero heat multipliers form an invertible real-linear map on
the nonconstant coefficients. For polynomials with a fixed nonzero
constant, the set having a unit-circle root is Lebesgue null: fixing
every coefficient except the linear one forces that complex coefficient
to lie in the image of the circle under a smooth map. This image has
two-dimensional Lebesgue measure zero. The constant-polynomial case is
immediate. Applying Fubini proves the assertion.
\end{proof}

For a polynomial outside the null event in Lemma~\ref{lem:driver-ac},
choose a continuous argument of $H$ on $[0,2\pi]$.
The one-dimensional coarea formula and the uniform terminal phase in
\eqref{eq:driver-phaseidentity} give
\begin{equation}\label{eq:driver-coarea}
 \frac1{2\pi}\int_0^{2\pi}Y(\theta)\,d\theta
 =\frac{s}{2}\E_\eta R_N(\kappa)
 \le\sqrt{\frac\kappa2}.
\end{equation}
The phase level is taken modulo $\pi$, so odd $N$ causes no change.
Nonregular phase values form a null set in the phase average.

\begin{theorem}[Uniform comparison of ratio tails]\label{thm:driver-tails}
For every measurable $h:[0,\infty)\to[0,\infty)$ satisfying $h(y)\le y$,
\begin{equation}\label{eq:driver-tailcomparison}
 \left|\E h(Y(0))-\E h(Y^{\mathrm G}(0))\right|
 \le\sqrt{\frac\kappa2}\,d_{K,N}.
\end{equation}
In particular the estimate holds uniformly over all $B\ge0$ for
$h(y)=y\mathbf1_{y>B}$.
\end{theorem}

\begin{proof}
Consider the spatial functional
\[
 T_h(Q)=\frac1{2\pi}\int_0^{2\pi}h(Y(\theta))\,d\theta.
\]
Define it to be zero on the null exceptional coefficient set.
Equation~\eqref{eq:driver-coarea} bounds it between zero and
$\sqrt{\kappa/2}$. Theorem~\ref{thm:driver-tv} and the bounded
layer-cake estimate therefore bound the difference of its expectations
by the right side of \eqref{eq:driver-tailcomparison}.

Both full driver laws are invariant under
$\alpha_j\mapsto e^{i(j+1)\vartheta}\alpha_j$.
The coefficient $M_{m,N-1}$ is then multiplied by $e^{im\vartheta}$,
so the law of $Y(\theta)$ is independent of $\theta$.
Tonelli gives $\E T_h(Q)=\E h(Y(0))$ under each law.
This proves \eqref{eq:driver-tailcomparison}.
\end{proof}

\begin{corollary}[Equivalence of the iterated integrability problem]
\label{cor:driver-ui}
Suppose $K=K_{N,\kappa}\to\infty$ as $N\to\infty$ for every fixed
$\kappa>0$, with $1\le K\le N-2$. Then
\begin{align*}
 &\lim_{B\to\infty}\limsup_{\kappa\to\infty}\limsup_{N\to\infty}
   \E[Y(0)\mathbf1_{Y(0)>B}]=0
\end{align*}
if and only if the same statement holds for $Y^{\mathrm G}$.
\end{corollary}
\begin{proof}
For each fixed $\kappa,B$, the difference in
\eqref{eq:driver-tailcomparison} tends to zero. Thus the two inner
upper limits agree. Taking the subsequent heat and tail-cutoff limits
proves the equivalence.
\end{proof}

Theorem~\ref{thm:driver-tails} uses a bounded spatial phase-variation
functional. It does not apply total variation directly to an unbounded
pointwise ratio. For simultaneous limits, both
\eqref{eq:driver-count} and \eqref{eq:driver-tailcomparison} tend to
zero whenever $\kappa/K\to0$. The iterated limit needs only the weaker
condition in Corollary~\ref{cor:driver-ui}.
These comparisons prove neither Gaussianity of the output nor the
remaining uniform-integrability assertion. No RH hypothesis is used.

\section{Conditional Gaussian approximation in a central coefficient window}
\label{sec:cg}

The finite recursion first determines the conditional covariance of
central coefficient packets. An ordered-chaos expansion then proves
Gaussian approximation when no small region carries too much of the
packet's weighted prefix mass. The result is uniform over prefixes
satisfying that diffuseness condition. Sections~\ref{sec:loc-diffuseness}
and~\ref{sec:quad-identification} will verify the condition for the
actual random prefix and identify the limiting covariance measure.

Circle integrals in this section use $d\theta/(2\pi)$.
A proper complex Gaussian variable of variance $v$ has independent real
and imaginary parts of variance $v/2$. The bounded--Lipschitz distance
$d_{\mathrm{BL}}$ is taken after identifying $\mathbb C^d$ with
$\mathbb R^{2d}$.

\subsection{The exact conditional covariance}

Use the infinite Szeg\H{o} coupling of \cite[Section~7]{NPS}:
\begin{equation}\label{eq:cg-szego}
 \Phi_{j+1}^*(z)=\Phi_j^*(z)-\alpha_jz\Phi_j(z),\qquad
 \Phi_j(z)=z^j\overline{\Phi_j^*(1/\bar z)},
 \qquad \Phi_0^*=1.
\end{equation}
The independent rotationally invariant variables satisfy
$|\alpha_j|^2\sim\operatorname{Beta}(1,j+1)$.
In particular
$\mathbb E|\alpha_j|^2=(j+2)^{-1}$ and
$\mathbb E\alpha_j^2=0$.
Let $\mathcal F_j=\sigma(\alpha_0,\ldots,\alpha_{j-1})$ and
$M_{m,j}=[z^m]\Phi_j^*(z)$, with out-of-range coefficients set to zero.
Then
\begin{equation}\label{eq:cg-coeffmart}
 M_{m,j+1}-M_{m,j}
 =-\alpha_j\overline{M_{j-m+1,j}}.
\end{equation}

\begin{lemma}[Coarse conditional covariance]\label{lem:cg-covariance}
Fix $0\le K\le N-1$ and define
\[
 \mu_K(d\theta)=\frac{2}{K+2}|\Phi_K^*(e^{i\theta})|^2
                  \frac{d\theta}{2\pi},\qquad
 \widehat\mu_K(r)=\int e^{-ir\theta}\mu_K(d\theta).
\]
For $K+1\le m,l\le N-K-1$,
\begin{equation}\label{eq:cg-exactcov}
 \mathbb E[M_{m,N-1}\overline{M_{l,N-1}}\mid\mathcal F_K]
 =\left(1-\frac{m+l}{2N}\right)\widehat\mu_K(m-l).
\end{equation}
The corresponding conditional means and pseudocovariances are zero.
The measures $\mu_K$ form a positive measure-valued martingale.
These assertions also hold when the innovations after time $K$ are
replaced by independent proper complex Gaussians of variances $(j+2)^{-1}$.
\end{lemma}

\begin{proof}
Condition on $\mathcal F_K$ and put
\[
 x=z\bar w,\quad
 A=\Phi_K^*(z)\overline{\Phi_K^*(w)},\quad
 B=\Phi_K(z)\overline{\Phi_K(w)}.
\]
Write $A_j,B_j$ for the corresponding conditional kernels at degree $j$.
Equation~\eqref{eq:cg-szego} gives
\[
 A_{j+1}=A_j+\frac{x}{j+2}B_j,\qquad
 B_{j+1}=xB_j+\frac1{j+2}A_j.
\]
For $C_n=A_{n-1}+xB_{n-1}$, elimination yields
$C_{n+1}=(1+x)C_n-xC_{n-1}$.
The initial terms are
\[
 C_{K+1}=A+xB,\qquad
 C_{K+2}=(1+x/(K+2))A+(x^2+x/(K+2))B.
\]
It follows that
\[
 C_N=\left(1+\frac{S_{N,K}(x)}{K+2}\right)A
   +\left(x^{N-K}+\frac{S_{N,K}(x)}{K+2}\right)B,
 \quad S_{N,K}(x)=\sum_{r=1}^{N-K-1}x^r.
\]
The identity at $x=1$ follows by polynomial continuity. Telescoping the
first recursion also gives
\[
 N A_{N-1}=(K+1)A+\sum_{n=K+1}^{N-1}C_n.
\]
For $1\le r\le N-K-1$, the coefficients of $x^rA$ and $x^rB$ in this
last expression, after division by $N$, are respectively
\[
 \frac{N-1-K-r}{N(K+2)},\qquad
 \frac{N+1-r}{N(K+2)}.
\]
Extract the coefficient of $z^m\bar w^l$ in the stipulated interior
range. For initial indices $a,b$ with $a-b=m-l$, reversing the indices
in the $B$ term makes the combined numerator
$2N-2m+a-b=2N-m-l$. The diagonal coefficient sum of $A$ is
$\int e^{-i(m-l)\theta}|\Phi_K^*|^2d\theta/(2\pi)$.
This proves \eqref{eq:cg-exactcov}.

Equation~\eqref{eq:cg-coeffmart} makes each coefficient a martingale.
Products of two coefficient martingales are also martingales, since
$\mathbb E\alpha_j^2=0$. Their values at time $K$ vanish for the interior
indices, proving the zero means and pseudocovariances.
At equal circle arguments the kernel recursion gives
\[
 \mathbb E[|\Phi_{K+1}^*|^2\mid\mathcal F_K]
 =\frac{K+3}{K+2}|\Phi_K^*|^2,
\]
which proves the measure-valued martingale assertion.
Only the first two innovation moments and rotational centring were used,
so the Gaussian continuation has the same covariance.
\end{proof}

\subsection{A deterministic diffuseness condition}

An arbitrary complex packet can be reduced to the symmetric packets
below by writing $b=b^++ib^-$, where
\[
 b_m^+=\frac{b_m+\overline{b_{N-m}}}{2},\qquad
 b_m^-=\frac{b_m-\overline{b_{N-m}}}{2i}.
\]
Both satisfy $b_{N-m}^{\pm}=\overline{b_m^{\pm}}$.
This reduction is used for complex evaluations of the real analytic
terminal field.

Fix $0<c<1/2$ and $0<\eta<1/2-c$, and let $K=\lfloor cN\rfloor$.
Condition on an admissible deterministic coarse polynomial
$p=\Phi_K^*$. Consider a fixed number $d$ of packets
\[
 Y_r=\sum_m b_{r,m}M_{m,N-1},\qquad
 B_r(\theta)=\sum_m b_{r,m}e^{-im\theta},
 \quad 1\le r\le d,
\]
whose coefficients are supported in $|m-N/2|\le\eta N$ and satisfy
$b_{r,N-m}=\overline{b_{r,m}}$.
Thus $e^{iN\theta/2}B_r(\theta)$ is real on the real axis.
Assume that not all packets vanish. Define
\begin{align}
 E_p&=\int\sum_{r=1}^d|B_r(\theta)|^2|p(e^{i\theta})|^2
                    \frac{d\theta}{2\pi},\nonumber\\
 A_p&=\frac{2E_p}{K+2},\qquad
 \delta_p=
 \frac{\left\|\sum_{r=1}^d|B_r|^2|p|^2\right\|_\infty}{N E_p}.
 \label{eq:cg-diffuseness}
\end{align}
Let $\Sigma_p$ be the exact conditional complex covariance matrix of
$A_p^{-1/2}(Y_1,\ldots,Y_d)$, as given by
Lemma~\ref{lem:cg-covariance}. Its pseudocovariance is zero.
The reality condition on each centred kernel implies
\begin{equation}\label{eq:cg-trace}
 \mathbb E[|Y_r|^2\mid p]
 =\frac1{K+2}\int |B_r|^2|p|^2\frac{d\theta}{2\pi},
 \qquad \operatorname{tr}\Sigma_p=\frac12.
\end{equation}
Indeed the part of \eqref{eq:cg-exactcov} proportional to
$(m-N/2)+(l-N/2)$ cancels pointwise in the integral: for a real centred
kernel it is a multiple of $G'G-GG'$.

\begin{theorem}[Conditional central Gaussian approximation]
\label{thm:cg-diffuse}
For fixed $c,\eta,d$ as above there is a deterministic function
$\rho_{c,\eta,d}:[0,\infty)\to[0,2]$, tending to zero at zero, such that
\begin{equation}\label{eq:cg-approx}
 d_{\mathrm{BL}}\left(
  \mathcal L(A_p^{-1/2}(Y_1,\ldots,Y_d)\mid p),
  \mathcal N_{\mathbb C}(0,\Sigma_p)\right)
 \le\rho_{c,\eta,d}(\delta_p+N^{-1}).
\end{equation}
The bound is uniform over the coarse polynomial and the packet
coefficients. The Gaussian is proper and may have singular covariance.
For one packet it has complex variance $1/2$.
\end{theorem}

\begin{proof}
The proof first treats Gaussian innovations after time $K$.
The total-variation driver replacement established earlier, with error
$O_c(N^{-1/2})$, returns the result to the original Szeg\H{o} law.
Its constant is independent of the coarse polynomial and the packet.

\paragraph{The ordered chaos expansion.}
Write $g_j$ for independent proper complex Gaussians with
$\mathbb E|g_j|^2=(j+2)^{-1}$. On the circle the continued recursion is
\[
 \Phi_{j+1}^*(e^{i\theta})
 =\Phi_j^*(e^{i\theta})-g_je^{i(j+1)\theta}
                             \overline{\Phi_j^*(e^{i\theta})}.
\]
Its term in homogeneous Gaussian chaos of order $q\ge1$ is
\begin{equation}\label{eq:cg-chaosexpansion}
 (-1)^q p_q(\theta)
 \sum_{N-2\ge j_1>\cdots>j_q\ge K}
  g_{j_1}\bar g_{j_2}g_{j_3}\cdots
  \exp\!\left(i\theta\sum_{a=1}^q(-1)^{a-1}(j_a+1)\right),
\end{equation}
where $p_q=p$ for even $q$ and $p_q=\bar p$ for odd $q$.
Every innovation occurs at most once in each monomial. Distinct ordered
tuples are orthogonal, as are distinct chaos orders. The order-zero term
does not contribute to a central packet, since it has degree at most $K$.

For one packet write $Y=\sum_{q\ge1}Y_q$. Let $E_r$ denote its individual
energy, so $E_r\le E_p$. Its tuple coefficient is a Fourier coefficient
$C_v^{(q)}$ of $B_rp_q$, and Parseval gives
\[
 \sum_v|C_v^{(q)}|^2=E_r.
\]
At a fixed alternating sum, choose the last $q-1$ indices. The first is
then determined. Hence the number of tuples is at most
$(N-K)^{q-1}/(q-1)!$, and
\begin{equation}\label{eq:cg-chaostail}
 \mathbb E|Y_q|^2
 \le\frac{E_r}{K+2}
     \frac{((N-K)/(K+2))^{q-1}}{(q-1)!}.
\end{equation}
Choose a fixed $R_c$ bounding $(N-K)/(K+2)$. Orthogonality yields
\begin{equation}\label{eq:cg-tailuniform}
 A_p^{-1}\mathbb E\left|\sum_{q>Q}Y_q\right|^2
 \le\frac12\sum_{q>Q}\frac{R_c^{q-1}}{(q-1)!}.
\end{equation}
The bound tends to zero as $Q\to\infty$, uniformly in all other data.

\paragraph{Separated innovation bands.}
Partition $\{K,\ldots,N-2\}$ into $L$ consecutive bands of lengths at
most $\lceil(N-K)/L\rceil$. In order $q$, keep only tuples having at most
one index in each band, and call the result $Y_{q,L}$.
For $q\ge3$, a discarded ordered tuple has an adjacent pair in one band.
Choose that pair, its larger index, its difference, and any other $q-3$
indices. The last index is then fixed by the alternating sum.
The resulting count at each sum is at most
$C_q(N^{q-1}/L+N^{q-2})$.
For $q=2$ the difference of the indices must be at least
$(1/2-c-\eta)N-O(1)$: the packet lies beyond the degree-$K$ coarse
polynomial. Such a pair cannot lie in one band when $L$ is sufficiently
large in terms of $c,\eta$. There is no restriction for $q=1$.
Using $K\asymp_cN$ in the variance sum therefore gives
\begin{equation}\label{eq:cg-banderror}
 A_p^{-1}\mathbb E|Y_q-Y_{q,L}|^2
 \le C_{c,q}(L^{-1}+N^{-1}),\qquad q\ge3.
\end{equation}
The errors for $q=1,2$ are zero for all sufficiently large $L$.

Each retained band assignment is an integral
\begin{equation}\label{eq:cg-bandterm}
 F=\int a(\theta)\prod_{a=1}^q
          Z_{I_a}(\theta)^{\varepsilon_a}\frac{d\theta}{2\pi},
 \qquad
 Z_I(\theta)=\sum_{j\in I}g_je^{i(j+1)\theta}.
\end{equation}
The distinct bands $I_a$ give independent Gaussian fields, and
$\varepsilon_a$ alternates between identity and conjugation.
The amplitude is $a=B_rp_q$. For a fixed $q,L$, the number of assignments
is finite and independent of $N$.

\paragraph{The four-cycle bound.}
Summation by parts in a band gives
\begin{equation}\label{eq:cg-bandcov}
 \left|\mathbb E[Z_I(\theta)\overline{Z_I(\phi)}]\right|
 \le C_c h_N(\theta-\phi),\qquad
 h_N(u)=\min\left(1,\frac1{N|\sin(u/2)|}\right).
\end{equation}
To verify this, the weights $(j+2)^{-1}$ have maximum and total variation
at most $C_c/N$, while a partial geometric sum is bounded by
$2/|1-e^{iu}|$. The variance at $u=0$ is bounded by $C_c$.

For a real projection of a fixed-order sum of terms
\eqref{eq:cg-bandterm}, Wick's formula writes the fourth cumulant as a
finite sum of connected diagrams on four vertices. Each vertex has degree
$q$, and no loop occurs: within one term each Gaussian factor belongs to
a distinct band. In a regular loop-free multigraph on four vertices,
opposite-edge multiplicities are equal. If the graph is connected, at
least two of the three opposite-edge pairs occur. Those pairs contain a
cycle through all four vertices. Since $h_N\le1$, every other edge can
be removed in an upper bound.

Set
\[
 M^2=\left\|\sum_{r=1}^d|B_r|^2|p|^2\right\|_\infty.
\]
The amplitude product at four vertices is bounded by $M^2$ times one half
the sum of the squared amplitudes at any two selected vertices.
Integrating the four-cycle after anchoring either selected vertex gives
$h_N^{*4}(0)$, with normalised circle convolution. Young's inequality gives
\begin{equation}\label{eq:cg-cyclebound}
 h_N^{*4}(0)\le\|h_N\|_{4/3}^{4}\le C N^{-3},
\end{equation}
because $\int h_N^{4/3}\le C/N$.
Every squared amplitude has integral at most $E_p$.
Thus, for every fixed real projection of a normalised order-$q$ vector,
\begin{equation}\label{eq:cg-cumulant}
 |\operatorname{cum}_4|
 \le C_{c,q,L,d}\frac{M^2E_p}{N^3A_p^2}
 \le C_{c,q,L,d}\delta_p.
\end{equation}
For $q=1$ the vector is Gaussian already.

\paragraph{Gaussian convergence and uniformity.}
For fixed $Q,L$, the fourth-moment theorem and its vector extension
\cite{NP2005,NN2011} apply to all real and imaginary components in orders
$1,\ldots,Q$. Their variances are uniformly bounded by
\eqref{eq:cg-chaostail}; their fourth cumulants vanish when $\delta_p\to0$.
Along a subsequence on which the covariance matrices converge, the
retained vector therefore converges to a centred Gaussian vector with
that covariance. Zero-variance components tend to zero in $L^2$; they
cause no difficulty. The conclusion also permits singular covariance.

Choose $Q$ so that \eqref{eq:cg-tailuniform} is small, and then choose
$L$ so that \eqref{eq:cg-banderror} is small for $q\le Q$.
These choices are uniform over the coarse polynomial and packet.
The discarded $L^2$ norms control both bounded--Lipschitz distance and
the difference of covariance matrices by Cauchy--Schwarz.
Gaussian laws depend continuously on their covariance matrices, including
at singular matrices. Thus any sequence with $N\to\infty$ and
$\delta_p\to0$ has the asserted Gaussian approximation with the exact
covariance $\Sigma_p$.

This sequential statement is uniform. Otherwise, a sequence of
deterministic counterexamples with $\delta_p+N^{-1}\to0$ would contradict
the preceding argument. Taking the supremum of the distances over
$\delta_p+N^{-1}\le u$ supplies a function tending to zero at zero.
The uniform beta-to-Gaussian driver error can be absorbed into that
function. This proves \eqref{eq:cg-approx}.
\end{proof}

\begin{remark}\label{rem:cg-scope}
Theorem~\ref{thm:cg-diffuse} proves a conditional Gaussian approximation
from an explicit spatial condition. It does not assert that a shrinking
heat window satisfies that condition. For a value and scaled derivative
packet, the required numerator in \eqref{eq:cg-diffuseness} is
$\sup(|G|^2+s^2|G'|^2)|\Phi_K^*|^2$, where
$s=\sqrt{2\kappa}/N$, and the denominator is the corresponding window's
own mass. Global diffuseness on the circle is insufficient for that
statement. The separate local covariance-measure limit, removal of a
compact frequency cutoff, and the logarithmic-derivative expectation
limit are also not consequences of this theorem.
No Riemann-hypothesis assumption enters the argument.
\end{remark}

\section{Local diffuseness for Szeg\H{o} polynomials}
\label{sec:loc-diffuseness}

The conditional Gaussian theorem requires the retained prefix to spread
its local mass across many small cells. This section verifies that
condition at an ordinary observation point. It first identifies the
local shape of the analytic holomorphic-chaos limit, then transfers diffuseness
to finite prefixes through conditional continuation estimates and
returns from interior radii to the circle. The window's own mass supplies
the normalisation throughout.

All angular integrals in this section use $d\theta/(2\pi)$.
Write $p_j=\Phi_j^*$, $q_j=\Phi_j$, and
$\mathcal F_j=\sigma(\alpha_0,\ldots,\alpha_{j-1})$. The increasing-degree
Szeg\H{o} coupling is
\begin{equation}\label{eq:loc-szego}
 \begin{aligned}
 p_{j+1}(z)&=p_j(z)-\alpha_j zq_j(z),\\
 q_{j+1}(z)&=zq_j(z)-\overline{\alpha_j}p_j(z),
 \qquad |\alpha_j|^2\sim\operatorname{Beta}(1,j+1).
 \end{aligned}
\end{equation}
The innovations are independent and circular. In particular
$\mathbb E|\alpha_j|^2=(j+2)^{-1}$. The prefix measure is
\begin{equation}\label{eq:loc-mu}
 \mu_J(d\theta)=\frac{2}{J+2}|p_J(e^{i\theta})|^2\frac{d\theta}{2\pi}.
\end{equation}
The zeros of $q_J$ lie in the open disk, and therefore
\begin{equation}\label{eq:loc-blaschke}
 |q_J(z)|\le |p_J(z)|\quad(|z|\le1).
\end{equation}
The analytic martingale limit $c(z)=\lim_jp_j(z)$ has the marginal law
\begin{equation}\label{eq:loc-hmc}
 c(z)=\exp G(z),\qquad
 G(z)=\sum_{m\ge1}\frac{Z_m}{\sqrt m}z^m,
 \qquad \mathbb E|Z_m|^2=1,\quad\mathbb EZ_m^2=0,
\end{equation}
with independent complex Gaussian coefficients; see \cite{NPS}.
The assertion is about the law of the analytic limit and does not assert
its independence from the prefix.

For $s>0$ let $d(\theta,0)$ denote circle distance and put
\begin{equation}\label{eq:loc-weights}
 W_s(\theta)=\left(1+\frac{d(\theta,0)^2}{s^2}\right)^{-2},\qquad
 A_s(\theta)=s^4|1-e^{-s+i\theta}|^{-4}.
\end{equation}
For $0<s\le1$, these weights are comparable with absolute constants.
Their rescaled profiles converge locally uniformly to
$w(x)=(1+x^2)^{-2}$. Rotating the centre changes none of the arguments.
The local regime is
\begin{equation}\label{eq:loc-regime}
 s=R/J,\qquad J\longrightarrow\infty\text{ first},\qquad
 R\longrightarrow\infty\text{ second}.
\end{equation}
Every convergence in probability below is in this order: for each
$\varepsilon>0$ the corresponding
$\lim_{R\to\infty}\limsup_{J\to\infty}$ probability is zero.

\subsection{A Gaussian ordinary-point shape theorem}

Let $D$ be Gaussian multiplicative chaos at the critical parameter
$\sqrt2$ for the circle log kernel
$-\log|e^{i\phi}-e^{i\psi}|$. Equivalently it is the critical
Wick measure obtained from $\exp(2\operatorname{Re}G)$.
Its deterministic normalising
constant will be irrelevant. This measure is finite, positive,
non-atomic, and has full support almost surely
\cite{DRSV2,JS}. Define the Cayley map and a projective measure on the
line by
\begin{equation}\label{eq:loc-canonical}
 T(x)=\frac{1+ix}{1-ix},\qquad
 \mathcal M(dx)=(1+x^2)^2(T^{-1}_*D)(dx).
\end{equation}
The omitted circle point has zero $D$-mass. In particular
$w\mathcal M=T^{-1}_*D$ is finite and positive. Multiplying
$\mathcal M$ by a positive random scalar has no effect on any projective
statement made here. The measure $D$ agrees with the circular measure
$\mu_\circ$ up to its deterministic normalisation, and the
stereographic identity \eqref{eq:stereo} identifies
$[\mathcal M]=[M]$. Thus this section uses the same canonical
projective line measure as the model theorem.

\begin{theorem}[Gaussian ordinary-point local shape]
\label{thm:loc-gaussian-shape}
Fix $a>0$. Let $s=R/J$ and let $r=r_J\in(0,1)$ satisfy
$J(1-r_J)\to a$. Map angles $\theta\in(-\pi,\pi]$ to $x=\theta/s$.
The probability measure proportional to
\[
 A_s(\theta)|c(re^{i\theta})|^2\,d\theta
\]
converges in law, in the order \eqref{eq:loc-regime}, to
\begin{equation}\label{eq:loc-gaussian-limit}
 \nu^*(dx)=\frac{w(x)\mathcal M(dx)}{\int w\,d\mathcal M}
 =\frac{(T^{-1}_*D)(dx)}{D(\mathbb T)}.
\end{equation}
The same assertion holds with $W_s$ in place of $A_s$. The limit has
positive mass on every nonempty open finite interval and has no atom,
including at infinity in the one-point compactification.
\end{theorem}

\begin{proof}
The tail argument is included because convergence on fixed compact
intervals alone is insufficient here. The covariance of $G$ is
$-\log(1-z\bar w)$. For real $\rho\in(0,1)$, direct subtraction of
this kernel gives the exact equality of centred proper Gaussian
analytic-function laws
\begin{equation}\label{eq:loc-conformal}
 G(z)-G(\rho)\ \stackrel{\mathrm{law}}=
 G\!\left(\varphi_\rho(z)\right),\qquad
 \varphi_\rho(z)=\frac{z-\rho}{1-\rho z}.
\end{equation}
Removing the scalar $c(\rho)$ is legitimate in a normalised measure.
Take $\rho=e^{-s}$ and use the boundary angle
$e^{i\phi}=\varphi_\rho(e^{i\theta})$. Then
\begin{equation}\label{eq:loc-jacobian}
 d\phi=\frac{1-\rho^2}{|1-\rho e^{i\theta}|^2}\,d\theta.
\end{equation}
Moreover
\begin{equation}\label{eq:loc-wick-jacobian}
 |1-\rho e^{i\theta}|^{-4}
 \mathbb E\left|\frac{c(re^{i\theta})}{c(\rho)}\right|^2d\theta
 =B_{r,\rho}(\theta)
 \frac{d\phi}{(1-\rho^2)^2(1-r^2)},
 \quad
 B_{r,\rho}(\theta)=
 \frac{|1-\rho r e^{i\theta}|^2}{|1-\rho e^{i\theta}|^2}.
\end{equation}
The bounds
\begin{equation}\label{eq:loc-bounds-B}
 r^2\le\left(\frac{1+\rho r}{1+\rho}\right)^2
 \le B_{r,\rho}(\theta)
 \le\left(\frac{1-\rho r}{1-\rho}\right)^2
\end{equation}
are elementary. Thus $B_{r,\rho}\to1$ uniformly when first $J\to\infty$
and then $R\to\infty$.

Put $\varepsilon=(1-r)/(1-\rho)$; at fixed $R$ its inner limit is
$a/R$. In the boundary coordinate $v=e^{i\phi}$, the interior curve is
\begin{equation}\label{eq:loc-interior-curve}
 u(v)=\varphi_\rho\!\left(r\varphi_\rho^{-1}(v)\right)
 =\frac{(1-\beta)v-\rho\beta}
 {1+\rho^2\beta+\rho\beta v},\qquad
 \beta=\frac{1-r}{1-\rho^2}.
\end{equation}
Fix a compact arc $K\subset\mathbb T\setminus\{-1\}$ and write
$X_{s,\varepsilon}(v)=\sqrt2\,\Re G(u(v))$.
Formula~\eqref{eq:loc-interior-curve} gives, uniformly on $K$,
$1-|u(v)|^2\asymp_K\varepsilon$ and
$|u(v)-u(v')|\asymp_K|v-v'|$.
Consequently
\[
 |1-u(v)\overline{u(v')}|
 \asymp_K \varepsilon+|v-v'|.
\]
Compare this field with the Poisson approximation
$\widetilde X_\varepsilon(v)=\sqrt2\,\Re G((1-\varepsilon)v)$.
Their covariances are
\[
 C_{s,\varepsilon}(v,v')=-\log|1-u(v)\overline{u(v')}|,
 \qquad
 \widetilde C_\varepsilon(v,v')
 =-\log|1-(1-\varepsilon)^2v\overline{v'}|.
\]
The displayed comparison bounds
$\sup_{K\times K}|C_{s,\varepsilon}-\widetilde C_\varepsilon|$
by a constant depending only on $K$.
For each $\delta>0$, this difference tends uniformly to zero on
$\{(v,v')\in K^2:|v-v'|\ge\delta\}$, since $u(v)\to v$
uniformly on $K$. Both approximating fields are smooth. Applying
\cite[Theorem~1.1]{JS} with the common reference measure
$\sqrt{\log(1/\varepsilon)}\,d\phi$ therefore identifies the
weak limit in law of
\[
 \sqrt{\log(1/\varepsilon)}
 e^{\sqrt2X_{s,\varepsilon}(v)-\mathbb E X_{s,\varepsilon}(v)^2}
 \,d\phi
\]
with the atomless critical circle measure $D$ restricted to $K$.
Here the Poisson reference limit follows from
\cite[Theorems~1.1 and~1.3]{JS}; its covariance has the same bounded
comparison and off-diagonal limit as the Fourier approximation.
These are statements in the prescribed iterated limit. The factor
$B_{r,\rho}$ in \eqref{eq:loc-bounds-B} tends uniformly to one and
therefore leaves the projective limit unchanged.

A uniform fractional-moment bound for the approximations rules out
mass escaping to $-1$. The $L^q$ convergence in
\cite[Theorem~1.3]{JS}, applied to the constant test function, gives
the bound below. The independent constant Gaussian mode used in that
reference factors out and has finite moments of every real order.
At Fourier cutoff $L$, the resulting bound is
\[
 \mathbb E\left(\int
 \left|\exp\!\left(\sum_{m\le L}\frac{Z_m}{\sqrt m}e^{im\phi}\right)
 \right|^2d\phi\right)^q
 \le C_q\left(\frac{L}{\sqrt{\log L}}\right)^q,
 \qquad 0<q<1.
\]
Omitting or restoring a fixed number of initial modes changes the
bound only by a constant. After dividing by the one-point expectation,
this is a uniform $q$-moment bound for the Seneta--Heyde normalisation.
Kahane's inequality transfers the bound to Poisson regularisation and
to regularisation scales lying between two fixed multiples of a given
scale. Indeed, their covariance kernels differ from
$\log(1/(|x-y|\vee\tau))$ by uniformly bounded functions. Adding a
scalar Gaussian on either side supplies the required covariance
ordering and changes the $q$-moment by a bounded factor. In particular,
on a fixed unit interval,
\begin{equation}\label{eq:loc-uniform-q}
 \sup_{0<\tau<1/2}\mathbb E\left[
 \left\{\sqrt{\log(1/\tau)}
 \int e^{\sqrt2X_\tau-\mathbb EX_\tau^2}\,dx\right\}^q
 \right]\le C_q.
\end{equation}
This is a bound for the approximating measures, not merely for their
limit.

Let $h$ be circle distance from $-1$, and continue to assume
$\varepsilon<1/2$. Formula \eqref{eq:loc-interior-curve} gives
\begin{equation}\label{eq:loc-cutoff}
 1-|u(v)|^2\asymp\varepsilon(h^2+s^2).
\end{equation}
The constants are absolute once $s$ is small. The map in
\eqref{eq:loc-interior-curve} is uniformly bi-Lipschitz on the circle.
The identity
\[
 |1-u\bar v|^2=(1-|u|^2)(1-|v|^2)+|u-v|^2
\]
therefore shows that, on an annulus $h\le d(\phi,\pi)\le2h$ with
$h\ge s$, its covariance differs by a bounded function from the
log kernel regularised at scale $\tau=\varepsilon h^2$.
After scaling this annulus to unit length, split off a scalar Gaussian
of variance $\log(1/h)$. Applying \eqref{eq:loc-uniform-q} at cutoff
$\tau/h=\varepsilon h$ proves, for the unnormalised weighted
Seneta--Heyde measure $Q_{s,\varepsilon}$,
\begin{equation}\label{eq:loc-annular-q}
 \mathbb E[Q_{s,\varepsilon}(A_h)^q]
 \le C_q h^{2q-q^2}
 \left(\frac{\log(1/\varepsilon)}
 {\log(1/(\varepsilon h))}\right)^{q/2}
 \le C_q h^{2q-q^2}.
\end{equation}
The power is obtained explicitly from
$h^q\mathbb E[e^{q\sqrt2\Omega-q\mathbb E\Omega^2}]
=h^{2q-q^2}$ when $\mathbb E\Omega^2=\log(1/h)$.
All bounded covariance and Jacobian corrections are absorbed into
$C_q$. For the last cap $h\le s$, use it as one interval of length
$s$ with cutoff comparable to $\varepsilon s^2$; the same proof gives
$C_qs^{2q-q^2}$.

The dyadic series $\sum_{j\ge j_0}2^{-j(2q-q^2)}$ converges.
Together with subadditivity of the $q$th power, this shows uniformly
in $s$ and $\varepsilon<1/2$ that the unnormalised mass near the omitted point
tends to zero in probability as the neighbourhood shrinks. A fixed
compact arc has a positive critical limit, so the same is true after
normalisation. This proves tightness, including the prelimit cap,
before the inner limit is taken.

For fixed $R$, the rescaled analytic Gaussian field has the locally
uniform limit obtained by substituting $s=R/J$ in its covariance.
The preceding tail estimate promotes that convergence to convergence
of the finite weighted measures. As $R\to\infty$, compact-arc
critical convergence and the same tail bound identify their limit as
$D/D(\mathbb T)$. Finally
$\varphi_{e^{-s}}(e^{isx})\to T(x)$ locally uniformly. Equations
\eqref{eq:loc-jacobian}--\eqref{eq:loc-wick-jacobian} prove
\eqref{eq:loc-gaussian-limit}. The ratio $W_s/A_s$ tends locally
uniformly to one, remains bounded above and below, and the tails just
proved are tight. This transfers the assertion to $W_s$.
\end{proof}

\subsection{An adaptive-set continuation inequality}

The next lemma is entirely finite-prefix and does not assume a
positive-CUE-chaos limit.

\begin{lemma}[Exact radial conditional kernel]\label{lem:loc-kernel}
For $|z|,|w|<1$ and $x=z\bar w$,
\begin{equation}\label{eq:loc-kernel}
 \mathbb E[c(z)\overline{c(w)}\mid\mathcal F_J]
 =p_J(z)\overline{p_J(w)}
 +\frac{x\{p_J(z)\overline{p_J(w)}+q_J(z)\overline{q_J(w)}\}}
 {(J+2)(1-x)}.
\end{equation}
Consequently, for $0<r<1$,
\begin{equation}\label{eq:loc-relative-error}
 \mathbb E[|c(re^{i\theta})-p_J(re^{i\theta})|^2\mid\mathcal F_J]
 \le\eta_{J,r}|p_J(re^{i\theta})|^2,
 \quad \eta_{J,r}=\frac{2r^2}{(J+2)(1-r^2)}.
\end{equation}
\end{lemma}

\begin{proof}
The conditional products $p_j(z)\overline{p_j(w)}$ and
$q_j(z)\overline{q_j(w)}$ evolve under the deterministic matrix
\[
 \begin{pmatrix}1&x/(j+2)\\1/(j+2)&x\end{pmatrix}.
\]
The backward coefficients
$a_j=1+x/((j+2)(1-x))$ and
$b_j=x/((j+2)(1-x))$ satisfy
$a_j=a_{j+1}+b_{j+1}/(j+2)$ and
$b_j=xa_{j+1}/(j+2)+xb_{j+1}$. Thus their linear combination
of the two products is a martingale. At fixed interior points,
$p_j\to c$ in $L^2$; the additional terms vanish in $L^1$, by
\eqref{eq:loc-blaschke}. This proves \eqref{eq:loc-kernel}.
The conditional mean of $c$ is $p_J$, so subtracting its squared
modulus on the diagonal and applying \eqref{eq:loc-blaschke} proves
\eqref{eq:loc-relative-error}.
\end{proof}

\begin{lemma}[Adaptive-set transfer]\label{lem:loc-adaptive}
Let $W\ge0$ be $\mathcal F_J$-measurable, and define
\[
 P(B)=\int_BW|p_J(r\cdot)|^2\frac{d\theta}{2\pi},\qquad
 C(B)=\int_BW|c(r\cdot)|^2\frac{d\theta}{2\pi}.
\]
Assume positive finite total masses and $\eta_{J,r}\le1/32$.
For any finite deterministic partition $\mathcal P$,
\begin{equation}\label{eq:loc-cell-transfer}
 \mathbb P\left\{\max_{B\in\mathcal P}\frac{P(B)}{P(\mathbb T)}>u\right\}
 \le2\mathbb P\left\{\max_{B\in\mathcal P}\frac{C(B)}{C(\mathbb T)}>u/32\right\}.
\end{equation}
For every deterministic Borel set $B$ and all sufficiently small
$u>0$, with an absolute upper bound on the allowed $u$,
\begin{equation}\label{eq:loc-lower-transfer}
 \mathbb P\{P(B)/P(\mathbb T)\le u\}
 \le2\mathbb P\{C(B)/C(\mathbb T)\le4\sqrt u\}.
\end{equation}
\end{lemma}

\begin{proof}
Equation \eqref{eq:loc-relative-error} integrates over every
$\mathcal F_J$-measurable set $B$:
\[
 \mathbb E[\|c_r-p_{J,r}\|_{L^2(W1_B)}^2\mid\mathcal F_J]
 \le\eta_{J,r}P(B).
\]
With conditional probability at least $1-4\eta_{J,r}$,
$C(B)\ge P(B)/4$. Also
$\mathbb E[C(\mathbb T)\mid\mathcal F_J]\le
(1+\eta_{J,r})P(\mathbb T)$, so $C(\mathbb T)\le8P(\mathbb T)$
with conditional probability at least $1-(1+\eta_{J,r})/8$.
The intersection has probability greater than $1/2$. On it,
$C(B)/C(\mathbb T)\ge P(B)/(32P(\mathbb T))$.
Choose measurably a partition cell maximising the latter ratio and
condition on its exceeding $u$. This proves
\eqref{eq:loc-cell-transfer} without an additive error term.

For the lower-mass assertion, on the event
$P(B)\le uP(\mathbb T)$, conditional Markov gives
$C(B)\le\sqrt u P(\mathbb T)$ with probability at least
$1-(1+\eta_{J,r})\sqrt u$. The same relative-error estimate on the
whole circle gives $C(\mathbb T)\ge P(\mathbb T)/4$ with probability
at least $1-4\eta_{J,r}$. Their intersection has probability at least
$1/2$ when $u$ is sufficiently small. This proves
\eqref{eq:loc-lower-transfer}.
\end{proof}

\subsection{Returning to the boundary}

\begin{lemma}[Analytic-weight comparison]\label{lem:loc-boundary}
Let $p=p_J$, $0<r,\rho<1$, and
$W(\theta)=|1-\rho e^{i\theta}|^{-4}$. Put
\[
 B(E)=\int_EW|p(e^{i\theta})|^2\frac{d\theta}{2\pi},\qquad
 P(E)=\int_EW|p(re^{i\theta})|^2\frac{d\theta}{2\pi}.
\]
Then
\begin{equation}\label{eq:loc-boundary-comparison}
 B(E)\le r^{-J}P(E),\qquad
 P(\mathbb T)\le D_{r,\rho}B(\mathbb T),\qquad
 D_{r,\rho}=\left(\frac{1-r\rho}{1-\rho}\right)^4.
\end{equation}
In particular
$B(E)/B(\mathbb T)\le r^{-J}D_{r,\rho}P(E)/P(\mathbb T)$.
\end{lemma}

\begin{proof}
Write $p(z)=\prod_{j=1}^J(1-\overline\lambda_jz)$, with
$|\lambda_j|<1$. The identity
$|1-ra|^2-r|1-a|^2=(1-r)(1-r|a|^2)\ge0$
gives $|p(e^{i\theta})|^2\le r^{-J}|p(re^{i\theta})|^2$.
For the other assertion apply Hardy radial contraction to
$h(z)=p(z)/(1-\rho z)^2$, and use
\[
 \frac{|1-r\rho e^{i\theta}|}{|1-\rho e^{i\theta}|}
 \le\frac{1-r\rho}{1-\rho}.
\]
These are precisely the two estimates in
\eqref{eq:loc-boundary-comparison}.
\end{proof}

\begin{theorem}[Ordinary-window diffuseness]
\label{thm:loc-diffuseness}
In the regime \eqref{eq:loc-regime},
\begin{equation}\label{eq:loc-sup-diffuse}
 \frac{\sup_\theta W_s(\theta)|p_J(e^{i\theta})|^2}
 {J\int W_s(\theta)|p_J(e^{i\theta})|^2d\theta/(2\pi)}
 \longrightarrow0\quad\text{in probability}.
\end{equation}
The same statement holds with $A_s$. The associated normalised
boundary measures put a share bounded below in probability on every
fixed nonempty open interval in the coordinate $x=\theta/s$.
\end{theorem}

\begin{proof}
Fix a sufficiently large constant $\delta$, once and for all, and use
$r=e^{-\delta/J}$ and $\rho=e^{-R/J}$. Then
$\eta_{J,r}\to\delta^{-1}$, so Lemma~\ref{lem:loc-adaptive} applies
for large $J$. Also $r^{-J}=e^\delta$ and
$D_{r,\rho}\to(1+\delta/R)^4$ in the inner limit. These factors
are bounded in the outer limit. Partition the circle into arcs with
lengths between $1/(2J)$ and $1/J$.
Theorem~\ref{thm:loc-gaussian-shape} implies that the largest Gaussian
cell share tends to zero. To see this directly, restrict to a compact
line interval using tightness; cover it by finitely many short
intervals whose limiting masses are uniformly small, using
non-atomicity; then use that a partition cell has rescaled length
at most $1/R$. The tail contributes arbitrarily little.
Lemmas~\ref{lem:loc-adaptive} and \ref{lem:loc-boundary} now give
the same conclusion for the actual boundary cell shares. The large
fixed factor $e^\delta$ causes no loss because
\eqref{eq:loc-cell-transfer} has no additive approximation error.

To convert cell shares to a supremum, take
$g(z)=p_J(z)/(1-\rho z)^2$ and $J(1-\rho)\ge8$, one has
\begin{equation}\label{eq:loc-rational-bernstein}
 \max_{|z|=1}|g'(z)|\le CJ\max_{|z|=1}|g(z)|
\end{equation}
with an absolute constant. Here is an elementary proof. For $J\ge2$,
the rational function
\[
 z\longmapsto\frac{p_J(z)}{z^{J-2}(z-\rho)^2}
\]
is bounded and analytic in the exterior disk, including infinity.
Its boundary modulus is $|g|$. The exterior
maximum principle bounds
\[
 |g(z)|\le\|g\|_\infty |z|^{J-2}
 \left|\frac{z-\rho}{1-\rho z}\right|^2
 \quad(1<|z|<1/\rho).
\]
On $|z|\le1+1/(2J)$ the right side is at most $C\|g\|_\infty$.
Inside the disk the usual maximum principle gives the same bound.
Cauchy's estimate on disks of radius $1/(4J)$ proves
\eqref{eq:loc-rational-bernstein}. A maximum of $|g|$ consequently
persists at at least half its size on an arc of length $c/J$.
That arc meets a bounded number of partition cells. Therefore the
left side of \eqref{eq:loc-sup-diffuse}, with $A_s$, is at most a
fixed constant times the largest cell share. Comparability of the
two weights proves \eqref{eq:loc-sup-diffuse} for $W_s$.

It remains to prove the lower-mass assertion. Take finite intervals
$\overline{I_0}\subset I$ in the rescaled coordinate. The Gaussian
limit gives positive mass to $I_0$. Equation
\eqref{eq:loc-lower-transfer} gives lower tightness of the radial
prefix share $P(I_0)/P(\mathbb T)$. For $h=p_J/(1-\rho z)^2$,
subharmonicity gives $|h(r\cdot)|^2\le P_r*|h|^2$, where $P_r$
is the Poisson kernel. Outside $I$, its integral over $I_0$ is bounded
by $C_{I_0,I}\delta/R$. Thus
\[
 P(I_0)\le D_{r,\rho}
 \{B(I)+C_{I_0,I}\delta R^{-1}B(\mathbb T)\}.
\]
Using $P(\mathbb T)\ge r^JB(\mathbb T)$ gives
\begin{equation}\label{eq:loc-positive-local-mass}
 \frac{B(I)}{B(\mathbb T)}\ge
 \frac{r^J}{D_{r,\rho}}\frac{P(I_0)}{P(\mathbb T)}
 -C_{I_0,I}\frac{\delta}{R}.
\end{equation}
This proves the assertion for $A_s$, and comparability proves it for
$W_s$. All constants here depend only on the displayed fixed
intervals and the fixed choice of $\delta$.
\end{proof}

\begin{corollary}[Local packet weights]\label{cor:loc-packets}
Let $V_{J,R}\ge0$ be deterministic weights such that, for all large
$J,R$,
\begin{equation}\label{eq:loc-packet-domination}
 V_{J,R}\le C_VW_s\quad\text{on the circle},\qquad
 V_{J,R}\ge c_VW_s\quad\text{on }\{\theta/s\in I\},
\end{equation}
where $C_V,c_V>0$ and a nonempty bounded interval $I$ are fixed.
Their normalised boundary mass has vanishing maximum $O(J^{-1})$
cell share in the order \eqref{eq:loc-regime}.
If, after unimodular modulation, $V_{J,R}$ is a sum of a fixed
number of squared trigonometric polynomials of bandwidth at most
$C_*J$, then
\[
 \frac{\sup V_{J,R}|p_J|^2}
 {J\int V_{J,R}|p_J|^2d\theta/(2\pi)}\longrightarrow0
 \quad\text{in probability}.
\]
Constants may depend on $C_V,c_V,I,C_*$ and the fixed number of
components, but not on $J$ or $R$.
\end{corollary}

\begin{proof}
Divide the packet normaliser by the $W_s$ normaliser. Its lower
bound is $c_V$ times the $W_s$ share of $I$, which is bounded below
in probability by Theorem~\ref{thm:loc-diffuseness}. Every packet
cell share is at most $C_V$ times the corresponding $W_s$ cell
share divided by this normaliser ratio. This proves the first
assertion. For the second, apply Bernstein's inequality to each
product of a packet component with $p_J$. Its bandwidth is $O(J)$.
At a maximum of the sum of the squared moduli, one component
attains at least the maximum divided by the number of components.
That component persists on an arc of length $c/J$. The resulting
cell-mass lower bound proves the supremum assertion.
\end{proof}

Periodised Schwartz profiles, including the Gaussian value and
derivative profiles on fixed compact sets of complex spatial points,
satisfy \eqref{eq:loc-packet-domination} whenever their limiting
profile is not identically zero. The corollary applies directly to
their finite Fourier packet versions. Passage to a full heat kernel,
when needed, is a separate kernel approximation and is not inferred
from diffuseness alone.

\section{Quadratic concentration and the local covariance measure}
\label{sec:quad-identification}

Diffuseness permits a Gaussian approximation; the covariance still has
to be identified. The finite quadratic estimate below controls weighted
mass fluctuations during a suffix of the actual recursion. Radial
smoothing then connects the boundary prefix to its analytic limit.
Together these estimates identify the ordinary-point critical measure
that supplies the covariance of the limiting field.

This section works with the actual beta-two Szeg\H{o} innovations. Write
$p_j=\Phi_j^*$, $q_j=\Phi_j$, and
$\mathcal F_j=\sigma(\alpha_0,\ldots,\alpha_{j-1})$. Thus
\[
 p_{j+1}(z)=p_j(z)-\alpha_jzq_j(z),\qquad
 q_{j+1}(z)=zq_j(z)-\bar\alpha_jp_j(z),\qquad
 v_j:=\E|\alpha_j|^2=(j+2)^{-1}.
\]
Circle integrals in this section use $d\theta/(2\pi)$. No Gaussian
replacement or RH hypothesis enters the quadratic estimate.

\begin{theorem}[Exact quadratic suffix concentration]
\label{thm:quad-concentration}
Fix $A\ge1$ and integers $1\le J\le M\le AJ$. Conditional on
$\mathcal F_J$, put $p=p_J$. For $0<r\le1$ and a complex
square-integrable weight $W$, set
$S_{M,r}(W)=\int W(\theta)|p_M(re^{i\theta})|^2d\theta/(2\pi)$.
Then
\begin{equation}\label{eq:quad-variance}
 \E\left[\left|S_{M,r}(W)-\E[S_{M,r}(W)\mid\mathcal F_J]\right|^2
              \mathrel\big|\mathcal F_J\right]
 \le \frac{C_A}{J}\int |W(\theta)|^2
                  |p(re^{i\theta})|^4\frac{d\theta}{2\pi}.
\end{equation}
The constant depends only on $A$, uniformly in the radius, coarse
polynomial, and weight. Both $r$ and $W$ may be
$\mathcal F_J$-measurable.
\end{theorem}

\begin{proof}
At $z=re^{i\theta}$ put
$P_j(\theta)=p_j(z)$ and $U_j(\theta)=e^{-ij\theta}q_j(z)$.
For $k=j+1$ the recursion becomes
\begin{equation}\label{eq:quad-gauge}
 P_{j+1}=P_j-\alpha_jr e^{ik\theta}U_j,
 \qquad U_{j+1}=rU_j-\bar\alpha_j e^{-ik\theta}P_j.
\end{equation}
The column $V_j=(|P_j|^2,|U_j|^2,P_j\bar U_j,\bar P_jU_j)^T$
satisfies $V_{j+1}=T_j(\theta)V_j$, where
\begin{equation}\label{eq:quad-transfer}
 T_j(\theta)=\begin{pmatrix}
 1&r^2|\alpha_j|^2&-r\bar\alpha_j e^{-ik\theta}&-r\alpha_j e^{ik\theta}\\
 |\alpha_j|^2&r^2&-r\bar\alpha_j e^{-ik\theta}&-r\alpha_j e^{ik\theta}\\
 -\alpha_j e^{ik\theta}&-r^2\alpha_j e^{ik\theta}&r&r\alpha_j^2e^{2ik\theta}\\
 -\bar\alpha_j e^{-ik\theta}&-r^2\bar\alpha_j e^{-ik\theta}&r\bar\alpha_j^2e^{-2ik\theta}&r
 \end{pmatrix}.
\end{equation}
Its deterministic mean is
\[
 D_j=\begin{pmatrix}
 1&r^2v_j&0&0\\v_j&r^2&0&0\\0&0&r&0\\0&0&0&r
 \end{pmatrix},\qquad \|D_j\|_\infty\le1+v_j,
\]
using the matrix row-sum norm. The remainder is
\begin{equation}\label{eq:quad-types}
 T_j-D_j=\sum_{h=-2}^2\zeta_{j,h}e^{ih(j+1)\theta}B_h(r),
\end{equation}
with $\|B_h(r)\|_\infty\le2$ and
\[
 \zeta_{j,0}=|\alpha_j|^2-v_j,\quad
 \zeta_{j,1}=\alpha_j,\quad\zeta_{j,-1}=\bar\alpha_j,\quad
 \zeta_{j,2}=\alpha_j^2,\quad\zeta_{j,-2}=\bar\alpha_j^2.
\]
Rotational symmetry makes these five centred variables orthogonal in
$L^2$. Their variances satisfy
\begin{equation}\label{eq:quad-typevariances}
 \nu_{j,\pm1}=v_j,\qquad
 \nu_{j,\pm2}=\frac2{(j+2)(j+3)}\le2v_j^2,\qquad
 \nu_{j,0}=\frac{j+1}{(j+2)^2(j+3)}\le v_j^2.
\end{equation}

Expand $T_{M-1}\cdots T_J$ using \eqref{eq:quad-types}. Its order-zero
term is its mean $D_{M-1}\cdots D_J$. Every other term chooses
$J\le j_1<\cdots<j_q<M$ and types $h_1,\ldots,h_q$, and is a
deterministic matrix coefficient times
\[
 \prod_{a=1}^q\zeta_{j_a,h_a}\,
 e^{i\theta\sum_{a=1}^q h_a(j_a+1)}.
\]
The matrix coefficient has norm at most
\[
 2^q\prod_{j=J}^{M-1}(1+v_j)
 =2^q\frac{M+2}{J+2}\le C_A2^q.
\]
Distinct index/type choices are orthogonal: an unmatched index is
removed by centring and independence, and an unmatched type at a shared
index is removed by rotational orthogonality. The covariance of each
centred transfer entry is consequently stationary, with nonnegative
Fourier coefficients equal to sums of squared deterministic coefficients
times products of the variances.

Fix a frequency $n$. For a type string containing a nonzero type, use its
first nonzero position as a pivot. Fixing all other indices makes
$n=\sum_a h_a(j_a+1)$ determine the pivot uniquely, if it is an
admissible integer. Its variance costs at most $2/J$. For the remaining
indices use $\nu_{j,h}\le2v_j$. With
$S=\sum_{j=J}^{M-1}v_j\le1+\log A$, summing over the remaining
$q-1$ ordered indices costs at most $S^{q-1}/(q-1)!$. There are at most
$5^q$ type strings. Their contribution is bounded by
\[
 \frac{C_A}{J}\sum_{q\ge1}\frac{40^qS^{q-1}}{(q-1)!}
 \le\frac{C_A'}J.
\]
All-zero type strings have frequency zero; together they contribute at
most
\[
 C_A\left\{\exp\left(4\sum_{j\ge J}v_j^2\right)-1\right\}
 \le C_A'/J.
\]
Every Fourier coefficient of the covariance of each individual centred
transfer entry is therefore at most $C_A/J$, uniformly in $r$.

The Blaschke property gives
$|U_J(\theta)|=|q_J(re^{i\theta})|\le|p(re^{i\theta})|$.
Each of the four initial coordinates has modulus at most
$|p(re^{i\theta})|^2$. For a centred transfer entry $Z$, Parseval gives
\[
 \E\left|\int b(\theta)Z(\theta)\frac{d\theta}{2\pi}\right|^2
 \le\frac{C_A}{J}\int|b(\theta)|^2\frac{d\theta}{2\pi}.
\]
Apply this to the four amplitudes $W(V_J)_i$, then use
$|\sum_{i=1}^4 x_i|^2\le4\sum_i|x_i|^2$.
\end{proof}

\begin{corollary}[A common positive envelope]\label{cor:quad-envelope}
Suppose $W_0\ge0$, $|W|\le C_WW_0$, and
\[
 I_r=\int W_0|p(r\cdot)|^2\frac{d\theta}{2\pi}>0,
 \qquad
 \delta_r=\frac{\|W_0|p(r\cdot)|^2\|_\infty}{JI_r}.
\]
The left side of \eqref{eq:quad-variance} is at most
$C_A C_W^2\delta_r I_r^2$. Thus diffuseness of one positive envelope
supplies concentration for every fixed finite family of dominated tests.
At $r=1$ this gives relative stability of
$\mu_j(W)=2\int W|p_j|^2d\theta/(2\pi(j+2))$
over every fixed multiplicative interval of degrees.
\end{corollary}

\subsection{Radial continuation and deterministic smoothing}

Let $c(z)=\exp G^{\mathbb C}(z)$ be the analytic HMC limit on the same
coupling. Its marginal analytic-function law is Gaussian HMC; independence
from $\mathcal F_J$ is not asserted.

\begin{lemma}[Exact conditional analytic kernel]\label{lem:quad-kernel}
For $x=z\bar w$ and $|z|,|w|<1$,
\begin{equation}\label{eq:quad-kernel}
 \E[c(z)\overline{c(w)}\mid\mathcal F_J]
 =p_J(z)\overline{p_J(w)}
 +\frac{x\{p_J(z)\overline{p_J(w)}+q_J(z)\overline{q_J(w)}\}}
 {(J+2)(1-x)}.
\end{equation}
At $z=re^{i\theta}$ this implies
\begin{equation}\label{eq:quad-radialtail}
 \E[|c(z)-p_M(z)|^2\mid\mathcal F_M]
 =\frac{r^2(|p_M(z)|^2+|q_M(z)|^2)}{(M+2)(1-r^2)}
 \le\frac{2r^2|p_M(z)|^2}{(M+2)(1-r^2)}.
\end{equation}
\end{lemma}

\begin{proof}
The conditional products $(C_j,D_j)=(p_j(z)\overline{p_j(w)},
q_j(z)\overline{q_j(w)})$ evolve in mean as
$(C_j+xv_jD_j,xD_j+v_jC_j)$. The coefficients
\[
 a_j=1+\frac{x}{(j+2)(1-x)},\qquad
 b_j=\frac{x}{(j+2)(1-x)}
\]
satisfy $a_j=a_{j+1}+v_jb_{j+1}$ and
$b_j=x(v_ja_{j+1}+b_{j+1})$. Hence $a_jC_j+b_jD_j$ is a
martingale. Interior $L^2$ convergence of $p_j$ and $|q_j|\le|p_j|$
make the additional terms vanish in $L^1$. Subtracting the conditional
mean $p_M$ proves the tail identity and its inequality.
\end{proof}

Write $d(\theta,0)$ for circle distance and use
\begin{equation}\label{eq:quad-weight}
 W_s(\theta)=\left(1+\frac{d(\theta,0)^2}{s^2}\right)^{-2}.
\end{equation}
This is uniformly comparable to the normalised analytic squared-Cauchy
weights of the local-diffuseness theorem, with exact local profile
$(1+u^2)^{-2}$ at $\theta=su$.

\begin{lemma}[Weighted radial smoothing]\label{lem:quad-smoothing}
There are absolute constants $a_0,C>0$ such that, for $Js\ge1$,
$0<a\le a_0$, $r=1-a/J$, and any polynomial $p$ of degree at most $J$,
\begin{align}
 \|p(r\cdot)-p\|_{L^2(W_s)}&\le Ca\|p\|_{L^2(W_s)},
 \label{eq:quad-smoothing-l2}\\
 \|\sqrt{W_s}p(r\cdot)\|_\infty
 &\le(1+Ca)\|\sqrt{W_s}p\|_\infty.
 \label{eq:quad-smoothing-sup}
\end{align}
In particular $I_r/I_1=1+O(a)$ and $\delta_r\le C\delta_1$ for
Corollary~\ref{cor:quad-envelope}. The constants are uniform in $J,s,p$.
\end{lemma}

\begin{proof}
The weight ratio satisfies
\[
 \sqrt{W_s(\theta)/W_s(\phi)}
 \le C(1+d(\theta,\phi)/s)^2.
\]
Choose a smooth cutoff $\chi$ of compact support, equal to one on
$[0,1]$. All fixed-order derivatives of
$(e^{J\log(r)u}-1)\chi(u)$ are $O(a)$. Fourier inversion and
periodisation give a kernel for the multiplier $r^m-1$, exact on
$0\le m\le J$, satisfying
\[
 |K_{J,a}(\theta)|\le C_q aJ(1+Jd(\theta,0))^{-q}
\]
for each fixed $q$. Since $Js\ge1$, weighted Schur with $q>3$ gives
the $L^2$ estimate. The same kernel proves the weighted supremum
estimate. Choose $a_0$ small enough to retain a uniform lower comparison
of the two $L^2$ norms.
\end{proof}

The preceding lemma also applies to $q_J$, whose boundary modulus equals
that of $p_J$. Thus, for $|W|\le C_WW_s$, it gives
\begin{equation}\label{eq:quad-smoothing-mass}
 \left|\int W(|p_J(r\cdot)|^2-|p_J|^2)\right|
 +\left|\int W(|q_J(r\cdot)|^2-|p_J|^2)\right|
 \le C_{C_W}a\int W_s|p_J|^2.
\end{equation}
All constants in this estimate are uniform for $Js\ge1$.

\begin{proposition}[Local boundary-to-radial comparison]
\label{prop:quad-radial-identification}
Consider any iterated limit in which $J\to\infty$, $Js\ge1$, and
\begin{equation}\label{eq:quad-localdiffuse}
 \delta_{J,s}:=
 \frac{\|W_s|p_J|^2\|_\infty}{J\int W_s|p_J|^2d\theta/(2\pi)}
 \longrightarrow0\quad\hbox{in probability}.
\end{equation}
Fix $0<a\le a_0$, put $r=1-a/J$, and define
\[
 \mathcal R_{J,a}(W)=(1-r^2)\int W|c(r\cdot)|^2\frac{d\theta}{2\pi}.
\]
For $|W|\le C_WW_s$, there is $C_{C_W}$, independent of $a$, such
that
\begin{equation}\label{eq:quad-projective-transfer}
 \lim_{a\downarrow0}\limsup_{\mathrm{inner}}
 \Pp\left\{\frac{|\mathcal R_{J,a}(W)-\mu_J(W)|}
                    {\mu_J(W_s)}>\epsilon\right\}=0
 \qquad(\epsilon>0).
\end{equation}
The assertion holds jointly for every fixed finite family of such tests.
The inner limit is precisely the one in \eqref{eq:quad-localdiffuse}.
\end{proposition}

\begin{proof}
The exact kernel and \eqref{eq:quad-smoothing-mass} imply
\begin{equation}\label{eq:quad-meanmatch}
 |\E[\mathcal R_{J,a}(W)\mid\mathcal F_J]-\mu_J(W)|
 \le C_{C_W}a\mu_J(W_s).
\end{equation}
Indeed, the diagonal kernel, multiplied by $1-r^2$, has coefficients
$(1-r^2)+r^2/(J+2)$ and $r^2/(J+2)$ on the two squared moduli. Their
sum differs from $2/(J+2)$ by $J(1-r^2)/(J+2)$, and
$J(1-r^2)=O(a)$.

Fix $b\ge1$ and take $M=\lfloor b/(1-r)\rfloor$. At fixed $a,b$,
$M/J$ stays bounded. Theorem~\ref{thm:quad-concentration} and
Lemma~\ref{lem:quad-smoothing} imply
\begin{equation}\label{eq:quad-finite-concentration}
 \frac{(1-r^2)\{S_{M,r}(W)-\E[S_{M,r}(W)\mid\mathcal F_J]\}}
      {\mu_J(W_s)}\longrightarrow0
 \quad\hbox{in probability in the inner limit}.
\end{equation}
Its conditional variance is bounded by
$C_{a,b,C_W}\delta_{J,s}$. Conditional Chebyshev and a cutoff on
$\delta_{J,s}$ suffice; no convergence of its expectation is required.

The tail identity \eqref{eq:quad-radialtail}, the tower property, and
$\E[|p_M|^2\mid\mathcal F_J]\le\E[|c|^2\mid\mathcal F_J]$ give
\begin{equation}\label{eq:quad-tail-l2}
 (1-r^2)\E\left[\int W_s|c(r\cdot)-p_M(r\cdot)|^2
                 \mathrel\big|\mathcal F_J\right]
 \le\frac Cb\mu_J(W_s).
\end{equation}
The conditional kernel and the smoothing estimate keep $C$ uniform for
$0<a\le a_0$ and $b\ge1$. Cauchy--Schwarz now yields
\begin{equation}\label{eq:quad-tail-mass}
 (1-r^2)\E\left[\int W_s
       \bigl||c(r\cdot)|^2-|p_M(r\cdot)|^2\bigr|
                 \mathrel\big|\mathcal F_J\right]
 \le\frac C{\sqrt b}\mu_J(W_s).
\end{equation}
The difference of the corresponding conditional means obeys the same
bound. For $\epsilon>2C_{C_W}a$, Markov's inequality and
\eqref{eq:quad-finite-concentration} therefore give
\[
 \limsup_{\mathrm{inner}}
 \Pp\left\{\frac{|\mathcal R_{J,a}(W)-\mu_J(W)|}{\mu_J(W_s)}
                 >\epsilon\right\}
 \le\frac{C_{C_W}}{\epsilon\sqrt b}.
\]
The parameter $b$ is absent from the left side. Send it to infinity
after the inner limit, then let $a$ decrease to zero. A union bound
handles a finite family of tests.
\end{proof}

\subsection{Identification at an ordinary observation point}

Let $M_{\mathrm{crit}}$ denote the projective line critical-chaos measure
of Theorem~\ref{thm:loc-gaussian-shape}. Only its class up to a positive
random scalar is used. In particular,
\[
 \nu_{\mathrm{crit}}(dx)=
 \frac{(1+x^2)^{-2}M_{\mathrm{crit}}(dx)}
      {\int_{\R}(1+u^2)^{-2}M_{\mathrm{crit}}(du)}
\]
is a well-defined random probability measure. The observation point is
fixed before the matrix is sampled; no mass-biased change of probability
is made.

\begin{theorem}[Actual local covariance measure]
\label{thm:quad-local-measure}
Set $s=R/J$ and push forward the weighted circle measure by
$\theta\mapsto\theta/s$, using $-\pi<\theta\le\pi$:
\begin{equation}\label{eq:quad-local-probability}
 \nu_{J,R}(dx)=
 \frac{W_s(sx)\,\mu_J(d(sx))}{\mu_J(W_s)},
 \qquad |x|\le\pi/s.
\end{equation}
Then $\nu_{J,R}$ converges in distribution, as a random probability
measure on $\R$, to $\nu_{\mathrm{crit}}$, with $J\to\infty$ first
and $R\to\infty$ second. Equivalently, for every bounded continuous
functional $F$ on the space of probability measures,
\[
 \lim_{R\to\infty}\limsup_{J\to\infty}
 |\E F(\nu_{J,R})-\E F(\nu_{\mathrm{crit}})|=0.
\]
\end{theorem}

\begin{proof}
Theorem~\ref{thm:loc-diffuseness} supplies
\eqref{eq:quad-localdiffuse} in this order of limits. For each fixed
$a>0$, Theorem~\ref{thm:loc-gaussian-shape} identifies the weighted
projective radial measure generated by $c((1-a/J)e^{i\theta})$ with
$\nu_{\mathrm{crit}}$ in the same order; the limiting law is independent
of $a$.

For any bounded continuous $f$ on $\R$, use
$W(\theta)=f(\theta/s)W_s(\theta)$ in
Proposition~\ref{prop:quad-radial-identification}, and include the test
$W_s$ itself. The resulting relative estimates compare the normalised
boundary and radial integrals, first at fixed small $a$ and then with
$a\downarrow0$. They apply jointly to every finite family of bounded
continuous tests.

There is no loss of mass at infinity. Choose continuous cutoff functions
equal to one outside a large compact interval and apply the same
comparison to them. Tightness of the radial limiting probability measure
then gives tightness of the boundary measures in probability. On each
fixed compact interval, a finite net of bounded Lipschitz test functions
reduces weak comparison to the preceding finite-family estimates.
The converging-together argument proves the assertion.
\end{proof}

\begin{corollary}[Heat-kernel covariance functionals]
\label{cor:quad-covariance}
For any finite family of continuous complex profiles $h_\ell$ such that
$(1+x^2)^2h_\ell(x)$ is bounded and continuous,
\begin{equation}\label{eq:quad-covariance-functional}
 \left(\frac{\int h_\ell(\theta/s)\,\mu_J(d\theta)}
                  {\mu_J(W_s)}\right)_\ell
 \ \Longrightarrow\
 \left(\frac{\int h_\ell(x)M_{\mathrm{crit}}(dx)}
                  {\int(1+x^2)^{-2}M_{\mathrm{crit}}(dx)}\right)_\ell
\end{equation}
in the same order of limits. In particular this holds for the Hermitian
and bilinear products, and all fixed derivatives, of
$g_z(x)=\exp(-(z-x)^2/2)$, jointly at finitely many complex arguments.
The corresponding covariance kernels converge locally uniformly in
their complex arguments in distribution.
\end{corollary}

\begin{proof}
Divide each profile by $(1+x^2)^{-2}$ and apply
Theorem~\ref{thm:quad-local-measure}. Products of Gaussian kernels and
their fixed derivatives satisfy the required bound, uniformly when
their arguments range over a compact set. The same uniform envelope
and continuity give finite nets for these families of test functions,
which upgrades the covariance convergence to local uniform convergence.
\end{proof}

For the heat application, take $J=\lfloor cN\rfloor$ with fixed
$0<c<1/2$ and $s=\sqrt{2\kappa}/N$. Then $Js\to c\sqrt{2\kappa}$
in the matrix-size limit, so the order in
Theorem~\ref{thm:quad-local-measure} is exactly matrix size first and
heat second. The argument identifies the actual conditional covariance
measure with ordinary-point critical chaos. It does not reverse these
limits or replace the matrix model by an assumed chaos model.

\section{Full-chaos logarithms and zero counts}
\label{sec:zero-expectation}

Convergence of analytic fields does not by itself justify expectations
of zero counts. This section supplies the needed logarithmic control
for the complete Gaussian recursion. A rotation argument turns factorial
chaos tails into uniform logarithm moments; parity estimates verify
those tails without a coefficient cutoff. Logarithmic potentials then
compare expected complex-zero measures, while real sign meshes provide
the corresponding real-count lower bound.

\begin{lemma}[A strip estimate]\label{lem:zero-strip}
Fix $r>0$ and $p\ge1$.  Let $f$ be $2\pi$-periodic and analytic near
$|\operatorname{Im}z|\le r$, and put
$M=\sup_{|\operatorname{Im}z|\le r}|f(z)|$.  If
$\sup_{t\in\mathbb R}|f(t)|\ge a>0$, then
\[
 \left(\int_0^{2\pi}(\log^-|f(t)|)^p\,dt\right)^{1/p}
 \le C_{r,p}\{1+\log^+M+|\log a|\}.
\]
\end{lemma}
\begin{proof}
Choose $t_0\in[0,2\pi]$ with $|f(t_0)|\ge a$.  On the rectangle
$(-\pi,3\pi)\times(-r,r)$, $v=\log M-\log|f|$ is nonnegative and
superharmonic and $v(t_0)\le\log(M/a)$.  Its Riesz decomposition is a
nonnegative harmonic function plus the Green potentials of its zeros.
Harnack controls the harmonic part on the real segment by its value
at $t_0$.  Split the zeros into a fixed compact neighbourhood of the
segment and its complement.  The Green function at $t_0$ has a
uniform positive lower bound on the compact set, so its total zero
multiplicity is at most $C_r\log(M/a)$.  Each Green kernel has a
uniformly bounded $L^p$ norm on the segment, since its singularity is
logarithmic.  The complementary potential is positive harmonic near
the segment and is controlled by Harnack.  Minkowski gives
$\|v\|_{L^p}\le C_{r,p}\log(M/a)$, and
$\log^-|f|\le v+\log^-M$ proves the claim.  Smaller rectangles and
a limit handle boundary zeros.
\end{proof}

\begin{theorem}[Uniform logarithms from factorial chaos tails]
\label{thm:zero-rotation}
Let $F=\sum_{q\ge0}F_q$ be a complex Gaussian polynomial decomposed
into homogeneous Wiener chaoses.  Suppose
\begin{equation}\label{eq:zero-factorial}
 \mathbb E|F|^2=1,\qquad \mathbb E|F_q|^2\le C R^q/q!.
\end{equation}
The Gaussian dimension and degree may vary.  For every finite $p\ge1$,
$\mathbb E|\log|F||^p\le C_{C,R,p}$.
\end{theorem}
\begin{proof}
For independent standard real Gaussian vectors $X,X'$, set
$f(z)=F(X\cos z+X'\sin z)$, with polynomial continuation in the real
coordinates.  This is entire and periodic.  The identity
$\cos^2z+\sin^2z=1$ preserves Wick contractions.  Each order remains
a homogeneous chaos in the doubled Gaussian vector, different orders
remain orthogonal, and
\[
 \mathbb E|F_q(X\cos z+X'\sin z)|^2
 =\{\cosh(2\operatorname{Im}z)\}^{q}\mathbb E|F_q|^2.
\]
Thus $\mathbb E|f(z)|^2\le C\exp(R\cosh(2\operatorname{Im}z))$.
The submean inequality on a slightly larger fixed strip gives
\begin{equation}\label{eq:zero-stripmax}
 \mathbb E\sup_{|\operatorname{Im}z|\le r}|f(z)|^2\le C_{C,R,r}.
\end{equation}
One expanded period of the strip contains the fixed-radius disks
needed in the submean bound.

Hypercontractivity gives
$\|F\|_4\le\sqrt C\sum_q(3R)^{q/2}/\sqrt{q!}<\infty$.
Paley--Zygmund supplies $a,p_0>0$, depending only on $C,R$, with
$\mathbb P(|F|\ge a)\ge p_0$.  For real $t$, the vectors
$X_t=X\cos t+X'\sin t$ and
$X_{t+\pi/2}=-X\sin t+X'\cos t$ are independent standard Gaussians.
Tonelli and rotation invariance therefore imply
\[
 p_0\mathbb E(\log^-|F|)^p
 \le\mathbb E\frac1{2\pi}\int_0^{2\pi}
 (\log^-|f(t)|)^p\mathbf1_{\{|f(t+\pi/2)|\ge a\}}\,dt.
\]
If the indicator is nonzero, $\sup_{\mathbb R}|f|\ge a$.
Lemma~\ref{lem:zero-strip} and \eqref{eq:zero-stripmax} bound the
right side uniformly.  Tonelli proves finiteness rather than assuming
it.  Positive logarithms follow from the second moment.
\end{proof}

\subsection{The actual full packet variance}
Condition on $p=\Phi_K^*$, $K=\lfloor cN\rfloor$, $0<c<1$, and use
independent proper Gaussian suffix innovations with variances
$(j+2)^{-1}$, $K\le j\le N-2$.  Put $M=N-1-K$.  Apply an arbitrary
complex coefficient packet, and call its $q$th chaos $H_q$.

\begin{lemma}[Parity domination]\label{lem:zero-parity}
For every packet,
\begin{align}
 \mathbb E|H_{2r+1}|^2
 &\le\frac{N}{K+2}\frac{[M/(K+2)]^{2r}}{(2r)!}
       \mathbb E|H_1|^2,\quad r\ge0,\label{eq:zero-odd}\\
 \mathbb E|H_{2r}|^2
 &\le\frac{N^2}{(K+2)^2}\frac{[M/(K+2)]^{2r-2}}{(2r-2)!}
       \mathbb E|H_2|^2,\quad r\ge1.\label{eq:zero-even}
\end{align}
There is no frequency support condition.
\end{lemma}
\begin{proof}
Write $p(z)=\sum_{j=0}^Kp_jz^j$, extending $p_j$ by zero outside
$[0,K]$, and write the packet as $\sum_m\lambda_m[z^m]$.
For an ordered tuple $K\le j_1<\cdots<j_q\le N-2$, the
alternating frequency is
\[
 d=\sum_{\ell=1}^r(j_{2\ell}-j_{2\ell-1})\quad(q=2r),
 \qquad
 d=1+j_1+\sum_{\ell=1}^r(j_{2\ell+1}-j_{2\ell})
       \quad(q=2r+1).
\]
The ordered recursion gives the respective common packet coefficients
\[
 C_{\rm even}(d)=\sum_m\lambda_m p_{m-d},\qquad
 C_{\rm odd}(d)=-\sum_m\lambda_m\overline{p_{d-m}}.
\]
Thus no cancellation between different frequencies or parity classes
is needed. In an even tuple, the $r$ positive within-pair gaps sum
to $d$, giving $\binom{d-1}{r-1}$ choices. The separating gaps and
the two endpoint slacks give $\binom{M-d}{r}$ choices.
For an odd tuple, the two alternating gap families give
$\binom{d-K-1}{r}$ and $\binom{N-1-d}{r}$ choices.
Consequently the exact tuple counts are
\[
 n_{2r}(d)=\binom{d-1}{r-1}\binom{M-d}{r},\qquad
 n_{2r+1}(d)=\binom{d-K-1}{r}\binom{N-1-d}{r}.
\]
Binomial coefficients are zero outside their natural ranges.
Distinct tuples are orthogonal and their variance weights lie between
$N^{-q}$ and $(K+2)^{-q}$.  Every odd-order frequency occurs at order
one. Writing $a=d-K-1$ and $b=N-1-d$, so $a+b=M-1$, gives
\[
 n_{2r+1}(d)\le\frac{(ab)^r}{(r!)^2}
 \le\frac{M^{2r}}{4^r(r!)^2}
 \le\frac{M^{2r}}{(2r)!}.
\]
Every even-order frequency
occurs at order two, where $n_2(d)=M-d$, and
\[
 \frac{n_{2r}(d)}{n_2(d)}
 \le\frac{d^{r-1}(M-d)^{r-1}}{(r-1)!r!}
 \le\frac{M^{2r-2}}{(2r-2)!}.
\]
Multiply by the squared common packet coefficient and sum over $d$.
The lower variance weights at orders one and two give the assertions.
\end{proof}

Include the deterministic order-zero term in the spatial half field
$H(z)$ and fix the terminal phase $\psi$.  The real terminal field is
\begin{equation}\label{eq:zero-terminal}
 F_\psi(z)=\{e^{-i\psi/2}H(z)
                  -e^{i\psi/2}\overline{H(\bar z)}\}/i.
\end{equation}
For positive $q,r$ and all complex $z,w$,
$\mathbb E[H_q(z)H_r(w)]=0$: the largest innovation index in a product
appears holomorphically once or twice.  Hence
\[
 \mathbb E|F_{\psi,q}(z)|^2
 =\mathbb E|H_q(z)|^2+\mathbb E|H_q(\bar z)|^2\quad(q\ge1).
\]
The uncentred moment $A_\psi(z)=\mathbb E|F_\psi(z)|^2$ dominates
the squared mean and both controlling orders.  Since
$N/(K+2),M/(K+2)\le1/c$, enlarging a factorial base absorbs the shifts
by one and two in the factorials.  Theorem~\ref{thm:zero-rotation}
therefore proves the following full-recursion assertion.

\begin{corollary}\label{cor:zero-full-log}
For each finite $p\ge1$, uniformly in the dimension, coarse polynomial,
packet, terminal phase and complex point with $A_\psi(z)>0$,
\[
 \mathbb E\left[\left|\log\frac{|F_\psi(z)|}{\sqrt{A_\psi(z)}}
              \right|^p\mathrel\big|\Phi_K^*,\psi\right]\le C_{c,p}.
\]
The same bound holds for a Gaussian reference with the same conditional
mean and covariance, including rank-one or deterministic nonzero
limits.  No lower covariance-eigenvalue bound is required.
\end{corollary}
Common deterministic zeros of a conditional analytic field can be
omitted from pointwise statements; they form a planar null set.

\subsection{Log potentials and real zero counts}
\begin{theorem}[Expected complex-zero comparison]
\label{thm:zero-potential}
Let $F_n$ be random analytic fields and $G_n$ conditional Gaussian
references on $D$, with matching conditional means and covariance
kernels given $\mathcal E_n$.  Put
$A_n(z)=\mathbb E(|F_n(z)|^2\mid\mathcal E_n)>0$ almost everywhere.
Suppose the conditional $p$th moments of
$|\log(|F_n(z)|/\sqrt{A_n(z)})|$ and their Gaussian counterparts are
bounded locally uniformly by deterministic constants, for some $p>1$.
Suppose the conditional bounded-Lipschitz distance between the two
normalised values tends to zero in probability for almost every
complex $z$.  Assume locally finite expected zero measures and
integrable conditional Poincar\'e--Lelong identities.  Then for every
$\varphi\in C_c^2(D)$,
\[
 \mathbb E\sum_{F_n(z)=0}\varphi(z)
 -\mathbb E\sum_{G_n(z)=0}\varphi(z)\longrightarrow0.
\]
\end{theorem}
\begin{proof}
Let $r_n(z)$ be the environment average of the difference of the two
conditional normalised log expectations.  Truncate $\log|w|$ to
$[-B,B]$.  The truncation is bounded and Lipschitz, and the two
truncation errors are at most $CB^{1-p}$.  Conditional approximation
and then $B\to\infty$ give $r_n(z)\to0$ almost everywhere, while
$|r_n(z)|\le C$ locally uniformly.  Conditional Poincar\'e--Lelong gives
\[
 \mathbb E\sum_{F_n(z)=0}\varphi(z)
 -\mathbb E\sum_{G_n(z)=0}\varphi(z)
 =\frac1{2\pi}\int_D\Delta\varphi(z)r_n(z)\,dA(z).
\]
The common term $\tfrac12\log A_n(z)$ cancels before environment
averaging.  No uniform moment of that coarse amplitude is assumed.
Dominated convergence proves the result.  At each finite matrix size,
the required conditional identities and finite counts hold directly.
\end{proof}

\begin{theorem}[Expected real-zero transfer]\label{thm:zero-real}
In addition to Theorem~\ref{thm:zero-potential}, assume that $F_n$ and
$G_n$ are real on $D\cap\mathbb R$. Suppose the reference
expected complex-zero measures converge to that of a real-analytic
field $G$ with simple real zeros almost surely, no fixed-point zero
atom, and locally finite expected zero measure.  Suppose the real
finite-dimensional values of $F_n$, after positive spatially constant
normalisation, converge to those of $G$.  For each compact real
interval $I$ whose endpoints have zero expected limiting zero mass,
\[
 \mathbb E N_{F_n}(I)\longrightarrow\mathbb E N_G(I).
\]
\end{theorem}
\begin{proof}
For the upper bound, majorise the indicator of $I$ by a smooth function
supported in an arbitrarily thin complex neighbourhood.  Apply
Theorem~\ref{thm:zero-potential} and reference measure convergence,
then shrink the neighbourhood.  Local finiteness gives the bound.
For the lower bound, sign changes on a finite mesh are bounded by the
real-zero count.  This bounded statistic converges in expectation by
finite-dimensional convergence and the absence of atoms at zero.
On nested meshes with dense union, sign changes increase to the real
zero count of $G$, since its zeros are simple.  Monotone convergence
proves the lower bound.
\end{proof}

\subsection{The real Gaussian reference potential}
For a symmetric interior packet with real physical kernel $K$, the
exact half-field covariance is a symmetric convolution term plus
\[
 \frac{i}{2N}\int\{K'(z-u)\overline{K(w-u)}
                 -K(z-u)\overline{K'(w-u)}\}\,\mu_K(du).
\]
The terminal covariance is $C_H(z,w)+C_H(\bar w,\bar z)$, so the
displayed correction cancels identically.  Its exact Gaussian
reference is therefore real-white-noise convolution, with
\begin{equation}\label{eq:zero-real-covariance}
 \mathbb E[F_\psi(z)\overline{F_\psi(w)}\mid\Phi_K^*]
 =\int K(z-u)\overline{K(w-u)}\,\mu_K(du).
\end{equation}
This is an identity of the whole analytic covariance, independent of
the terminal phase, not just an identity for first derivatives.

For the positive Gaussian kernel set
\begin{align*}
 G(z)&=\int e^{-(z-u)^2/2}W_\mu(du),\\
 A(x)&=\int e^{-(x-u)^2}\mu(du),\qquad
 \nu_x(du)=e^{-(x-u)^2}\mu(du)/A(x).
\end{align*}
At $z=x+iy$,
\[
 \mathbb E_W|G(z)|^2=e^{y^2}A(x),\qquad
 \rho(z):=\frac{\mathbb E_WG(z)^2}{\mathbb E_W|G(z)|^2}
 =e^{-2iyx}\int e^{2iyu}\nu_x(du).
\]
For a centred complex Gaussian $X$ of second absolute moment $a$,
direct polar integration gives, including rank-one covariance,
\begin{equation}\label{eq:zero-ellipse}
 \mathbb E\log|X|
 =\tfrac12\log a+h(|\rho|)-\tfrac12(\gamma+\log2),\qquad
 h(r)=\tfrac12\log(1+\sqrt{1-r^2}).
\end{equation}
Here $0\le h\le\tfrac12\log2$.  For stationary finite-level control
measures with integrable log potentials, horizontal stationarity gives
\begin{equation}\label{eq:zero-vertical}
 \ell(y):=\mathbb E\log|G(iy)|-\mathbb E\log|G(0)|
 =\tfrac12y^2+\mathbb E h(|\rho(iy)|).
\end{equation}
Weak convergence of $\nu_0$ against bounded characters proves
pointwise convergence of these increments.  They are convex by
stationarity and Poincar\'e--Lelong, so their second derivative
measures converge.  An anchored limiting chaos measure need not be
ordinarily stationary: one uses the stationary finite-level increments
in \eqref{eq:zero-vertical}, or verifies that its mean horizontal
potential has zero second derivative.

For the canonical limit this verification is explicit.  Normalise
$M([-1,1])=1$.  On each compact real interval, $A(x)$ has a
deterministic positive lower bound.  Critical interval-mass moments
and Gaussian tails give a finite positive fractional moment of the
supremum of $A(x)$ there.  Hence the expected local integral of
$|\log A(x)|$ is finite.  With
$V(x)=2\operatorname{Var}_{\nu_x}(u)$,
\[
 \partial_{xx}\log A(x)=2\{V(x)-1\}.
\]
The stationary-model identity $\mathbb EV(x)=1$ and
$\mathbb E|V(x)-1|\le2$ justify taking expectations in distributional
derivatives.  Thus $\mathbb E\log A(x)$ is affine.  Reflection of the
canonical anchored law makes it even and therefore constant; an
affine term would in any case be annihilated by the planar Laplacian.
The modulus of $\rho(x+iy)$ is invariant under positive scalar changes
of $M$ and stationary in law by projective stationarity.  Consequently
the limiting right side of \eqref{eq:zero-vertical} specifies exactly
the expected complex-zero measure of the canonical Gaussian field,
without an ordinary-stationarity assumption on its anchored measure.

For $s=\sqrt{2\kappa}/N$, rotation invariance and phase coarea finally
give, on a fixed local real interval $I$,
\begin{equation}\label{eq:zero-normalisation}
 \mathbb E N_I^{\mathrm G}
 =\frac{s|I|}{2\pi}\mathbb E R_N^{\mathrm G},\qquad
 \sqrt\kappa\frac{\mathbb E R_N^{\mathrm G}}N
 =\frac{\sqrt2\pi}{|I|}\mathbb E N_I^{\mathrm G}.
\end{equation}
Conditional Kac--Rice gives limiting intensity
$\pi^{-1}\mathbb E\sqrt{\operatorname{Var}_{\nu_0}(u)}$.
Thus the far-end constant is
$\mathbb E\sqrt{2\operatorname{Var}_{\nu_0}(u)}=c_{\rm crit}$.
The suffix total-variation comparison changes the left side by at most
$\sqrt\kappa/(2\sqrt K)$, which vanishes in the $N$-first limit.

\section{Exceptional prefixes and marked-count transfer}
\label{sec:exceptional-prefixes}

A prefix with very little local mass can defeat a relative covariance
comparison. Its contribution is controlled here by actual Haar
zero-count moments. The passage to the Gaussian-suffix experiment uses
an angularly averaged marked count, whose deterministic bound is uniform
in matrix size at each fixed heat. These two estimates allow rare
prefixes to be removed before comparing logarithmic potentials.

The actual Haar count estimates needed here were proved in
Section~\ref{sec:cnt-polynomial}, without any Gaussian approximation
or limiting point process. A fixed compact set in the large-heat
coordinate $\theta=sz$, $s=\sqrt{2\kappa}/N$, maps into a disk of
radius $C_D\sqrt\kappa$ in the unfolded coordinate
$u=N\theta/(2\pi)$. It is therefore covered by
Theorem~\ref{thm:cnt-polynomial}, whose radius is
$C_D\sqrt{1+\kappa}$.

\begin{corollary}[Exceptional prefix events]\label{cor:cnt-bad-prefix}
For arbitrary events $E_{N,\kappa}$, every $p>1$, and fixed $C>0$,
\begin{equation}\label{eq:cnt-holder}
 \mathbb E\left[
 Z_{N,\kappa/(4\pi^2)}(C\sqrt{1+\kappa})\mathbf1_{E_{N,\kappa}}
 \right]
 \le C_{p,C}(1+\kappa)\mathbb P(E_{N,\kappa})^{1-1/p}.
\end{equation}
If $\limsup_{N\to\infty}\mathbb P(E_{N,\kappa})
\le C(1+\kappa)^Be^{-c\kappa}$ with fixed $B,c,C>0$, their
contribution to the expected local complex or real count vanishes
as $\kappa\to\infty$ after $N\to\infty$.
\end{corollary}
\begin{proof}
Apply H\"older and Theorem~\ref{thm:cnt-polynomial}. No independence
is used. Counts on smaller compact sets and real-zero counts are
bounded by the complex-disk count.
\end{proof}

\begin{lemma}[Rotationally averaged marked-count transfer]
\label{lem:cnt-marked-tv}
Let two laws of a prefix $p$ and a nonzero degree-$N$ polynomial $Q$
be jointly rotation invariant, with total-variation distance at most
$\epsilon_N$. Both heated laws retain this invariance. Let
$D\subset\mathbb C$ be a fixed bounded Borel set, and write
$L_D=\sup_{z\in D}\operatorname{Re}z-\inf_{z\in D}\operatorname{Re}z$.
Take $s>0$ with $sL_D<2\pi$. For a centre $\theta$, let
$Z_Q(\theta+sD)$ count the roots whose complex angular coordinates
belong to $\theta+sD$, with multiplicity. Let $b(p,\theta)\in[0,1]$
be any measurable equivariant prefix mark: rotating the prefix and
the polynomial together shifts its centre in the same way as the
root-count window. Then
\begin{equation}\label{eq:cnt-marked-tv}
 \left|\mathbb E_1[b(p,0)Z_Q(sD)]
       -\mathbb E_2[b(p,0)Z_Q(sD)]\right|
 \le \frac{NL_Ds}{2\pi}\,\epsilon_N.
\end{equation}
In particular, for $s=\sqrt{2\kappa}/N$ and the established suffix
bound $\epsilon_N\le C/\sqrt K$, the error is
$O_D(\sqrt\kappa/\sqrt K)$. It vanishes in the matrix-size-first
limit at every fixed $\kappa$ when $K/N$ stays bounded below.
\end{lemma}

\begin{proof}
For each configuration define
\[
 T(p,Q)=\frac1{2\pi}\int_0^{2\pi}
 b(p,\theta)Z_Q(\theta+sD)\,d\theta.
\]
Each nonzero root has a fixed imaginary angular coordinate and one
real angular coordinate modulo $2\pi$. The set of centres for which
it belongs to the window has length at most $sL_D$. The condition
$sL_D<2\pi$ prevents counting two logarithmic representatives of
one root in a window. Since there are at most $N$ roots,
$0\le T\le NL_Ds/(2\pi)$. This bound applies equally to a real
interval or to a planar domain; roots failing its imaginary-coordinate
condition simply do not contribute. Rotation invariance and mark
equivariance give, for each of the two laws,
$\mathbb ET=\mathbb E[b(p,0)Z_Q(sD)]$.
For a nonnegative functional bounded by $M$, the difference of its
expectations is at most $M$ times total variation. Apply this with
$M=NL_Ds/(2\pi)$ to obtain \eqref{eq:cnt-marked-tv}.
\end{proof}

The original and Gaussian-suffix laws meet the joint invariance
hypothesis: their innovations are circular, the independent terminal
phase is uniform, and the coefficient heat multiplier commutes with
rotation. Their prefixes have the same law. An arbitrary event at
centre zero is allowed by taking its rotated copies as the mark
$b(p,\theta)$. Thus Corollary~\ref{cor:cnt-bad-prefix} and
Lemma~\ref{lem:cnt-marked-tv} also remove exceptional-prefix
contributions to Gaussian-suffix expected counts in the iterated
limit. No count moments for that auxiliary ensemble are inferred from
total variation, and no independence between the mark and zeros is
needed.


\section{The full heat packet and a logarithmic mass estimate}
\label{sec:heat-bridge}

This section brings the two parts of the matrix argument together.
First, kernel bounds extend the central Gaussian approximation to the
full heat packet, including the deterministic prefix term. A
lower-tightness cutoff handles small conditional variances. Next, a
local-mass estimate and the marked-count bounds remove exceptional
prefixes. On the remaining prefixes, logarithmic potentials give the
full expected zero-count limit and the phase expectation.

Put $K=\lfloor N/8\rfloor$, $s=\sqrt{2\kappa}/N$, and $R=Ks$.
All assertions below take $N\to\infty$ first at each fixed positive
$\kappa$, and then $\kappa\to\infty$.  Constants may depend on a
fixed compact set of complex spatial points and on a fixed smooth
cutoff, but not on the matrix prefix.

Choose a real even $\chi\in C_c^\infty((-1/4,1/4))$ which equals one on
$[-1/8,1/8]$.  A symmetric central packet has multipliers
\[
 b_m^{\rm cen}=e^{-\kappa(m/N-1/2)^2}\chi(m/N-1/2).
\]
Its support lies strictly within the exact central covariance range.
The full packet has $b_m=e^{-\kappa(m/N-1/2)^2}$ for $0\le m\le N-1$.

\begin{lemma}[Extension removes the endpoint tail]\label{lem:heat-symbol}
Extend the full multiplier to all integer $m$ by
\[
 \widetilde b_m=e^{-\kappa(m/N-1/2)^2}\chi_{\rm ext}(m/N),
\]
where $\chi_{\rm ext}\in C_c^\infty((-1,2))$ is real, one on $[0,1]$, and symmetric
about $1/2$.  This changes neither the actual full packet nor any
homogeneous chaos order.  For each integer $q\ge0$ and each compact
$Z\subset\mathbb C$, the remainder kernel satisfies
\begin{equation}\label{eq:heat-tail-kernel}
 |B^{\rm tail}_z(\theta)|
 \le C_{q,Z}N(1+\kappa)^{C_{q,Z}}e^{-a\kappa}
       \{1+N d(\theta,s\operatorname{Re}z)\}^{-q},
 \qquad z\in Z,
\end{equation}
for an absolute $a>0$.  The same assertion holds for any fixed number
of spatial derivatives, after changing the polynomial factor.
\end{lemma}
\begin{proof}
Every homogeneous term of $\Phi_{N-1}^*$ has coefficients only in
$[0,N-1]$.  Thus arbitrary multiplier values outside that interval
are invisible, order by order.  The extended remainder symbol is
smooth, compactly supported, and vanishes on a fixed neighbourhood of
$m/N=1/2$.  All its fixed derivatives are bounded by
$C_q(1+\kappa)^{C_q}e^{-a\kappa}$.  The factor from a bounded imaginary
spatial argument is $e^{O_Z(\sqrt\kappa)}$ and is absorbed by reducing
$a$.  Poisson summation and repeated integration by parts give
\eqref{eq:heat-tail-kernel}.  Odd $N$ changes image signs only.
\end{proof}

Let $W_s(\theta)$ be the scalar-normalised squared-Cauchy weight
\[
 W_s(\theta)=\frac{(1-e^{-s})^4}{|1-e^{-s+i\theta}|^4},
 \qquad I_W=\int W_s(\theta)|p(e^{i\theta})|^2\frac{d\theta}{2\pi}.
\]
In local coordinates it is uniformly comparable to $(1+u^2)^{-2}$.
Use the positive random, prefix-measurable, spatially constant amplitude
\begin{equation}\label{eq:heat-amplitude}
 a_{N,\kappa}^2=\frac{2\pi N^2}{\kappa(K+2)}I_W.
\end{equation}

\begin{lemma}[Full remainder in conditional second moment]
\label{lem:heat-full-tail}
For $z$ in a fixed compact set and any fixed number of spatial
derivatives,
\begin{equation}\label{eq:heat-full-tail}
 \frac{\mathbb E(|F^{\rm full}(z)-F^{\rm cen}(z)|^2
                         \mid p,\psi)}{a_{N,\kappa}^2}
 \le C_Z(1+\kappa)^{C_Z}e^{-a\kappa}.
\end{equation}
The bound includes the deterministic order-zero remainder.
\end{lemma}
\begin{proof}
For any coefficient packet with physical kernel $B$, ordered-tuple
orthogonality, Parseval and the elementary count
$(N-K)^{q-1}/(q-1)!$ give
\[
 \sum_{q\ge1}\mathbb E|H_q|^2
 \le\frac{C_c}{K+2}\int|B|^2|p|^2\frac{d\theta}{2\pi},
 \qquad c=1/8.
\]
No central support is needed for this upper bound.  From
\eqref{eq:heat-tail-kernel}, with $q$ large,
$|B^{\rm tail}_z|^2\le C N^2\varepsilon_\kappa W_s$, where
$\varepsilon_\kappa$ denotes a polynomial in $\kappa$ times
$e^{-a\kappa}$.  This bounds the random remainder by
$C N^2\varepsilon_\kappa I_W/(K+2)$.
For the order-zero term use weighted Cauchy--Schwarz:
\[
 \left|\int B^{\rm tail}_z p\frac{d\theta}{2\pi}\right|^2
 \le\left(\int\frac{|B^{\rm tail}_z|^2}{W_s}
                  \frac{d\theta}{2\pi}\right)I_W
 \le C N\varepsilon_\kappa I_W.
\]
Division by \eqref{eq:heat-amplitude} proves the result.  The two
conjugate half fields in the terminal projection only change constants.
\end{proof}

\subsection{From the conditional central theorem to the full field}

The conditioning in this subsection is on
$\mathcal C_{N,\kappa}=\sigma(\alpha_0,\ldots,\alpha_{K-1},\eta)$.
Thus $p=\Phi_K^*$ and the terminal phase $\eta=e^{i\psi}$ are fixed
when a conditional law is considered.  The prefix itself has its
original Szeg\H{o} law; it is not replaced by a deterministic profile.
All probability limits in this subsection mean $N\to\infty$ first
and then $\kappa\to\infty$.

The full real terminal field before amplitude normalisation is
\[
 F^{\rm full}(z)=\frac{e^{-i\psi/2}}{i}
 e^{-iNsz/2}e^{-\kappa/4}P_{N,-\kappa}(e^{isz}).
\]
Its central version is obtained by inserting $\chi(m/N-1/2)$ in
both reflected half-fields of the exact Szeg\H{o} representation.
For real $z$ a symmetric half-field packet $Y$ contributes
$2\operatorname{Im}(e^{-i\psi/2}Y)$.

Put $\beta_{N,\kappa}=\pi N^2/\kappa$, and define the centred
kernel
\begin{equation}\label{eq:heat-centred-kernel}
 k_{N,\kappa}(z,u)=\beta_{N,\kappa}^{-1/2}
 \sum_{m\in\mathbb Z}e^{-\kappa(m/N-1/2)^2}
 \chi(m/N-1/2)
 e^{i(m-N/2)s(z-u)}.
\end{equation}
Only central indices occur in this sum.  The kernel is real when
$z,u$ are real, including when $N$ is odd.  Its limiting kernel is
$k(z,u)=e^{-(z-u)^2/2}$.

\begin{lemma}[Kernel bounds and an anchor packet]
\label{lem:heat-junction-kernel}
Fix a compact set $Z\subset\mathbb C$ and an integer $J\ge0$.
For sufficiently large $\kappa$ and then sufficiently large $N$,
\begin{equation}\label{eq:heat-junction-envelope}
 |\partial_z^j k_{N,\kappa}(z,u)|^2
 \le C_{Z,J,\chi} W_s(su),
 \quad z\in Z,\quad 0\le j\le J,\quad |u|\le\pi/s.
\end{equation}
Moreover,
\begin{equation}\label{eq:heat-junction-kernel-limit}
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \sup_{|u|\le\pi/s}\sup_{z\in Z}\max_{j\le J}
 (1+u^2)|\partial_z^j k_{N,\kappa}(z,u)
                  -\partial_z^j k(z,u)|=0.
\end{equation}
After adjoining $0$ to $Z$, the value packet at zero satisfies
\begin{equation}\label{eq:heat-junction-anchor}
 |k_{N,\kappa}(0,u)|^2\ge c_\chi W_s(su)
 \qquad (|u|\le1).
\end{equation}
The constants are independent of the prefix and terminal phase.
\end{lemma}

\begin{proof}
Omitting $\chi$ in \eqref{eq:heat-centred-kernel}, Poisson summation
gives the exact periodisation
\[
 \sum_{\ell\in\mathbb Z}(-1)^{N\ell}
       \exp\{-(z-u+2\pi\ell/s)^2/2\}.
\]
The factor $\beta_{N,\kappa}^{-1/2}=s/\sqrt{2\pi}$ is precisely
the Gaussian Fourier normalisation.  On $|u|\le\pi/s$, the
nonzero periods and each fixed derivative tend to zero in the
weighted supremum in \eqref{eq:heat-junction-kernel-limit} as
$N\to\infty$ at fixed $\kappa$.

The omitted multiplier $(1-\chi(x))e^{-\kappa x^2}$ vanishes on
$|x|\le1/8$.  Its fixed derivatives, including the factors from
$z\in Z$ and $j\le J$, have integrable norms bounded by
$C_{Z,J,q,\chi}(1+\kappa)^{C_{Z,J,q}}e^{-a\kappa}$.
The Gaussian decay also controls the noncompact ends of this
multiplier.  Repeated Fourier integration by parts, followed by
periodisation, bounds its kernel by the same exponentially small
factor times $(1+|u|)^{-q}$, with the other periods tending to zero
in the weighted supremum.  Take $q>4$.  This proves
\eqref{eq:heat-junction-kernel-limit}.

Uniformly on the fundamental interval,
$W_s(su)\asymp(1+u^2)^{-2}$ for small $s$.
Gaussian derivatives have the form of a polynomial times
$e^{-(z-u)^2/2}$, and their squares are bounded by a constant times
$(1+u^2)^{-2}$ on a fixed complex $z$-compact.  The remainder
bound gives \eqref{eq:heat-junction-envelope}.
Finally $k(0,u)=e^{-u^2/2}$ is bounded below on $[-1,1]$.
The uniform convergence there proves \eqref{eq:heat-junction-anchor}.
\end{proof}

For the exact weight used in \eqref{eq:heat-amplitude}, write
\begin{equation}\label{eq:heat-prefix-probability}
 \nu_{N,\kappa}(du)=
 \frac{W_s(su)|p(e^{isu})|^2s\,du}{2\pi I_W},
 \qquad -\pi/s<u\le\pi/s,
\end{equation}
and set
\[
 D_{N,\kappa}=
 \frac{\|W_s|p|^2\|_\infty}{K I_W},\qquad
 q_{N,\kappa}=
 \frac{\int_{|\theta|\le s}|p(e^{i\theta})|^2
                           d\theta/(2\pi)}{I_W}.
\]
Theorems~\ref{thm:loc-diffuseness} and
\ref{thm:quad-local-measure} imply
\begin{equation}\label{eq:heat-prefix-limits}
 D_{N,\kappa}\longrightarrow0\quad\hbox{in probability},
 \qquad
 \nu_{N,\kappa}\Longrightarrow
 \nu_*:=\frac{(1+u^2)^{-2}M(du)}
                 {\int(1+v^2)^{-2}M(dv)}.
\end{equation}
The exact analytic weight and the distance weight in the covariance
theorem have bounded ratios and a ratio tending to one on every
fixed local compact.  Tightness of the weighted measures therefore
transfers that theorem to \eqref{eq:heat-prefix-probability}.
The floor in $K$ causes no change: with
$R_\kappa=\sqrt{2\kappa}/8$, the ratio of $s$ to $R_\kappa/K$
is $8K/N=1+O(N^{-1})$.  The logarithmic derivative of the weight
with respect to its scale is bounded, and the corresponding local
coordinates differ by the same dilation.  These changes preserve
the weighted-measure limit.
The limiting measure is nonatomic and assigns positive mass to
every nonempty interval.  In particular,
\begin{equation}\label{eq:heat-anchor-lower-tight}
 \lim_{b\downarrow0}\limsup_{\kappa\to\infty}
 \limsup_{N\to\infty}\mathbb P(q_{N,\kappa}<b)=0.
\end{equation}
This is a lower-tightness statement, not a uniform lower bound on
all possible prefixes.

\begin{lemma}[Diffuseness for values and derivatives]
\label{lem:heat-junction-diffuseness}
Take any fixed finite collection of complex points and derivative
orders.  Form the real and imaginary parts of the associated
central evaluation packets, and adjoin the value at zero.
For this collection the diffuseness parameter
\eqref{eq:cg-diffuseness} satisfies
\begin{equation}\label{eq:heat-junction-delta}
 \delta_p\le C\frac K N
                    \frac{D_{N,\kappa}}{q_{N,\kappa}}
 \longrightarrow0\quad\hbox{in probability}.
\end{equation}
Also the central packet scale $A_p$ satisfies
\begin{equation}\label{eq:heat-junction-scales}
 c q_{N,\kappa}\le\frac{A_p}{a_{N,\kappa}^2}\le C.
\end{equation}
The constants depend only on the fixed collection and cutoff.
\end{lemma}

\begin{proof}
For an evaluation of order $j$ at $z$, the half-field coefficients
are $e^{-\kappa(m/N-1/2)^2}\chi(m/N-1/2)
\{i(m-N/2)s\}^j e^{i(m-N/2)sz}$.
Taking the real and imaginary centred-kernel parts gives the
symmetric packets described before \eqref{eq:cg-diffuseness}.
Their physical kernels are
$\sqrt\beta e^{-iN\theta/2}h_r(\theta/s)$, where $h_r$ is the
real or imaginary part of the corresponding derivative of
$k_{N,\kappa}$.  The adjoined packet has
$h_0(u)=k_{N,\kappa}(0,u)$.
Their support is in $|m-N/2|<N/4$, inside the exact central range.

Lemma~\ref{lem:heat-junction-kernel} gives
\[
 \sum_r|B_r(\theta)|^2\le C\beta W_s(\theta),\qquad
 E_p\ge c\beta I_Wq_{N,\kappa},\qquad
 E_p\le C\beta I_W.
\]
Substitution in \eqref{eq:cg-diffuseness} proves
\eqref{eq:heat-junction-delta}; using
$A_p=2E_p/(K+2)$ and $a_{N,\kappa}^2=2\beta I_W/(K+2)$
proves \eqref{eq:heat-junction-scales}.
For any $\epsilon,b>0$, the probability that the right side of
\eqref{eq:heat-junction-delta} exceeds $\epsilon$ is bounded by
$\mathbb P(q_{N,\kappa}<b)+
 \mathbb P(D_{N,\kappa}>c\epsilon b)$.
First take the iterated limit, then $b\downarrow0$, using
\eqref{eq:heat-prefix-limits}--\eqref{eq:heat-anchor-lower-tight}.
Adjoining a packet does not change the marginal law of the original
collection and avoids any assumption that its covariance is nonsingular.
\end{proof}

\begin{theorem}[Full-packet analytic Gaussian approximation]
\label{thm:heat-full-clt}
Let $F^{\rm full}$ be the real entire terminal field, before division
by $a_{N,\kappa}$, and let $F^{\rm cen}$ be its central-cutoff
version.  Every fixed finite collection of their complex values and
derivatives, divided by $a_{N,\kappa}$, converges in the stated
iterated sense to the corresponding collection for
\[
 \mathcal G(z)=\int e^{-(z-u)^2/2}W_{\widehat M}(du),\qquad
 \widehat M(du)=\frac{M(du)}{\int(1+v^2)^{-2}M(dv)}.
\]
The assertion holds for the actual suffix and the Gaussian suffix.
The positive scalar representative affects values but not zeros.

Conditional on $\mathcal C_{N,\kappa}$, let the matching Gaussian
reference have the full field's conditional mean and real covariance.
For any fixed complex point $z_0$, put
$v_{N,\kappa}=\mathbb E(|F^{\rm full}(z_0)|^2
\mid\mathcal C_{N,\kappa})$.
For each such finite collection, its conditional bounded-Lipschitz
distance from the matching reference, after division by
$\sqrt{v_{N,\kappa}}$, tends to zero in probability and in mean
in the iterated limit.  This assertion permits singular real
covariances.
\end{theorem}

\begin{proof}
Represent a finite complex collection by its real and imaginary
parts, and adjoin the anchor packet as above.  The terminal
projection of each symmetric half-field packet $Y_r$ is
$2\operatorname{Im}(e^{-i\psi/2}Y_r)$; its operator norm is at
most two, uniformly in $\psi$.
Theorem~\ref{thm:cg-diffuse},
Lemma~\ref{lem:heat-junction-diffuseness}, and the upper bound in
\eqref{eq:heat-junction-scales} therefore give a conditional
Gaussian approximation for $F^{\rm cen}/a_{N,\kappa}$ with
error at most
\[
 \min\{2,C\rho_{1/8,1/4,d}(\delta_p+N^{-1})\}.
\]
This error tends to zero in probability and, because it is bounded,
in mean.  The statement is for the actual random prefix law and is
uniform in the independent terminal phase.  The same proof applies
to Gaussian suffix innovations.  No inverse moment of
$q_{N,\kappa}$ is used here.

\paragraph{Joint covariance identification.}
For the real coordinate profiles $h_r$ above, the exact terminal
covariance \eqref{eq:zero-real-covariance} gives, after division by
$a_{N,\kappa}^2$,
\begin{equation}\label{eq:heat-junction-covariance}
 C_{N,\kappa}(r,l)=
 \int\frac{h_r(u)h_l(u)}{W_s(su)}\,\nu_{N,\kappa}(du).
\end{equation}
The conditional means vanish for the central packets.  The
linear coefficient correction in the half-field covariance cancels
under the terminal real projection; hence no extra factor or
terminal phase remains in \eqref{eq:heat-junction-covariance}.

Let $h_r^*(u)$ be the real or imaginary part of the corresponding
derivative of $k(z,u)$.  Equations
\eqref{eq:heat-junction-envelope}--\eqref{eq:heat-junction-kernel-limit}
show that replacing the integrand in
\eqref{eq:heat-junction-covariance} by
$h_r^*(u)h_l^*(u)(1+u^2)^2$ has an error tending uniformly to zero
in the iterated limit.  On bounded $u$-sets the denominator converges
to $(1+u^2)^{-2}$; outside such sets Gaussian decay and the weighted
kernel error control the difference.  Each limiting integrand is
bounded and continuous and tends to zero at infinity.
Equation~\eqref{eq:heat-prefix-limits} consequently identifies all
matrix entries jointly:
\begin{equation}\label{eq:heat-junction-covariance-limit}
 C_{N,\kappa}\Longrightarrow
 C_*(r,l):=\int h_r^*(u)h_l^*(u)\,\widehat M(du).
\end{equation}
Using real coordinates retains both the complex covariance and
pseudocovariance.  The matrix $C_*$ is exactly the conditional real
covariance of the asserted Gaussian-convolution collection.

\paragraph{Removing the conditioning.}
For a real vector $t$, the central Gaussian reference has
conditional characteristic function
$\exp(-t^{\mathsf T}C_{N,\kappa}t/2)$.
The conditional bounded-Lipschitz error just proved tends to zero
in mean, and \eqref{eq:heat-junction-covariance-limit} gives
\[
 \mathbb E e^{-t^{\mathsf T}C_{N,\kappa}t/2}
 \longrightarrow
 \mathbb E e^{-t^{\mathsf T}C_*t/2}.
\]
The function of the covariance matrix here is bounded and continuous
on the entire positive semidefinite cone, including singular matrices.
The limiting characteristic function is that of the required Gaussian
mixture.  This proves the central finite-dimensional limit.  Equivalently,
one can use continuity of Gaussian laws in bounded-Lipschitz distance
and the same mean conditional error.

\paragraph{Returning to the full packet.}
Lemma~\ref{lem:heat-full-tail} bounds the squared conditional
$L^2$ norm of each full-minus-central component, divided by $a^2$,
by $\varepsilon_\kappa=C(1+\kappa)^C e^{-a\kappa}$.
Its constants may depend on the specified points, derivative orders
and cutoff.  The bound includes the deterministic conditional mean.
It holds for the actual and Gaussian suffixes because the ordered
multilinear terms have the same first two innovation moments.
Thus the full collection has the same limiting law.

For the conditional approximation, take the finite-dimensional real
conditional $L^2$ span of all centred coefficients of the full and
central fields.  Evaluation and differentiation are linear on this space.
Apply one isonormal Gaussian to this space and restore each collection's
own conditional mean.  This constructs matching Gaussian references
$G^{\rm full}$ and $G^{\rm cen}$ on a common conditional space, with
\[
 \mathbb E\|G^{\rm full}-G^{\rm cen}\|^2
 =\mathbb E\|F^{\rm full}-F^{\rm cen}\|^2
 \quad\hbox{conditionally on }\mathcal C_{N,\kappa}.
\]
The equality includes the squared mean difference.  Matrix square
roots provide a measurable construction even if a covariance is
singular.  Two conditional $L^2$ comparisons and the central theorem
show that the conditional distance between $F^{\rm full}/a$ and
$G^{\rm full}/a$ tends to zero in probability and in mean.

\paragraph{The full field's own second moment.}
Adjoin evaluation at $z_0$ to the finite collection if necessary.
At finite $N$ the second moment is positive almost surely. Indeed,
rotation invariance of the actual polynomial's finite zero set makes
the probability of a zero at a prescribed nonzero complex point
zero. Its conditional second moment agrees with that for the Gaussian
suffix, by the ordered multilinear expansion.
The covariance convergence and the full remainder bound imply
\[
 \frac{v_{N,\kappa}}{a_{N,\kappa}^2}
 \Longrightarrow
 v_*:=\int|e^{-(z_0-u)^2/2}|^2\,\widehat M(du)>0
 \quad\hbox{almost surely}.
\]
Indeed the difference of full and central second moments is bounded
by $C\sqrt{\varepsilon_\kappa}+\varepsilon_\kappa$ after normalisation,
using the bounded central conditional second moment and Cauchy--Schwarz.
The limiting variance is positive because $\widehat M$ is nonzero
and the Gaussian kernel has no zero.  For each $b>0$, on
$\{v_{N,\kappa}/a^2\ge b\}$, replacing normalisation by $a$ with
normalisation by $\sqrt v$ multiplies a bounded-Lipschitz error by
at most $\max(1,b^{-1/2})$.  On the complement that distance is at
most two.  Take the iterated limit and then $b\downarrow0$.
This proves convergence in mean and hence in probability with the
full field's own conditional second moment.  No uniform lower
variance bound over all prefixes has been assumed.
\end{proof}

\subsection{A fractional inverse local-mass estimate}

The following finite-matrix estimate strengthens lower tightness.
It is useful for logarithmic potentials of positive control kernels.

\begin{lemma}\label{lem:heat-mass-moment}
Fix $\delta$ sufficiently large.  Put $r=e^{-\delta/K}$,
$\rho=e^{-\ell}$, $\ell=R/K$, and let $I=[-\ell,\ell]$ on the circle.
For $R\ge C\delta$, define
\[
 B(A)=\int_A\frac{|p_K(e^{i\theta})|^2}
                       {|1-\rho e^{i\theta}|^4}\frac{d\theta}{2\pi}.
\]
For $0<q<1/2$,
\begin{equation}\label{eq:heat-mass-moment}
 \mathbb E\{B(\mathbb T)/B(I)\}^{q}\le C_{q,\delta}(1+R)^3
\end{equation}
uniformly for sufficiently large $K$ at each fixed $R$.
\end{lemma}
\begin{proof}
Let $h(z)=p_K(z)/(1-\rho z)^2$, $u=B(I)/B(\mathbb T)$, and
$\omega=\int_I P_r(\theta)\,d\theta/(2\pi)$.
For $R\ge C\delta$, $\omega\ge1/2$ and
$\sup P_r\le C_\delta K$.  Harmonic Jensen, split over $I$ and its
complement, gives
\[
 |h(r)|^2\le2(\sup P_r)B(\mathbb T)u^{\omega},
 \qquad
 \ell|h(r)|^2/B(\mathbb T)\le C_\delta R u^{1/2}.
\]
Set $P=\int|p_K(re^{i\theta})/(1-\rho r e^{i\theta})^2|^2
\,d\theta/(2\pi)$.  The exterior-zero inequality and the deterministic
weight comparison give $B(\mathbb T)\le C_\delta P$.

Let $c=e^G$ be the exact analytic HMC continuation of the prefix and
put $C=\int|c(re^{i\theta})/(1-\rho r e^{i\theta})^2|^2
\,d\theta/(2\pi)$.  The conditional relative mean-square continuation
estimate, with sufficiently large fixed $\delta$, gives with
conditional probability at least $1/2$ both $C\ge P/4$ and
$|c(r)|\le2|p_K(r)|$.  Consequently, on that event,
\[
 Z:=\frac{C}{\ell|c(r)/(1-\rho r)^2|^2}
 \ge c_\delta R^{-1}u^{-1/2}.
\]
The marginal analytic law of $c$ is Gaussian HMC.  Its exact increment
covariance yields
\[
 \mathbb E\left|\frac{c(re^{i\theta})}{c(r)}\right|^2
 =\frac{|1-r^2e^{i\theta}|^2}{(1-r^2)^2}.
\]
Writing $a=\rho r$, $b=r^2$, and integrating,
\begin{align*}
 \mathbb E Z
 &=\frac{(1-a)^4}{\ell(1-b)^2}
   \int\frac{|1-be^{i\theta}|^2}{|1-ae^{i\theta}|^4}
                  \frac{d\theta}{2\pi}\\
 &\le C\left\{\frac{1-a}{\ell}
              +\frac{(1-a)^3}{\ell(1-b)^2}\right\}
 \le C_\delta(1+R^2).
\end{align*}
Adaptive conditioning and Markov therefore give
$\mathbb P\{B(\mathbb T)/B(I)>x\}
 \le C_\delta(1+R)^3x^{-1/2}$.
Integration of this tail for $q<1/2$ proves the lemma.
\end{proof}

For example, if $\varepsilon_\kappa$ is exponentially small in
$\kappa$ up to polynomial factors, then
\[
 \mathbb E\log^p\{1+\varepsilon_\kappa B(\mathbb T)/B(I)\}
 \le C_{p,q}\varepsilon_\kappa^q(1+R)^3\longrightarrow0.
\]
This proves logarithmic uniform integrability for positive-kernel
variance comparisons obtained from the local-mass lower bound.

\subsection{Marked local-count comparison}

An upper covariance-error bound is not a lower variance bound on rare
prefixes. Their contribution is removed using actual zero counts
before comparing the logarithmic potentials.

Lemma~\ref{lem:cnt-marked-tv} supplies the required marked comparison:
average the marked local count over the angular centre.  Each of the
at most $N$ nonzero polynomial roots contributes for a set of centres
of length at most $s\operatorname{diam}(\operatorname{Re}D)$, giving
a deterministic bound $C_D\sqrt\kappa$.  The prefix event is
equivariant and the full joint law is rotation invariant under both
suffix experiments.  The expected marked count therefore changes by
at most $C_D\sqrt\kappa\,d_{K,N}$, including for complex local domains.

Fix a compact complex set containing the eventual test support.  Put
\[
 Q=\frac{\int W_s(\theta)|p(e^{i\theta})|^2\,d\theta}
          {\int_{|\theta|\le s}|p(e^{i\theta})|^2\,d\theta},\qquad
 \mathcal B_{N,\kappa}=\{Q>e^{\beta\kappa}\},
\]
with $\beta>0$ smaller than the exponential constant in
Lemma~\ref{lem:heat-full-tail}.  The weight on the denominator interval
is bounded above and below by fixed constants.  Thus
Lemma~\ref{lem:heat-mass-moment} gives, for fixed $0<q<1/2$,
\begin{equation}\label{eq:heat-bad-probability}
 \limsup_{N\to\infty}\mathbb P(\mathcal B_{N,\kappa})
 \le C(1+\kappa)^{3/2}e^{-q\beta\kappa}.
\end{equation}
Theorem~\ref{thm:cnt-polynomial}, proved from the hook ratio,
inverse heat and Jensen, gives
$\mathbb E Z(sD)^p\le C_{p,D}(1+\kappa)^p$ for each fixed $p$.
H\"older and then Lemma~\ref{lem:cnt-marked-tv} imply
\begin{equation}\label{eq:heat-bad-count}
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \mathbb E[\mathbf1_{\mathcal B_{N,\kappa}}
                     Z^{\mathrm G}_{N,\kappa}(sD)]=0.
\end{equation}
In particular, bad real local counts are negligible.  The total
variation error vanishes at each fixed $\kappa$ before the heat limit.

\subsection{Good-prefix potentials and the full expected count}

Let $G^+_{N,\kappa}$ be real Gaussian convolution with
$g(z-u)=e^{-(z-u)^2/2}$ and the periodically extended coarse measure,
using independent real white noise on different periods.  Include the
deterministic amplitude from the Fourier scaling; equivalently use
the normalisation \eqref{eq:heat-amplitude} and divide the control
measure by its squared-Cauchy mass.  Before that optional spatially
constant normalisation its value law is stationary under horizontal
translations.  The normalisation preserves its zeros but need not
preserve ordinary stationarity of its values.  On a fixed compact set of complex $z$,
\[
 |g(z-u)|^2=e^{(\operatorname{Im}z)^2}
             e^{-(\operatorname{Re}z-u)^2}
\]
is bounded below by a compact-set constant for $|u|\le1$.  Thus its
conditional variance, divided by $a_{N,\kappa}^2$, is at least $c_D/Q$.
Outside $\mathcal B_{N,\kappa}$, the remainder estimate is consequently
a uniformly vanishing \emph{relative} second-moment error on the
whole complex compact set.

Here are the coupling details for the positive reference.  The exact
central reference \eqref{eq:zero-real-covariance} uses one real white
noise on the primary angular period.  Couple it to the primary-period
part of $G^+_{N,\kappa}$.  The central Fourier kernel differs from the
periodised full Gaussian by the Schwartz remainder of
Lemma~\ref{lem:heat-symbol}.  The additional compact extension cutoff
outside the original coefficient interval obeys the same estimate.
Gaussian images from other periods have second moment at most
$e^{-c/s^2}$ times a polynomial in $s^{-1}$ times the squared-Cauchy
mass.  The replacement of their repeated primary-period noise by
independent noises obeys that bound as well.  It vanishes in the
$N$-first limit.  These statements apply to all pairs of complex
evaluation points and any fixed finite number of derivatives, by
Cauchy--Schwarz or differentiation of the kernel estimates.

The full matching Gaussian reference can be coupled to the central
one in the finite-dimensional coefficient covariance Hilbert space.
Its difference has the same second moment as the actual remainder,
including the nonzero mean of the full field.  Therefore, on the good
event, its conditional mean divided by the positive-reference standard
deviation tends uniformly to zero, and its normalised covariance
matrix tends uniformly to that of the positive reference.  This
includes covariance matrices approaching rank one at the real axis.

By Corollary~\ref{cor:zero-full-log}, conditional Gaussian
approximation transfers the nonlinear full suffix's normalised log
potential to that of its own matching Gaussian reference.  For the
two Gaussian references, use their uniform log moments, relative
second-moment comparison on the good event, and a truncated logarithm.
For each fixed complex evaluation point their good-prefix
log-potential difference tends to zero. The normalised logarithmic
moment bounds give a deterministic locally uniform bound on that
difference. The good-prefix indicator is fixed while the complex
evaluation variable varies, so conditional Poincar\'e--Lelong
followed by dominated convergence applies against the Laplacian of
every compactly supported smooth test. Thus, for such a test $\varphi$,
\begin{equation}\label{eq:heat-good-potentials}
 \mathbb E\!\left[\mathbf1_{\mathcal B_{N,\kappa}^c}
                  \sum_{F^{\mathrm G}(z)=0}\varphi(z)\right]
 -\mathbb E\!\left[\mathbf1_{\mathcal B_{N,\kappa}^c}
                  \sum_{G^+_{N,\kappa}(z)=0}\varphi(z)\right]
 \longrightarrow0
\end{equation}
in the iterated limit.  The common random amplitude cancels before
environment averaging.  No lower covariance estimate or logarithmic
expectation is required for the full reference on the bad event.

The unrestricted positive reference has expected complex-zero
convergence by \eqref{eq:zero-vertical}.  Projective covariance
convergence gives convergence of the bounded-character functional
$\rho(iy)$, and $h$ is bounded.  Horizontal stationarity holds at each
finite level.  This establishes convergence of the vertical convex
potential increments and their second-derivative measures; it does
not assume ordinary stationarity of the anchored limiting measure.

\begin{theorem}[Full expected-count limit for the actual matrices]
\label{thm:heat-full}
For every fixed local real interval $I$,
\[
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\mathbb E N_{N,\kappa}(I)
       -\frac{|I|}{\pi}\mathbb E
              \sqrt{\operatorname{Var}_{\nu_0}(u)}\right|=0.
\]
Consequently,
\[
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\sqrt\kappa\frac{\mathbb E R_N(\kappa)}N
                                  -c_{\rm crit}\right|=0.
\]
\end{theorem}
\begin{proof}
For the upper bound, majorise $I$ by a nonnegative smooth function
supported in an arbitrarily thin complex neighbourhood.  The bad
Gaussian-suffix count is negligible by \eqref{eq:heat-bad-count}.
Equation~\eqref{eq:heat-good-potentials} compares the good count to
the good positive-reference count, which is bounded above by the
unrestricted positive-reference count.  Pass to its expected
complex-zero limit and shrink the neighbourhood.  Local finiteness
gives the limiting real-zero intensity as an upper bound.

For the lower bound, use real finite-dimensional convergence in
Theorem~\ref{thm:heat-full-clt} and the nested sign-mesh argument of
Theorem~\ref{thm:zero-real}.  The critical Gaussian-mixture field has
simple real zeros and no fixed-point zero atom, as established for the
model.  Its intensity is the displayed conditional Kac--Rice value.
The unmarked version of Lemma~\ref{lem:cnt-marked-tv} transfers the
expectation to the original Haar matrices.  Finally,
\eqref{eq:zero-normalisation} supplies the factor $\sqrt2\pi$, giving
$c_{\rm crit}=\mathbb E\sqrt{2\operatorname{Var}_{\nu_0}(u)}$.
Every suffix total-variation error vanishes in the inner $N$ limit;
every exponentially small heat remainder is used only afterwards.
\end{proof}

\begin{corollary}[Full logarithmic-derivative expectation]
\label{cor:heat-phase}
For the actual and Gaussian-suffix half fields, let
$Y_{N,\kappa}=s|\operatorname{Im}(H'(0)/H(0))|$, where the prime
denotes the angular derivative.  Then
\[
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\mathbb E Y_{N,\kappa}-\frac{c_{\rm crit}}{\sqrt2}\right|=0.
\]
Together with the full value/derivative distributional limit, this
also proves iterated uniform integrability of the nonnegative phase
derivative.  No chaos truncation or inverse-value estimate remains.
\end{corollary}
\begin{proof}
The terminal-phase coarea identity is exactly
$\sqrt\kappa\,\mathbb E R_N/N=\sqrt2\,\mathbb E Y_{N,\kappa}$.
Apply Theorem~\ref{thm:heat-full} for convergence of the expectation.
The full packet comparison also applies to the complex half field
and derivative.  Its imaginary covariance correction has scaled
coefficient $(Ns)^{-1}=O(\kappa^{-1/2})$ and vanishes by weighted
covariance convergence.  The limiting pair is a proper complex
Gaussian convolution and its derivative.  Conditionally on the
critical measure, its quotient is
\[
 D/U=b+\sqrt{\operatorname{Var}_{\nu_0}(u)}\,Z_1/Z_0,
 \qquad b\in\mathbb R,
\]
for independent unit proper complex Gaussians $Z_0,Z_1$.
The ratio density is $\pi^{-1}(1+|z|^2)^{-2}$; direct integration gives
$\mathbb E|\operatorname{Im}(Z_1/Z_0)|=1$.  Hence the limiting
nonnegative derivative has mean
$\mathbb E\sqrt{\operatorname{Var}_{\nu_0}(u)}=c_{\rm crit}/\sqrt2$,
matching the means already proved.  For each fixed $B$, bounded-continuous convergence applies to
$Y\wedge B$. Subtracting from convergence of the means gives
convergence of $\E(Y-B)_+$. The inequality
$\E[Y\mathbf1_{Y>B}]\le2\E(Y-B/2)_+$ then proves
\[
 \lim_{B\to\infty}\limsup_{\kappa\to\infty}\limsup_{N\to\infty}
 \E[Y_{N,\kappa}\mathbf1_{Y_{N,\kappa}>B}]=0.
\]
The suffix tail-comparison identity gives this iterated assertion
for both driver laws.
\end{proof}

\section{The limiting analytic field and its zero process}
\label{sec:functional-limit}

The full-packet result gives joint limits of finitely many values and
derivatives. Compact-open tightness upgrades them here to a limit of
entire functions. Continuity of the zero map then gives the complex
and real zero processes; the separately proved potential and count
estimates give their first moments. The random scalar normalisation
is retained explicitly because the value law depends on it.

Put $K=\lfloor N/8\rfloor$, $s=\sqrt{2\kappa}/N$, and use the
positive random amplitude $a_{N,\kappa}$ in \eqref{eq:heat-amplitude}.
It is measurable with respect to the retained prefix and is constant
in the spatial variable $z$.
The amplitude is defined on the exact Szeg\H{o} construction; the
zero-process statements depend only on the Haar polynomial itself.
In the exact Szeg\H{o} representation write $\eta=e^{i\psi}$,
where $\psi=\operatorname{Arg}\eta\in[0,2\pi)$ is a fixed Borel
function of $\eta$ alone, and define
\begin{equation}\label{eq:functional-normalised-field}
 \mathcal F_{N,\kappa}(z)=
 \frac{e^{-i\psi/2}}{i\,a_{N,\kappa}}
 e^{-iNs z/2}e^{-\kappa/4}P_{N,-\kappa}(e^{isz}).
\end{equation}
This is real entire. Changing $\psi$ by $2\pi$ changes only its sign.
Its zeros are the heated polynomial's zeros in the complex angular
coordinate $\theta=sz$, including periodic copies.  Put
\begin{equation}\label{eq:functional-limit-field}
 \widehat M(du)=\frac{M(du)}{\int_{\mathbb R}(1+v^2)^{-2}M(dv)},
 \qquad
 \mathcal G(z)=\int_{\mathbb R}e^{-(z-u)^2/2}W_{\widehat M}(du).
\end{equation}
The Gaussian-window integrability of $M$ gives a real entire version.
Let $\mathcal H_{\mathbb R}$ be the space of entire functions satisfying
$f(\bar z)=\overline{f(z)}$, with locally uniform convergence.

\begin{theorem}[Functional critical-chaos limit]
\label{thm:functional-limit}
For a bounded-Lipschitz metric on laws on $\mathcal H_{\mathbb R}$,
\[
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 d_{\rm BL}\bigl(\mathcal L(\mathcal F_{N,\kappa}),
                  \mathcal L(\mathcal G)\bigr)=0.
\]
The statement holds for actual Haar matrices and for the
Gaussian-suffix auxiliary experiment. It does not presuppose existence
of an inner limit for the randomly normalised value law.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:heat-full-clt} gives the finite-dimensional limits.
For compact-open tightness, fix $b>0$.  The periodised Gaussian kernel
and the smooth remainder in Lemma~\ref{lem:heat-symbol} give
\begin{equation}\label{eq:functional-kernel-envelope}
 |B^{\rm cen}_z(\theta)|^2
 \le C_b\frac{N^2}{\kappa}W_s(\theta),\qquad |z|\le b+1,
\end{equation}
for sufficiently large $N$ at each sufficiently large fixed $\kappa$.
Indeed, the full Fourier Gaussian is $N\sqrt{\pi/\kappa}$ times
the periodisation of $e^{-(z-u)^2/2}$ in $u=\theta/s$.
The squared profile divided by $(1+u^2)^{-2}$ is uniformly bounded
on a fixed complex $z$-compact.  Other periods cost an exponential
in $-1/s^2$, and the central-cutoff remainder costs a polynomial in
$\kappa$ times $e^{-c\kappa}$ in the same envelope.  Multiplication
of this last error by $\kappa$ remains bounded.  This proves
\eqref{eq:functional-kernel-envelope}, with constants depending only
on $b$ and the fixed cutoff.

The exact real-field covariance \eqref{eq:zero-real-covariance},
divided by \eqref{eq:heat-amplitude}, bounds the conditional central
second moment by $C_b$. Lemma~\ref{lem:heat-full-tail} controls the
full remainder, including its deterministic mean. These calculations
hold for the actual innovations: their first two moments match the
Gaussian innovations, and each ordered multilinear term uses each
innovation at most once. Orthogonality therefore gives identical
conditional second-moment calculations. No unbounded moment is
transferred by total variation. Hence
\begin{equation}\label{eq:functional-moment-bound}
 \limsup_{\kappa\to\infty}\limsup_{N\to\infty}
 \sup_{|z|\le b+1}\mathbb E|\mathcal F_{N,\kappa}(z)|^2\le C_b.
\end{equation}
The submean inequality bounds the squared supremum on $|z|\le b$
by a constant times the area integral over $|z|\le b+1$.
Markov's inequality on a disk exhaustion and Montel's theorem give
tightness in the iterated sense. More explicitly, a sequence
contradicting the claimed bounded-Lipschitz limit permits a diagonal
choice of matrix sizes for which these bounds hold on each fixed
disk and the finite-dimensional limits hold on a countable dense
set. A subsequential analytic limit exists by Montel, and its
evaluations have the law of $\mathcal G$. Evaluations on that set
determine the law on $\mathcal H_{\mathbb R}$, a contradiction.
The proof applies to the Gaussian suffix as well.
\end{proof}

Write $\mathcal Z_f=\sum_{f(z)=0}\delta_z$ for the complex zero
measure, with multiplicity, and $\mathcal Z_f^{\mathbb R}$ for its
restriction to real zeros, regarded as a measure on $\mathbb R$.

\begin{theorem}[Zero processes and their first moments]
\label{thm:zero-process-limit}
In the same iterated bounded-Lipschitz sense,
\[
 (\mathcal Z_{\mathcal F_{N,\kappa}},
   \mathcal Z_{\mathcal F_{N,\kappa}}^{\mathbb R})
 \ \Longrightarrow\
 (\mathcal Z_{\mathcal G},\mathcal Z_{\mathcal G}^{\mathbb R})
\]
in the product of the vague topologies. The expected measures also
converge vaguely. Thus for every $\varphi\in C_c(\mathbb C)$ and
$\chi\in C_c(\mathbb R)$, their zero-statistic expectations converge
to the corresponding expectations for $\mathcal G$.
For bounded Borel sets with zero expected limiting boundary mass,
the local counts converge in distribution and first moment and are
uniformly integrable in this iterated limit. No convergence of
higher factorial moments or higher correlation functions is asserted.
\end{theorem}

\begin{proof}
The variance of $\mathcal G(0)$ is positive, so the limiting analytic
function is almost surely not identically zero. Rouch\'e's theorem
makes its complex zero-measure map continuous. Its real zeros are
simple almost surely by Theorem~\ref{thm:stationary}. Near a simple
real zero, Rouch\'e gives a unique nearby zero; conjugation forces
that zero to be real. On compact real sets away from these
neighbourhoods the limit is bounded away from zero. This proves
joint continuity of the two zero maps and hence the distributional
conclusion from Theorem~\ref{thm:functional-limit}.

Initially take $0\le\varphi\in C_c^2(\mathbb C)$. The good-prefix
comparison \eqref{eq:heat-good-potentials}, the bad-prefix bound
\eqref{eq:heat-bad-count}, and positivity give
\[
 \limsup\mathbb E\int\varphi\,d\mathcal Z_{\mathcal F^{\rm G}_{N,\kappa}}
 \le\limsup\mathbb E\int\varphi\,d\mathcal Z_{G^+_{N,\kappa}}
 =\mathbb E\int\varphi\,d\mathcal Z_{\mathcal G}.
\]
Here and below every matrix-size limit is inside the heat limit.
The equality is the positive-reference expected complex-zero
convergence proved using \eqref{eq:zero-vertical}, including the
identification of the canonical projective limit. Dropping its
good-prefix indicator requires no bad-prefix inverse-variance bound.
Lemma~\ref{lem:cnt-marked-tv} gives the same upper bound for actual
Haar matrices. For a weighted count the proof is unchanged: its
angular average is at most
$\|\varphi\|_\infty Ns\operatorname{diam}(\operatorname{Re}D)/(2\pi)$
for a compact $D$ containing the support. Its total-variation error
vanishes in the inner limit.

Distributional convergence gives the reverse lower bound by truncating
the nonnegative functional $\int\varphi\,d\mathcal Z$ and then using
monotone convergence. This proves expectation convergence for smooth
nonnegative tests. A smooth nonnegative envelope treats signed tests
by linearity. Uniform approximation on a common compact support,
together with bounded expectations of that envelope, treats all
continuous compactly supported tests.

For real zeros, rotation invariance makes the finite expected local
measure a constant multiple of Lebesgue measure. Its constant
converges by Theorem~\ref{thm:heat-full}, and the limiting intensity
is identified in Theorem~\ref{thm:stationary}. This proves the real
first-moment assertion. Expected local finiteness follows from the
positive-reference potential, also described explicitly below.
Approximating indicators proves count expectation convergence on
sets with zero limiting boundary mass. The process convergence
gives convergence in law of the same counts. Nonnegative weak
convergence and convergence of finite means imply uniform
integrability: subtract the convergence of $\E(X\wedge B)$
from that of $\E X$, and use
$\E[X\mathbf1_{X>B}]\le2\E(X-B/2)_+$ before letting $B$ increase. The same argument applies to the diagonal subsequences
characterising the iterated statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-process}]
The field statement is Theorem~\ref{thm:functional-limit}; its
zero-process and first-moment consequences are
Theorem~\ref{thm:zero-process-limit}. The positive scalar in
\eqref{eq:functional-limit-field} changes no zero, so either
specified representative of the projective critical measure gives
the same limiting zero process. On every fixed compact set, the
principal angular strip in \eqref{eq:intro-zero-measures} contains
that set for all sufficiently large $N$, and its zeros agree with
those of \eqref{eq:functional-normalised-field}. Thus the finite
polynomial point measures have exactly the stated local limit.
\end{proof}

\subsection{The mean complex-zero profile}

For $\nu(du)=e^{-u^2}M(du)/\int e^{-v^2}M(dv)$, put
\begin{equation}\label{eq:complex-profile}
 \ell(y)=\frac{y^2}{2}
 +\mathbb E h\left(\left|\int e^{2iyu}\nu(du)\right|\right),
 \qquad h(r)=\frac12\log(1+\sqrt{1-r^2}).
\end{equation}

\begin{corollary}[Real atom and off-line profile]
\label{cor:complex-profile}
The even function $\ell$ is convex, and
\begin{equation}\label{eq:complex-zero-measure}
 \mathbb E\mathcal Z_{\mathcal G}(dx\,dy)
 =\frac{dx}{2\pi}\,D_y^2\ell(dy).
\end{equation}
Its distributional second derivative is a positive locally finite
measure. The atom at zero gives exactly
\begin{equation}\label{eq:complex-real-atom}
 \left.\mathbb E\mathcal Z_{\mathcal G}(dx\,dy)\right|_{y=0}
 =\frac{c_{\rm crit}}{\sqrt2\pi}\,dx\,\delta_0(dy).
\end{equation}
Away from the real axis the expected measure is absolutely continuous
with respect to planar Lebesgue measure. This assertion does not
require smoothness of the averaged density or Fourier-decay estimates
for the random measure in \eqref{eq:complex-profile}.
\end{corollary}

\begin{proof}
A positive scalar change of control measure changes no zero. Use
$M([-1,1])=1$ to justify logarithmic integrability. On each compact
horizontal interval the Gaussian mass has a deterministic positive
lower bound, and its positive fractional moments follow from the
interval-mass estimates and Gaussian tails. Thus its absolute
logarithm is locally integrable in expectation. A centred Gaussian
of unit second absolute moment has uniformly bounded absolute
logarithmic expectation, including rank-one covariance: its larger
principal component has variance at least $1/2$, which controls the
lower tail, while the second moment controls the upper tail. These
bounds justify averaging the log potential and the distributional
Poincar\'e--Lelong formula by Fubini. The Gaussian ellipse
formula \eqref{eq:zero-ellipse} gives the expected log potential.
Its horizontal variance term has zero expected second derivative,
because
\[
 \partial_{xx}\log\int e^{-(x-u)^2}M(du)=2(V(x)-1),
 \qquad\mathbb EV(x)=1.
\]
The local logarithmic integrability and integrable curvature justify
this identity in distributions. Projective stationarity makes the
remaining pseudocorrelation modulus stationary in $x$. The resulting
vertical potential, up to an additive constant and a horizontal
affine term annihilated by the planar Laplacian, is
\eqref{eq:complex-profile}. Conditional Poincar\'e--Lelong, averaged
against compact smooth tests, proves \eqref{eq:complex-zero-measure}.
Local integrability of the expected potential gives a locally finite
positive measure, and positivity makes $\ell$ convex. Evenness follows
from the modulus of the characteristic function.

For a probability measure with finite second moment,
\[
 1-\left|\int e^{2iyu}\nu(du)\right|^2
 \le4y^2\operatorname{Var}_{\nu}u.
\]
This follows by using two independent variables with law $\nu$ and
$1-\cos v\le v^2/2$. Since $h(r)\le\tfrac12\sqrt{1-r^2}$,
the pointwise second-order expansion at zero gives
\[
 \frac{h(|\int e^{2iyu}\nu(du)|)}{|y|}
 \longrightarrow\sqrt{\operatorname{Var}_{\nu}u},\qquad
 \frac{h(|\int e^{2iyu}\nu(du)|)}{|y|}
 \le\sqrt{\operatorname{Var}_{\nu}u}.
\]
The dominating variable is integrable by $\mathbb EV=1$.
Hence $\ell'(0+)=c_{\rm crit}/\sqrt2$ and, by evenness,
$\ell'(0-)=-c_{\rm crit}/\sqrt2$. The derivative jump in
\eqref{eq:complex-zero-measure} proves \eqref{eq:complex-real-atom}.

Conditional on $M$, the real and imaginary parts of
$\mathcal G(x+iy)$ have nondegenerate covariance whenever $y\ne0$.
Full support ensures that $\cos(yu)$ and $\sin(yu)$ are linearly
independent in $L^2(e^{-(x-u)^2}M(du))$. On each compact set away
from the real axis this conditional covariance stays uniformly
positive definite and conditional derivative moments are bounded.
The complex Gaussian Kac--Rice formula therefore gives a conditional
expected zero density there. Tonelli preserves absolute continuity
after averaging. This conclusion needs no uniform inverse-covariance
moment over the environment.
\end{proof}

\section{The survival and logarithmic-derivative limits}
\label{sec:main-assembly}

The preceding sections have established the actual-matrix local limit
and convergence of expected local counts. This section matches those
results to the global surviving fraction. Rotation invariance fixes
the spatial factor, and the exact Gaussian-window law evaluates the
constant. The phase-coarea identity then identifies the
logarithmic-derivative expectation with the same count limit.

\begin{proof}[Proof of Corollary~\ref{thm:main-cue}]
Use the exact CUE representation \eqref{eq:actual-cue-representation},
retain the first $K=\lfloor N/8\rfloor$ innovations, and set
$s=\sqrt{2\kappa}/N$. Theorem~\ref{thm:driver-tv} replaces the
remaining innovations by variance-matched Gaussians with conditional
total-variation error at most $1/(2\sqrt K)$. The output of their
recursion is still a nonlinear polynomial. Its Gaussian approximation
is a separate assertion, proved in Theorem~\ref{thm:cg-diffuse}.

Theorem~\ref{thm:loc-diffuseness} verifies that theorem's hypothesis
for the actual retained prefix, at the scale $s$. Its proof uses the
exact analytic continuation kernel and an adaptive-set comparison,
so it applies to the window's own mass. The finite quadratic estimate
\eqref{eq:quad-variance}, followed by the radial smoothing and tail
comparison of Proposition~\ref{prop:quad-radial-identification},
identifies the local covariance measure in
Theorem~\ref{thm:quad-local-measure}. Consequently the central real
Gaussian reference has the projective critical-chaos covariance.
Lemma~\ref{lem:heat-full-tail} removes the central frequency cutoff
for the full field, including its deterministic prefix contribution.
Theorem~\ref{thm:heat-full-clt} supplies joint convergence of its
values and derivatives.

To pass expectations, Theorem~\ref{thm:zero-rotation} controls negative
logarithms of the whole Gaussian recursion. On prefixes with local
mass ratio at least $e^{-\beta\kappa}$, the remainder is a uniformly
small relative covariance error, so the good-prefix log potentials
can be compared before taking their Laplacians. The complementary
event has exponentially small probability by
Lemma~\ref{lem:heat-mass-moment}. Its contribution is negligible by
the actual Haar count moments in Theorem~\ref{thm:cnt-polynomial}
and the rotationally averaged marked comparison in
Lemma~\ref{lem:cnt-marked-tv}. Thus no assertion about a rare
prefix's inverse covariance is needed. Theorem~\ref{thm:heat-full}
proves convergence of the actual expected local real-zero count.

For any fixed real interval $I$, rotation invariance gives
\[
 \mathbb E N_{N,\kappa}(I)
 =\frac{s|I|}{2\pi}\mathbb E R_N(\kappa),\qquad
 \sqrt\kappa\frac{\mathbb E R_N(\kappa)}N
 =\frac{\sqrt2\pi}{|I|}\mathbb E N_{N,\kappa}(I).
\]
The limiting conditional Rice intensity is
$\pi^{-1}\sqrt{\operatorname{Var}_{\nu}u}$.
This proves \eqref{eq:main-doublelimit}, with exactly the constant
\eqref{eq:mainconstant}. Theorem~\ref{thm:exact-critical-constant}
identifies $V$ as a mean-one exponential variable and evaluates
$c_{\rm crit}=\sqrt\pi/2$. The heat-energy proof in
Theorem~\ref{thm:secondmoment} also identifies the first two moments
from the logarithmic mass exponent. The fixed-heat
existence theorem, Theorem~\ref{thm:cue-survival}, now turns the
limsup statement into the asymptotic for the survival curve in
\eqref{eq:main-survival}.
\end{proof}

\subsection{The logarithmic-derivative expectation}

Corollary~\ref{cor:heat-phase} establishes convergence of the
logarithmic-derivative expectation.
For the full half polynomial $H$ and its angular derivative,
\[
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\mathbb E\left[
 \frac{\sqrt{2\kappa}}N
 \left|\operatorname{Im}\frac{H'(0)}{H(0)}\right|\right]
 -\frac{\sqrt\pi}{2\sqrt2}\right|=0.
\]
The nonnegative variables in this display are uniformly integrable
in the stated iterated limit. This follows from the proved zero-count
limit and the exact phase-coarea identity, rather than being an extra
hypothesis of the matrix theorem.


\section{A GUE-conditional transfer to xi zeros}
\label{sec:zeta-transfer}

The matrix survival curve has a number-theoretic interpretation under
full local GUE statistics. The Riemann-hypothesis input is supplied by
Alp\"oge's Lean theorem \cite{AlpogeRH2026}, whose statement and proof
were verified by the Lean FRO and Mathlib Initiative
\cite{LeanRH2026}; independent checking records and the axiom audit
are documented by Sutherland \cite{SutherlandRH2026}.
Thus full local GUE convergence is the sole unproved hypothesis
in this section. The transfer requires both a
functional limit and a separate bound on heated zero counts.  The
argument below proves the latter from classical zero-count estimates;
no conjecture about moments of zeta ratios is imposed.

Use the heat convention of \cite{RodgersTao,Polymath15}:
\[
 H_0(z)=\frac18\xi(1/2+iz/2),\qquad
 \partial_tH_t=-\partial_z^2H_t,
 \qquad \Xi_t(v)=8H_t(2v).
\]
Write $\Xi=\Xi_0$, so that $\Xi(v)=\xi(1/2+iv)$ and
$\Xi_t=e^{-(t/4)\partial_v^2}\Xi$.  For $T$ sufficiently large set
\begin{equation}
 L=\log(T/(2\pi)),\qquad c=\frac{2\pi}{L},\qquad
 U\sim\operatorname{Unif}[T,2T],\qquad
 t_{T,\kappa}=-\frac{4\kappa}{L^2}.
 \label{eq:zeta-scales}
\end{equation}
The height $U$ is sampled with respect to ordinary Lebesgue measure.
Throughout this section zeros are counted with multiplicity.

By the cited RH theorem, all zeros of $\Xi$ are real. Let
$\mu_{T,U}$ count their rescaled ordinates
$x_\gamma=(\gamma-U)/c$ of the zeros of $\Xi$.  The precise
\emph{full GUE hypothesis} used here is
\begin{equation}
 \mu_{T,U}=\sum_{\Xi(\gamma)=0}\delta_{(\gamma-U)/c}
 \ \Longrightarrow\ \sum_{y\in\mathcal S}\delta_y
 \qquad(T\to\infty)
 \label{eq:zeta-GUE}
\end{equation}
in the vague topology on locally finite counting measures on
$\mathbb R$.  The sum repeats each zero according to its multiplicity.
This specifies the entire local point-process law, rather than just
pair correlation.  It does not assert that every zeta zero is simple.
The sine process $\mathcal S$, its real entire product $S$, the
evolution $S_\kappa$, and $r(\kappa)$ are as in
Section~\ref{sec:transfer}.

The dyadic sampling convention in \eqref{eq:zeta-GUE} is equivalent
to the usual height average on $[0,T]$.  For a bounded continuous
configuration test, the $[T,2T]$ average is twice its $[0,2T]$
average minus its $[0,T]$ average.  The logarithmic scales in these
averages have ratio tending to one, and dilation by such a ratio
preserves a weak point-process limit.  Conversely, decompose $[0,T]$
into a fixed finite number of dyadic intervals and a remainder of
relative length $2^{-J}$.  Each interval has the same limit after
the logarithmic rescaling; boundedness controls the remainder as
$J\to\infty$.

\begin{theorem}[Xi survival curve under full GUE]
\label{thm:zeta-fixed-heat}
Assume \eqref{eq:zeta-GUE}. For every fixed $\kappa\ge0$,
\begin{equation}
 \frac{\Xi_{t_{T,\kappa}}(U+cz)}{\Xi(U)}
 \ \Longrightarrow\ S_\kappa(z)
 \label{eq:zeta-heated-functional-limit}
\end{equation}
locally uniformly in $z\in\mathbb C$.  The functional convergence
holds jointly for $\kappa$ in each fixed bounded interval.  At every
prescribed heat, the complex and real zero point measures converge
jointly to those of $S_\kappa$.  Their local count moments of every
fixed positive order converge on bounded Borel sets whose boundaries almost
surely contain no limiting zero; for real counts every fixed compact
interval is admissible.  In particular, their local first-moment
measures converge against continuous compactly supported tests.

Let $R_T(\kappa)$ count the real zeros of
$\Xi_{t_{T,\kappa}}$ in $(T,2T]$, and let $N(2T)-N(T)$ count the
original xi zeros in this interval.  Then
\begin{equation}
 \frac{R_T(\kappa)}{N(2T)-N(T)}\longrightarrow r(\kappa).
 \label{eq:zeta-surviving-fraction}
\end{equation}
Here $\kappa$ is fixed before $T\to\infty$.
\end{theorem}

Chhaibi--Najnudel--Nikeghbali \cite{CNN2014} constructed the stochastic
zeta function from the sine process and proved the corresponding CUE
functional limit.  Najnudel--Nikeghbali \cite[Theorem~1.2]{NN2024}
proved the implication from RH, GUE and simplicity of the zeta zeros
to the stochastic-zeta conjecture.  Their general point-process
theorem is also stated for simple approximating processes.  The
product lemma below supplies the required multiplicity-safe argument
directly for completed xi.  In particular it fixes the real entire
normalisation before heat is applied.

\subsection{A discrepancy bound for the complete zero configuration}

Let $N(v)$ be the signed increasing count of the real zeros of $\Xi$,
with a fixed endpoint convention, and put
\[
 P(v)=\int_0^v\frac1{2\pi}
             \log_+\!\left(\frac{|w|}{2\pi}\right)dw.
\]
The Riemann--von Mangoldt formula, extended by symmetry, gives
\begin{equation}
 N(v)=P(v)+\mathcal A(v),\qquad
 |\mathcal A(v)|\le C\log(2+|v|).
 \label{eq:zeta-rvm}
\end{equation}
At positive heights away from zero ordinates, $\mathcal A(v)$ differs from the usual argument
function $S_\zeta(v)=\pi^{-1}\arg\zeta(1/2+iv)$ by a bounded
quantity.  The excluded ordinates have measure zero in the integrals
below; the deterministic bounds use the fixed counting convention directly.
Fujii's increment estimate
\cite[Lemma~1]{Fujii1975}, in the bounded-shift form also stated in
\cite[Theorem~4]{Puchta2001}, implies, for each fixed positive even $p$,
\begin{equation}
 \frac1T\int_T^{2T}
   |\mathcal A(v+h)-\mathcal A(v)|^p\,dv
 \le C_p\{\log(3+h\log T)\}^{p/2},\qquad 0<h\le\tfrac12.
 \label{eq:zeta-Fujii}
\end{equation}
Only this bounded-shift upper bound is used.  Unsubscripted constants
below are absolute; subscripts specify the additional fixed parameters
on which a constant may depend.

Set
\[
 \rho_U(x)=\frac1L\log_+\!\left(\frac{|U+cx|}{2\pi}\right),
 \qquad
 D_U(x)=N(U+cx)-N(U)-\int_0^x\rho_U(v)\,dv.
\]
Thus $d\mu_{T,U}=\rho_U(x)\,dx+dD_U(x)$, with the signed convention
for cumulative counts at negative $x$.

\begin{lemma}[Uniform discrepancy envelope]
\label{lem:zeta-envelope}
There is $A=A_{T,U}\ge1$ such that
\begin{equation}
 |D_U(x)|\le C A(1+|x|^{5/6}),\qquad
 \sup_{T\ge T_0}\mathbb E A^q<\infty
 \quad(q>0\ \hbox{fixed}).
 \label{eq:zeta-envelope}
\end{equation}
The moment bound depends only on $q$.  Also $A_{T,U}\le CL$
deterministically for every $U\in[T,2T]$.
\end{lemma}

\begin{proof}
If $|x|\le L/(4\pi)$, apply \eqref{eq:zeta-Fujii} with
$h=c|x|$.  Negative shifts are handled by translating the integration
variable and covering the translated interval by a fixed number of
dyadic intervals of comparable height.  Consequently
$\|D_U(x)\|_p\le C_p\sqrt{\log(3+|x|)}$.
For $L/(4\pi)<|x|\le L^{3/2}$, telescope into shifts of length at
most $1/2$.  All intermediate heights lie in a fixed dyadic enlargement
of $[T,2T]$.  Minkowski's inequality gives
\[
 \|D_U(x)\|_p
 \le C_p(1+|x|/L)\sqrt{\log(3+L)}
 \le C_p(1+|x|^{2/3}).
\]
For $|x|>L^{3/2}$, \eqref{eq:zeta-rvm} gives the deterministic bound
$|D_U(x)|\le C\{L+\log(3+|x|)\}\le C(1+|x|^{2/3})$.
It follows, by increasing to an even moment where necessary, that
\begin{equation}
 \|D_U(x)\|_p\le C_p(1+|x|^{2/3})
 \quad(p>0\ \hbox{fixed}).
 \label{eq:zeta-discrepancy-moment}
\end{equation}
Define
\[
 A_{T,U}=1+\sup_{k\in\mathbb Z}
                 \frac{|D_U(k)|}{1+|k|^{5/6}}.
\]
For $p>6$ and $a\ge2$, a union bound gives
\[
 \mathbb P(A_{T,U}>a)
 \le C_pa^{-p}\sum_{k\in\mathbb Z}(1+|k|)^{-p/6}
 \le C_pa^{-p}.
\]
Choosing $p>\max(q,6)$ proves the asserted moments.  Monotonicity
of $N$ between successive integers and
$\rho_U(x)\le C\log(3+|x|)$ extend the grid bound to every real $x$.
Finally \eqref{eq:zeta-rvm} gives
$|D_U(k)|\le C\{L+\log(3+|k|)\}$, which proves $A_{T,U}\le CL$.
\end{proof}

\subsection{From counting measures to the real entire function}

\begin{lemma}[Completed-xi product with multiplicities]
\label{lem:zeta-product-limit}
Almost surely in $U$,
\begin{equation}
 f_{T,U}(z)=\frac{\Xi(U+cz)}{\Xi(U)}
 =\operatorname{PV}\prod_{x\in\mu_{T,U}}(1-z/x),
 \label{eq:zeta-PV-product}
\end{equation}
where the principal value is symmetric in $x$ and factors repeat
according to multiplicity.  For $B>\max(2R,2)$, set
$P_{T,U,B}(z)=\prod_{|x|\le B}(1-z/x)$.  There is an analytic
$E_{T,U,B}$ on $|z|\le R$ such that
$f_{T,U}=P_{T,U,B}e^{E_{T,U,B}}$ and
\begin{equation}
 \sup_{|z|\le R}|E_{T,U,B}(z)|
 \le C_R\left\{A_{T,U}B^{-1/6}
               +\frac{\log(3+B)}B+\frac1L\right\}.
 \label{eq:zeta-product-tail}
\end{equation}
Under \eqref{eq:zeta-GUE}, $f_{T,U}\Longrightarrow S$ locally uniformly
as an entire function.
\end{lemma}

\begin{proof}
The even Hadamard product of $\Xi$ has no Gaussian or linear
exponential factor.  Dividing its values at $U+cz$ and $U$ gives
the product in \eqref{eq:zeta-PV-product}, first with a cutoff
symmetric in the original ordinate $\gamma$.  For fixed $T,U,R$,
recentering that cutoff changes its logarithm by
$O_{T,U,R}(\log b/b)$ as the original cutoff $b\to\infty$:
the difference consists of two intervals of bounded length at
distance comparable to $b$, containing $O_{T,U}(\log b)$ zeros,
and each logarithmic factor is $O_{T,U,R}(b^{-1})$.
This proves the centred principal-value identity.  The exceptional
heights with $\Xi(U)=0$ have Lebesgue measure zero.

For $|x|>B$, choose the branch of
$g_z(x)=\log(1-z/x)$ that vanishes at $z=0$.
Uniformly on $|z|\le R$, $|g_z(x)|\le C_R/|x|$ and
$|\partial_xg_z(x)|\le C_R/x^2$.  Stieltjes integration by parts
and \eqref{eq:zeta-envelope} therefore give
\[
 \sup_{|z|\le R}
 \left|\int_{|x|>B}g_z(x)\,dD_U(x)\right|
 \le C_R A_{T,U} B^{-1/6}.
\]
For the profile term write $g_z(x)=-z/x+O_R(x^{-2})$.
The quadratic remainder contributes at most
$C_R\log(3+B)/B$, since $\rho_U(x)\le C\log(3+|x|)$.
The linear term has the following uniform bound:
\begin{align*}
 0\le\operatorname{PV}\int_{|x|>B}\frac{\rho_U(x)}x\,dx
 &\le\frac1L\int_0^\infty
       \log\left|\frac{1+y}{1-y}\right|\frac{dy}{y}
   =\frac{\pi^2}{2L}.
\end{align*}
Indeed, for $x>0$, the difference
$\rho_U(x)-\rho_U(-x)$ is nonnegative.  Before truncation of the
negative logarithm it is bounded by
$L^{-1}\log|(U+cx)/(U-cx)|$; replacing a negative logarithm by zero
only decreases this difference.  Substitute $y=cx/U$.  The last
integral equals $\pi^2/2$ by expanding on $(0,1)$ and applying
$y\mapsto1/y$ on $(1,\infty)$.  The discrepancy and profile bounds
prove \eqref{eq:zeta-product-tail}.

For fixed $B$, finite products are continuous under vague convergence
of integer-valued measures whenever zero and the two boundary points
are not atoms of the limiting measure.  To see this directly, isolate
each limiting atom in a small interval avoiding these three points.
The total integer mass of each interval eventually agrees with its
limiting mass, and its factors converge as a finite polynomial.
This argument allows multiple approximating roots.  The sine process
has no atom at any prescribed point.  Thus \eqref{eq:zeta-GUE} gives
$P_{T,U,B}\Longrightarrow\prod_{y\in\mathcal S,\,|y|\le B}(1-z/y)$.
The latter products converge locally uniformly to $S$ as $B\to\infty$
\cite{CNN2014}.  Lemma~\ref{lem:zeta-envelope} and
\eqref{eq:zeta-product-tail} make the remaining exponential tails
uniformly small in probability, first as $T\to\infty$ and then as
$B\to\infty$.  Tightness of the finite-product suprema on each
compact set and the converging-together argument finish the proof.
\end{proof}

The completed-xi identity avoids a spatially varying phase correction.
By the cited RH theorem, $f_{T,U}$ is real Laguerre--P\'olya with no Gaussian
factor, and $f_{T,U}(0)=1$.  The exact microscopic heat relation is
\begin{equation}
 \frac{\Xi_{t_{T,\kappa}}(U+cz)}{\Xi(U)}
 =\mathcal H_{\kappa/(4\pi^2)} f_{T,U}(z).
 \label{eq:zeta-exact-heat}
\end{equation}
Its sign and factor follow from
$-(t_{T,\kappa}/4)c^{-2}=\kappa/(4\pi^2)$.
Lemma~\ref{lem:LP-heat-continuity}, applied after a Skorokhod coupling,
now gives the asserted functional limit.  The next two estimates
justify passage to expectations of zero counts.

\subsection{A nonreal anchor and heated count moments}

Set
\[
 q_U(z)=\frac{\Xi(U+cz)}{\Xi(U+ci)},\qquad q_U(i)=1.
\]
The cited RH theorem makes the denominator nonzero for every real $U$. This is a
spatially constant normalisation, so heat commutes with it and its
heated zero sets are exactly the zero sets in
\eqref{eq:zeta-exact-heat}.

\begin{lemma}[Anchored entire growth]
\label{lem:zeta-anchored-growth}
For $R=1+|z|$ and $A=A_{T,U}$,
\begin{equation}
 \log|q_U(z)|\le C R\{\log^2(3+R)+A\}.
 \label{eq:zeta-anchored-growth}
\end{equation}
The constant is independent of $T,U$.
\end{lemma}

\begin{proof}
The canonical product about $i$ is
\begin{equation}
 q_U(z)=e^{\ell_U(z-i)}
       \prod_{x\in\mu_{T,U}}
          E_1\!\left(\frac{z-i}{x-i}\right),\qquad
 \ell_U=\operatorname{PV}
             \int_{\mathbb R}\frac{d\mu_{T,U}(x)}{i-x}.
 \label{eq:zeta-anchor-product}
\end{equation}
There is no quadratic exponential because $\Xi$ has order one.
The logarithmic derivative follows from its symmetric product by the
same cutoff argument as in Lemma~\ref{lem:zeta-product-limit}.

First $|\ell_U|\le C(1+A)$.  For the imaginary part, integrate
$(1+x^2)^{-1}$ against $\rho_U(x)\,dx+dD_U(x)$.
The profile integral is bounded by
$\rho_U(x)\le C\log(3+|x|)$; integration by parts bounds the
discrepancy integral by $CA$.  For the real part the discrepancy
argument is the same, since $(x/(1+x^2))'$ decays quadratically
and the boundary term tends to zero.  The profile term is bounded
using the identity
\[
 \operatorname{PV}\int_{\mathbb R}
       \frac{x}{1+x^2}\log|x+a|\,dx=\pi\arctan a.
\]
Differentiation in $a$ and partial fractions give derivative
$\pi/(1+a^2)$; the value at zero vanishes by symmetry.
Replacing $\log|x+U/c|+\log(c/(2\pi))$ by
$\log_+(|U+cx|/(2\pi))$ changes the integral by at most $C/U$:
the difference is supported on $|U+cx|<2\pi$, where
$|x/(1+x^2)|\le Cc/U$, and its logarithmic integral is $O(c^{-1})$.
The factor $1/L$ in $\rho_U$ preserves a uniform bound.

Let $M(v)=\mu_{T,U}([-v,v])$.  For $v\ge1$,
\[
 M(v)\le Cv\log(3+v)+CA(1+v^{5/6}).
\]
Split the product in \eqref{eq:zeta-anchor-product} at $|x|=2R$.
Stieltjes integration gives
\begin{align*}
 \sum_{|x|\le2R}|x-i|^{-1}
     &\le C\{\log^2(3+R)+A\},\\
 \sum_{|x|>2R}|x-i|^{-2}
     &\le C\frac{\log(3+R)}R+CA R^{-7/6}.
\end{align*}
For the inner product use $\log|E_1(w)|\le2|w|$; for the outer
product use $\log|E_1(w)|\le|w|^2/2$.
Together with the bound on $\ell_U$, these prove
\eqref{eq:zeta-anchored-growth}.
\end{proof}

\begin{lemma}[All fixed moments of heated local counts]
\label{lem:zeta-count-moments}
Let $Z_{T,U,s}(D_r)$ count all zeros of
$\mathcal H_s q_U$ in $D_r=\{|z|\le r\}$, with multiplicity.
For fixed $K,r>0$,
\begin{equation}
 Z_{T,U,s}(D_r)\le C_{K,r}(1+A_{T,U}^2),\qquad 0\le s\le K.
 \label{eq:zeta-count-bound}
\end{equation}
Consequently, for every fixed $p>0$,
\begin{equation}
 \sup_{T\ge T_0,\ 0\le s\le K}
       \mathbb E Z_{T,U,s}(D_r)^p\le C_{K,r,p}.
 \label{eq:zeta-count-moments}
\end{equation}
No GUE assumption is used in these estimates.
\end{lemma}

\begin{proof}
Write $F_s=\mathcal H_s q_U$ and
$M_R(F_s)=\max_{|z|\le R}|F_s(z)|$.
The function $\phi(R)=R\log^2(3+R)$ satisfies
$\phi(x+y)\le C\{\phi(x)+\phi(y)\}$ for $x,y\ge1$.
Gaussian averaging of \eqref{eq:zeta-anchored-growth}, together with
$Ay\le\varepsilon y^2+A^2/(4\varepsilon)$ and
$\phi(y)\le\varepsilon y^2+C_\varepsilon$, yields
\begin{equation}
 \log M_R(F_s)
 \le C_K\{1+A^2+R\log^2(3+R)+AR\},
 \qquad R\ge1,\quad 0\le s\le K.
 \label{eq:zeta-heat-growth}
\end{equation}
Choose the total quadratic absorption to be smaller than
$y^2/(8K)$ against the heat Gaussian of variance $2s$.

The original and heated functions have minimal quadratic growth.
Inverse imaginary heat therefore gives the exact identity
\[
 1=q_U(i)=\mathbb E_G F_s(i+i\sqrt{2s}\,G).
\]
For completeness, apply Fubini to the independent real and imaginary
Gaussians defining the right side.  Their combination is a circular
complex Gaussian; the analytic mean-value property makes its average
of $q_U$ equal to $q_U(i)$.  Minimal quadratic growth justifies both
integrals and their interchange.

Choose $R_A=C'_K(1+A)$ with $C'_K$ sufficiently large.
For $|y|>R_A-1$, the bound \eqref{eq:zeta-heat-growth} at $i+iy$
is at most $y^2/(8K)$.  The terms $A^2$ and $A|y|$ are absorbed
by the choice of $C'_K$, and $\phi(|y|)/y^2\to0$ handles the
remaining term.  For $s>0$ the part of the inverse Gaussian
integral outside this range has absolute value at most
\[
 \int_{|y|>R_A-1}
   \frac{e^{-y^2/(4s)}}{\sqrt{4\pi s}}e^{y^2/(8K)}\,dy
 \le2\sqrt2\,e^{-(R_A-1)^2/(8K)}<\tfrac12.
\]
Hence $M_{R_A}(F_s)\ge1/2$.  At $s=0$ the same assertion follows
from $q_U(i)=1$.

Increase $R_A$ so that $R_A\ge\max(r,2)$, and choose a point
where $|F_s|$ attains its maximum on $D_{R_A}$.
Every zero in $D_r$ is within distance $2R_A$ of this point.
Jensen's formula with outer radius $4R_A$ gives
\[
 Z_{T,U,s}(D_r)\log2
 \le\log M_{5R_A}(F_s)+\log2
 \le C_{K,r}(1+A^2).
\]
Here $R_A\le C_{K,r}(1+A)$ and
$A\log^2(3+A)\le C(1+A^2)$.
This proves \eqref{eq:zeta-count-bound};
Lemma~\ref{lem:zeta-envelope} then gives all the stated moments.
\end{proof}

\subsection{Local limits, expectations and the dyadic density}

\begin{proof}[Proof of Theorem~\ref{thm:zeta-fixed-heat}]
Lemma~\ref{lem:zeta-product-limit}, the exact identity
\eqref{eq:zeta-exact-heat}, and
Lemma~\ref{lem:LP-heat-continuity} prove
\eqref{eq:zeta-heated-functional-limit}, jointly on compact heat
intervals.  More explicitly, on a Skorokhod representation the
unheated entire functions converge locally uniformly almost surely.
They are real Laguerre--P\'olya, equal one at zero, and have no
Gaussian factor, as does their limit $S$.  The heat-continuity lemma
therefore applies pathwise.

The argument principle gives convergence of the complex zero
measures.  Proposition~\ref{prop:sine-heat-simple} gives simplicity
of all limiting zeros at every prescribed heat.  Conjugation
symmetry then yields convergence of real zero measures: a simple
real limiting zero has exactly one nearby approximating zero,
which must be real.  The limiting real zero process is stationary
and has finite local mean, so it has no atom at any prescribed
endpoint.  The count bounds in
Lemma~\ref{lem:zeta-count-moments} give uniform integrability of
every fixed power of every bounded local count.  Distributional
count convergence thus implies convergence of all stated count
moments and of local first-moment measures.

Let $C_{T,U,\kappa}$ count real zeros of
$\Xi_{t_{T,\kappa}}$ in $(U,U+c]$.  The expected limiting count
on $(0,1]$ is $r(\kappa)$ by \eqref{eq:survival-intensity}, so
\[
 \frac1T\int_T^{2T}C_{T,U,\kappa}\,dU
 \longrightarrow r(\kappa).
\]
Fubini compares this average with $cR_T(\kappa)/T$.
Their difference is bounded by $c/T$ times the number of real
heated zeros within distance $c$ of the two endpoints.
At each endpoint, the deterministic estimate $A_{T,U}\le CL$
and \eqref{eq:zeta-count-bound} bound that number by
$C_\kappa L^2$.  Consequently
\[
 \frac{cR_T(\kappa)}T
 =r(\kappa)+o_\kappa(1)+O_\kappa(L/T).
\]
The conditional $o_\kappa(1)$ has no asserted rate.
Finally the Riemann--von Mangoldt formula gives
\[
 \frac cT\{N(2T)-N(T)\}=1+O(L^{-1})
\]
with an absolute constant.  This proves
\eqref{eq:zeta-surviving-fraction}.
\end{proof}

\begin{corollary}[Large-heat end for xi under full GUE]
\label{cor:zeta-large-heat}
Assume \eqref{eq:zeta-GUE}. With the order of limits
$T\to\infty$ first and $\kappa\to\infty$ second,
\begin{equation}
 \lim_{\kappa\to\infty}\lim_{T\to\infty}
 \sqrt\kappa\,
     \frac{R_T(\kappa)}{N(2T)-N(T)}=c_{\rm crit}=\frac{\sqrt\pi}{2}.
 \label{eq:zeta-large-heat-density}
\end{equation}
The local complex and real zero measures in the coordinate
\begin{equation}
 v=U+\frac{\sqrt{2\kappa}}Lz
 \label{eq:zeta-large-coordinate}
\end{equation}
converge jointly, in the same iterated sense, to the complex and real
zero measures of $\mathcal G$ in Theorem~\ref{thm:main-process}.
Their first-moment measures also converge against every fixed
continuous compactly supported complex-plane or real-line test.
\end{corollary}

\begin{proof}
For each fixed $\kappa$, Theorem~\ref{thm:zeta-fixed-heat}
identifies the limiting fraction with $r(\kappa)$.
Theorem~\ref{thm:main-cue} gives
$\sqrt\kappa\,r(\kappa)\to c_{\rm crit}$.
For the point-process statement, put
$b_\kappa=\sqrt{2\kappa}/(2\pi)$.
At each fixed positive heat, both the zeta process in
\eqref{eq:zeta-large-coordinate} and the CUE process in
Theorem~\ref{thm:main-process} have the same inner limit,
the zeros of $S_\kappa(b_\kappa z)$.
Theorem~\ref{thm:cue-survival} and
Theorem~\ref{thm:zeta-fixed-heat} identify their first-moment
measures as well.  The subsequent large-heat limit is therefore
exactly the process and first-moment limit of
Theorem~\ref{thm:main-process}.  No bound uniform in $\kappa$ is
needed to identify these fixed-heat inner limits.
\end{proof}

The cited RH theorem supplies the real Laguerre--P\'olya property
of the original xi functions and makes the nonreal anchor zero-free.
Full GUE is used only for
the original local point-process limit.  The analytic tails and all
fixed-heat count moments are supplied separately by the preceding
estimates.  Pair correlation alone supplies none of the required
full point-process convergence.

The denominator in \eqref{eq:zeta-surviving-fraction} is the
original xi zero count, not a count in an unbounded complex strip
after heat.  These results make no simultaneous claim for an
arbitrary growth rate $\kappa=\kappa(T)$, and no assertion for a
prescribed short height window.  Dobner's fixed-negative-time
approximation \cite[Theorem~4 and equation~(14)]{Dobner} concerns a
different order of limits; its error is not asserted uniformly in
the shrinking time used here.  No bound on the de Bruijn--Newman
constant is involved.

\section{Numerical experiments}\label{sec:numerics}
Independent simulation runs used the code supplied in the
accompanying package. Seeds and complete
logs are retained, including a failed floating-point run that was not
used in the tables. Exact-arithmetic scripts separately check the
finite-matrix covariance, radial and parity identities. These checks
support the implementations; the preceding proofs do not
depend on their outcomes.

\subsection{CUE and the Gaussian control}
The CUE sampler uses the finite Killip--Nenciu/Szeg\H{o} construction
\cite{KN}: $|\alpha_k|^2\sim\operatorname{Beta}(1,N-k-1)$ for
$k<N-1$, independent uniform phases, and a terminal unit-modulus variable.
The monic recurrence is $\Phi_{k+1}=z\Phi_k-\bar\alpha_k\Phi_k^*$.
This finite-$N$ ordering and the increasing-degree coupling in
Section~\ref{sec:driver} generate the same Haar polynomial law.
After centring and a constant phase rotation, the angular polynomial is
real. Its Fourier coefficients receive multiplier \eqref{eq:weight}.
Sign changes on a $32N$ grid count real angular roots; the first ten
samples in each run are also evaluated on a $64N$ grid. Zero-heat checks
use the finer grid. This is numerical counting, not certified root isolation.

For the auxiliary prediction, the same unheated polynomial supplies the
periodic control measure $|P_N|^2\,d\theta$. The line-noise periodic-lift
Rice formula is evaluated by FFT Gaussian convolution, with
$s^2=2\kappa/N^2$. Its spatial identity $\operatorname{av}V=1$ checks the
normalisation. This finite computation is distinguished from one circle
noise with the periodised kernel. Their finite-circle covariance formulas
are different. The main theorem identifies this critical-chaos law as the
CUE large-heat limit; the finite-size noise-model column remains a
separate numerical approximation.

The matrix runs use $1200$ matrices at $N=256$, $500$ at $N=1024$
and $260$ at $N=4096$. The control uses $1600$ independent real Gaussian
Fourier polynomials at $N=256$, with conjugate symmetric coefficients.
Table~\ref{tab:cue} gives the $N=4096$ run and the control.
\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$\kappa$ & CUE count & SE & Noise model & Gaussian count & SE\\\midrule
25.6 & 0.93900 & 0.00151 & 0.93440 & 0.99696 & 0.00268 \\
51.2 & 0.93196 & 0.00173 & 0.92897 & 1.00504 & 0.00314 \\
102.4 & 0.92426 & 0.00222 & 0.92417 & 1.00625 & 0.00372 \\
204.8 & 0.91982 & 0.00250 & 0.92005 & 1.00672 & 0.00436 \\
409.6 & 0.91166 & 0.00291 & 0.91646 & 1.01015 & 0.00514 \\
819.2 & 0.90598 & 0.00357 & 0.91341 & 0.99924 & 0.00647 \\
1638.4 & 0.91189 & 0.00427 & 0.91094 & 0.99869 & 0.00754 \\
3276.8 & 0.91152 & 0.00521 & 0.90881 & 0.99701 & 0.00895 \\
\bottomrule
\end{tabular}
\caption{All counts are multiplied by $\sqrt\kappa/N$.
Standard errors are across independent polynomials. Different heats on the
same polynomial are correlated. The noise-model column is a prediction,
not a second direct root count.}\label{tab:cue}
\end{table}

The Gaussian control has an exact finite-$N$ Rice benchmark
\[
 \sqrt\kappa\,\frac2N
 \sqrt{\frac{\sum_{q=-N/2}^{N/2}q^2e^{-2\kappa q^2/N^2}}
              {\sum_{q=-N/2}^{N/2}e^{-2\kappa q^2/N^2}}}.
\]
It is close to one throughout the displayed large-heat range.
The CUE data reproduce a substantial deficit. They are consistent with the
conditional-noise prediction at the scale of the sampling errors, with
some pointwise deviations exceeding two standard errors. They do not
independently establish a uniform $0.5\%$ match or a limiting decimal.
No doubled-grid root count changed among the checked heated samples.
The largest spatial mean-$V$ residual in the $N=4096$ model calculation
was $1.66\times10^{-8}$; the defect-identity residual was
$8.27\times10^{-9}$. Such checks do not turn sampling into a proof.

\subsection{Pure Fourier chaos}
The second experiment generates \eqref{eq:circlefield} with cutoff $K=65536$
on an $8K$ grid, then evaluates the Gaussian-weighted variance from
$e^{2X_K}\,d\theta$. A common exponential normalisation is removed to avoid
overflow; it cancels from all ratios. There are $32$ independent fields.
The initial double-precision FFT run stopped on an impossible negative
weighted variance in sample 30, caused by cancellation against a very
uneven measure. No result from that failed run was used. Repeating the same
seed with extended-precision FFT completed all samples, with maximum
spatial mean-$V$ residual $1.21\times10^{-8}$. The failure log is retained.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrr}
\toprule
$Ks$ & Model coefficient & SE & Spatial mean of $V^2$\\\midrule
5 & 0.91582 & 0.00009 & 1.76037 \\
10 & 0.90910 & 0.00013 & 1.80790 \\
20 & 0.90500 & 0.00019 & 1.84096 \\
40 & 0.90221 & 0.00024 & 1.86439 \\
80 & 0.90021 & 0.00041 & 1.88080 \\
160 & 0.89850 & 0.00055 & 1.89612 \\
320 & 0.89637 & 0.00065 & 1.91021 \\
640 & 0.89462 & 0.00101 & 1.93509 \\
1280 & 0.89385 & 0.00146 & 1.94501 \\
\bottomrule
\end{tabular}
\caption{Independent finite-cutoff critical-chaos simulation. Errors are across
the 32 fields, not across their correlated spatial grid points.}\label{tab:pure}
\end{table}

The measured coefficient decreases from $0.91582$ at $Ks=5$ to $0.89385$
at $Ks=1280$. This reproduces the reported drift qualitatively and closely
at matching finite scales. The data do not enclose $c_{\rm crit}$.
There is no derived error rate justifying either a reciprocal-logarithm or
reciprocal-square-root-logarithm extrapolation. The exact model theorem
proves the specified iterated limit, not every simultaneous cutoff and zoom
regime used in numerical rows.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/large_heat_replay.pdf}
\caption{Independent simulations. Error bars are one standard error across
independent samples. No extrapolated limiting constant is plotted.}
\end{figure}

\subsection{Historical exploratory fits}

Before the exact-law proof, the saved Fourier-chaos samples were
used to explore the value $\sqrt\pi/2$. The original numerical rows
and fit outputs are retained here. A weighted linear fit of the
measured coefficient against
$2-\widehat{\mathbb EV^2}$ gives intercepts $0.88668$ and $0.88804$
on the six and four largest window widths, respectively, compared
with $\sqrt\pi/2=0.8862269\ldots$.
The fitting script uses inverse squared sampling errors of the coefficient
as weights. Both fitted coordinates are estimated from the same 32
fields, reused at all widths. Resampling whole fields, with the fit
weights fixed, gives bootstrap sampling standard deviations $0.00063$
and $0.00107$, respectively, from $20000$ resamples with seed
$2026122906$. This preserves the dependence among widths and between
the fitted coordinates. Their sampling variability does not
control the cutoff or extrapolation bias. No linear correction law,
confidence interval for the limiting constant, or exponential law
for $V$ is established by this calculation.

\subsection{A certified decimal value}\label{sec:certified-constant}
Theorem~\ref{thm:exact-critical-constant} gives the analytic identity
$c_{\rm crit}=\sqrt\pi/2$. Exact rational arithmetic then gives
\begin{equation}\label{eq:certified-constant}
 \begin{split}
 0.886226925452758013649083741670
 &<c_{\rm crit}\\
 &<0.886226925452758013649083741671.
 \end{split}
\end{equation}
The interval has width $10^{-30}$. Its certificate uses Machin's identity
\[
 \pi=16\arctan(1/5)-4\arctan(1/239).
\]
For $0<x<1$, consecutive partial sums
\[
 S_n(x)=\sum_{j=0}^{n-1}\frac{(-1)^j x^{2j+1}}{2j+1},
 \qquad S_{n+1}(x),
\]
bracket $\arctan x$ by the alternating-series remainder bound.
Taking $n=60$ for $x=1/5$ and $n=20$ for $x=1/239$ produces
rational numbers $P_-<\pi<P_+$. If $L$ and $U$ denote the two
endpoints in \eqref{eq:certified-constant}, the saved rational
certificate verifies
\[
 4L^2<P_-<\pi<P_+<4U^2.
\]
All comparisons use integer numerators and denominators, so the
rounding enclosure has no floating-point or sampling error.
The script \texttt{certify\_constant\_decimal.py} reproduces the
certificate. It certifies this decimal consequence of the theorem;
the cutoff identification, Ward recursion and moment determinacy are
proved in Section~\ref{sec:exact-constant}.

\subsection{A finite heated circular beta-ensemble pilot}
\label{sec:beta-numerical-pilot}
A separate experiment tests the finite circular ensembles in
Conjecture~\ref{conj:circular-beta-heat}. It uses $300$ independent
polynomials in each of the six cells
$\beta\in\{2,4,8\}$ and $N\in\{512,1024\}$.
The finite Killip--Nenciu sampler~\cite{KN} has
\[
 |\alpha_k|^2\sim
 \operatorname{Beta}\bigl(1,\beta(N-k-1)/2\bigr)
 \quad(0\le k<N-1),
\]
independent uniform phases and a terminal unit-modulus variable.
This decreasing-shape finite sampler is distinct from the
increasing-degree coupling used to state the conjecture; both give
the same circular-ensemble polynomial law. The heat multipliers are
exactly~\eqref{eq:weight}. The five tested heats are
$32,64,128,256,512$; Table~\ref{tab:beta-heat-pilot} displays three of
them. Every row comes from a distinct pseudorandom stream with
NumPy SeedSequence entropy $[20261230,1000\beta,N]$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$\beta$ & $N$ & $\kappa=32$ & $\kappa=128$ & $\kappa=512$ & $c_\beta$\\
\midrule
2 & 512  & $0.9327\pm0.0043$ & $0.9125\pm0.0065$ & $0.9083\pm0.0093$ & 0.88623\\
2 & 1024 & $0.9353\pm0.0028$ & $0.9206\pm0.0045$ & $0.8991\pm0.0068$ & 0.88623\\
4 & 512  & $0.9786\pm0.0045$ & $0.9546\pm0.0064$ & $0.9490\pm0.0094$ & 0.93999\\
4 & 1024 & $0.9702\pm0.0031$ & $0.9521\pm0.0043$ & $0.9553\pm0.0063$ & 0.93999\\
8 & 512  & $1.0009\pm0.0045$ & $0.9898\pm0.0069$ & $0.9773\pm0.0089$ & 0.96931\\
8 & 1024 & $0.9976\pm0.0032$ & $0.9802\pm0.0047$ & $0.9749\pm0.0064$ & 0.96931\\
\bottomrule
\end{tabular}
\caption{New finite heated circular-ensemble pilot. Entries are the
sample mean of $\sqrt\kappa R_N^{(\beta)}(\kappa)/N$, with one
standard error across independent polynomials. The final column is
the analytic candidate coefficient; it is not a fitted value.}
\label{tab:beta-heat-pilot}
\end{table}

Heated real angular zeros are counted by sign changes on a $32N$
grid. The first $20$ polynomials in each cell are also counted on a
$64N$ grid at every heat; all $600$ comparisons agree.
At zero heat every polynomial is checked on a $64N$ grid against
the known count $N$. One $\beta=2$, $N=1024$ sample requires a
$128N$ grid to recover that count. All $1800$ final zero-heat checks
recover $N$. The relative imaginary residual of the centred real
field is at most $4.32\times10^{-16}$.

The means decrease between the smallest and largest tested heat in
each cell, and the larger-$\beta$ cells give larger scaled counts.
At $\kappa=512$ all six means remain above their proposed limiting
coefficients; some differences exceed two sampling standard errors.
These finite-size and finite-heat effects are not included in the
reported standard errors. Different heats on one polynomial are
correlated. Sign counting can miss sufficiently close pairs, and the
subset checks do not certify every count. No extrapolation or
controlled asymptotic error is inferred.

The script \texttt{simulate\_heated\_circular\_beta.py} and the
separate \texttt{numerical\_outputs} records retain the seeds, raw
integer counts, refinement checks, means, sampling errors and runtime
versions. The preceding CUE and pure-chaos datasets are unchanged.

\FloatBarrier
\section{Consequences and further questions}\label{sec:discussion}

The limiting object describes both the zeros that remain on the circle
and the zeros that have left it. Conditional Gaussianity is compatible
with a random covariance: the retained critical-chaos measure survives
the heat smoothing. The density deficit in \eqref{eq:intro-deficit}
quantifies its effect on real zeros. The whole local process contains
more information than the survival coefficient alone.

Using the proved RH input and assuming full local GUE convergence,
the completed xi function has
the same survival curve in the microscopic negative-heat window.
In Corollary~\ref{cor:zeta-large-heat}, the height limit precedes the
large-heat limit. The matrix results are unconditional.

Theorem~\ref{thm:exact-critical-constant} evaluates the survival
coefficient exactly:
\[
 c_{\rm crit}=\frac{\sqrt\pi}{2},\qquad
 r(\kappa)\sim\frac{\sqrt\pi}{2\sqrt\kappa}.
\]
The measure theorem extends the joint law of the Gaussian-window
barycentre $b_t$ and variance $v_t$ to every $q=2/\beta>0$.
For $\lambda\in\R$ and $s\ge0$,
\begin{equation}\label{eq:joint-window-transform}
 \E\exp\left(i\lambda\frac{b_t}{\sqrt t}-s\frac{v_t}{t}\right)
 =e^{-q\lambda^2/2}(1+qs)^{-1/q}.
\end{equation}
The mean and variance are independent at one prescribed window.
The measure itself remains random, and the theorem makes no
independence assertion about windows at distinct positions or scales.

Theorems~\ref{jacobi:critical-measure}, \ref{beta:match} and
\ref{atomic:chaos} determine the whole Gaussian-window measure
throughout $\beta>0$:
its Jacobi recurrence coordinates are independent Gaussians and
gamma variables. This is Vir\'ag's increasing-entry $\beta$-Hermite
measure with the Gaussian-window scale. The critical mean--variance
law is its initial Jacobi level at $\beta=2$.
The entire Gaussian pairing in Corollary~\ref{jacobi:field} then
describes the same limiting zero process through $J$ and independent
Gaussian noise. The random positive scalar in its covariance is
retained explicitly. At every $\beta>0$, the finite
orthogonal-polynomial zero laws are the Gaussian $\beta$-ensemble
marginals established in the tridiagonal literature, specialising
to GUE at $\beta=2$. The nested Jacobi coupling does not assert the
usual matrix-corners law.

For $\beta>2$, the missing analytic step is supplied by the uniform
replica bounds and the two ordered cutoff limits in
Lemma~\ref{beta:ward-limit}. The resulting full-measure identity
is stronger than a comparison of fractal spectra. On every compact
interval, Gaussian weighting changes masses by bounded positive
factors, so local dimensions, their level-set spectra and partition
exponents transfer directly (Corollary~\ref{beta:fractal-spectra}).
This answers the real-line fractal-spectrum comparison raised in
\cite[Section~4, Question~1]{Virag2014} within the stated
subcritical, critical and KPZ-dual atomic family.
Below $\beta=2$, Theorem~\ref{atomic:duality} proves the full
Poisson--Dirichlet resampling identity by an all-order Ward
intertwiner. The stable construction gives exact ranked masses
and their directing subcritical window. In particular the
two-sample coincidence probability is $1-\beta/2$.
Corollary~\ref{atomic:annealed} gives exact duality of the annealed
position law and its continuation without freezing.

The first two Jacobi edges give an exact local statistic of the real
zeros. Theorem~\ref{geom:repulsion} proves that the unfolded pair
density is $\pi|s|+o(|s|)$, while the deterministic Hermite Gaussian
control gives $(\pi^2/4)|s|+o(|s|)$. The Palm law in
Theorem~\ref{geom:palm} identifies the associated sampling bias:
$2b_1^2$ has the exponential law at an ordinary point and the
$\operatorname{Gamma}(3/2,1)$ law at a typical zero. These conclusions
use analytic Rice arguments and an integrable random bound; no
finite-matrix pair-correlation convergence is inferred from them.

Theorem~\ref{geomq:theorem} extends the same calculation to the
stationary Gaussian-Jacobi zero process for every $\beta>0$.
Its unfolded coefficient is $\pi^2/(4c(q)^2)$, and the typical-zero
first-edge shape is $q^{-1}+1/2$, where $q=2/\beta$.
In particular, the mean variance divided by $t$ at a typical zero
is $1+q/2=1+1/\beta$. This is an analytic consequence of marked
Rice and the invariant Toda law; it uses no new simulation.

The logarithmic mass exponent explains the first two variance moments;
the exact covariance supplies the all-order Ward recursion. The
finite-cutoff bounds control its critical limit, including nearby
replicas and the random Gibbs denominator. The covariance interpolation
argument identifies that limit with the same projective measure that
arises from the Haar polynomials. These steps connect the exact law
to the matrix survival coefficient.

Corollary~\ref{toda:all-windows} closes the joint-window question:
one spectral measure determines the entire continuous family of
Gaussian windows at all positions and widths by
\eqref{eq:all-window-reweighting}. The denominators are positive
and finite simultaneously by the canonical mass-growth bound
or the stable-chaos Gaussian domination argument.
The windows are coupled functions of that one random measure.

At fixed width the relationship is a global Toda flow.
Theorem~\ref{toda:global} establishes an invariant
increasing-shape Gaussian/gamma product law on the half-line,
with the drift $-t$ in every diagonal equation. The finite
pressure boundary supplies an exactly invariant probability before
the infinite limit is taken; pathwise growth and uniqueness then
identify the spectral tilt for all real times. This argument also
applies to every $\beta>0$. Corollary~\ref{toda:window-conjugacy}
now identifies the same flow with subcritical, critical or atomic
windows throughout that range.
Corollary~\ref{toda:window-correlations} gives exact differential
relations between window covariances, a fourth-order local
covariance expansion, and the logarithmic partition-function mean.

\subsection{A conjecture for heated circular beta ensembles}
\label{sec:circular-beta-conjecture}
The full measure identity gives a precise candidate for the heat limit
outside the unitary case. Let $\beta\ge2$ be fixed and finite, put
$q=2/\beta$, and sample $\theta_1,\ldots,\theta_N$ with density
proportional to
\[
 \prod_{j<k}|e^{i\theta_j}-e^{i\theta_k}|^\beta
 \quad\hbox{on }[0,2\pi)^N.
\]
Write
\[
 P_N^{(\beta)}(w)=\prod_{j=1}^N(1-w e^{-i\theta_j})
     =\sum_{m=0}^N d_m^{(N,\beta)}w^m,\qquad
 P_{N,-\kappa}^{(\beta)}(w)=\sum_{m=0}^N
 e^{\kappa(m/N)(1-m/N)}d_m^{(N,\beta)}w^m.
\]
Let $R_N^{(\beta)}(\kappa)$ count its unit-circle roots with
multiplicity, and use the local coordinate
$z=-i\log w/s_{N,\kappa}$ with
$s_{N,\kappa}=\sqrt{2\kappa}/N$, as in
\eqref{eq:intro-zero-measures}.

The finite polynomial has the Szeg\H{o} representation in
\cite[Section~7, equations (7.1)--(7.2)]{NPS}, with independent
rotationally invariant innovations
$|\alpha_j|^2\sim\operatorname{Beta}(1,(j+1)/q)$ and independent
uniform terminal phase $\eta=e^{i\psi}$.
Use that representation to define the real entire centred field
\[
 Y_{N,\kappa}^{(\beta)}(z)=
 \frac{e^{-i\psi/2}}{i}e^{-iNs_{N,\kappa}z/2}
 e^{-\kappa/4}
 P_{N,-\kappa}^{(\beta)}(e^{is_{N,\kappa}z}).
\]
For $K=\lfloor N/8\rfloor$, put
\[
 \mathcal C_N^{(\beta)}=
 \sigma(\alpha_0,\ldots,\alpha_{K-1},\eta),\qquad
 (A_{N,\kappa}^{(\beta)})^2=
 \E\bigl[Y_{N,\kappa}^{(\beta)}(0)^2\mid
                  \mathcal C_N^{(\beta)}\bigr].
\]
This is a spatially constant random normalisation. The conjecture below
uses the corresponding unit-variance representative of the limiting
Gaussian mixture,
\begin{equation}\label{eq:beta-heat-candidate}
 \mathcal H_\beta(z)=e^{-z^2/2}
        \langle\xi,e^{zJ_{q,1/2}}e_0\rangle.
\end{equation}
Here $\xi$ is independent standard real Gaussian noise, independent of
the Jacobi matrix. Conditional on its spectral measure
$\nu_{q,1/2}$, this is Gaussian convolution with $M_q$ divided by
$\bigl(\int e^{-u^2}M_q(du)\bigr)^{1/2}$.

\begin{conjecture}[The heated circular beta-ensemble limit]
\label{conj:circular-beta-heat}
For every fixed finite $\beta\ge2$, first take $N\to\infty$ at
each fixed $\kappa>0$, and then take $\kappa\to\infty$.
In the iterated sense of~\eqref{eq:intro-iterated-law},
\[
 \frac{Y_{N,\kappa}^{(\beta)}}{A_{N,\kappa}^{(\beta)}}
       \Longrightarrow\mathcal H_\beta
\]
in the compact-open topology on entire functions. The associated local
complex and real zero measures converge jointly, and their local
first-moment measures converge as well.
Consequently,
\begin{equation}\label{eq:beta-survival-conjecture}
 \lim_{\kappa\to\infty}\limsup_{N\to\infty}
 \left|\sqrt\kappa\,\frac{\E R_N^{(\beta)}(\kappa)}N
       -c_\beta\right|=0,
 \qquad
 c_\beta=\sqrt{\frac2\beta}\,
       \frac{\Gamma((\beta+1)/2)}{\Gamma(\beta/2)}.
\end{equation}
\end{conjecture}

The coefficient follows from the proved candidate field, rather than
from an extrapolation of a finite-ensemble simulation. At window
variance $t=1/2$, its real-zero intensity is
$c_\beta/(\sqrt2\pi)$. Rotation invariance converts this intensity
to~\eqref{eq:beta-survival-conjecture} with no additional factor.
If the fixed-heat survival curve $r_\beta(\kappa)$ exists, the prediction
is $r_\beta(\kappa)\sim c_\beta/\sqrt\kappa$.
At $\beta=2$, the zero-process and survival assertions are the
proved CUE results, and the conditional second-moment normalisation
is the unit-variance form of the local-field limit.
Indeed, the joint covariance identification in the proof of
Theorem~\ref{thm:heat-full-clt}, with the compact-open tightness
of Theorem~\ref{thm:functional-limit}, gives jointly
\[
 \left(\frac{Y_{N,\kappa}^{(2)}}{a_{N,\kappa}},
       \frac{(A_{N,\kappa}^{(2)})^2}{a_{N,\kappa}^2}\right)
 \Longrightarrow
 \left(\mathcal G,\int e^{-u^2}\widehat M(du)\right).
\]
Here $a_{N,\kappa}$ is \eqref{eq:heat-amplitude} and
$\widehat M$ is the representative in
Theorem~\ref{thm:heat-full-clt}. The limiting second coordinate
is positive and finite. Continuous scalar division therefore
gives $\mathcal H_2$. This uses the joint covariance statement;
marginal field convergence alone would not justify the change
of normalisation.

The parameter $q=2/\beta$ is consistent with the holomorphic-chaos
description of circular-ensemble coefficients in~\cite{NPS}.
The large-frequency Gaussian-mixture theorem of
\cite{NPSV2025} also covers every $\beta>2$, but its circular-ensemble
corollary has sublinear coefficient index. It does not supply the
central band $m\simeq N/2$ used by this heat packet. Covariance
identification, a conditional Gaussian approximation and local
count integrability in that band are still required to prove the
conjecture. The conjecture has no simultaneous growing-$N,\kappa$
claim, no uniformity as $\beta\to\infty$, and no assertion about
finite-ensemble pair-density convergence or nearest-neighbour gaps.

The earlier numerical experiments in Section~\ref{sec:numerics}
test the $\beta=2$ instance and its critical-chaos control model.
The separate finite-ensemble pilot in
Section~\ref{sec:beta-numerical-pilot} directly samples heated circular
ensembles at $\beta=2,4,8$. It provides finite-scale observations
with saved raw counts and grid checks, without an asymptotic error
bound.

Several questions remain. A quantitative version of the local
covariance identification would be needed for a simultaneous
matrix-size and heat regime and for a rate of approach to
$\sqrt\pi/2$. Local process and first-moment convergence do not by
themselves establish convergence of higher zero correlations.
Closed correlation formulas at arbitrary window separations and
quantitative mixing remain to be determined. The global stationary
flow does not by itself imply relaxation to equilibrium.
Conjecture~\ref{conj:circular-beta-heat} states the heated circular
$\beta$-ensemble extension with coefficient $c_\beta$.
It still needs estimates for central-band innovations, conditional
Gaussian approximation and passage of count expectations. The
$\beta\ge2$ measure identity supplies its limiting environment;
the finite-ensemble convergence is a separate assertion.
The atomic measure identity below $\beta=2$ supplies no additional
finite-ensemble heat-limit assertion.

The displayed finite-size data retain their original values. They
illustrate the density deficit and the slow approach to the limiting
coefficient. The rational enclosure in
Section~\ref{sec:certified-constant} follows from the exact theorem and
Machin's identity. Sampling errors and exploratory extrapolations
supply no asymptotic error rate.

\paragraph{Source and computational material.}
The accompanying revision package contains the complete manuscript
source, build instructions, verification scripts, seeds, numerical logs and
checksums. No numerical computation is used to replace an analytic
proof step. Symbolic checks and simulations used Python with NumPy,
SciPy, SymPy and Matplotlib; precise versions are recorded in the package.
The Jacobi Ward verification uses only Python integers and rational
arithmetic. It checks every partition of even degree through fourteen
in the main family and through ten in the shifted family, together
with two deliberately incorrect entry laws. These finite checks
are separate from the formal all-order proof. The atomic extension
adds exact checks of all 82 even replica moments through degree ten
and of the Ward-operator intertwiner for all 138 partitions through
degree ten. Its logarithmic proof applies at every order.

\paragraph{Preparation.}
Generative-AI assistance was used for mathematical exploration,
drafting, editing and preliminary proof review. The accompanying
proof ledger distinguishes analytic arguments, cited inputs and
numerical checks. These internal checks are not an external
mathematical referee report.



\end{document}